\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid
  \pdftrailerid{\pdfmdfivesum file{\jobname.tex}}
\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=25mm,top=25mm,bottom=24mm,headheight=22pt,headsep=6mm]{geometry}
\usepackage{xcolor,booktabs,titlesec}
\definecolor{ink}{HTML}{162F45}
\definecolor{sea}{HTML}{006662}
\definecolor{slate}{HTML}{486174}
\usepackage[unicode,colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=0,linktoc=all]{hyperref}
\hypersetup{pdfauthor={Axel Hu (sponsor)},pdftitle={Exact overlaps and dimension for stationary measures and conformal attractors},
 pdfsubject={Entropy of exact products, distinct-map pressure and invariant quotients},
 pdfkeywords={iterated function systems, stationary sources, exact overlaps, dimension, entropy, pressure}}
\renewcommand{\thepart}{\arabic{part}}
\counterwithin{section}{part}
\renewcommand{\thesubsection}{\thesection(\alph{subsection})}
\hypersetup{bookmarksdepth=2}
\newcommand{\area}{Introduction}
\newcommand{\tocjump}{\hyperref[contents]{Contents}}
\newcommand{\morecontents}{\newpage\hypertarget{continuation}{}\section*{Contents}}
\newcommand{\journalhead}{%
  \vbox{%
    \hbox to\textwidth{%
      \footnotesize\sffamily\color{slate}\area\hfil
      \tocjump\enspace{\color{slate!60}\textbar}\enspace
      \hyperref[overview]{Results}\enspace{\color{slate!60}\textbar}\enspace
      \hyperref[allresults]{Index}\hspace{1.45em}%
      \makebox[1.9em][r]{\bfseries\color{ink}\thepage}\strut}%
    \vskip 3.5pt{\color{slate!35}\hrule height .4pt}}}
\makeatletter
\newcommand{\ps@research}{%
  \let\@oddhead\journalhead\let\@evenhead\journalhead
  \let\@oddfoot\@empty\let\@evenfoot\@empty}
\makeatother
\titleclass{\part}{straight}
\titleformat{\part}[display]{\color{ink}\LARGE\bfseries}
  {\normalsize\sffamily\bfseries\color{sea}\MakeUppercase{Chapter \thepart}}{.45em}{}[\vspace{.45em}{\color{sea}\titlerule[.75pt]}]
\titlespacing*{\part}{0pt}{0pt}{2ex}
\titleformat{\section}{\Large\bfseries\color{ink}}{\textcolor{sea}{\thesection}}{.65em}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{\textcolor{sea}{\thesubsection}}{.55em}{}
\titleformat{\paragraph}[runin]{\bfseries\color{ink}}{}{0pt}{}[\,]
\titlespacing*{\section}{0pt}{3ex plus .8ex minus .6ex}{1.35ex}
\titlespacing*{\subsection}{0pt}{2.3ex plus .5ex minus .35ex}{1ex}
\titlespacing*{\paragraph}{0pt}{1.8ex plus .4ex minus .2ex}{.5em}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{.75em}{3.05em}}
\renewcommand*\l@part[2]{%
  \addpenalty{-300}\addvspace{1.25ex}%
  \begingroup\bfseries\color{ink}\def\@pnumwidth{2.25em}%
  \@dottedtocline{0}{0em}{1.8em}{#1}{#2}%
  \endgroup\nobreak\smallskip}
\makeatother
\allowdisplaybreaks[1]
\author{Sponsored by Axel Hu}
\newcommand{\researchdisclosure}{The mathematics, writing and formal proofs used extensive AI assistance.
Codex prepared the text from the manuscripts identified in
\hyperref[formal]{Appendix~\ref*{formal}}, which gives the scope of the Lean verification.}
\newcommand{\arX}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\principal}[3]{%
  \ref{#1} & \hyperref[#1]{#2} & \pageref{#1} & \pageref{#3}}
\newcommand{\entry}[2]{\hyperref[#1]{#2} & \pageref{#1}}
\newcommand{\go}[2]{\hyperref[#1]{#2} (p.~\pageref{#1})}
\usepackage{tikz,array}
\newtheorem{thm}{Theorem}[section]
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\pr}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\KL}{\mathsf D}
\newcommand{\HH}{\mathrm H}
\newcommand{\MI}{\mathrm I}

\newcommand{\PP}{\mathcal P}

\newcommand{\rw}{h_{\rm RW}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\cD}{\mathcal D}
\newcommand{\cC}{\mathcal C}
\newcommand{\dimh}{\dim_{\rm H}}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\tv}{\mathrm{TV}}

\newcommand{\1}{\mathbf 1}
\newcommand{\Law}{\mathcal L}
\newcommand{\Torus}{\mathbb T}

\newcommand{\past}{\mathcal F}

\newcommand{\ind}{\mathbf 1}

\newcommand{\id}{\mathrm{id}}

\newcommand{\im}{\operatorname{Im}}
\newcommand{\ph}{\varphi}

\newcommand{\Ox}{\mathrm O}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\st}{\mathsf C}
\newcommand{\hn}{\mathsf h}
\newcommand{\sr}{\mathsf R}
\newcommand{\len}[1]{|#1|_0}
\newcommand{\dir}{\operatorname{dir}}
\newcommand{\aff}{\operatorname{aff}}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\numberwithin{equation}{section}
\begin{document}

\thispagestyle{empty}
\phantomsection\label{overview}
\pdfbookmark[0]{Principal results}{overview}
\begin{center}
{\color{ink}\LARGE\bfseries Exact overlaps and dimension for stationary\\[4pt]
measures and conformal attractors\par}
\vspace{1.05em}
{\normalsize Sponsored by Axel Hu\par}
\vspace{.3em}
{\small Revised 26 December 2026\par}
\end{center}
\begin{abstract}
A product of contractions may have many spellings. We compute
dimensions by grouping equal products at each length, adding
their probabilities for measures and counting them once for sets.
For real analytic contractions
of an interval with nonvanishing derivatives and no common
fixed point the answers are the
entropy rate divided by the Lyapunov exponent and the zero of
the distinct-map pressure, both capped at one. We assume no
separation. For stationary measures we take positive one-letter
probabilities and require that the independent
product of the past and future marginals be absolutely continuous
with respect to the joint law. This allows infinite mutual information.

For holomorphic systems periodic multipliers distinguish a planar
case from two real cases, one of which requires projections. For
similarities we give a formula on invariant quotients, and show
how reversing the absolute continuity condition for an ergodic
source can force the quotient to depend on a common state. For conformal systems in
higher dimensions without a common fixed point we count restrictions
to the smallest generalized sphere containing the attractor. Normal
rotations can change the answer from codimension three onwards.
\end{abstract}

\medskip
\noindent{\large\bfseries\color{ink}Principal results}\hfill
{\small\sffamily\go{contents}{Contents}\quad\go{intro}{Introduction}}\par
\smallskip
\begingroup
\small\renewcommand{\arraystretch}{1.28}
\noindent\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}llrr@{}}
\toprule
Setting & No. & Result & Statement & Proof\\
\midrule
Interval & \principal{line:th:analytic}{Stationary projections}{line:sc:first}\\
 & \principal{line:cor:iid}{Independent letters}{line:cor:iid}\\
 & \principal{line:t:formula}{Dimension of the attractor}{part:interval}\\
 & \principal{line:p:periodic}{A periodic test for a common coordinate}{line:periodic-proof}\\[2pt]
Plane & \principal{plane:thm:real}{Real multipliers and invariant curves}{plane:s:real}\\
 & \principal{plane:th:analytic}{Stationary measures in the three cases}{plane:s:reduction}\\
 & \principal{plane:t:formula}{Attractors and the projection obstruction}{part:complex}\\[2pt]
Similarities & \principal{sim:ordinary}{Invariant quotients and fibres}{sim:free-join}\\
 & \principal{sim:main}{State-dependent quotients and fibres}{sim:sec:states}\\
 & \principal{sim:cost}{The cost of a fixed subspace}{sim:sec:cost}\\
 & \principal{sim:thm:tail}{A sharp weak second-moment threshold}{sim:sec:tail}\\[2pt]
Conformal & \principal{sphere:thm:main}{Dimension for full spherical span}{sphere:sec:geom}\\
 & \principal{sphere:thm:intrinsic}{Restrictions to the smallest sphere}{sphere:sec:extension}\\
 & \principal{sphere:thm:low-order}{Dimensions of orders between zero and one}{sphere:sec:low-order}\\
 & \principal{sphere:thm:exterior}{An exterior fixed point and prefix codes}{sphere:sec:exterior}\\
\bottomrule
\end{tabular*}
\endgroup
\par\smallskip
{\footnotesize\color{slate}\noindent The last two columns give page numbers. For the planar affine cases see \go{plane:s:reduction}{the reduction}.}\par
\medskip
\noindent{\small\sffamily\go{joint:p:two}{Two histories}\hfill
\go{pressure:guide}{Pressure proofs}\hfill
\go{formal}{Lean verification}\hfill
\go{allresults}{Index of results}}
\vfill
\noindent\begin{minipage}{\linewidth}
\footnotesize\color{slate}
\researchdisclosure
\end{minipage}

\clearpage
\renewcommand{\area}{Exact overlaps and dimension}
\phantomsection\label{contents}
\pdfbookmark[0]{Contents}{contents}
\begingroup
\renewcommand{\baselinestretch}{1.14}\normalsize
\tableofcontents
\endgroup
\clearpage
\renewcommand{\area}{Introduction}
\makeatletter
\def\toclevel@section{0}\def\toclevel@subsection{1}
\makeatother

\setcounter{secnumdepth}{0}
\renewcommand{\theequation}{\arabic{equation}}
\section{Introduction}\label{intro}

Choose a point by reading a sequence of contractions from the
outside in. How much of the sequence can one recover by observing
the point at scale $r$? The first loss of information can occur
before the point is chosen. Several words can prescribe exactly
the same map. The harder question is whether products which are
merely very close cause a further loss of dimension.

\subsection{Nine words, seven maps}

Take $f_i(x)=x/2+i/4$ on $[0,1]$, for $i=0,1,2$. A word $ij$
gives $f_i f_j(x)=x/4+(2i+j)/8$. For instance, $02$ and $10$
agree at every input. At length two the whole calculation fits in
one table.
\begin{center}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lccccccc@{}}
\toprule
Translation in eighths & 0 & 1 & 2 & 3 & 4 & 5 & 6\\
\midrule
Spellings & $00$ & $01$ & $02,10$ & $11$ & $12,20$ & $21$ & $22$\\
Mass for uniform i.i.d.\ letters & $1/9$ & $1/9$ & $2/9$ & $1/9$ & $2/9$ & $1/9$ & $1/9$\\
Weight for pressure & $4^{-s}$ & $4^{-s}$ & $4^{-s}$ & $4^{-s}$ & $4^{-s}$ & $4^{-s}$ & $4^{-s}$\\
\bottomrule
\end{tabular}
\end{center}
For independent uniform letters the entropy of the random map is $\log_2 9-4/9$ bits. For the
attractor the sum of weights is $7\cdot4^{-s}$. The two rows use
the same equivalence classes. The difference lies in what we do
with a second spelling.

Now concatenate two such blocks. A pair of translation indices
$(a,b)$ gives translation $(4a+b)/32$. Already $(0,4)$ and
$(1,0)$ give the same map. Choosing one word in each column has
left a new relation across the join. Thus a formula for stationary
measures, even for every choice of block weights, leaves a genuine
problem in the lower bound for the attractor.

\subsection{What to observe}

Let $K$ be the attractor of a finite family of injections.
We use $f_{uv}=f_u\circ f_v$, so the first letter acts last.
For a word of length $n$ let $X_w$ denote the map it induces in
the space being observed. Put $\mathcal D_n=\{X_w:|w|=n\}$.
If $p[w]$ is the probability of $w$, the law of $X_{W_n}$ is
\[
   \pi_n(X)=\sum_{\substack{|w|=n\\ X_w=X}}p[w],
   \qquad R=\lim_{n\to\infty}\frac1n\HH(\pi_n).
\]
Here $W_n$ is a random prefix and $\HH$ is Shannon entropy.
At each length only equality of the induced functions identifies
two entries. In particular an intersection of cylinder images
does not identify the functions. For stationary letters,
subadditivity gives the limit whenever the observed maps compose.
The entropy rate can be far below that of the letters.

For a conformal product let $s_X$ be its largest derivative norm
on $K$, or a uniformly comparable scale, and let $\chi$ be the
mean exponential contraction rate. In the scalar formula the
second quantity to compute is the zero $s_*$ of
\[
       P(t)=\lim_{n\to\infty}\frac1n
                       \log\sum_{X\in\mathcal D_n}s_X^t .
\]
In the cases where a single intrinsic dimension $k$ suffices, the
two answers take the form
\begin{equation}\label{intro:scalar}
     \dim\mu=\min\{k,R/\chi\},\qquad
     \dimh K=\min\{k,s_*\}.
\end{equation}
Here $\mu$ is the law of the coded point. The set result is
independent of the source. We obtain exact dimensionality for
the measure and equality of Hausdorff, packing and both box
dimensions for the set in the settings stated in Chapter~\ref{part:results}.
The geometric choice of $X$ and the exceptions to
\eqref{intro:scalar} are essential.

\paragraph{An interval and a plane domain.}
On a real interval, nonvanishing derivatives, uniform contraction
and the absence of a common fixed point give \eqref{intro:scalar}
with $k=1$ for analytic maps. A useful way to recognize the
similarity case is to fix one letter $g$ and inspect a family
of words $g^nP_i$ for each generator. After division by the
absolute multiplier of $g$ to the power $n$, the absolute
multipliers always converge. Recurrence of one exact value
along an unbounded subsequence for each of the prescribed tails
is equivalent to simultaneous linearization
(Proposition~\ref{line:p:periodic}).

For a holomorphic system, a single nonreal periodic multiplier
gives $k=2$. If all multipliers are real, an invariant real
analytic curve gives $k=1$. In the absence of such a curve the other possibility is a common
coordinate in which the maps are real homotheties spanning the
plane. There a projection onto a line can lose enough information
to determine the dimension. Example~\ref{plane:ex:seven} has
seven maps and no equal products of distinct words, yet only two digits survive
in the vertical projection.

\paragraph{Quotients and restrictions.}
For similarities let $E$ be the affine span of the attractor,
with an origin chosen in it. If a subspace $V$ is invariant
under the rotations, each map acts on $E/V$. Denote the
entropy rate there by $R_V$. The bound $\dim V+R_V/\chi$
allows for everything a point could still carry along a fibre.
Under the source condition below the least of these bounds is
attained as the dimension. Taking just $0$ and $E$ as candidates
recovers the two terms of the scalar minimum. The planar example
shows why the intermediate candidates matter.

In dimension at least three, conformal maps with a common exterior
fixed point reduce to similarities. In the absence of a common
fixed point on the compactified space one must first restrict
to the smallest generalized sphere containing $K$. This removes
normal rotations invisible to every point of $K$. In
Figure~\ref{sphere:fig:restriction} the $4^n$ ambient products
have just $2^n$ restrictions. After restriction the scalar
formula holds. Section~\ref{sphere:sec:low-order} treats orders
between zero and one under an additional hypothesis on the
costs of spellings, stated in \eqref{sphere:eq:ext-ref}.

\subsection{Which independence is needed?}\label{intro:cut}

Let $p$ be a stationary law on $\Lambda^{\mathbb Z}$ for a finite
alphabet $\Lambda$, with positive probability for each letter. Write
$A_i$ for the letters, $A_{i:j}=A_i\cdots A_{j-1}$, $W_n=A_{0:n}$ and
$\past_i=\sigma(A_j:j<i)$. The law obtained by cutting before
zero and joining independent halves is
\[
        q=p^-\otimes p^+,\qquad
        p^-=\Law(A_{<0}),\quad p^+=\Law(A_{\ge0}).
\]
The hypothesis used for the measure formulas just described is
\begin{equation}\label{cut:forward}
                         q\ll p .
\end{equation}
Every event available with positive probability after the cut
must occur with positive probability in the source. This suffices
to split a bounded number of times and transfer a sublinear
information estimate. It imposes no uniform bound on the density.
In Section~\ref{line:sc:example} the past shares infinitely many
bits of information even with the \emph{point} coded by the
future, while equality of maps costs a positive number of bits
per letter.

Lemma~\ref{cut:le:cuts} shows that \eqref{cut:forward} implies
equivalence and ergodicity of all positive powers of the shift.
For similarities we also treat the weaker assumption
\begin{equation}\label{cut:reverse}
              p\ll q\quad\text{and $p$ is ergodic}.
\end{equation}
A variable read from either side of the cut may now be
nonconstant. It can be invisible in every finite window, even
for a source positive on all finite words. The quotient must
then be allowed to move with the state. Theorem~\ref{sim:main}
conditions the entropy of the induced map on the two endpoint
states. Theorems~\ref{sim:cost} and~\ref{sim:thm:tail} quantify
the loss from insisting on a single subspace. In particular the
weak second-moment threshold $1/4$ is sharp under full support
and connectedness of the closed rotation group.

\subsection{From an observation to an exact product}

Suppose $\dim\mu=D<k$ in a scalar case. At the scale of a
typical word of length $n$, observing a point accounts for roughly
$nD\chi$ bits. The required inequality $R\le D\chi$ concerns
the entire exact map. Two obstructions separate these statements.
An observation is made at a single input, and the distances
between distinct maps have no prescribed lower bound.

For the first obstruction we vary the input using additional
letters. A report records a finite label for the whole map.
Tests based on derivatives and on a finite table of inputs
give very accurate reports at essentially the cost of one
observation. In the plane the argument of the derivative is
needed as well as its modulus. In higher dimensions one must
control the full orthogonal factor. The corresponding estimates
are in Sections~\ref{line:s:fine} and~\ref{sphere:sec:derivative-law}.

For the second obstruction we refine the report until it
determines the map. A sublinear error per refinement is useless
when the number of refinements is uncontrolled. In the analytic
argument the cost of each refinement is bounded by a difference
of conditional entropies at two resolutions. The sum telescopes.
A maximal estimate at the two ends of a word and a single typical
set for resampling keep the exceptional mass under control
throughout the sum.

A near coincidence can persist through several stages. Compare
two histories with common random words inserted at specified
positions. From the left we know the state just before a random
word. From the right we can reconstruct the state just after it
to a precision determined by the \emph{remaining} length. If both
histories charge very little information to that word, they give
too many edges in a graph of local analytic maps. The resulting
bound in Proposition~\ref{joint:p:two} serves twice, first for the
return of a discrepancy in a stationary sample, then for the
collisions created by independently repeating blocks for pressure.
The latter task leads to Chapters~\ref{part:interval} and~\ref{part:complex}.
In higher dimensions a simultaneous code handles all block
lengths at logarithmic cost (Theorem~\ref{sphere:thm:free-code}).

\paragraph{Relation to earlier work.}
For similarities with independent letters the quotient viewpoint
appears in~\cite{EO}. The role of exponential separation in the
real and complex analytic settings is discussed in~\cite{R,FR}.
We bring together the cut argument of~\cite{Cut}, the invariant
and moving quotients of~\cite{DR,CS}, the analytic constructions
of~\cite{AO,DP,QB,RM,CM,HP} and the restriction argument
of~\cite{MO}. Chapter~\ref{part:results} states the hypotheses
separately. Readers interested in the analytic measure proofs
can go from the cut estimates of Sections~\ref{cut:sc:cuts}
and~\ref{cut:sc:sample} directly to Chapter~\ref{part:analytic},
using Theorem~\ref{sim:ordinary} for the affine cases.

\paragraph{Conventions.}
Use base two for entropy and logarithms unless specified otherwise.
The similarity arguments in Sections~\ref{sim:sec:main}
and~\ref{sim:free-join}--\ref{sim:sec:tail} and Appendix~\ref{sim:sec:acbands}
use natural logarithms throughout. Entropy and Lyapunov exponent
change by the same factor. In word experiments $p_n$ is the law
of the spelling $W_n$. In the low-order formulas of
Sections~\ref{sphere:sec:main} and~\ref{sphere:sec:extension},
$p_n$ instead denotes its image on restricted products, called
$\pi_n$ above. The conformal formulas write $\rw$ for $R$.
Outside the cut conditions, $q$ may denote a local sampling law
or the order of a dimension.

\medskip
\noindent{\bfseries\color{ink}Four examples to compare}\par\smallskip
\begingroup
\small\renewcommand{\arraystretch}{1.18}
\noindent\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}lr@{}}
\toprule
Mechanism & What the example shows & Page\\
\midrule
Copying & \entry{line:sc:example}{Infinite shared information and exact relations}\\
Projection & \entry{plane:ex:seven}{A seventh map adds no points}\\
Common state & \entry{sim:sec:acopposite}{A quotient invisible in finite windows}\\
Normal rotation & \entry{sphere:sec:normal-factors}{Four full maps, two restrictions}\\
\bottomrule
\end{tabular*}\par
\endgroup
\setcounter{secnumdepth}{3}
\renewcommand{\theequation}{\thesection.\arabic{equation}}
\makeatletter
\def\toclevel@section{1}\def\toclevel@subsection{2}
\makeatother

\clearpage
\renewcommand{\area}{\hyperref[part:results]{\color{slate}Chapter 1\quad Dimension formulas and examples}}
\part{Dimension formulas and examples}\label{part:results}

\section{Real analytic contractions of an interval}\label{line:s:formula}

A generator may already be a composition of the others. Adjoining
it leaves the attractor unchanged but can change the law of a
random point. More generally, a single map can have many spellings
and two genuinely different maps can be arbitrarily close. We ask
how much information is lost when one passes from the words to
points of the attractor. On the interval the only identifications
we need to make are \emph{equalities of maps}.

Let $\Phi=(f_i)_{i\in\Lambda}$ be a finite nonempty family of real
analytic maps on a neighborhood of $I=[0,1]$. Suppose that
\begin{equation}\label{line:eq:hyp}
 f_i(I)\subset I,\qquad 0<\sigma\le |f'_i(x)|\le \rho<1
 \quad (x\in I),\qquad
           \bigcap_{i\in\Lambda}\operatorname{Fix}_I(f_i)
                    =\varnothing .
\end{equation}
Let $K$ be the attractor. Put $M=|\Lambda|$. A product
$f_{i_1}\cdots f_{i_n}$ denotes composition, with the
leftmost map outermost. Write $\mathcal D_n$ for the set of
distinct such maps, identifying all spellings giving the
same function on $I$. Logarithms are to base two unless stated otherwise.
For $w$ a spelling let $f_w$ denote its map. We use juxtaposition for
composition and $Px$ for evaluation.

For the measure statements take a stationary source with every
letter of positive probability and $p^-\otimes p^+\ll p$ as in
\eqref{cut:forward}. This implies the conclusions of Lemma~\ref{cut:le:cuts}.

Let $Y_i=\lim_{n\to\infty}f_{A_{i:i+n}}(0)$, $\mu=\Law(Y_0)$ and
$P_n=f_{W_n}$. Write $\HH$ for Shannon entropy and $\MI$ for mutual
information. Define
\[
   R=\lim_{n\to\infty}\frac1n\HH(P_n),\qquad
   \chi=-\E\log |f_{A_0}'(Y_1)|.
\]
The distribution of $P_n$ sums the probabilities of all the
spellings of each $W\in\mathcal D_n$. The limit exists by
subadditivity and stationarity. The number $\chi$ is positive.
\begin{thm}[Stationary projections]\label{line:th:analytic}
Under \eqref{line:eq:hyp} and \eqref{cut:forward}, with each letter of positive
probability, the measure $\mu$ is exact dimensional. For $\mu$-almost
every $x$,
\[
        \lim_{r\downarrow0}\frac{\log\mu(B(x,r))}{\log r}
              =\dim\mu=\min(1,R/\chi).
\]
\end{thm}

\begin{cor}[Independent letters]\label{line:cor:iid}
For a positive probability vector $(q_i)_{i\in\Lambda}$ and
$\mu=\sum_i q_i(f_i)_*\mu$ the same conclusion holds with
\[
  q_W^{(n)}=\sum_{w:\,|w|=n,\ f_w=W}\prod_{j=1}^n q_{w_j},
  \quad R=\lim_n\frac1n\HH\big((q_W^{(n)})_{W\in\mathcal D_n}\big),
  \quad \chi=-\sum_i q_i\int\log|f_i'|\,d\mu.
\]
\end{cor}
Indeed in the independent case the two laws in \eqref{cut:forward} coincide.
More generally a uniform lower bound
$p[uv]\ge c\,p[u]p[v]$ for the probabilities of concatenated
cylinders, $c>0$, suffices by extension from finite windows.

For sets the weight of a map is geometric. Put
\[
    L(W)=-\log\|W'\|_\infty,\quad
    Z_n(s)=\sum_{W\in\mathcal D_n} 2^{-sL(W)},\quad
    P(s)=\lim_{n\to\infty}\frac1n\log Z_n(s).
\]
The limit exists for $s\ge 0$
by submultiplicativity. The derivative bounds give
\[
     t\log\sigma\le P(s+t)-P(s)\le t\log\rho\quad(t\ge0).
\]
As $P(0)\ge0$, the function has a unique nonnegative zero
$s_0$. Under a fixed analytic change of coordinate with
nonvanishing derivative the losses $L(W)$ change by a
bounded amount independent of $W$, so the pressure is
unchanged.

\begin{thm}[Attractors]\label{line:t:formula}
Under \eqref{line:eq:hyp}, without any choice of source,
\[
 \dimh K=\dim_{\rm P} K=\underline{\dim}_{\rm B} K
       =\overline{\dim}_{\rm B} K=\min(1,s_0).
\]
\end{thm}

Here $\dim_{\rm P}$ is packing dimension and the last two dimensions
are lower and upper box dimension. If distinct words at every fixed
length give distinct maps then $R=\HH(q)$ in Corollary~\ref{line:cor:iid}
and the pressure is the ordinary word pressure. Thus a strict drop
below either of the corresponding capped predictions forces an
exact overlap.
Equality of two maps on $K$ suffices. Indeed $K$ is infinite,
as seen by taking arbitrarily small cylinders of positive
diameter, and the identity theorem applies. If two different
words of unequal lengths give the same map, interchanging the
order of the two words gives equal products of equal length.
The two new strings are distinct, since commuting nonempty
strings are powers of a common string by successive prefix
cancellation, and two different positive powers of an
injective contraction have different image diameters.

It matters that the two formulas are proved separately. At length
$n$ one can choose a single spelling for each map and give the maps
probabilities proportional to $2^{-sL(W)}$. Independent repetition
can create fresh relations \emph{between} the blocks. Corollary~\ref{line:cor:iid}
on the block alphabet then sees a rate which may be smaller than the
one-block entropy. Controlling this deficit is the central issue in
the proof of Theorem~\ref{line:t:formula}.

\paragraph{Context.}
For analytic projections Rapaport~\cite[Theorem~1.2]{R} proved the
word-entropy formula assuming exponential separation. In that
hypothesis the uniform distance of each pair of distinct words of
length $n$ is at least $c^n$ for some $c>0$ and infinitely many
$n$. The examples of Troscheit~\cite{T} show why the regularity
of the maps matters. For similarities of the line, see
\cite{OA,KK} for the independent entropy-rate formula without
separation and Jordan and Rapaport~\cite[Theorem~1.1]{JR} for
ergodic symbolic laws under exponential separation. The Euclidean
independent case and questions concerning slices are treated
in~\cite{EO}. Here the analytic problem and the absence of a
uniform bound on dependence have to be handled together.

\paragraph{Recognizing a similarity system.}
There is a way to decide which proof of the measure formula
applies by looking only at periodic orbits. Each letter needs
one family of tests. The same multiplier must recur exactly
after normalization. Mere convergence occurs in every family.

\begin{prop}[Periodic criterion]\label{line:p:periodic}
Assume \eqref{line:eq:hyp}. Fix any generator $g$ with fixed point $c$
and choose one generator $u$ with $u(c)\ne c$. Set
\[
       P_i=\begin{cases}
              f_i &\text{if } f_i(c)\ne c,\\
              u f_i &\text{if } f_i(c)=c.
            \end{cases}
       \qquad
       g^n P_i x_{n,i}=x_{n,i},\quad x_{n,i}\in I .
\]
Each $x_{n,i}$ is unique. The following are equivalent.
\begin{enumerate}
\item The family has a common bi-Lipschitz coordinate in which
      the generators are similarities.
\item For each $i$ there exists a number $d_i$ such that
\begin{equation}\label{line:eq:periodic}
                 \frac{|(g^n P_i)'(x_{n,i})|}{|g'(c)|^n}=d_i
               \qquad\text{for arbitrarily large integers }n.
\end{equation}
\item A single real analytic coordinate with nonvanishing
      derivative on $I$ makes the generators affine.
\end{enumerate}
The exponents may differ with $i$. In the second condition one
can even allow the repeated value to change from pair to pair.
It suffices to find two equal readings beyond every cutoff,
separately for each $i$.
\end{prop}

For the proof see page~\pageref{line:periodic-proof}.
For a family passing the test, Section~\ref{line:sc:straight}
deduces the dimension formula from the similarity case. The
\hyperref[formal:line]{Lean proof} also starts from the periodic
data, with no coordinate supplied.

\paragraph{Proofs.}
The proof of Theorem~\ref{line:th:analytic} starts in
Section~\ref{line:sc:first}. If the system has no common affine
coordinate, the main steps are the exponential report
(Proposition~\ref{line:p:rough}), the tree of finer reports
(Proposition~\ref{joint:pr:tree}) and the first return argument
(Section~\ref{joint:sc:returns}). Chapter~\ref{part:interval}
proves Theorem~\ref{line:t:formula}, including the separate
projective case. We first illustrate why both the cut condition
and the grouping by maps are useful.

\subsection{Infinite shared information with exact relations}\label{line:sc:example}

Heavy-tailed copying can give infinite excess entropy on a
finite alphabet, as in \cite[Example~3]{Deb}. Here is an example
with full support, equivalent cut laws, a nonlinear system and
strictly positive entropy loss at exact relations.

Use binary symbols $0,1$ and markers $a,b$. Each independent
block starts with a fair marker and has $l$ following binary
symbols, where
\[
           p_l=C(l+1)^{-5/2}\quad(l\ge0),\qquad
                         m=\sum_l(l+1)p_l<\infty.
\]
Given $l$, use independent fair bits, except that for $l=2j>0$
with probability $1/2$ we instead repeat a fair $j$-bit string
twice. This choice and the marker are independent. Use the
stationary concatenation, obtained by biasing the block at the
origin by its length and taking uniform position there. Equivalently
the expectation of any bounded observable is $1/m$ times the
expected sum over positions in one ordinary block with independent
ordinary blocks on both sides. Shifting telescopes the sum and
the two boundary terms agree in expectation.

Let $r,s$ be the numbers of consecutive bits just before and just
after the cut, counting position 0 on the right. The nearest
markers are at $-r-1$ and $s$. The probability of each such
pair is $p_{r+s}/m$. Indeed each possible position of the cut
in the gap, including the cut just before the next marker,
contributes once. Given $r,s$ the two finite strings have full
joint support and the exterior consists of independent whole
blocks on either side and the independent bounding marker types.
These same exterior laws occur under the independent product
of the halves. Each pair and each finite pair of strings has
positive probability under both laws. This proves \eqref{cut:forward}.

Use the three basic interval maps
\[
   f_0(x)=x/8,\qquad f_1(x)=(1+x)/4,\qquad
                         H(x)=3/4+x/8+x^2/32.
\]
Let $f_a=H$ and $f_b=H^2$ (composition). All four derivatives
are positive and at most $1/4$ on the interval. The three
basic images are disjoint, so $Y_0$ recovers the future in
the expanded alphabet, replacing $b$ by two occurrences of $H$.
In particular it recovers the entire initial binary fragment.
The periodic test of Proposition~\ref{line:p:periodic} rules out a common
bi-Lipschitz coordinate making the maps affine. At the fixed point
$x_n$ of $f_0^nH$ we have $8^n x_n=H(x_n)>0$, so the $x_n$ are
distinct. The normalized multipliers
$8^n(f_0^nH)'(x_n)=1/8+x_n/16$ therefore never repeat.

The pair $(r,s)$ and the flag recording the copying choice
have finite entropy, since
$\sum_l(l+1)p_l\log(l+2)<\infty$. Given $r+s=2j$ and copying,
the past fragment and the fragment read from $Y_0$ share
$\min(r,s)$ independent bits. Summing the conditional information
over $j/2\le r\le3j/2$ gives a constant times
$\sum_j j^2 p_{2j}=\infty$ as a lower bound. Removing the
conditioning costs at most its entropy. Hence
\[
                    \MI(\past_0;Y_0)=\infty .
\]
One may first restrict the fragment observations to lengths
at most a fixed integer and then increase the cutoff.

\paragraph{A direct test for copying.}
Read $U=A_{-r:0}$ from the past and $V=A_{0:s}$ from $Y_0$,
both in chronological order. We can test for copying without
knowing which blocks were copied. For binary strings $u,v$ put
\[
  E_{u,v}=\{U=u,\ V=vuv\},\qquad
  t_u=\ln\frac{\pr\{|U|=|u|\}}{\pr\{U=u\}}\ge0 .
\]
The events remain disjoint if $U=u$ is relaxed to $|U|=|u|$.
Indeed $|u|$ and $vuv$ determine $|v|$, and hence both strings.
Thus for the independent product $Q$ of the two marginal laws,
$\sum_{u,v}Q(E_{u,v})e^{t_u}\le1$.

For every finite selection of these events we have
\[
 (\ln 2)\,\MI(\past_0;Y_0)+1
 \ \ge\ \sum_{u,v}\pr(E_{u,v})t_u .
\]
This follows by integrating $xt\le x\ln x+1-x+e^t$ on the
selected events, with $x$ the density of the joint law of
$(U,V)$ relative to $Q$. The integrand $x\ln x+1-x$ is nonnegative
on the remaining pairs. Apply data processing to pass from the
fragments to the two observations.
For $|u|=r$ and $|v|=j-r$, $0\le r\le j$ and $j>0$, the copied
word $uvuv$ gives $\pr(E_{u,v})\ge p_{2j}/(2m\,2^j)$.
The average of $t_u$ over the $2^r$ possible $u$ is at least
$r\ln 2$ by Jensen's inequality. Taking $1\le j<n$ and
summing first over $r$ gives
\[
 (\ln 2)\,\MI(\past_0;Y_0)+1
 \ \ge\ \frac{\ln 2}{4m}\sum_{j=1}^{n-1}j^2p_{2j}
 \ \longrightarrow\ \infty .
\]

\paragraph{Two local exchanges.}
Write $h_p$ for the entropy rate of the original four symbols.
The single value $P_n(1)$ determines the expanded finite word.
Indeed the three basic images are disjoint and avoid $1$.
One can therefore read and cancel successive letters until the
remaining value is $1$.

Let $L$ be a finite label. Suppose a measure-preserving involution
maps every atom of a finite partition $\mathcal A$ to itself,
fixes each point outside $B$ and changes $L$ on $B$.
In each atom intersected with $B$, every label class is disjoint
from its image of equal mass. Thus its conditional probability
is at most $1/2$. Conditioning also on $\1_B$ gives
$\HH(L\mid\mathcal A)\ge\pr(B)$.

First take $\mathcal A$ to be the prefix of length $i<n$, and let
$L=\1_{\{A_i=1\}}$. Knowing the prefix and $P_n(1)$ determines
$L$, by reading the next expanded letter. Flip the bit at $i$ if
it is the sole bit between consecutive markers. This preserves
the law and changes $L$ on an event of probability $p_1/m$.
Consequently
\[
 \MI(P_n;A_i\mid A_{0:i})\ge \HH(L\mid A_{0:i})\ge p_1/m .
\]
For the second exchange take each disjoint pair $2i,2i+1$ in
$W_n$ in turn. Condition on $P_n$ and the prefix preceding the
pair. Swap the two symbols if they are unlike markers. Given
the gaps and all bits, marker types are independent fair coins,
so this preserves the law. It fixes the prefix and also $P_n$
since $H$ and $H^2$ commute. The pair changes with probability
$p_0/(2m)$.
Summing by the chain rule in the two arguments gives
\[
 \HH(P_n)\ge n p_1/m,\qquad
 \HH(W_n\mid P_n)\ge \lfloor n/2\rfloor p_0/(2m).
\]
In particular $0<p_1/m\le R\le h_p-p_0/(4m)$.
Since $\chi\ge2$ and $h_p\le2$, the strict loss persists after
capping the dimension at one. Theorem~\ref{line:th:analytic} gives
$\dim\mu=R/\chi<h_p/\chi$. Infinite information across a cut
and a linear entropy loss from exact products occur here in
the same example. The two effects have distinct sources.
The duplicated bits in long blocks account for the former.
A local exchange of adjacent markers already gives the latter.

For the set the new symbol $b$ has no effect on the zero of the
pressure. If $Z_n^\circ$ uses only $0,1,a$, expansion gives
\[
       Z_n^\circ(t)\le Z_n(t)\le\sum_{j=n}^{2n} Z_j^\circ(t)
                         \qquad (t\ge0).
\]
Below the original zero the lower bound grows exponentially.
Above it the upper bound decays exponentially. Already at length
one, $Z_1(t)>Z_1^\circ(t)$ for every real $t$, since $H^2$ is a
new map with strictly positive weight.

\section{Holomorphic injections of a plane domain}\label{plane:s:opening}

Suppose that a finite nonempty family $(f_i)_{i\in\Lambda}$ of
holomorphic injections acts on a domain $\Omega\subset\C$, with
$f_i(\Omega)\Subset\Omega$ for every $i$. We assume that the
generators have no common fixed point in $\Omega$. Otherwise the
attractor and all the measures in question are supported on one
point. We allow unbounded and multiply connected domains.

Products are compositions, with the leftmost letter outermost.
Write $f_w$ for the map of a word $w$, $z_w$ for its fixed point
when $w$ is nonempty, and $m(w)=f_w'(z_w)$ for its multiplier.
We justify the existence and uniqueness of $z_w$ below.
The attractor $K$ consists of the points coded by infinite words.
All logarithms are to base two unless indicated otherwise.

\paragraph{The geometric choice.}
A curve will mean a nonempty regular real analytic one-dimensional
submanifold, relatively closed in $\Omega$, possibly disconnected
and without boundary. We require forward invariance under every
letter. A coordinate is an injective holomorphic change of variable
on the domain.
\begin{thm}[Real multipliers]\label{plane:thm:real}
All the multipliers are real if and only if the generators
preserve such a curve or in one coordinate are homotheties
$z\mapsto a_i z+b_i$ with $a_i\in\R$. In the absence of a
homothetic coordinate, if all multipliers are real then one can
linearize any chosen nonempty word so that a suitable invariant
curve becomes a finite union of open intervals on one line.
\end{thm}

\noindent This gives three disjoint cases. A curve contains
the fixed points and forces all multipliers to be real. In a
homothetic coordinate the whole attractor lies in the affine
span of the fixed points of the letters, each of which belongs
to it. If this span is a line, its intersection with the
coordinate domain gives a curve. Conversely, an invariant curve
in a homothetic coordinate lies in one line, by iterating any one
homothety toward its fixed point and using the tangent there.
Thus the following choices exhaust the possibilities.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}cll@{}}
\toprule
 & Geometry & Dimension rule\\
\midrule
I & Some multiplier is nonreal & $d=2$\\
II & There is an invariant curve & $d=1$\\
III & Real homotheties spanning the plane in one coordinate
 & Quotients\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Measures.}

Use the stationary law of the \hyperref[intro:cut]{Introduction} with all
letters of positive marginal probability and $p^-\otimes p^+\ll p$.

Let $Y_i$ be the point coded by $A_i A_{i+1}\cdots$,
$\mu=\mathcal L(Y_0)$, and $P_n=f_{W_n}$. Put
\[
           R=\lim_n n^{-1}\HH(P_n),\qquad
           \chi=-\E\log|f'_{A_0}(Y_1)|.
\]
Each map receives the sum of the probabilities of its spellings.
Here $\HH$ is Shannon entropy and $\MI$ below is mutual
information. The limit follows from stationarity and
subadditivity. In case III let $R_V$ be the corresponding
entropy rate of the induced maps on $\C/V$ in the homothetic
coordinate, for any \emph{real} linear subspace $V\le\C$.
Thus $R_0=R$ and $R_\C=0$.

\begin{thm}[Stationary projections]\label{plane:th:analytic}
The measure is exact dimensional, with
\[
  \dim\mu=
  \begin{cases}
     \min(d,R/\chi) &\text{in cases I and II},\\[2pt]
     \displaystyle\min_{V\le\C}\{\dim V+R_V/\chi\}
                      &\text{in case III}.
  \end{cases}
\]
\end{thm}

The direction in \eqref{cut:forward} permits independent tests at
fixed cuts. It does not require the past and future to have
finite mutual information. Independent letters and
quasi-Bernoulli sources are special cases.

\paragraph{Sets.}
No law is prescribed here. Write $\mathcal D_n$ for the
distinct maps at length $n$. Equality on $K$ suffices since
$K$ is infinite and contained in the domain. Define
\[
 Z_n(s)=\sum_{X\in\mathcal D_n}\|X'\|_K^s,\qquad
 P(s)=\lim_{n\to\infty}n^{-1}\log Z_n(s),\qquad P(s_*)=0.
\]
Here $\|\cdot\|_K$ is the supremum norm. Submultiplicativity
gives the limit and the exponential bounds below give a unique
nonnegative zero.
\begin{thm}[Distinct-map pressure]\label{plane:t:formula}
The Hausdorff, packing and upper and lower box dimensions of $K$
coincide. Their common value is
\[
  \begin{cases}
     \min(d,s_*) &\text{in cases I and II},\\[2pt]
     \displaystyle\sup_{\nu\ \mathrm{ergodic}}\min_{V\le\C}
       \{\dim V+R_V(\nu)/\chi(\nu)\}
                      &\text{in case III}.
  \end{cases}
\]
The supremum runs over invariant ergodic laws on the two-sided
letter shift, with no cut or positivity condition. Here
$\chi(\nu)$ is the mean of $-\log|a_i|$ and the quotient rates
are computed for $\nu$.
\end{thm}

\begin{ex}[A free system where the quotient matters]\label{plane:ex:seven}
On the disk of radius three about zero take
\[
  z\longmapsto (z+j+ih)/3,\qquad
    (j,h)\in\{0,1,2\}\times\{0,2\}\ \cup\ \{(\sqrt2,0)\}.
\]
The first six maps give the product of the unit interval with
the middle-thirds Cantor set. The seventh maps this product into
itself. Each spelling can be recovered from its slope and
translation. The imaginary part gives all the $h$-digits.
The coefficient of $\sqrt2$ in the real part recovers the
positions of the seventh letter, and the rational part gives
the other digits by finite ternary expansion. Thus even without
relations the dimension is
$1+\log_3 2<\log_3 7=s_*$. Projection onto the imaginary axis
shows the obstruction. Only two digits can be seen there
(Figure~\ref{plane:fig:seven}).
\end{ex}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=stealth]
\definecolor{ember}{HTML}{A64112}
\begin{scope}[x=3.7cm,y=3.7cm]
  \foreach \y in {0,2,6,8,18,20,24,26} {
    \fill[sea!32] (0,{\y/27}) rectangle (1,{(\y+1)/27});
  }
  \foreach \j in {0,1,2} {
    \foreach \h in {0,2} {
      \draw[ink!75,thin] ({\j/3},{\h/3}) rectangle ({(\j+1)/3},{(\h+1)/3});
    }
  }
  \foreach \y in {0,2,6,8} {
    \fill[ember!80] ({sqrt(2)/3},{\y/27}) rectangle ({(sqrt(2)+1)/3},{(\y+1)/27});
  }
  \draw[ember,thick] ({sqrt(2)/3},0) rectangle ({(sqrt(2)+1)/3},1/3);
  \draw[ink!65,densely dashed] (2/3,0)--(2/3,1/3);
  \draw[ember,->] (1.17,.53)--({(sqrt(2)+.5)/3},1/3);
  \node[ember,anchor=west] at (1.17,.53) {Seventh image};
  \node[ink,anchor=west] at (1.17,.27) {$\displaystyle
    \left[\frac{\sqrt 2}3,\frac{1+\sqrt2}3\right]\times\frac{C}3$};
  \node[anchor=north west,ink] at (0,-.02) {$0$};
  \node[anchor=north east,ink] at (1,-.02) {$1$};
  \node[ink,anchor=west] at (1.17,.89) {$K=[0,1]\times C$};
  \node[slate,anchor=west] at (1.17,.73) {$C$ is the ternary Cantor set};
\end{scope}
\begin{scope}[xshift=9.9cm,y=3.7cm]
  \draw[ink!35] (0,0)--(0,1);
  \foreach \y in {0,2,6,8,18,20,24,26} {
     \fill[sea] (-.08,{\y/27}) rectangle (.08,{(\y+1)/27});
  }
  \node[anchor=west,ink] at (.2,.84) {digit $2$};
  \node[anchor=west,ink] at (.2,.16) {digit $0$};
  \node[slate,anchor=north] at (.4,-.02) {Vertical projection};
\end{scope}
\end{tikzpicture}
\caption{Example~\ref{plane:ex:seven} at three levels of the Cantor set.
The six outlined squares give the original system. The seventh
image crosses the boundary between two squares but adds no
vertical digit and no new point to $K$.
For the quotient calculation see Section~\ref{plane:s:reduction}.}
\label{plane:fig:seven}
\end{figure}

\paragraph{Context and proof.}
Feng and Rapaport \cite[Theorem~1.5 and Corollaries~1.6--1.7]{FR}
proved dimension formulas under exponential separation and
geometric hypotheses excluding invariant curves and common
homotheties. They asked after Corollary~1.7 whether these two
exclusions together imply existence of a nonreal multiplier.
Theorem~\ref{plane:thm:real} answers this under their no-common-point
assumption, without a separation hypothesis. For one rational
map a related rigidity result is due to Eremenko and van Strien
\cite[Theorem~1]{EVS}.

The classification is proved in Section~\ref{plane:s:real}.
For case III the similarity theorem of Section~\ref{sim:sec:main}
and the variational principle in~\cite{GW} apply after conjugation.
Appendix~\ref{alt:plane} gives a direct planar argument.
In cases I and II we first make the reduction of
Section~\ref{plane:s:reduction}. The measure proof then joins
the interval argument in Section~\ref{joint:information}.
The distinction between a real tangent and a complex derivative
returns in the pressure proof in Chapter~\ref{part:complex}.

\section{Similarities and common states}\label{sim:sec:main}

An exact product can have many spellings. If the letters are
independent, summing their probabilities on each induced map
on a quotient leads to the dimension formula of~\cite{EO}.
With dependence, even the choice of the quotient can change.
This can happen when every word has positive probability and
the orthogonal parts themselves are independent.

Keep the stationary law $p$ on $\Lambda^{\mathbb Z}$ and independent
cut $q$ of the \hyperref[intro:cut]{Introduction}, with every letter of positive probability.
Use $\sigma$ for the shift. We distinguish the two assumptions
\eqref{cut:forward} and~\eqref{cut:reverse}.

Lemma~\ref{cut:le:cuts} gives \eqref{cut:reverse} under \eqref{cut:forward}. Under either
condition the mutual information of the two halves can be
infinite. Under \eqref{cut:reverse} some words may be forbidden. For
ergodic sources one can equivalently require a nonzero common
part of the two laws. In Section~\ref{sim:sec:states} we give a
test that allows reweighting and finite changes of prefixes.

Let $f_a(y)=b_a+r_a U_a y$ be contracting similarities of a Euclidean
space, $0<r_a<1$ and $U_a$ orthogonal. Compose from the outside in,
so $f_{uv}=f_u f_v$. Let $Y$ be the point coded by $A_{\ge0}$,
$\mu$ its law and $\chi=\E(-\log r_{A_0})$. All logarithms are
natural. We can take the affine span of the attractor of the full
alphabet as ambient space $E$, with any origin. This makes no
restriction on which words the source can use. Write $d=\dim E$.

\subsection{The ordinary score}

Let $W_n=A_{0:n}$ denote the first $n$ letters. A subspace $T$
is invariant if $U_aT=T$ for every $a$. Write $f_w^T$ for the
map induced on $E/T$, which we identify with $T^\perp$. Use
$\pi_T$ for the quotient projection and set
\begin{equation}\label{sim:eq:ordinary}
  R_T=\lim_n n^{-1}\HH(f_{W_n}^{T}),\qquad
  B=\min_T\{\dim T+R_T/\chi\}.
\end{equation}
The minimum is over invariant subspaces, including zero and $E$.
The Shannon entropy $\HH$ is discrete, with all spellings of
the same map grouped together. The rates exist by stationarity
and subadditivity. In particular $R_E=0$. Inclusions below
allow equality.

\begin{thm}[Independent cuts dominated by the actual law]\label{sim:ordinary}
Under \eqref{cut:forward}, the measure $\mu$ is exact dimensional and
$D=\dim\mu=B$. For each invariant $T$, the projection $\pi_T\mu$
is exact dimensional with dimension
\begin{equation}\label{sim:conserve}
       D_T=\min_{W\supseteq T}\{\dim W-\dim T+R_W/\chi\}.
\end{equation}
The conditional measures on its fibres are almost surely
exact dimensional of dimension $D-D_T$.
\end{thm}

There is no restriction on the group generated by the $U_a$.
In Section~\ref{sim:sec:ambient} we determine exactly when the
same answer works in a larger ambient space. In particular,
sublinear entropy of the orthogonal products suffices there.
The following formula also treats the other direction
\eqref{cut:reverse}, which admits a common variable even under full
support. For a concrete example see Figure~\ref{sim:fig:states}.

\subsection{The common state}

Let $\st_0$ generate the intersection of the completed past and
future fields modulo $p$. This is the maximal common variable of
the two halves, in the sense of common information \cite{GK}.
For example, for a first-order finite Markov source it is the
component of the realized edge in the bipartite graph of positive
transitions, using separate left and right copies of the alphabet.
Indeed the two half-lines are independent given the respective end
letters and their joint pair, so on each edge the two versions of
a common variable must be constant with the same value.

The state can always be chosen countable under \eqref{cut:reverse},
even for two observations on arbitrary measurable spaces.
To see this, consider common variables in $\mathbb N^{\mathbb N}$.
Minimize the probability under $q$ that their two versions agree.
The infimum is attained. Take a minimizing sequence and gather
all coordinates into one sequence. Agreement for it implies
agreement for every term. Under $q$ the versions are independent
and identically distributed. Their coincidence off the atoms has
probability zero, hence also has probability zero under $p$.
Relabel the positive atoms by natural numbers. If a common event
split any of these atoms into two parts of positive masses
$r,t$, adjoining its bit before relabelling would decrease the
agreement probability by at least $2rt$. Hence every common
event agrees modulo null sets with a union of the atoms.
Write $\st_i=\st_0\circ\sigma^i$, $p_s=p\{\st_0=s\}$, and set
\[
 \mu_s=\Law(Y\mid\st_0=s),\qquad L_s=\aff\supp\mu_s,
                    \qquad E_s=\dir L_s .
\]
All the spaces $L_s$ have the same dimension. For each edge
$(s,a,t)$ with $p\{\st_0=s,A_0=a,\st_1=t\}>0$ one has
$f_a L_t=L_s$. The proof is in Section~\ref{sim:sec:states}.

Call a family $V=(V_s)$ \emph{compatible} if
\[
             V_s\subseteq E_s,\qquad U_a V_t=V_s
                                  \quad\text{on every edge}.
\]
All inclusions between families are componentwise. The common
dimension is denoted by $\dim V$. Fix Euclidean coordinates on each affine
quotient. With the two endpoint states known let $Z_n(V)$ be the
exact map
\[
           L_{\st_n}/V_{\st_n}\ \longrightarrow\
           L_{\st_0}/V_{\st_0}
           \quad\text{induced by }f_{W_n}.
\]
All spellings inducing the same map are grouped together.
Define
\begin{equation}\label{sim:eq:rate}
 \sr(V)=\lim_{n\to\infty}\frac1n
                  \HH(Z_n(V)\mid\st_0,\st_n).
\end{equation}
Conditioning fixes the two charts. There are then at most
$|\Lambda|^n$ possible maps, even if $\HH(\st_0)=\infty$.
The choice of charts has no effect.

\begin{thm}[Compatible quotients]\label{sim:main}
Under \eqref{cut:reverse} the limits \eqref{sim:eq:rate} exist. The measure
$\mu$ is exact dimensional and
\begin{equation}\label{sim:eq:score}
       D=\dim\mu=\min_{V\ {\rm compatible}}
                      \left(\dim V+\frac{\sr(V)}{\chi}\right).
\end{equation}
For each fixed compatible $V$ and every $s$, projection of
$\mu_s$ to $L_s/V_s$ gives an exact dimensional measure of dimension
\begin{equation}\label{sim:eq:rel}
 D_V=\min_{W\supseteq V}\left(\dim W-\dim V+\frac{\sr(W)}{\chi}\right).
\end{equation}
The conditional measures on the fibres are almost surely exact
dimensional of dimension $D-D_V$.
For an ordinary invariant subspace $T\subseteq E$, the same
projection and fibre conclusions hold for $\mu$ and the projection
off $T$, with $V_s=T\cap E_s$.
\end{thm}

In particular, if the two halves have no nonconstant common
variable, all positive letter maps preserve $\aff\supp\mu$.
On this affine span the answer is the ordinary invariant-subspace
minimum. This covers the three-state stationary Markov chain
allowing every change of symbol and forbidding every repetition.
No single fixed connector can follow every possible left end in
this example.

Even when the graph of finite words is the full
shift, a common state may be invisible on every finite window.
In that case a compatible family can use a different kernel in
each state, whereas $B$ uses just one. In
Section~\ref{sim:sec:cost} we compare the two minima quantitatively.

\subsection{The cost of using a fixed subspace}
\begin{thm}[Bounds in terms of the number of states]\label{sim:cost}
Assume \eqref{cut:reverse} and suppose all cylinders have positive mass.
Put $h=dp/dq$ and let $m$ be the number of common states.
If there are $m<\infty$ common states, then $D\le B$ and, for
$D<d$, there is an integer $0\le k<D$ such that
\[
                         B\le D+(m-1)k.
\]
Here $D=0$ is impossible when $d>0$. In particular $D=B$ when
$D\le1$, and $B=d$ implies $D\ge\lceil d/m\rceil$.

For $2\le u<\infty$ one has
$m\le(\int h^u\,dq)^{1/(u-1)}$, allowing infinity, and
$m\le\|h\|_\infty$. The lower bound $\lceil d/m\rceil$ for
$B=d$ is sharp as an infimum with at most $m$ states, even with
$h\le m$. For every $d\ge2$ one can have $B=d$, $D\to1$ and
$h\to1$ in every fixed $L^u(q)$, $1\le u<2$, along the same
sequence of one-dependent examples.
\end{thm}

For $m,d\ge2$, equality $D=\lceil d/m\rceil$ with $B=d$ requires
$d=mk+1$ for some $k\ge1$. Section~\ref{sim:s:sharp-equality}
shows that in these dimensions it is ruled out by a bounded
density but can occur with all finite moments.

\begin{thm}[Weak second moment]\label{sim:thm:tail}
Assume \eqref{cut:reverse}, suppose all cylinders have positive mass and
let $h=dp/dq$. If the closed rotation group is connected and
\[
                \limsup_{t\to\infty}t^2 q\{h>t\}<1/4 ,
\]
then $D=B$. The ordinary formula also holds on every invariant
quotient. For every $d\ge2$ there are full-support examples with
rotation group $\mathrm{SO}(d)$ in which this upper limit equals
$1/4$, $B=d$ and $D\to1$. They can be taken over a fixed finite
system, with $\sup_{t>0}t^2q\{|h-1|>t\}\to1/4$.
Along the same sequence $h\to1$ in every fixed $L^u(q)$,
$1\le u<2$, and in the Luxemburg norm of any one preassigned
finite Young function $\Phi(t)=o(t^2)$.
\end{thm}

The strict inequality in Theorem~\ref{sim:thm:tail} forces finiteness
of the common state space even without the geometric hypotheses.
The examples at equality will be constructed in
Section~\ref{sim:sec:tail}.

The proof of Theorem~\ref{sim:main} and the comparison with the
ordinary minimum occupy Chapter~\ref{part:probability}. In particular,
Proposition~\ref{sim:normal} characterizes the cost of retaining
normal rotations. There is a related issue for general conformal
systems, which we address next.

\section{Conformal injections in higher dimensions}\label{sphere:sec:main}

Let $d\ge3$ and let $\Omega$ be a domain in $\R^d$. Consider a finite
nonempty collection of M\"obius maps $f_i$, $i\in\Lambda$, satisfying
\begin{equation}\label{sphere:eq:compact}
                       f_i(\Omega)\Subset\Omega .
\end{equation}
Either orientation is allowed. Here $A\Subset B$ means that the closure
of $A$ is compact and contained in $B$. By Liouville's theorem this
includes all conformal injections in these dimensions, see for example
\cite[Section~2.2]{Ka}. We work on the sphere
$\widehat{\R^d}=\R^d\cup\{\infty\}$ when discussing fixed points.
A generalized sphere is a round sphere, an affine plane completed by
infinity, or the whole sphere. A point is treated separately.

For a word $w=i_1\cdots i_n$ put $f_w=f_{i_1}\cdots f_{i_n}$,
with $f_{i_1}$ outermost. Denote by $K$ the attractor and by
$\mu$ the distribution of the coded point for independent letters
of strictly positive probabilities $p_i$. Logarithms are binary
unless denoted by $\ln$. For a product $X$ let
\[
 s_X=\sup_{x\in K}\|DX(x)\|,\quad L(X)=-\log s_X,\qquad
              \cD_n=\{f_w:|w|=n\}.
\]
This is a set, so arbitrarily many identical maps count once.
Write $W_n$ for the random prefix of length $n$ and set
\begin{align*}
 \rw&=\lim_n n^{-1}\HH(f_{W_n}),&
 \chi&=\lim_n n^{-1}\E L(f_{W_n}),\\
 P(s)&=\lim_n n^{-1}\log\sum_{X\in\cD_n}s_X^s
                  \quad(s\ge0),&
 P(s_*)&=0 .
\end{align*}
Here $\HH$ denotes Shannon entropy. The geometric estimates below
give existence of the limits, $\chi>0$ and uniqueness of $s_*$.

\begin{thm}[Full spherical span]\label{sphere:thm:main}
Suppose the maps have no common fixed point on the sphere and $K$
is not contained in a proper generalized sphere. Then $\mu$ is
exact dimensional and
\[
            \dim\mu=\min\{d,\rw/\chi\}.
\]
Moreover
\[
    \dimh K=\dim_{\rm P}K=\underline{\dim}_{\rm B}K
      =\overline{\dim}_{\rm B}K=\min\{d,s_*\}.
\]
\end{thm}

For the first assertion the letters may more generally follow a
stationary law $p$ on the two-sided shift with positive one-letter
probabilities and $p^-\otimes p^+\ll p$, where the two factors
are its past and future marginals. This includes quasi-Bernoulli
laws and allows both ratios of cylinder probabilities to be
unbounded. See Section~\ref{cut:sc:cuts} for a renewal example and
Theorem~\ref{sphere:thm:measure-proof} for the proof. Here $\rw,\chi$
are computed with the actual word probabilities. The upper bound for the set is
in Section~\ref{sphere:sec:geom}. The lower bound in
Section~\ref{sphere:sec:code-lower} uses a free code
(Theorem~\ref{sphere:thm:free-code}) followed by the measure statement.
The code handles every pair $(n,X)$, $X\in\cD_n$, at once, even if
the same map occurs at many lengths. The added length is $O(\log(n+2))$,
and the logarithmic order cannot in general be reduced.

\subsection{Lower-dimensional supports}
Retain the absence of a common fixed point on the ambient
sphere, including infinity. We now allow any ambient dimension
$d\ge1$, taking real projective maps in dimension one, and in
dimension two fractional linear maps or their compositions
with complex conjugation. Assume \eqref{sphere:eq:compact} as before.
Let $\Sigma$ be the smallest generalized sphere containing $K$,
allowing the full sphere, and put $k=\dim\Sigma$. Write
\[
  X_w=f_w|_\Sigma,\quad \cD_n^\Sigma=\{X_w:|w|=n\},\quad
  s_{X_w}=\sup_K\|Df_w\|,\quad L(X_w)=-\log s_{X_w}.
\]
The restricted maps preserve $\Sigma$. Equality on $K$ determines
both the restriction and its scale. Section~\ref{sphere:sec:extension}
proves these facts and the following result, even for disconnected
$\Omega\cap\Sigma$.

\begin{thm}\label{sphere:thm:intrinsic}
For a stationary law satisfying \eqref{cut:forward} with positive
one-letter probabilities and product $X_{W_n}$ on the sphere,
put $h_\Sigma=\lim_n\HH(X_{W_n})/n$. Its projection is exact
dimensional with
\[
                      \dim\mu=\min\{k,h_\Sigma/\chi\}.
\]
Hausdorff, packing and both box dimensions of $K$ are
$\min\{k,s_*^\Sigma\}$, where $s_*^\Sigma$ is the zero of
\[
           s\longmapsto\lim_n n^{-1}\log
                            \sum_{X\in\cD_n^\Sigma}s_X^s .
\]
Theorem~\ref{sphere:thm:free-code} holds for the pairs $(n,X)$ with
$X\in\cD_n^\Sigma$, with orientation and Zariski density on
$\Sigma$ and all auxiliary words spelled in the original alphabet.
\end{thm}

Which rotations can be ignored? In codimension at most
two the entropy rates and pressure limits for full and restricted
products agree. In codimension three the example in
Section~\ref{sphere:sec:normal-factors} has $2^n$ restrictions but
$4^n$ full products. Even with the cap $k$ the latter give
strictly wrong dimensions.

In that example a digit $i=0,1$ determines the map along an
axis. Independently, either of two rotations $U,V_1$ acts
in the three normal directions. Figure~\ref{sphere:fig:restriction}
shows the first step.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \node[anchor=west,text=slate] at (0,1.8) {Full maps};
 \node[anchor=west,text=slate] at (0,0) {On the axis};
 \foreach \x/\i/\rot in {3.35/0/{U},5.55/0/{V_1},8.5/1/{U},10.7/1/{V_1}}{
    \draw[ink!65,fill=ink!4,rounded corners=2pt] (\x-0.91,1.43)
       rectangle (\x+0.91,2.17);
    \node[text=ink] at (\x,1.8) {$f_{\i}\rot$};
 }
 \foreach \x/\i in {4.45/0,9.60/1}{
    \draw[->,sea,thick] (\x-1.10,1.40)--(\x-.23,.46);
    \draw[->,sea,thick] (\x+1.10,1.40)--(\x+.23,.46);
    \draw[sea,fill=sea!7,rounded corners=2pt] (\x-1.1,-.38)
       rectangle (\x+1.1,.38);
    \node[text=sea] at (\x,0) {$f_{\i}|_{\R e}$};
 }
 \node[anchor=west,text=ink] at (12.16,1.8) {$4^n$};
 \node[anchor=west,text=sea] at (12.16,0) {$2^n$};
 \node[text=slate] at (12.54,2.55) {Length $n$};
\end{tikzpicture}
\caption{Four maps of a ball in $\R^4$ restrict in pairs to the
same map on the axis of the attractor. The rotations generate
freely and commute with both digit maps. At equal weights the
extra bit per letter disappears under restriction.}
\label{sphere:fig:restriction}
\end{figure}

\subsection{Dimensions of orders between zero and one}
Continue with no common fixed point. For $0<q<1$ the distribution
of probability among spellings matters. We use the original
alphabet to measure the cost of those spellings and the restricted
products to measure their entropy. Write $[Y]_t=\lfloor 2^tY\rfloor$
coordinatewise, and let $\KL$ denote relative entropy in bits.

Let $p$ be a probability on one-sided infinite spellings, positive
on all cylinders. Denote its length-$n$ law by $p|_n$ and its
pushforward to $\cD_n^\Sigma$ by $p_n$. Use the reference condition
of \cite{LS}. With $a_n(w)=-\log p(w)$ for words of length $n$,
assume
\begin{equation}\label{sphere:eq:ext-ref}
 \delta_m=\limsup_{j\to\infty}\max_{|w|=jm}
  \frac{\big|a_{jm}(w)-\sum_{i=1}^j a_m(w_i)\big|}{jm}
                                    \longrightarrow0
                          \qquad(m\to\infty),
\end{equation}
where $w_i$ are the successive $m$-letter blocks. This includes
Bernoulli probabilities and the uniform bounds $p(uv)\asymp p(u)p(v)$.
Stationarity of $p$ is unnecessary. For $Y$ the coded point under
$p$ let $\mu$ be its law. For $0<q<1$ set
\[
 c=\frac q{1-q},\qquad
 H^{(q)}(P)=\frac1{1-q}\log\sum_i P_i^q,\qquad
 D_q(\mu)=\lim_{t\to\infty}t^{-1}H^{(q)}(\operatorname{law}[Y]_t).
\]
In this subsection $q$ denotes the order. Let $\mathcal S$ denote
the stationary laws on the two-sided full shift and $\mathcal E$
the ergodic ones. For $\nu\in\mathcal S$ write $\nu_n$ for the
law of a length-$n$ word $W_n$ and put
\[
 \chi_\nu=\lim_n\frac{\E_\nu L(X_{W_n})}{n},\qquad
 R_\nu=\lim_n\frac{\HH_\nu(X_{W_n})}{n},\qquad
 J_\nu=\lim_n\frac{\KL(\nu_n\Vert p|_n)}n .
\]
Thus $R_\nu$ counts exact restrictions and the cost $J_\nu$
is on spellings. For large $n$ let $\omega$ vary over the
probability laws on $\cD_n^\Sigma$, and define
\[
 \bar L_\omega=\sum_X\omega(X)L(X),\qquad
 B_n(c)=\max_\omega\left\{\min\left(k,\frac{\HH(\omega)}{\bar L_\omega}\right)
                       -c\frac{\KL(\omega\Vert p_n)}{\bar L_\omega}\right\}.
\]

\begin{thm}\label{sphere:thm:low-order}
Under the geometric hypotheses of Theorem~\ref{sphere:thm:intrinsic}
and the reference condition \eqref{sphere:eq:ext-ref} on the positive
cylinder probabilities, all the preceding limits exist. Put
$B_\nu(c)=\min(k,R_\nu/\chi_\nu)-cJ_\nu/\chi_\nu$. Then
\begin{equation}\label{sphere:eq:ext-spectrum}
 D_q(\mu)=\lim_n B_n(c)=\max_{\nu\in\mathcal S}B_\nu(c)
                              =\sup_{\nu\in\mathcal E}B_\nu(c).
\end{equation}
For $u\ge0$ put $r=u/(1+u)$ and denote by $S(u)$ the unique zero
in $s$ of the limiting pressure
\begin{equation}\label{sphere:eq:ext-weighted}
            \lim_n\frac1n\log\sum_{X\in\cD_n^\Sigma}
                         p_n(X)^r\,2^{-(1-r)sL(X)} .
\end{equation}
Then
\[
 S(u)=\max_{\nu\in\mathcal S}\frac{R_\nu-u J_\nu}{\chi_\nu},
       \qquad D_q(\mu)= k-c\sup_{u\ge c}\frac{k-S(u)}u .
\]
In particular $S(0)=s_*^\Sigma$.
\end{thm}

For an i.i.d.\ reference law the block error in
\eqref{sphere:eq:ext-ref} vanishes identically. For more general
references the proof in Section~\ref{sphere:sec:low-order} has to
control the cost of shifting the beginning of a block.

\subsection{A common exterior fixed point}
An interior common fixed point gives a singleton. If the attractor
is not a singleton and the maps fix a point outside the domain,
send that point to infinity. We obtain a family of contracting
similarities on the affine span of the transformed attractor.
For a stationary source satisfying \eqref{cut:forward} with positive
letter probabilities Theorem~\ref{sim:ordinary} gives the dimension.
For low orders, however, optimizing over stationary sources alone
can give a strict overestimate, even in the plane with dense rotations
\cite{LS}. A prefix code allows the word lengths to vary.

For a finite family $g_i$ of similarities, acting on the affine span
$E$ of its own attractor, use orthonormal coordinates on $E$ and
write $g_i(x)=r_i U_i x+b_i$. Let $w_i>0$ be probabilities, let
$G$ be the closed group generated by the $U_i$ and let $P_n$ be the
product of $n$ independent maps with this law. For $V$ invariant
under $G$ put
\[
 h_V=\lim_n\frac1n\HH(P_n^V),\qquad
 \mathcal D(g,w)=\min_{V\text{ invariant}}
        \left\{\dim V+\frac{h_V}{\sum_i w_i(-\log r_i)}\right\},
\]
where one observes the entire induced map on $E/V$.
In a zero-dimensional span put $\mathcal D=0$. The projection of the
Bernoulli law is exact dimensional of dimension $\mathcal D(g,w)$ by
\cite[Theorem~1.2]{EO}.

Use a positive reference law $p$ satisfying
\eqref{sphere:eq:ext-ref}. The next formula uses the similarities
obtained after the change of coordinates.

Let $Q$ be a strictly positive law on any finite prefix code of
nonempty words. The code need not be complete. Denote by $\nu_Q$
the law of the point from independent codewords $U_1,U_2,\ldots$
of law $Q$ and by $g_Q$ the family of corresponding similarities.
Use the affine span of the attractor of $g_Q$ in computing
$\mathcal D(g_Q,Q)$. The loss $T(w)$ is the negative log similarity
ratio of the word in the original similarity system. Put
\[
 \chi_Q=\E T(U_1),\quad
 I_p(Q)=\lim_{n\to\infty}\frac1n\E
       \log\frac{\prod_{j=1}^n Q(U_j)}{p(U_1\cdots U_n)}.
\]
The denominator is the cylinder mass without any conditioning on
code length or on the code being read successfully.

\begin{thm}\label{sphere:thm:exterior}
In the above notation, for $0<q<1$ and $c=q/(1-q)$,
\[
           D_q(\mu)=\sup_Q
           \left\{\mathcal D(g_Q,Q)-c\frac{I_p(Q)}{\chi_Q}\right\}.
\]
The same formula at $q=c=0$ gives all four dimensions of $K$ in
Theorem~\ref{sphere:thm:main}. In both cases all indicated limits exist.
\end{thm}

Section~\ref{sphere:sec:exterior} proves the reduction
and the prefix code formula.

\paragraph{Background and approach.}
Feng and Rapaport \cite[Section~1]{FR} discuss the higher-dimensional
problem in terms of the projective orthogonal group and prove
a planar theorem under exponential separation. K\"aenm\"aki
\cite{Ka} studies exponential separation in all dimensions using
the pre-Schwarzian and Schwarzian derivatives. We do not assume
separation of the maps or their derivatives. In the real variable
the analytic hypothesis matters. See Troscheit \cite{T} for
counterexamples using local perturbations. The previous results
used here include the exact quotient entropy formula for
similarities \cite{EO}, the holomorphic measure and set arguments
\cite{CM,HP}, the dependent-source comparison in \cite{QB},
and coding and probability arguments in
\cite{DP,RC,LS}. We give the higher-dimensional details, in
particular the following two steps.

The logarithm of the scale alone leaves the rotations undetermined.
In Section~\ref{sphere:sec:derivative-law} we prove entropy growth up to the
full dimension $1+d(d-1)/2$ of the group of linear similarities
without translations. The estimates in Section~\ref{sphere:sec:measure-proof}
use the information in one observation for a whole sequence of
tests. A single prefix can detect every difference of two products
up to the given word length, even when their distance is arbitrarily
small. This uses bounded polynomial degree and a positive proportion
of positions with suitable conditional probabilities.

For sets, distinct maps of a fixed length need not stay distinct
under independent concatenation. In Section~\ref{sphere:sec:free-code}
we use quotients of products of matrices at several absolute values.
The gaps in the ordered expansion factors can occur in different
positions. We keep all the relevant planes of a flag, including
both components needed in the middle exterior power.

\bigskip
\noindent{\large\color{ink}\bfseries Reading the proofs}\par\smallskip
\noindent The first two sections of Chapter~\ref{part:probability}
give the cut estimates used throughout. For an independent
source the two laws at a cut coincide. The geometric steps still apply.

\medskip
\begingroup\small
\renewcommand{\arraystretch}{1.2}
\noindent\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}ll@{}}
\toprule
Topic & Start here & Related argument\\
\midrule
A stationary source
  & \hyperref[cut:sc:cuts]{Splitting the law}
  & \hyperref[cut:sc:sample]{Uniform estimates for long words}\\
Invariant quotients
  & \hyperref[sim:free-join]{One common state}
  & \hyperref[sim:sec:states]{Returns in the original time}\\
An analytic measure
  & \hyperref[line:sc:first]{Interval} or \hyperref[plane:s:real]{plane}
  & \hyperref[joint:information]{The shared information bound}\\
An analytic attractor
  & \hyperref[bridge:pressure]{Loss across block joins}
  & \hyperref[pressure:guide]{The two pressure proofs compared}\\
Higher dimensions
  & \hyperref[sphere:sec:geom]{Geometry of the action}
  & \hyperref[sphere:sec:derivative-law]{Recovering rotations}\\
Orders below one
  & \hyperref[sphere:sec:low-order]{Restricted products}
  & \hyperref[sphere:sec:exterior]{The exterior fixed point case}\\
\bottomrule
\end{tabular*}\par
\endgroup
\medskip
\noindent For a direct comparison with the Lean statements see
\hyperref[formal]{Appendix~\ref*{formal}}. The
\hyperref[allresults]{index} lists the intermediate results by subject.

\clearpage
\renewcommand{\area}{\hyperref[part:probability]{\color{slate}Chapter 2\quad Cuts and invariant quotients}}
\part{Cuts, common states and invariant quotients}\label{part:probability}

We first isolate the facts about stationary sources used in
all three geometries. Sections~\ref{cut:sc:cuts} and~\ref{cut:sc:sample}
assume \eqref{cut:forward} with every letter of positive probability.
We then prove the similarity results. The reduction to a common
state is what allows us to reverse the direction of absolute
continuity there.

\section{The cut law and transfer of information}\label{cut:sc:cuts}

\begin{lem}\label{cut:le:cuts}
Condition \eqref{cut:forward} implies $p\sim p^-\otimes p^+$. In particular
the conditional law of a finite interval given all other symbols
is almost surely positive on every word. The shift to any positive
power is ergodic.
\end{lem}
\begin{proof}
Write $Q_a$ for the independent product across the cut before $a$.
Every $Q_a\ll p$. Any event invariant modulo $p$ under a positive
power of the shift has versions measurable in either half. Indeed
approximate by finite windows with summable errors and shift them
far enough by multiples of the power. The two versions agree
$p$-almost surely and hence $Q_0$-almost surely. Their independence
and equal probability under $Q_0$ give ergodicity.

The conditional probability of every letter at 0 given the
strict past is positive almost surely, by $Q_0\ll p$. For the
strict future use $Q_1\ll p$. Thus $Q_0$ and $Q_1$ are both
equivalent to the independent product of the strict past,
the letter and the strict future. Any $Q_0$-null set therefore
has a shift-invariant $Q_0$-null enlargement by taking all its
integer translates. This enlargement cannot have full $p$-measure,
so has zero $p$-measure. The two measures are equivalent.
One may now split any finite number of times by taking marginals
and products. In particular all finite words have positive mass,
and splitting off a finite word proves the conditional assertion.
\end{proof}

The mixture of the all-zero and all-one sequences with equal weights
satisfies $p\ll Q_0$ and fails \eqref{cut:forward}. Grouping letters into
blocks of any fixed length preserves \eqref{cut:forward}.

\paragraph{A renewal example.}
Quasi-Bernoulli laws satisfy \eqref{cut:forward} by the lower bound
$p(uv)\ge c p(u)p(v)$ on cylinder masses. Neither a uniform lower
nor a uniform upper comparison is necessary. For example use a
stationary binary renewal process with successive distances between
ones of law $b_j=c_0 j^{-3}$ for $j\ge1$. Let $m=\sum j b_j$.
For the last one at $-r$ before zero and the first at $s$ from
zero onward, the joint law of $r\ge1,s\ge0$ is $b_{r+s}/m$.
Given these, extend outwards independently with successive gaps
of law $b$. This defines the stationary law, as shifting one step
changes $(r,s)$ to $(r+1,s-1)$ for $s>0$, and for $s=0$ starts a
new gap with $r'=1$ and moves the completed gap to the past.
Independent halves give exactly the same conditional laws, with
joint weights $\pr_b(j\ge r)\pr_b(j\ge s+1)/m^2$. All weights
are positive. The independent to actual ratio is of order $1/n$
at $(n,n)$ and of order $n$ at $(1,n)$. Both events specify
cylinders on the two sides of the cut.

\subsection{A bounded number of cuts}
For two families of probabilities $Q_j,P_j$ we say that the former
are uniformly absolutely continuous with respect to the latter
if for each $\eta>0$ some finite $C$ works in
\[
                  Q_j(E)\le C P_j(E)+\eta
                   \qquad\text{for all }j,E.
\]
For individual absolute continuities this is equivalent to uniformly
small $Q_j$-mass of $\{dQ_j/dP_j>C\}$ at large $C$.
It persists under a common probability kernel, including adjoining
independent randomness. By stationarity a single split at any
deterministic position has the same bounds on the full sequence.
Thus taking a bounded number of cuts, possibly at moving positions,
and replacing the pieces by independent copies of their marginals
gives uniform absolute continuity in both directions. The assertion
follows by splitting one interval at a time, keeping all other
independent intervals and composing the inequalities.
The conclusion in the forward direction also holds for
finite mixtures of such reference experiments and for laws
bounded by a fixed multiple of one of them.

For independent letters every deterministic splitting leaves
the law unchanged. A uniform two-sided word probability
comparison would bound the change of density for a fixed number
of splits. Here there need be no such bound. The following
transfer suffices for a single entropy estimate. To add many
estimates we will need the more precise control at the two
ends of a word in Lemma~\ref{cut:le:ends}.

We record two information consequences. If $\log|\operatorname{range}
U_j|=O(n_j)$ with $n_j\to\infty$, then
\begin{equation}\label{cut:transfer}
 \MI_{P_j}(U_j;V_j\mid L_j)=o(n_j)\quad\Longrightarrow\quad
 \MI_{Q_j}(U_j;V_j\mid L_j)=o(n_j)
\end{equation}
under the indicated uniform absolute continuity. In fact,
if $P\ge a\nu$ for a probability $\nu$ and $0<a\le1$, then
\[
                 \MI_P(U;V\mid L)\ge a\MI_\nu(U;V\mid L)-1
\]
by adjoining the mixture bit. Restrict $Q_j$ to density at most $C$
against $P_j$, losing mass at most $\eta$. Use this inequality
with the normalized part, and pay at most
$1+\eta\log|\operatorname{range}U_j|$ for the bit and the rest
under $Q_j$. First let $j\to\infty$ and then $\eta\to0$.
The observation and conditioning fields need not be finite.
Writing $\mathcal O_n$ for all symbols outside $[0,n)$, we get
\begin{equation}\label{cut:out}
                         \MI_p(W_n;\mathcal O_n)=o(n)
\end{equation}
by comparison with the three independent pieces. The full past and
future may nonetheless have infinite mutual information.

\subsection{Continuations at a fixed position}\label{cut:windows}
For a word chosen with its actual law, every prescribed finite
continuation has a positive lower probability outside a small set
of prefixes, uniformly in the position of the cut.

More precisely, for each fixed length $a$ and every $\eta>0$ there is
$\kappa>0$ such that for every $b\ge0$, outside a set of length-$b$
prefixes of probability at most $\eta$,
\begin{equation}\label{cut:tail}
       \pr\{W_{b:b+a}=v\mid W_b\}\ge\kappa
                                  \qquad(v\in\Lambda^a).
\end{equation}
Here $W_{i:j}$ uses positions $i$ through $j-1$ and $W_b=W_{0:b}$.
For each $v$, the event of a bad prefix for $v$ followed by $v$
has true probability at most $\kappa$. By the one-cut bound its
independent probability tends uniformly to zero with $\kappa$.
Divide by $p(v)>0$ and sum over the fixed finite list. This
assertion is about fixed positions. We give the counting argument
for stopping positions when they occur.

\section{Uniform estimates for long words}\label{cut:sc:sample}
The analytic proofs require two further uniformities. The first
controls the change of law at a cut for all lengths of the word
ending there. The second concerns many insertions into a single
word. In the latter problem the number of cuts is unbounded.

\subsection{An estimate uniform in the length ending at a cut}

In the next lemma there is a second law for the symbols after
the observed word. It may depend on the word length and the
required precision, but is independent of the observed word.
Write $\theta$ for the left shift.
\begin{lem}\label{cut:le:ends}
Let $\lambda_j\ll p^+$ be uniformly absolutely continuous with
respect to $p^+$. Put
\[
             Q=p^-\otimes p_b\otimes\lambda_j,\qquad
             p_b=\Law_p(W_b),\qquad f=dQ/dp .
\]
For every $\epsilon,\eta>0$ there exist a constant $D_*>1$
and two events $B_-,B_+$, each of $p$-probability at most $\eta$,
with the following property simultaneously for every $b\ge1,j$.
There is a set $\mathcal B_{b,j}$ of $b$-words such that
\begin{align}
 Q(f>D_*\mid W_b=w)&\le\epsilon
                   &&(w\notin\mathcal B_{b,j}),\label{cut:ends1}\\
 \{W_b\in\mathcal B_{b,j}\}&\subset B_-\cup\theta^{-b}B_+
                   &&\text{up to null sets}.\label{cut:ends2}
\end{align}
It suffices to take countably many experiments.
\end{lem}
\begin{proof}
Let $g_a=dQ_a/dp$. Start with
$\widetilde Q=p^-\otimes p_b\otimes p^+$ and set
$F=d\widetilde Q/dQ_0$. On the last two pieces $F$ is
the derivative of the projection of $Q_b$ onto $[0,\infty)$
against the corresponding marginal of $p$. For $L>1$,
\[
 \widetilde Q(F>2L\mid W_b)
            \le 2 Q_b(g_b>L\mid W_b).
\]
Indeed, on the event on the left the part with $g_b\le L$
contributes at most half its $Q_b$-mass, also after intersecting
with any $W_b$-cylinder. Moving the right end to zero gives
the conditional expectations under $Q_0$ of
$\ind_{\{g_0>L\}}$ given $A_{-b:0}$. These are a martingale
as $b$ grows. The past marginal is unchanged. By the maximal
inequality, outside one event $B_+$ of $p$-mass at most $\eta$
at the right end all these expectations can be made arbitrarily
small by choosing $L$ large. At the left end, for $L'>1$,
\[
 \widetilde Q(g_0>L'\mid W_b)
      \le \widetilde Q(F>2L\mid W_b)+2L Q_0(g_0>L'\mid W_b).
\]
The last conditional probabilities form a martingale at the
fixed left end. With $L$ fixed we again make them sufficiently
small off a single event $B_-$, this time in the future.

For clarity choose $D_0$ first, so $\lambda_j$ gives mass at
most $\epsilon/2$ to densities larger than $D_0$. This is
still the bound under $Q$ given any word. Choose $L,L'$ so
the conditional $\widetilde Q$-probability of
$\{F>2L\}\cup\{g_0>L'\}$ is at most $\epsilon/(2D_0)$ off the
two exceptional events. Since
$f=(d\lambda_j/dp^+)F g_0$ on the respective coordinates,
$D_*=2D_0LL'$ works. Take the bad words to be precisely those
where \eqref{cut:ends1} fails.
\end{proof}

The use of entire half-lines in Lemma~\ref{cut:le:ends} will let us
charge bad words over all scales by a single maximal inequality.
Only the word itself is used for deciding if it is bad.

\subsection{Resampling on one typical set}\label{line:resampling}

We give an estimate for events whose sections are small under
independent resampling. The good words for this estimate are fixed
before specifying any event. This will be important when adding
entropy increments.

\begin{lem}\label{cut:le:resample}
Given $\ell\ge1$ and $c_0>0$, there exist $h>\ell$ a multiple
of $\ell$, an interior slot of length $\ell$ in an $h$-letter
word starting at a multiple of $\ell$ from its beginning, a
constant $\gamma>0$ and events $\mathcal G_a$ on words of length
$ah$ such that
\[
       \pr_p(W_{ah}\in\mathcal G_a\text{ for all }a\ge m)
                            \longrightarrow 1\qquad(m\to\infty).
\]
In each of the $a$ consecutive $h$-words select that slot.
Fix at least $3a/4$ marked slots by position and an event
$E\subseteq\Lambda^{ah}$. For every subset $J$ of the marked
slots, write $s=|J|$. Assume that for every assignment of the
letters of this word outside $J$, uniform independent resampling
in $J$ gives $E$ probability at most $2^{-c_0s}$. Then
\[
                       p(E\cap\mathcal G_a)\le2^{-\gamma a}.
\]
\end{lem}
\begin{proof}
Use $h=(2l+1)\ell$ and the center slot. Write $X$ for its word
and $V$ for all remaining symbols in the same block. Align the
center at a fixed position as $l$ increases. Write $u$ for
the uniform law on $\Lambda^\ell$. By Lemma~\ref{cut:le:cuts} and
martingale convergence there exists $\delta>0$ such that for
all sufficiently large $l$,
\[
          \pr_p\{p(X\in\cdot\mid V)\ge\delta u\}>7/8 .
\]
Call such values of $V$ good. Set
$\alpha=-\log(1-\delta+\delta 2^{-c_0})>0$.
Choose $l$ so large that, in addition,
\[
    \HH(X\mid V)-\HH(X\mid\text{all symbols outside the slot})
                                                         <\alpha/8.
\]
Fix $h$ from now on.

Let $Q_a$ keep the true joint law of $V_1,\ldots,V_a$ and,
given these, draw the $X_i$ independently with their one-block
conditional laws $p(X_i\in\cdot\mid V_i)$. Under the actual
law,
\[
 \lim_{a\to\infty}\frac1a\log\frac{p(W_{ah})}{Q_a(W_{ah})}
   =\HH(X\mid V)-
     \lim_{a\to\infty}\frac{\HH(X_1,\ldots,X_a\mid V_1,\ldots,V_a)}a
   <\alpha/8\quad\text{a.s.}
\]
Indeed the equality follows by Shannon--McMillan--Breiman for
the complete and the deleted block sequences and the ergodic
theorem for the single-block conditionals. Both processes are
ergodic because the $h$-step shift is ergodic. For the inequality,
each term of the conditional entropy chain is bounded below
by conditioning on every other symbol. Let $\mathcal G_a$
require the log ratio to be at most $a\alpha/4$ and at least
$3a/4$ values of $V_i$ to be good. These conditions hold eventually
almost surely.

In the independent experiment fix the $V_i$ satisfying the
count bound. At least $a/2$ marked slots have good contexts.
At each such slot independently select the uniform component
with probability $\delta$. After conditioning on the choices
and all other letters, the section bound applies. Averaging
gives at most $(1-\delta+\delta 2^{-c_0})^{a/2}$. The likelihood
ratio on $\mathcal G_a$ gives the result with $\gamma=\alpha/4$.
\end{proof}

Thus the independent probability estimates are used only on
a fixed sparse set of positions. Trying to multiply lower bounds
for conditionals at all adjacent sites would require a uniform
bound which \eqref{cut:forward} does not supply.

\section{The reduction to one common state}\label{sim:free-join}
We return to the similarities of Section~\ref{sim:sec:main} and
use natural logarithms through Section~\ref{sim:sec:tail}.
We first deduce Theorem~\ref{sim:ordinary} from Theorem~\ref{sim:main}
under \eqref{cut:forward} and give a criterion for retaining
the ambient space. Section~\ref{sim:sec:acopposite} then exhibits
the loss caused by a single kernel under \eqref{cut:reverse},
using the constructions of~\cite{DR}.

The proof of Theorem~\ref{sim:main} starts afresh from \eqref{cut:reverse}.
Following~\cite{CS} we pass to first returns to a common state.
This gives a countable alphabet with no upper bound on the
logarithmic contraction and no lower bound on the conditional
probability of prescribed words.

Section~\ref{sim:sec:states} reduces the formula to one such source.
Section~\ref{sim:sec:bridge} identifies the whole future tail of a
compact group extension and proves an estimate for a word
between two observed ends. We use this to start the rotation
comparison with a single label, to obtain a common reference
measure for several projected directions, and to build a
comparison experiment using only actual connections.
Section~\ref{sim:sec:backward} handles delayed exchanges from the
other end of a word. In particular it allows more than one
suffix length in a loss window. The entropy bookkeeping uses
the fixed and moving refinements of~\cite[Section~9]{DR}. We
give the two entropy estimates in Section~\ref{sim:sec:finish}
and prove the smoothing bounds used in the rotation
comparison in Appendix~\ref{sim:sec:acbands}.

\begin{proof}[Proof of Theorem~\ref{sim:ordinary} from Theorem~\ref{sim:main}]
The two versions of any common event agree under $p$ and hence
under $q$. Under $q$ they are independent with the same mass,
which is therefore zero or one. Thus the common state is trivial.
Every finite word has positive probability by Lemma~\ref{cut:le:cuts},
so the support of the image is the whole attractor, by continuity
of the coding on the compact full shift. The only state has
$L_s=E$ and every letter occurs on a loop. Compatibility is
therefore just invariance. Both endpoint labels are constant,
so \eqref{sim:eq:rate} reduces to $R_T$. Now use \eqref{sim:eq:score}
and \eqref{sim:eq:rel}.
\end{proof}

\subsection{Six maps with dependent rotations and exact overlaps}\label{sim:sec:six}

On $\mathbb R\times\mathbb R^3$ take
\[
 f_{ij}(x,y)=\left(\frac{x+i}{2},\,\frac{U_j y+j e_1}{2}\right),
 \qquad i\in\{0,1,2\},\quad j\in\{0,1\},
\]
where $e_1$ is the first coordinate vector in $\mathbb R^3$ and
\[
 5U_0=\begin{pmatrix}5&0&0\\0&3&-4\\0&4&3\end{pmatrix},
 \qquad
 5U_1=\begin{pmatrix}3&-4&0\\4&3&0\\0&0&5\end{pmatrix}.
\]
Let the $j$-sequence be the stationary symmetric Markov chain
with switching probability $0<t<1/2$. Conditional on this chain
take each $i$ to be the sum of two independent bits, one fair
and one with success probability $a_j$, where $0<a_0<a_1<1$.
Use fresh bits at each step. This is a positive Markov law on
the six symbols. Put $h(t)=-t\log t-(1-t)\log(1-t)$.

The rotations are dense in $\mathrm{SO}(3)$ on the second
summand. Their angles are irrational multiples of $\pi$ since
$6/5$ is not an algebraic integer. They give all rotations
in two coordinate planes by closure. That summand is irreducible,
and its two maps have no common fixed point, so its attractor
affinely spans it. The full attractor is the product of the two
factor attractors. There are exact overlaps, since the scalar
digits $02$ and $10$ give the same map with any fixed rotation
word of length two.

A length-$n$ rotation product determines its symbols. In fact
the matrices $5U_j$ modulo five have outer products $u_jv_j^T$
with
\[
 u_0=(0,3,4),\quad v_0=(0,1,2),\qquad
 u_1=(3,4,0),\quad v_1=(1,2,0).
\]
Every $v_i^T u_j$ is nonzero modulo five. After multiplication
by $5^n$ the product has image line spanned by $u_j$ for its
first symbol $j$. Cancel that factor over the reals and repeat.
Thus the exact rate on the second summand is $h(t)$, all
of which is already in the rotations.

The scalar map has rate $\log2$, even conditionally on the
rotation word. Indeed the numerator with denominator $2^n$
has $O(2^n)$ possible values and, given the second bits too,
is a translate of the uniform law on $2^n$ consecutive integers.
Thus $R_0=h(t)+\log2$. The only proper nonzero invariant
subspaces are the two summands, so Theorem~\ref{sim:ordinary} gives
\[
       D=1+\frac{h(t)}{\log2}.
\]
The conditional measures over the second summand have
dimension one, and those over the first have dimension
$h(t)/\log2$. The latter assertion uses the dependence of
the two digit streams in the calculation of the joint rate.

\section{When the ambient space can be kept}\label{sim:sec:ambient}

In this section assume \eqref{cut:forward}. Denote the possibly larger
original Euclidean space by $E$.
Choose the origin in the affine span $L$ of the attractor and
write $N=L^\perp$. These two spaces are invariant. For invariant
$T\subseteq L$ let $\tilde f^T_w$ denote the map on $L/T$
and $\widetilde R_T$ its entropy rate. The quantities $R_V$
in this section use the original space $E$.

\begin{prop}\label{sim:normal}
There is a least invariant minimizer $T_*$ of
$\dim T+\widetilde R_T/\chi$ on $L$. The dimension formula of
Theorem~\ref{sim:ordinary} holds in the original space if and only if
\begin{equation}\label{sim:normal-relative}
               \HH(U_{W_n}|_N\mid\tilde f^{T_*}_{W_n})=o(n).
\end{equation}
The dimension and all conditional dimension formulas hold there
simultaneously if and only if
\[
                        \HH(U_{W_n}|_N)=o(n).
\]
\end{prop}
\begin{proof}
The score on invariant subspaces is submodular in either
ambient space. Indeed two quotient maps together determine
the quotient map by the intersection, as one sees by evaluating
on each input. Each separately determines the map modulo
the sum of the subspaces. The entropy inequality for joint
and common information thus gives submodularity at each
length, and dimensions satisfy the exact sum identity.
Pass to the limit. A bounded below submodular function on
this lattice attains its infimum. Choose a minimizing sequence
of constant dimension as small as possible. If infinitely
many distinct subspaces occur, pair distinct terms and take
their intersections. These still approach the infimum by
submodularity, but have smaller dimension, a contradiction
after taking a constant-dimensional subsequence. Intersections
of minimizers are minimizers. A minimizer of least dimension
is therefore the least one.

For each $V\subseteq E$ in the lattice, the restriction of
$f_w^V$ to the projected affine span determines the map on
$L/(L\cap V)$ via a fixed linear isomorphism. Hence
\[
 \dim V+R_V/\chi\ge D+\dim V-\dim(L\cap V).
\]
A minimizer attaining $D$ must lie in $L$ and minimize the
reduced score. For $T\subseteq L$ we have
\[
 R_T-\widetilde R_T
       =\lim_n n^{-1}\HH(U_{W_n}|_N\mid\tilde f^T_{W_n}).
\]
Indeed the full quotient determines both entries, and to
recover that quotient from them one needs at most the ratio,
of entropy $O(\log(n+1))$. The difference is nonnegative
and nondecreasing in $T$. This proves \eqref{sim:normal-relative}.

In $E/V$ the normal space to the projected affine span is
$N\cap V^\perp$. Thus the unconditional zero-rate hypothesis
passes to every quotient. Apply the first criterion on each
and use \eqref{sim:conserve}. Conversely take $V=L$. The projection
is a point, so its score must be zero for the conditional
formula to hold. All terms with kernel strictly larger than
$L$ contribute at least one to this quotient score. This forces
$R_L=0$, giving the unconditional condition.
\end{proof}

\begin{cor}\label{sim:zero-rotations}
Under \eqref{cut:forward}, if $\HH(U_{W_n})=o(n)$, the dimension and
conditional dimension formulas of Theorem~\ref{sim:ordinary} hold
in the original ambient space. This applies in dimensions one
and two, including systems with reversing maps.
\end{cor}
\begin{proof}
Restriction of a product to $N$ cannot increase its entropy.
On the line at most two signs occur. In the plane write the
orthogonal maps as $z\mapsto e^{i\theta_a}z$ or
$z\mapsto e^{i\theta_a}\bar z$. The product has one sign
and an angle $\sum_a n_a\theta_a$ with $|n_a|\le n$ and
integer $n_a$. The number of possibilities grows at most
polynomially. This also covers a point attractor.
\end{proof}

For a direct proof of the dimension assertion in
Corollary~\ref{sim:zero-rotations} avoiding smoothing on the
rotation group see~\cite[Theorem~1.2]{Cut}. The conditions
in Proposition~\ref{sim:normal} distinguish two genuine issues.

For example take the two matrices of Section~\ref{sim:sec:six}
and the equiprobable maps on $\R\times\R^3$
\[
             (x,y)\longmapsto ((x+2j)/3,U_j y/3),
                                    \qquad j=0,1 .
\]
The Cantor coordinate reads the whole word, so the relative
condition holds with $T_*=0$. The normal rate is $\log 2$.
The original-space formula for the dimension is correct, but
for $V=L$ its conditional formula predicts zero instead of
$\log 2/\log 3$. Conversely one may take the six-map system
of Section~\ref{sim:sec:six} with one additional coordinate
$z\mapsto z/2$. Then the normal rate vanishes and the full
rotation rate is positive. Both formulas hold.

\section{A common state invisible in finite windows}
\label{sim:sec:acopposite}

Even a bounded density in the reverse direction of \eqref{cut:forward}
allows a dimension drop. It can occur for a one-dependent source
of full support with independent rotations and an irreducible
finite rotation group.

\begin{prop}\label{sim:ac-opposite}
For each $d\ge2$ there are finite systems on $\R^d$ and stationary
one-dependent word laws $p$, positive on every cylinder, with
\[
               p\le d\,(p^-\otimes p^+),\qquad
                        p^-\otimes p^+\not\ll p .
\]
The ordinary score $B$ in \eqref{sim:eq:ordinary} is $d$,
whereas the image is exact dimensional of dimension arbitrarily
close to one. In the plane the only rotations needed are the
identity and a quarter turn, and the density takes just the
values zero and two.
\end{prop}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \x/\name in {0/{\text{independent }q},4.6/{\text{actual }p},9.2/{h=dp/dq}}{
 \begin{scope}[shift={(\x,0)}]
 \node[ink] at (1.24,3.63) {$\name$};
 \foreach \i in {1,2} {
    \node[slate] at ({1.24*\i-.62},2.81) {$\i$};
    \node[slate] at (-.32,{3.10-1.24*\i}) {$\i$};}
 \foreach \i in {0,1} {
  \foreach \j in {0,1} {
   \begin{scope}[shift={({1.24*\i},{1.24*(1-\j)})}]
   \ifdim\x pt<1pt
     \fill[slate!12] (.02,.02) rectangle (1.22,1.22);
     \node[ink] at (.62,.62) {$1/4$};
   \else
     \ifnum\i=\j
       \fill[sea] (.02,.02) rectangle (1.22,1.22);
       \node[white] at (.62,.62) {\ifdim\x pt<6pt $1/2$\else $2$\fi};
     \else
       \fill[slate!6] (.02,.02) rectangle (1.22,1.22);
       \node[slate] at (.62,.62) {$0$};
     \fi
   \fi
   \end{scope}
  }}
 \end{scope}
}
\end{tikzpicture}
\caption{The planar law in Proposition~\ref{sim:ac-opposite}.
Rows record the state recovered from the past and columns
the state recovered from the future. Each half decides the
state by a limiting majority. The off-diagonal cells have
zero actual mass even though every finite word is possible.}
\label{sim:fig:states}
\end{figure}

\begin{proof}
Let $s_i$, $i\in\mathbb Z$, be independent uniform coordinate
indices in $\{1,\ldots,d\}$. Given these indices take independent
signed permutation matrices $U_i$, each uniform among those
sending $e_{s_{i+1}}$ to $\pm e_{s_i}$. In dimension two use
instead
\[
           U_i=R^{\1_{\{s_i\ne s_{i+1}\}}},
               \qquad R=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
Let $b_i=s_i$ with probability $1-\eps$, and otherwise choose
$b_i$ uniformly among the other $d-1$ indices, independently
at each step given the states. Here $0<\eps<1/2$.
Use also independent uniform digits $a_i\in\{0,\ldots,M-1\}$,
independent of everything else. The visible letter $(U,b,a)$
acts by
\[
                   x\longmapsto\frac{(M-1)Ux+a e_b}{M}.
\]
Choose $M$ so large that $\log M>d\chi$ for
$\chi=\log(M/(M-1))$. In the plane $M=3$ suffices.

The output is stationary and one-dependent since each letter
uses two adjacent states and fresh randomness. In particular it
is ergodic. Every allowed rotation sequence is possible. The
first state and the rotations prescribe the subsequent states,
and every such transition has positive probability. In fact at
each step, given the current state and the preceding history,
the next rotation is uniform on the rotation alphabet, since the
next state is uniform. Thus the rotations themselves are
independent. The remaining letter coordinates have full support
given the states and rotations. The translations for identity
rotation show full affine span. The signed permutation group
acts irreducibly by the independent signs and permutations.
The cyclic quarter-turn group acts irreducibly on the real plane.

Given $s_0$, the two visible half-lines are independent, with
conditional laws say $P^-_{s_0},P^+_{s_0}$. Both half-lines determine
$s_0$ almost surely. Indeed forget the signs of the matrices and
transport each index $b_i$ back to time zero by the intervening
permutations, using the inverse product on the past side.
The result equals $s_0$ precisely when $b_i=s_i$. The frequency
of these successes on each half-line is $1-\eps>1/2$ almost
surely. Hence the measures
\[
    p=\frac1d\sum_j P^-_j\otimes P^+_j,\qquad
    p^-\otimes p^+=\frac1{d^2}\sum_{j,k}P^-_j\otimes P^+_k
\]
have density ratio $d$ on the matching pairs and zero on all
other pairs, giving the assertions about absolute continuity.

Given the rotations and indices of an $n$-word, its translation
determines every digit. Indeed multiply it by $M^n$ to get
\[
       \sum_{i=0}^{n-1}(M-1)^i M^{n-1-i}
                  a_i\, U_0\cdots U_{i-1} e_{b_i}.
\]
Reduction modulo $M$ reads the last digit since its coefficient
is a unit times a signed coordinate vector. Subtract, divide by
$M$, and repeat. Thus $R_0\ge\log M$, so irreducibility gives
the stated score $d$.

Since the source is ergodic and $p\ll q$, Theorem~\ref{sim:main}
gives exact dimensionality. The state just identified is
maximal. Indeed conditional independence given $s_0$ makes
every common event constant on each state. The lines
$\R e_s$ thus form a compatible family, and the following
direct count bounds the dimension transverse to these lines.

Given $s_0$, the projection perpendicular to $e_{s_0}$ receives
a nonzero digit only at errors $b_i\ne s_i$. At such a position
there are at most $2(d-1)M$ possible projected digits including
the sign. The number of errors through length $n$ is
$\eps n+o(n)$ almost surely. For any fixed small tolerance,
count the error positions by binomial coefficients, then the
projected digits at them. At mesh $\exp(-n\chi)$ this covers
the transverse coordinates up to bounded multiplicity, since
the remaining tail is bounded in these units. The one main
coordinate costs at most $\exp(n\chi+O(1))$ cells. Apply the
covers to the sets obeying the tolerance at every sufficiently
large length and then let the tolerance decrease to zero. Thus
\[
   \dim\mu\le1+
       \frac{-\eps\log\eps-(1-\eps)\log(1-\eps)
                              +\eps\log(2(d-1)M)}{\chi}.
\]

Finally project by $x\mapsto\sum_j x_j$. Given all states,
rotations and indices, the digits here are the independent
uniform $a_i$ with prescribed signs. Replacing $-a_i$ by
$(M-1-a_i)-(M-1)$ shows that the conditional projection is
a translate of the independent one-dimensional digit law.
This law has dimension one by the independent case of
Theorem~\ref{sim:ordinary}, since the same reduction modulo $M$
gives exact map entropy $\log M>\chi$. Consequently every
full-measure set for the projected law has Hausdorff dimension
at least one, and $\dim\mu\ge1$. Taking $\eps$ small completes
the proof.
\end{proof}

One may also use the complete digit list $1,\ldots,M$ throughout.
Then all letter maps are distinct, with the same estimates.

\section{State spaces, returns and entropy in the original time}
\label{sim:sec:states}

\subsection*{Changing the cut}

Write the two halves as streams starting at the cut, the first in
reverse order. We call two streams equivalent if they become equal
after deleting a finite prefix from each, possibly of different
lengths. The next assertion includes arbitrary finite gaps.

\begin{prop}\label{sim:prop:edits}
Let $p$ be stationary ergodic on a countable alphabet. Take any
probability $\nu\ll p$ on the samples and any measurable pair of
streams, each equivalent to the corresponding original stream
almost surely under $\nu$. The following are equivalent.
\begin{enumerate}
\item The unmodified process satisfies \eqref{cut:reverse}.
\item Under $\nu$ the new pair has law absolutely continuous
with respect to the product of its own marginals.
\item This last joint law has a nonzero common part with some
product of two probabilities.
\end{enumerate}
The changes may use the entire sample. Neither the discarded words
nor their lengths need be reported.
\end{prop}

\begin{proof}
For a finite measure $r$ on pairs write $\widehat r$ for the
product of its marginals. We use two elementary facts. First,
$r\ll\alpha\otimes\beta$ implies $r\ll\widehat r$.
Indeed a null set for $r_1\otimes\beta$ has $\beta$-null
sections off an $r_1$-null set. Remove that exceptional strip,
which is $r$-null, then apply Fubini to $\alpha\otimes\beta$.
This replaces $\alpha$ by $r_1$. Interchange the coordinates
to replace $\beta$ by $r_2$.

Second, suppose on each member of a countable measurable cover a
new pair is a separate measurable function of each old coordinate.
If the law of the old pair is dominated in the sense of absolute
continuity by a product, the same holds for the new law relative
to its own product. On each piece push the restricted measure
forward by the separate functions. The result is dominated by
the corresponding product image, thus by its own marginal
product by the first fact, and hence by the new marginal product
for the whole sample. Sum over the cover. The same argument
applies to every restriction of the original sample measure.

Let $A$ be a measurable support of the absolutely continuous part
of $p$ relative to $q$, chosen with $q(A^c)=0$ and $p|_A\ll q$.
The shift acts by separate functions on each piece specified by
the letter crossing the cut. Thus the image of $p|_A$ is dominated
by the product of its own marginals, hence by $q$ by stationarity.
It gives no mass to $A^c$. Therefore $A\subseteq\sigma^{-1}A$
modulo $p$. Ergodicity gives $p(A)=0$ or $1$, proving the
dichotomy between singularity and absolute continuity.

There are countably many operations of deleting one finite prefix
and prepending a prescribed finite word. The sets on which a
given operation works are measurable. Apply the second fact to
both coordinates and the law $\nu$ to obtain the first implication.
The second is immediate. For the converse restrict the new law
to a set of positive probability on which it is absolutely
continuous relative to the indicated product, and take the same
restriction on samples. Apply the second fact to the reverse
operations. The old pair now has a nonzero sublaw absolutely
continuous with respect to both $p$ and $q$. The dichotomy gives
\eqref{cut:reverse}.
\end{proof}

In fact the dichotomy proof applies to any pair of observations
of an ergodic system whose one-step updates admit countably many
such separate descriptions. It does not require the system to be
invertible.

\subsection*{Stationary mixtures}

A stationary finite-alphabet law satisfies \eqref{cut:reverse} if and only
if it is a countable mixture of ergodic laws satisfying that same
condition with their own marginals. Indeed, each invariant event
is common. Approximate it in measure by finite-window events and
translate the windows entirely to either side. Thus the invariant
field is a subfield, modulo null sets, of the field of a countable
partition. It too is generated by a countable partition. To see
this, separate each pair of distinguishable atoms by one invariant
event and take all these events together. On each resulting
positive atom the conditional law is stationary and ergodic.
Its absolute continuity follows from the first fact in the proof
of Proposition~\ref{sim:prop:edits}. Conversely each positive
component's marginal product is absolutely continuous with respect
to the product of the mixture's marginals.

Apply Theorem~\ref{sim:main} to the components, dropping unused
letters in each. At almost every coded point of each component
the local dimension of the whole mixture is the value for that
component. This follows by differentiation of the component
measure with respect to the mixture, since the derivative is
positive and finite almost everywhere for the component.
The same argument works after a fixed projection, and in the
fibres with the posterior component weights. In particular the
mixture is exact dimensional precisely when its positive
components give the same dimension.

\subsection*{Return words}

Fix a positive state $s$ and condition on $\st_0=s$. Cut at
successive visits to $s$ in both directions, grouping all letters
from one visit up to but excluding the next. We obtain a stationary
ergodic process on a countable alphabet of nonempty words. We use
the usual induced transformation and Kac's formula. In particular,
the mean length in original letters is $1/p_s$ and the mean
logarithmic contraction is $\chi_s=\chi/p_s$. To see the
normalization, the disjoint tower levels before the next visit
partition the space modulo null sets, so the integral of any
integrable function summed over a return cycle, on the base,
equals its integral on the whole space.

The past return words can be read from the original past and the
future return words from the original future. Conditional on the
state, the two-sided law is absolutely continuous relative to the
product of its two conditional marginals, by restricting
\eqref{cut:reverse} to the matching pair of state events. This passes to
the return process. Moreover, the two halves of the return process
have no nonconstant common variable. Extend a common event by
the empty set off $\{\st_0=s\}$ to get a common event in the
original process. We call triviality of this intersection
condition (T).

\begin{lem}\label{sim:lem:span}
For a stationary law satisfying (T) and any compact metrizable
group $K$ generated topologically by the positive letter
rotations, the extension
\[
             (x,g)\longmapsto(\sigma x,g U_{x_0})
\]
is ergodic for the product with Haar measure. For similarities
with bounded coded points, the conditional point law given the
past has almost surely the same affine span as its marginal.
Each positive letter map preserves this span.
\end{lem}

\begin{proof}
Approximate an invariant square-integrable function by functions
of a finite interval of letters and the group coordinate.
Moving forward sufficiently far gives approximations using
only the future and the time-zero group coordinate. Moving
backward gives the past version. For almost every group
coordinate the two versions agree, hence are constant in the
letters by (T). Invariance now gives invariance under right
translations by all positive letter rotations. Strong continuity
of translations and generation imply constancy.

Let $L(x)$ be the affine span of the point law given the past
in the original coordinates of this process. Such subspaces are
measurable, for instance using the mean and the range of the
covariance matrix. We have
\[
                   L(x)\supseteq f_{x_0}L(\sigma x)
\]
almost surely by conditional disintegration. The dimensions have
the same distribution, so the inclusion is equality. With the
closed rotation group in the displayed extension, $g\dir L(x)$
is invariant. It is therefore constant, so by Fubini $\dir L(x)$
is a deterministic subspace. In the perpendicular space the
offset is both a function of the past and the projection of the
actual point, which uses the future. By (T) it is deterministic.
The fixed affine space is thus exactly the marginal span. The
equality of affine spaces gives its invariance under all positive
letters.
\end{proof}

In the original time let $L(x)$ again be the span given the past.
At a visit to $s$ this is the span for the return process, since
the past return words recover the original past by concatenation,
and the state is past measurable. The preceding lemma gives
$L(x)=L_s$ on that event. Equality in the inclusion in the
lemma used only stationarity, and gives $f_a L_t=L_s$ along
each positive edge. Ergodicity gives the common dimension.

There is an order-preserving bijection between compatible families
and subspaces of $E_s$ invariant under all the positive return
maps, meaning invariant under their orthogonal parts. Restriction
to $s$ gives one direction. Conversely transport a given $V_s$
to the current position from the last visit by the inverse
rotation product. Equivalently transport it from the next visit
by the forward product, since the whole return preserves it.
The two descriptions are respectively past and future measurable.
Thus this subspace is a function of the current common state.
It obeys the edge condition, and it is the unique possible
extension by recurrence. This argument does not require arbitrary
paths in the state graph to have positive probability.

\subsection*{Conditional entropy at deterministic times}

\begin{lem}\label{sim:lem:fixedrate}
The limit in \eqref{sim:eq:rate} exists. It is unchanged on computing
the entropies under the law conditioned on any fixed event of
positive probability. Write $R_{s,V_s}$ for the entropy rate per
return of the induced exact maps on $L_s/V_s$. Then
\begin{equation}\label{sim:eq:returnrate}
                       \sr(V)=p_s R_{s,V_s}.
\end{equation}
\end{lem}

\begin{proof}
Write $H_a=\HH(Z_a(V)\mid\st_0,\st_a)$. Fix a finite set $F$
of states of mass $1-\delta$. Divide a length-$n$ interval into
length-$a$ blocks and two end pieces of length less than $a$.
Give the states at the block boundaries, with all states outside
$F$ recorded by a single symbol. Give the raw letters at the
ends and on any block with at least one unknown state. On other
blocks give the exact quotient map with its law under $p$
conditioned on its endpoint states. These data suffice given
the actual initial and terminal states. Indeed concatenate raw
blocks through each interval of unknown states and take the
quotient only at its known endpoints.

For a full block, charge $\log(|F|+1)$ for the truncated state
at one end, and either $a\log|\Lambda|$ or the negative log of
the conditional map probability just specified. Its mean charge
is at most
\[
                \log(|F|+1)+2\delta a\log|\Lambda|+H_a .
\]
An extra truncated state and the end pieces cost $O_{a,F}(1)$.
The mean charges also bound the corresponding conditional entropy
under any fixed conditioning event, when averaged under that
event. This follows from the chain rule and nonnegativity of
relative entropy using the stated reference distributions.

Average the upper bounds over the $a$ possible starting residues.
The resulting cost per letter converges in mean, also on the
conditioning event, to at most the displayed bound divided by
$a$, by the ergodic theorem for the original shift. Use a sequence
$a\to\infty$ achieving the lower limit of $H_a/a$, then let
$F$ increase. This proves existence for the original law and the
same upper bound for the conditioned laws. Giving the event
indicator costs at most $\log 2$. Apply the upper bound also to
the complementary event to get the reverse inequality, ignoring
a null complement. This proves the first two claims without
assuming any entropy bound on the state.

Work now under $\st_0=s$. Take $k=\lfloor np_s\rfloor$ and let
$\tau_k$ be the time of the $k$th subsequent visit. By integrability
and the ergodic theorem for the induced map,
$\tau_k/n\to1$ in $L^1$. The entropy of the length difference is
$O(\log(n+1))$, using the geometric entropy bound for a nonnegative
integer of mean $O(n)$ and giving its sign. Given $\st_n$, the
quotient map up to $n$ and the quotient map up to $\tau_k$ can
each be recovered from the other by giving that difference and
the intervening raw letters. The endpoints of that piece are known
and the maps are invertible. The mean additional cost is $o(n)$.

Conditioning the return map on $\st_n$ also changes its entropy
by $o(n)$. Give first the $F$-truncation of $\st_n$. The exceptional
event has conditional probability at most $\delta/p_s$ by
stationarity. On it use $\tau_k$ and all raw letters up to
$\tau_k$, of weighted cost bounded by
\[
        O(\log(n+1))+\log|\Lambda|\,\E_s
                              [\tau_k\1_{\{\st_n\notin F\}}]
        \le O(\log(n+1))+(\delta/p_s)n\log|\Lambda|+o(n).
\]
Let $F$ increase. Finally the entropy rate per return exists
by subadditivity, with finite single-return entropy by the
same length code. Dividing by $n$ proves \eqref{sim:eq:returnrate}.
\end{proof}

\subsection*{The remaining assertion}

It remains to compute the dimension for countable sources
satisfying (T) and \eqref{cut:reverse}, with each letter represented by
a nonempty string over a fixed finite system and the original
length integrable. We use the ordinary invariant-subspace formula
there, in the affine span. We also allow the induced maps on
invariant quotients of this span. For these maps each full product
still has the description by a raw word followed by restriction
and a fixed coordinate projection, whether or not the individual
raw letters preserve the quotient.

Indeed apply this assertion at $s$ and use the bijection and
\eqref{sim:eq:returnrate} to obtain the same answers \eqref{sim:eq:score}
and \eqref{sim:eq:rel} for each state. A countable mixture of exact
dimensional probabilities of the same dimension has that dimension,
by differentiation of each component relative to the mixture.
The same applies after projection by a fixed invariant $T$.
On $L_s$ this projection factors through the quotient by
$T\cap E_s$ by an invertible affine map onto the projected span.
The conditional measures of a countable mixture are mixtures
with the posterior weights at the projected point. Differentiating
on the fibres gives the last assertion of Theorem~\ref{sim:main}.

\section{Bridges of prescribed length}\label{sim:sec:bridge}

A bridge is a block whose letters we omit while keeping the two
sides. We will also test its rotation. At a prescribed length there
may be a deterministic obstruction to averaging over the whole
group. We identify exactly the coset on which averaging takes place.

In this section only, $X=A_{<0}$ and $Y=A_{\ge0}$ denote the past
and future of a stationary law $p$ on a countable alphabet $\Lambda$.
Use $A_{i:j}$ for the letters at $i,\ldots,j-1$, and reindex
$Z_j=A_{\ge j}$ starting at zero. Remove letters of zero probability.
Write $q=p^-\otimes p^+$ for the product of the laws of $X,Y$.
We assume $p\ll q$ and the condition
\[
 \textup{(T)}\qquad
 \sigma(X)\cap\sigma(Y)\text{ is trivial modulo }p.
\]
We use completed fields throughout. No entropy bound on a letter
or quantitative bound on the density is required.

Let $K$ be a compact metrizable group topologically generated by
$U_a$, $a\in\Lambda$. Use a compatible bi-invariant metric and
write $U_w$ for the product in word order, $R_j=U_{A_{0:j}}$.
Put
\begin{equation}\label{sim:bridge-phase}
 N=\overline{\langle kU_aU_b^{-1}k^{-1}:
                       a,b\in\Lambda,\ k\in K\rangle},\qquad
 \alpha=U_aN\in K/N .
\end{equation}
The class $\alpha$ is independent of $a$ and generates a dense
cyclic subgroup of $K/N$. Thus this quotient is abelian.
Write $m_K$ for Haar probability on $K$ and $m_c$ for Haar
probability on $N$ translated to a coset $c\in K/N$.
Abbreviate $m_{\alpha^j}$ to $m_j$. Every
length-$j$ product lies in this coset.

For each $w\in\Lambda^j$ let $h_w$ be the density with respect
to $q$ of the measure
\[
       F\longmapsto p\{(X,Z_j)\in F,\ A_{0:j}=w\}.
\]
It exists since $(X,Z_j)$ has law $q$ under $q$. Define
\[
       \rho_j(x,z)=\sum_{w\in\Lambda^j} h_w(x,z)\delta_{U_w},
       \qquad d_j(x,z)=\rho_j(x,z)(K).
\]
Then $d_j$ is the density of the two ends, and $\rho_j/d_j$
is the conditional distribution of the product given the ends
where $d_j>0$. For a finite signed measure on $K$ use
$\|\cdot\|_{\rm BL}$, the supremum of absolute integrals against
real functions of supremum norm and Lipschitz constant at most one.

\begin{thm}\label{sim:thm:bridge}
At deterministic lengths $j\to\infty$,
\begin{align}
 \int\|\rho_j(x,z)-m_j\|_{\rm BL}\,\dd q(x,z)&\longrightarrow0,
                                                   \label{sim:bridge-BL}\\
 \|\rho_j(X,Z_j)-m_j\|_{\rm BL}&\longrightarrow0
                    \quad\text{almost surely under both $q$ and $p$}.
                                                   \label{sim:bridge-path}
\end{align}
Both conclusions hold also for the conditional distributions,
with arbitrary probability values at zero density. In particular,
\begin{equation}\label{sim:bridge-beta}
 \beta_j=\|\Law_p(X,Z_j)-q\|_{\tv}
          =\tfrac12\int|d_j-1|\,\dd q\longrightarrow0 .
\end{equation}
\end{thm}

In \eqref{sim:bridge-path} the right end moves along one realization.
In \eqref{sim:bridge-BL} we use a single space of reindexed ends.
The latter estimate controls tests on the two ends in total
variation even though the group coordinate is tested weakly.
When $N$ is infinite, the countable support at each length
precludes convergence in total variation in that coordinate.

The unweighted conclusion \eqref{sim:bridge-beta} also follows from
Berbee's periodicity theorem \cite[Theorem~2.2]{BridgeBerbee}.
Here $p\ll q$ gives $\beta_0<1$, and (T) gives ergodicity of
every positive power of the shift. Indeed an invariant event
for such a power has versions on both sides, by moving finite
window approximations in either direction. For independent
increments the corresponding moving cosets arise in the study
of convolution powers by Kawada and It\^o
\cite[Theorem~8, equations (36)--(37)]{BridgeKI}.
For compact Lie extensions of aperiodic one-sided shifts of
finite type with H\"older data and an equilibrium state, Coelho and Parry
\cite[Theorem~3]{BridgeCP} deduce exactness from weak mixing.
Here we compute the entire tail for a letter-dependent group
extension and then condition on both half-lines.

\subsection*{The tail of the extension}

Let $S(A,g)=(TA,gU_{A_0})$ on the two-sided sequence space
times $K$, where $T$ is the left shift. Use $p$ times Haar
probability on $K$. This makes $S$ invertible and measure
preserving. Set $g_0=g$, $g_i=g_0R_i$ for $i\ge0$ and
$\mathcal F_i=\sigma(A_{<i})$. Each $g_i$ is independent of
the entire symbol sequence.

\begin{lem}\label{sim:lem:bridge-tail}
The fields $\sigma(A_{\ge n},g_n)$ are decreasing and
\begin{equation}\label{sim:bridge-tail}
             \mathcal C=\bigcap_{n\ge0}\sigma(A_{\ge n},g_n)
                         =\sigma(g_0N).
\end{equation}
In particular the ordinary future tail is trivial and $S$ is
ergodic.
\end{lem}

\begin{proof}
The recursion for $g_n$ gives the nesting and $S^{-1}\mathcal C
=\mathcal C$. We first prove that each event $B\in\mathcal C$
is measurable in $(X,g_0)$, without using (T).
Put $B_i=\1_B\circ S^i$. We claim that
$\HH(B_{0:n})=o(n)$.

First, $B_{0:n}$ has a version depending only on
$(A_{\ge n},g_n)$. Use this version also under the reference
law in which $A_{0:n},A_{\ge n},g_n$ are independent with their
true marginals. Relative to this reference law the true joint
laws are uniformly absolutely continuous in $n$. They are
projections of the comparison $p\ll q$ shifted to the cut
before $n$, with a common independent Haar variable adjoined.
Consequently
\[
                  \MI(A_{0:n};B_{0:n})=o(n).
\]
Indeed truncate the density at a fixed $M$ to lose mass at
most $\eta$. On the normalized retained part the information
is at most $\log(M/(1-\eta))$ by relative entropy to the
independent law and data processing. The cost of the mixture bit
and the discarded part is at most $\log 2+\eta n\log 2$.
Let $n\to\infty$ and then $\eta\downarrow0$.

Next fix $0<\epsilon<1/2$. Approximate $\1_B$ in $L^1$ to
within $\epsilon/4$ by a function of $A_{0:r},g_0$ with a
uniform modulus of continuity in $g_0$. Finite sums of products
of cylinder indicators and continuous functions on $K$ suffice.
Take a finite quantization $Q(g_0)$ fine enough that replacing
$g_0$ by the representative changes this approximation by at
most $\epsilon/4$, even after right multiplication of both
arguments by the same product. Given $A_{0:n},Q(g_0)$, apply
the approximation to $A_{i:i+r}$ and the representative times
$R_i$, at each $0\le i\le n-r$. Thresholding at $1/2$ gives error probability at most
$\epsilon$ at each position, by stationarity. Thus, with
$h_2$ the binary entropy,
\[
 \HH(B_{0:n})\le
 \MI(A_{0:n};B_{0:n})+\HH(Q(g_0))+n h_2(\epsilon)+r\log 2 .
\]
This proves the claim. Only the initial group coordinate was
quantized. Knowing both group coordinates exactly could reveal
a product with entropy of order $n$.

Since $\sigma(\mathcal F_i,g_i)=
\sigma(\mathcal F_0,g_0,A_{0:i})$, the chain rule gives
\[
 \begin{aligned}
 n\MI(A_0;\1_B\mid\mathcal F_0,g_0)
    &=\sum_{i=0}^{n-1}\MI(A_i;B_i\mid\mathcal F_i,g_i)\\
    &\le \MI(A_{0:n};B_{0:n}\mid\mathcal F_0,g_0)
     \le \HH(B_{0:n})=o(n).
 \end{aligned}
\]
This holds for every $B\in\mathcal C$. By invariance of
$\mathcal C$ we obtain
$\MI(A_i;\1_B\mid\mathcal F_i,g_i)=0$ for every $i\ge0$ with
the same event $B$. Summing and increasing the word length
shows that $\1_B$ is conditionally independent of $Y$ given
$(X,g_0)$. Since $B$ is measurable in $(Y,g_0)$, it is
measurable in $(X,g_0)$ as claimed.

Now slice at almost every $g_0$. By (T) the event is constant
on almost every such slice, so $\mathcal C\subseteq\sigma(g_0)$.
View $L^2(\mathcal C)$ as a closed subspace of $L^2(K)$.
On this subspace all right translations by $U_a$ act by the
same unitary operator. Indeed for each vector $\psi$ the
function $\psi(g_0U_{A_0})$ depends only on $g_0$, each letter
has positive probability, and the action of $S$ on the tail
is invertible. By strong continuity this subspace is invariant
under all right translations by $K$, and the kernel of the
restricted representation contains $N$. Averaging over $N$
gives $\mathcal C\subseteq\sigma(g_0N)$. Conversely
$g_0N=(g_nN)\alpha^{-n}$ for every $n$.

The ordinary future tail is independent of $g_0$ and contained
in $\mathcal C$. An $S$-invariant event belongs to $\mathcal C$
by shifting approximations depending on a finite window and
the group coordinate arbitrarily far forward. On $K/N$ the
action is rotation by the dense generator $\alpha$, hence
ergodic.
\end{proof}

\begin{proof}[A second proof, by translating fibres]
Write $\lambda=m_K$. For Borel subsets of $K$ use the pseudometric
$d(C,D)=\lambda(C\triangle D)$ and the isometries
$L_uD=\{g:gu\in D\}$. Thus $L_uL_v=L_{uv}$. The map $u\mapsto L_uD$
is continuous for $d$, by approximation of $\1_D$ in $L^1(\lambda)$
by continuous functions.

We first record a consequence of $p\ll q$ and \textup{(T)}.
Let $P_j(X),Q_j(Y)$ be Borel subsets of $K$ with measurable membership
relations, and suppose that $d(P_j(X),Q_j(Y))\to0$ almost surely.
There are deterministic Borel sets $H_j$ such that
$d(H_j,Q_j(Y))\to0$ almost surely. Indeed, write $P\sim Q$ for this
asymptotic agreement of two sequences of sets. It is an equivalence
relation by the triangle inequality. All events in this argument are measurable by Fubini.
The event $P(X)\sim Q(Y)$ has full $p$-measure, so it has positive
$q$-measure. Fix a past $x$ with
$p^+\{y:P(x)\sim Q(y)\}>0$. This event of the future agrees modulo $p$
with the past event $P(x)\sim P(X)$. By \textup{(T)} it has full
measure. Take $H_j=P_j(x)$.

The recursion for $g_n$ gives the decreasing fields.
Consider an event $B$ in their intersection, and choose a Borel
version with fibres $B_a=\{g:(a,g)\in B\}$ for a full path $a$.
Approximate $B$ to within $2^{-j}$ in measure by an event $W_j$
depending on $g_0$ and $A_{-r_j:r_j}$. Put $n_j=r_j+j$.
For each $j$ take a Borel $D_j$ such that
\[
 \1_B=\1_{D_j}(Z_{n_j},g_{n_j})\qquad\hbox{almost surely}.
\]
Fix $i\ge0$. For $j\ge i$ view both readings from time $n_j-i$,
using the group coordinate at that time. The window reading
$\1_{W_j}\circ S^{-(n_j-i)}$ uses only the past and the group
coordinate. The second reading uses only the future and the group
coordinate, with fibre
\[
 V_{i,j}(a)=\{g:(Z_i(a),gR_i(a))\in D_j\}.
\]
By stationarity and Fubini the expected distance between these fibres
is at most $2^{-j}$. Summing over $j$ shows that the distances tend to
zero almost surely. Our observation yields deterministic sets $H_{i,j}$ such that
$d(H_{i,j},V_{i,j}(A))\to0$ almost surely for each fixed $i$.

Since $V_{i+1,j}(a)=L_{U_{a_0}}V_{i,j}(Ta)$, stationarity and
positive mass of each letter give
$d(H_{i+1,j},L_{U_b}H_{i,j})\to0$ for every $b$. Iterating this
deterministic conclusion gives
\[
 d(H_{|w|,j},L_{U_w}H_{0,j})\longrightarrow0
 \qquad\text{for every word }w,
\]
including words of zero probability.

At $i=0$, dominated convergence and a change of coordinates by
$S^{n_j}$ give
\[
 \E\,d(B_A,L_{R_{n_j}(A)}H_{0,j})
   =\E\,d(V_{0,j}(A),H_{0,j})\longrightarrow0 .
\]
Pass to a subsequence with almost sure convergence, fix one path $a$
of convergence, and pass to a further subsequence along which
$R_{n_j}(a)^{-1}\to k$. By continuity of translation,
$H_{0,j}\to D=L_kB_a$ in $d$. Thus $L_{U_w}D=L_{U_v}D$ modulo
$\lambda$ whenever $|w|=|v|$. Apply this exact identity at each length
$n_j$ to the prefixes of $A$ and $a$. Along the subsequence,
\[
 d(B_A,B_a)\le
 d(B_A,L_{R_{n_j}(A)}D)+d(L_{R_{n_j}(a)}D,B_a)\longrightarrow0
 \qquad\hbox{almost surely}.
\]

The stabilizer of $D$ modulo $\lambda$ is a closed subgroup.
Applying the equal-length identity to $bw,cw$ shows that it contains
\[
 U_w^{-1}U_b^{-1}U_cU_w
\]
for all $b,c,w$. The positive word products are dense in $K$.
Indeed, if $u^{q_j}$ converges and $q_{j+1}\ge q_j+2$, then
$u^{q_{j+1}-q_j-1}\to u^{-1}$. Compactness supplies such a sequence
for each generator $u$. Thus the stabilizer contains all conjugates
of $U_b^{-1}U_c$. Since $U_cU_b^{-1}$ is one such conjugate, it
contains $N$.
Normality gives the same conclusion for $B_a=L_{k^{-1}}D$.
By Fubini,
\[
 \Big\{g:\int_N\1_{B_a}(gt)\,dm_N(t)>0\Big\}
\]
is an exactly $N$-saturated version of $B_a$. The integral is Borel
as a function of $gN$, first for continuous integrands by compactness,
then for bounded Borel integrands by a monotone class argument.
This gives the required inclusion in $\sigma(g_0N)$.
Conversely $g_0N=(g_nN)\alpha^{-n}$ for each $n$.

The ordinary future tail is trivial since it is independent of $g_0$
and contained in $\sigma(g_0)$. Any invariant event belongs to each future
field by shifting finite-window approximations sufficiently far
forward. Its representative in $g_0$ is fixed modulo $\lambda$ by
every $U_b$, hence by all of $K$. Fubini gives measure zero or one.
\end{proof}

\subsection*{Recovering the distribution at the two ends}

\begin{proof}[Proof of Theorem~\ref{sim:thm:bridge}]
Work under $q$ times independent Haar measure. Write
$h=dp/dq$. For $\varphi\in C(K)$ take conditional expectations
of $h(X,Y)\varphi(g_0^{-1})$ given the decreasing fields
$\sigma(X,Z_j,g_j)$. The future and the group coordinate
have the same joint law as in Lemma~\ref{sim:lem:bridge-tail},
and $X$ is independent of both. The reverse martingale
therefore converges almost surely and in $L^1$ to
\[
                 \int_N \varphi(vg_0^{-1})\,\dd m_N(v),
\]
where $m_N$ denotes Haar probability on $N$. Indeed one may
first replace $h$ by a product $a(X)b(Y)$ and apply
\eqref{sim:bridge-tail} to $b(Y)\varphi(g_0^{-1})$. Then use
finite sums and $L^1(q)$ approximation, observing that
$\E_q(h\mid X)=1$.

At time $j$ the conditional expectation and its limit are,
respectively,
\[
 \int_K\varphi(rg_j^{-1})\,\dd\rho_j(X,Z_j)(r),
 \qquad
 \int_K\varphi(rg_j^{-1})\,\dd m_j(r).
\]
For the first identity use $g_0^{-1}=R_jg_j^{-1}$ and
independence of $g_j$ from the symbols. For the second,
$NR_j$ is the coset with coordinate $\alpha^j$.
Taking $\varphi=1$ gives $d_j(X,Z_j)\to1$ almost surely and in $L^1(q)$.

Fix a symbol path for which the masses converge and the
difference of the two integrals tends to zero for almost every
$g_0$, using Fubini. The masses are bounded on this path.
Integrate the absolute difference over $g_0$ and then change
variables to $k=g_0R_j$. By dominated convergence,
\[
 \int_K\left|\int_K\varphi(rk^{-1})\,
                  \dd(\rho_j(X,Z_j)-m_j)(r)\right|\,\dd m_K(k)
                                      \longrightarrow0 .
\]
As functions of $k$ the integrands have a common modulus of
continuity on this path. The inner difference tends to zero uniformly in
$k$, since every ball of a fixed positive radius has the same
positive Haar mass. In particular take $k$ equal to the identity.
Applying this argument on a countable dense subset of the
compact unit ball of bounded Lipschitz tests, in the uniform
norm, gives \eqref{sim:bridge-path} under $q$, hence under $p$.

The error is bounded by $1+d_j(X,Z_j)$, a uniformly integrable
family under $q$. This gives \eqref{sim:bridge-BL} because $(X,Z_j)$
has the same law $q$ for every $j$ in this experiment. The
constant test one gives \eqref{sim:bridge-beta}. Normalizing the
measures changes their bounded Lipschitz distance by at most
$|d_j-1|$, including at zero mass.
\end{proof}

\begin{cor}\label{sim:cor:bridge-gaps}
Keep a fixed number of consecutive segments separated by
omitted bridges of deterministic lengths $j_1,\ldots,j_l$,
where $\min_i j_i\to\infty$. The first and last segments may
extend to infinity. For fixed continuous $0\le\varphi_i\le1$
on $K$, weight the true law by
$\prod_i\varphi_i(U_{w_i})$, where $w_i$ are the bridges.
The resulting measure on the retained segments differs in
total variation by $o(1)$ from the product of their true
marginals multiplied by
\[
                         \prod_i\int_K\varphi_i\,\dd m_{j_i}.
\]
The estimate is uniform in the lengths of all retained segments.
\end{cor}

\begin{proof}
For one bridge with test $\varphi$, the density on the full
ends is $\int\varphi\,\dd\rho_j$. It differs from
$\int\varphi\,\dd m_j$ by $o(1)$ in $L^1(q)$ by
\eqref{sim:bridge-BL} and uniform approximation by Lipschitz
functions. Remove the bridges from left to right. At each step
project the left half-line to the required segment. The remaining
projections and weights act on the right half-line by a common
kernel of mass at most one, so the errors add.
\end{proof}

One useful variant allows a bridge to carry prescribed end
pieces. Let $v,w$ be words of respective lengths $s,t$ chosen
measurably from the two ends $(x,z)$. For fixed $\varphi\in C(K)$,
\begin{equation}\label{sim:bridge-ends}
 \int\left|\int_K\varphi(U_v r U_w)\,\dd\rho_j(x,z)(r)
             -\int_K\varphi\,\dd m_{j+s+t}\right|\,\dd q(x,z)
                                                   \longrightarrow0
\end{equation}
uniformly in $s,t$ and the choices of words. Indeed the
translations preserve Lipschitz bounds, and carry $m_j$ to
$m_{j+s+t}$ by \eqref{sim:bridge-phase}. Apply \eqref{sim:bridge-BL}
and uniform approximation, using $\int d_j\,\dd q=1$.

\subsection*{Which rotations can be prescribed}

If $\alpha^{j_k}\to c$ in $K/N$ then $m_{j_k}$ converges weakly
to $m_c$, since averaging a continuous function on translates
of $N$ gives a continuous function of the coset. In
Corollary~\ref{sim:cor:bridge-gaps} we may therefore use an indicator
at such lengths if its boundary has zero mass for the limiting
coset law. Approximate it from above and below by continuous
functions in integral for that law.

\begin{cor}\label{sim:cor:bridge-targets}
For a finite list of nonempty open subsets $O_i\subseteq K$
there are fixed integers $s_i\ge0$, lengths $j_k\to\infty$ and
$\delta>0$ such that
\[
 q\left\{(x,z):
      \rho_{j_k+s_i}(x,z)(O_i)\ge\delta
                          \ \text{for every }i\right\}\longrightarrow1.
\]
If all the $O_i$ meet $N$, one may take every $s_i=0$.
\end{cor}
\begin{proof}
Take $\alpha^{j_k}\to N$, the identity coset. The positive
powers of $\alpha$ are dense by compactness. Hence for each
$i$ the coset $\alpha^{s_i}$ meets $O_i$ for some $s_i\ge0$, and we may take
$s_i=0$ whenever $O_i$ meets $N$. Use a nonnegative continuous
minorant of $\1_{O_i}$ of positive integral on that coset,
then apply \eqref{sim:bridge-BL} and the finite union bound.
\end{proof}

The boundary condition above concerns the limiting coset.
For example, take independent increments, each uniform on
$\{(a,0),(a,b)\}$ on the two-torus, with
$a,b$ irrational. Here $N=\{0\}\times\Torus$. Choose
$j_k a\to0$ modulo one and take the countable set of all
products at the lengths $j_k$. Its closure adds at most the
vertical circle $N$, so its boundary has zero Haar measure
in the whole torus. Each $m_{j_k}$ gives the set mass zero,
but every length-$j_k$ product belongs to it.

Independence of the two ends across a positive gap cannot
replace (T). Let $s_i$ be independent
uniform signs and take $A_i=(s_i,s_{i+1})$ and
$U_{A_i}=s_i s_{i+1}$ in $K=\{1,-1\}$. Then $p\le2q$ and
$\beta_j=0$ for $j\ge1$, with $N=K$. Yet the two ends
determine $R_j=s_0s_j$, even though its marginal is Haar.

\section{A rotation comparison with forbidden words}\label{sim:sec:comparison}

Let $p$ satisfy \eqref{cut:reverse} and (T) on a countable alphabet
and let $K\subseteq\Ox(d)$ be generated as a closed group by the
positive letters. Use the notation of Section~\ref{sim:sec:bridge}.
Put $H=[K^\circ,K^\circ]$ and let $\xi_w$ record the exact letter
counts and the coset $U_wH$. All counts have finite support.
The group $H$ is compact, connected and normal, with perfect
Lie algebra (Appendix~\ref{sim:sec:acbands}). In particular $H\subseteq N$.

\begin{thm}\label{sim:thm:rotate}
For some $\beta>0$ there are laws $\nu_m$ on words of length $m$
with $\|\nu_m-p_m\|_{\tv}=o(1)$. For all sufficiently large $m$
one can couple $w\sim\nu_m$ to a rotation $G$ such that, given
$\xi_w$, the law of $G$ is Haar probability on $U_wH$ and
\[
        \|G-U_w\|_{\rm F}\le \exp(-m^\beta)
                         \qquad\text{almost surely}.
\]
In particular the conditional mean of this distance given
$\xi_w$ satisfies the same bound. The coupling can be realized
on two-sided sequences with total variation cost $o(1)$ and
unchanged exterior marginal. One may then include the entire
exterior in the conditioning. The same coupling works for the
inverses $G^{-1},U_w^{-1}$.
\end{thm}

Here the changed law is used only for comparison. It may put
mass on words forbidden under the original law.

\subsection*{What survives deletion}

The proof uses finite laws on words that avoid an arbitrary
exceptional set of small source probability. A different law may
be needed for each set. At the last step we pass from a choice
for each test function to one coupling valid for all tests.
This is where we obtain a small total variation cost.

Use the operator norm on rotations. For $s>0$ let $k_s$ on $H$
be the probability density proportional to $(1-\|x-I\|/s)_+$,
and $b_s=k_s*k_s$. Thus $b_s$ is supported within $2s$ of $I$.
Write $\mathcal S_s(\lambda)$ if the density of $\lambda*b_s$
is bounded by $5/2$ on the coset carrying $\lambda$.
Translations by elements of $K$ and inversion preserve this
condition. If $H$ is trivial take $G=U_w$ and leave the path
unchanged. Otherwise take $D,M_*$ from Lemma~\ref{sim:ac-compact}
and choose $0<s_0\le M_*^{-D}$. Put
\[
     M_j=s_j^{-1/D},\qquad s_{j+1}=s_j/M_j,\qquad
     s_j=\exp\{-c(1+1/D)^j\},\quad c=-\log s_0 .
\]

Fix an integer $r\ge1$. The edge of an $n$-word, $n\ge2r$,
is the pair of its first and last $r$ letters. At stage $j$ we
use finitely supported word probabilities with one edge, one
label and rotation law satisfying $\mathcal S_{s_j}$. Denote this
class by $\mathcal A_j(n,r)$. We say that deletion of mass $t$
is possible at $(j,n,r)$ if every $T\subseteq\Lambda^n$ with
$p_n(T)\le t$ is avoided by a member of $\mathcal A_j(n,r)$.
In particular one can include all forbidden words in $T$.
The condition concerns the existence of a law after deletion.
No estimate on its density is part of the condition.

\paragraph{Redrawing the interiors.}
Write $h=\dd p/\dd q$, and let $h_r$ be its conditional
expectation under $q$ given the nearest $r$ letters on each side
of the cut. Set $\epsilon_r=\|h-h_r\|_{L^1(q)}\to0$.
Split into $k+1$ pieces of lengths at least $r$, with half-lines
allowed at the ends. Relative to the independent true piece
marginals the joint density is within $k\epsilon_r$ in $L^1$ of
\begin{equation}\label{sim:eq:product}
                      \prod_{\text{cuts}} h_r .
\end{equation}
Indeed, split off the first piece while keeping all remaining
pieces joined. Replacing the exact density at this cut by $h_r$
costs at most $\epsilon_r$ by projection. Integrating $h_r$ in the
first piece gives one for every right edge of positive mass, so
the next replacement is paid under the correct marginal.
Iteration proves the estimate.

Consider $k$ consecutive $n$-blocks on the original two-sided
path. Keep their exterior and their edges, and independently
redraw each block from $p_n$ conditioned on its edge.
For fixed $k$ this changes the path law by $o_{r\to\infty}(1)$
in total variation uniformly in $n\ge2r$. In fact, use
\eqref{sim:eq:product} for the $k$ blocks and the two exterior
half-lines. The approximation is invariant under redrawing,
as the density depends only on the adjacent edge strings.
The error is therefore at most $2(k+1)\epsilon_r$.
This also bounds the error after projection to the $kn$ letters.

\subsection*{A common label at the first scale}

We claim that some $t_0>0$ works for deletion at $(0,n,r)$
for every $r$, with $n\ge2r$ allowed to depend on $r$.

Choose a finite $\delta$-net $Y_0=I,Y_1,\ldots,Y_m$ in $H$.
A single finite list in $K^\circ$ has orders whose products
are the $Y_i$. Indeed each $Y_i$ is a product of commutators.
Use a separate group of four entries $a,b,a^{-1},b^{-1}$ for
each commutator. Each such group may be ordered to contribute
the commutator or the identity. Take open neighbourhoods
$O_1,\ldots,O_l$ of the entries within $K^\circ$, open also
in $K$, so that choosing one rotation in each changes the
specified products by less than $\delta$.

We show that a word can be chosen for each $O_i$ so that all
permutations of the resulting blocks, between the same two
outer strings of length at least $r$, avoid $T$. Block lengths
may differ but are fixed before $T$ is given. For each $i$ take
a continuous $0\le\varphi_i\le\1_{O_i}$ with integral $c_i>0$
on some $N$-coset. For any fixed edge width $a$, there are
arbitrarily long lengths $n_i$ such that the law $p_{n_i}$
weighted by $\varphi_i(U_w)$ has edge marginal as close as
desired in total variation to $c_i p_a\otimes p_a$. Indeed
choose $\alpha^{n_i}$ approaching the specified coset in $K/N$
and apply \eqref{sim:bridge-ends} across the middle $n_i-2a$
letters. The constants $c_i$ are independent of $a$.

Choose $u,d_0>0$ such that $q\{h_a\ge u\}\ge d_0$ for all
large $a$, using $L^1$ convergence and $\int h\,\dd q=1$.
Draw the $l$ weighted blocks and two unweighted outer strings
of length $\max(a,r)$ independently, retaining the weights
without normalization. Require $h_a\ge u$ from every possible
left piece to every possible right piece, including a middle
block joined to itself. There are $l+1$ final strings and
$l+1$ initial strings of width $a$ in this test. Under the
independent edge marginals the probability of all these
inequalities is at least $d_0^{(l+1)^2}$. Indeed let $Z$ be
the $p_a$-mass of initial strings compatible with every one
of the sampled final strings. With $b=l+1$, conditioning on
the final strings and applying Jensen twice gives
\[
    \E Z^b\ge(\E Z)^b
     =\left(\int p_a\{x:h_a(x,y)\ge u\}^{\,b}\,\dd p_a(y)\right)^b
     \ge d_0^{b^2}.
\]
Taking the edge errors small makes the weighted mass of the
required event at least
$c_*=\tfrac12d_0^{b^2}\prod_i c_i$, uniformly in $a$.

For any one order of the middle blocks, its weighted mass on
this event with concatenation in $T$ is at most
\[
                 u^{-b}\big(p_n(T)+b\epsilon_a\big)
\]
by \eqref{sim:eq:product}, since the weights are at most one.
Here $n$ is the total length. The reference measure in this
order is the product of the marginals at the reordered lengths.
First take $t_0>0$ small and $a$ large so that
$l!\,u^{-b}(t_0+b\epsilon_a)<c_*$. Then choose the lengths as
above. The union bound supplies the required words for every
$T$ of mass at most $t_0$.

The middle products $V_i$ in the specified orders lie in one
$H$-coset, since $K^\circ/H$ is abelian. Thus
$V_i V_0^{-1}\in H$ and $\|V_i V_0^{-1}-Y_i\|\le2\delta$.
Give these orders the Haar masses of a measurable partition
assigning each point to a net point within $\delta$. The law
of $V_i V_0^{-1}$ is coupled to Haar within $3\delta$.
By uniform continuity of $b_{s_0}$ its smoothed density is
uniformly within $1/4$ of one for small enough $\delta$, fixed
at the outset. Restoring $V_0$ and the two outer strings
preserves $\mathcal S_{s_0}$. The edge and all letter counts
are fixed. This proves the claim.

\subsection*{Independent choices for a single test}

Suppose deletion of mass $0<t\le1$ is possible at $(j,n,r)$.
Call an edge of positive mass eligible if, given that edge,
every set of conditional probability at most $s=t/2$ can be avoided by
a law in $\mathcal A_j(n,r)$ on this edge. The eligible edges
have probability greater than $s$. Otherwise first delete all
zero-probability words at no cost. Then delete the eligible edges
and a witnessing set in each remaining positive-mass edge.
The total cost is at most $s+s=t$, yet no law survives.

For fixed $s>0$, integer $a\ge1$ and tolerance $\gamma>0$ we can
take $k$ so large that among $k$ consecutive $n$-blocks at least
$a$ have eligible edges except with probability $\gamma$, for
all large $n$. Indeed use every other block. For fixed $k$ these
blocks are within $o(1)$ of independent by
Corollary~\ref{sim:cor:bridge-gaps}, uniformly over the choice of
the event of probability at least $s$. The independent assertion
follows from the binomial bound.

Now fix the edge list and let $\mu=\prod_i\mu_i$ be the product
of the conditional block laws. Given $0\le F\le1$ on the
concatenation, $l\ge1$ and $0<\gamma\le1/4$, suppose the number
$a$ of eligible coordinates satisfies
\[
                         2^{l+1}(1-s/2)^a\le\gamma .
\]
We can replace $\mu$ by a product of point masses and at least
$l$ members of $\mathcal A_j(n,r)$, increasing the expectation
of $F$ by at most $\gamma$.

To see this, add to the expectation the penalty $2^{l+1}$ times
the product of one weight per coordinate. The initial weights
are $1-s/2$ at eligible coordinates and one elsewhere.
The new weights are $1/2$ for a chosen member of the class
and one for a point mass. Change the coordinates one at a time,
keeping this objective nonincreasing. At an ineligible coordinate
take a point on the given edge of cost at most the average. At an eligible one,
let $f$ be $F$ averaged over the other current laws,
$z=\int f\,\dd\mu_i$, and $L$ the penalty coefficient including
all other weights. Put $b=z-Ls/2$. A point with $f\le b$
suffices. If there is none on this edge, then
$\mu_i\{f>b+L/2\}\le s$ since $\int(f-b)\,\dd\mu_i=Ls/2$.
Choose a member of the class avoiding this set. Its contribution,
including the penalty, is at most $b+L=z+L(1-s/2)$.
The final objective is at most $1+\gamma$, whereas fewer than
$l$ chosen members would contribute at least two in penalty.
Dropping the penalty proves the assertion.

\paragraph{Iteration.}
Take $t=\min(t_0,1/8)$, $s=t/2$, and use the preceding choice with
$l=20$ and $\gamma=1/4$. Fix $a$ large enough and then
$k\ge2$ so the shortage probability is at most $1/16$.
For all sufficiently large $r$ the redrawing error for $k$
blocks is at most $1/16$ and the shortage bound holds for
every $n\ge2r$. These choices work at every stage.

If deletion of mass $t$ is possible at $(j,n,r)$, deletion of
mass $1/8$ is possible at $(j+1,kn,r)$. Indeed take
$p_{kn}(T)\le1/8$. The mean probability of $T$ after redrawing,
plus the probability of shortage, is at most $1/4$.
Thus some edge list has enough eligible coordinates and
conditional product probability of $T$ at most $1/4$.
Use the single-test choice with $F=\1_T$. The new product
gives $T$ mass at most $1/2$. Condition on avoiding $T$,
a change of density by a factor at most two. Each factor has
a fixed edge and label, so the concatenation also has a fixed
edge and label, by normality of $H$. Lemma~\ref{sim:ac-compact}
gives $\mathcal S_{s_{j+1}}$ after this conditioning.
This proves the implication. In particular for every sufficiently
large $r$ there is $b\ge2r$ such that
\begin{equation}\label{sim:ac-delete}
    \text{deletion of mass }1/8\text{ is possible at }
                       (j,k^j b,r)\quad(j\ge1).
\end{equation}
Here $k$ is fixed before choosing the final accuracy.

\subsection*{One coupling for all tests}

We use a finite separation argument. Let $\mu$ be a probability
on a countable set $X$ and $\mathcal P$ a convex family of
probabilities there. Suppose for each $F:X\to[0,1]$ some
$\nu\in\mathcal P$ satisfies $\nu(F)\le\mu(F)+\delta$,
where $\delta>0$. Then a single $\nu\in\mathcal P$ satisfies
$\|\nu-\mu\|_{\tv}\le3\delta$.

Indeed take finite $W$ with $\mu(W^c)\le\delta$. Form the
convex set of vectors
\[
          \big(\nu(E^c)-\mu(E^c)\big)_{E\subseteq W},
                           \qquad \nu\in\mathcal P .
\]
If it misses the open set where every coordinate is below
$2\delta$, a separating functional has nonnegative coefficients
since the open set is unbounded in all negative directions.
Normalize them to sum to one. Their combination of the
$\1_{E^c}$ would give a test with excess at least $2\delta$
for every $\nu$, a contradiction. Thus for some $\nu$,
$\mu(E)-\nu(E)\le2\delta$ for all $E\subseteq W$.
Intersecting any event with $W$ gives the assertion.
Only $\mu$ was truncated.

\begin{proof}[Proof of Theorem~\ref{sim:thm:rotate}]
Fix $0<\eta\le1/4$. Choose $l$ so large that for all large $j$
the bound of Lemma~\ref{sim:ac-compact} at $(s_j,s_{j+1})$
gives uniform error at most $\eta$ with $l$ factors.
Use the single-test choice with $s=1/16$ and $\gamma=\eta$,
taking $a$ large enough. Take a fixed number $L$ of blocks
so that the probability of fewer than $a$ eligible edges
is at most $\eta$ for all sufficiently large block lengths.
Choose $r$ large enough for \eqref{sim:ac-delete} and to give
redrawing error at most $\eta$ for $L$ blocks on the whole path.
Fix the resulting $b$ and take $n=k^j b$ with $j$ large.

At any edge list with enough eligible coordinates, let $\mu$
be the law of the redrawn $Ln$-word. Consider the family of
word laws admitting a coupling to $G$ which, given the label,
is Haar on the prescribed coset and satisfies
$\|G-U_w\|\le2s_{j+1}$ almost surely. This family is convex.
Indeed the target conditional law is a fixed function of
the label, so mixtures of couplings have the same property.

For each $[0,1]$-valued test $F$ choose the product above with
expectation at most $\mu(F)+\eta$. All words in this product law share one label.
Multiply the rotation on the right by independent noise
of density $b_{s_{j+1}}$. The resulting rotation $G$ has
density $f$ in $[1-\eta,1+\eta]$ on the coset. Weight the
joint law by $1/f(G)$. Now $G$ is Haar on the coset, the
distance bound holds, and the expectation of $F$ increases
by at most $2\eta$. Apply finite separation with $\delta=3\eta$
to obtain one coupling whose word marginal is within $9\eta$
of $\mu$ in total variation.

Sample the original path. At the given edge list replace the
$Ln$ letters using the chosen coupling, retaining the entire
exterior. There are countably many edge lists. In case of
shortage use any of the successful couplings, which exist
since $\eta<1$. Compared to independent redrawing the path
cost is at most $9\eta+\eta$ by conditioning on the original
path. Including the redrawing error gives total cost at most
$11\eta$. The Haar assertion holds even given the original
path and the new label.

For an arbitrary large $m$, choose $j$ maximal with $Lk^jb\le m$.
Use the coupling on this prefix and leave the suffix $z$
unchanged. Replace $G$ by $G U_z$. Given the original path
and new prefix label this is Haar on the total coset, by
normality of $H$. The total label and the exterior of the
$m$-word are determined by these data, so the same assertion
holds given them, and then given just the label. The exterior
marginal is unchanged. The Frobenius error is at most
$2\sqrt d\,s_{j+1}$. Fix
\[
                  0<\beta<\frac{\log(1+1/D)}{\log k}.
\]
Since $m<Lbk^{j+1}$, this error is at most $\exp(-m^\beta)$
for all sufficiently large $m$ at each fixed $\eta$.
Let $\eta$ decrease to zero on sufficiently long intervals
of $m$. Projection gives the asserted word cost.
Inversion preserves the distance and sends Haar probability
to Haar probability on the inverse coset.
\end{proof}

\section{Information for integrable words}\label{sim:sec:data}

We work from now through Section~\ref{sim:sec:finish} in the
countable setting at the end of Section~\ref{sim:sec:states}, writing
$p$ for this source, $\Lambda$ for its alphabet and
$\Lambda_0$ for the finite alphabet before grouping. We assume
\eqref{cut:reverse} and (T). Let $|w|$ be word length in $\Lambda$ and
$\len{w}$ total original length. The assumption
$\E\len{A_0}<\infty$ gives $\HH(A_0)<\infty$ by first specifying
length and then letters. Write
\[
       \ell_w=-\log r_w,\qquad \ell_a\ge\ell_*>0,\qquad
       \chi=\E\ell_{A_0}<\infty,\qquad \hn=\HH(A_0\mid A_{<0}).
\]
Use $E=\aff\supp\mu$ and $d=\dim E$ locally, with fixed
orthonormal coordinates. By Lemma~\ref{sim:lem:span} almost every
conditional point law given the past has full affine span.
All positive letter maps preserve this space. We may take $R\ge1$
so that a common ball of radius $R$ about zero is preserved:
the translations are bounded before the restriction to the
span and hence also afterward in fixed coordinates, and
$r_a\le e^{-\ell_*}$. All these properties persist in an
invariant quotient.

For future use a small-probability event $E_n$ on the entire
process costs $o(n)$ in weighted entropy of $W_n$ if
$p(E_n)\to0$. Indeed encode $W_n$ by the original letters
and the positions of the divisions. Given total length $L$
the number of possibilities is at most $(2|\Lambda_0|)^L$.
Length itself has entropy $O(\log(n+1))$ without the event.
Thus for any such event, of any probability, we have
\begin{equation}\label{sim:eq:discard}
 p(E_n)\HH(W_n\mid E_n)\le O(\log(n+1))+
       \log(2|\Lambda_0|)\E[\len{W_n}\1_{E_n}].
\end{equation}
Here conditioning on an event means using its normalized
restriction. The normalized lengths converge to their mean in
$L^1$ by the ergodic theorem. The same holds for
$\ell_{W_n}/n$ with limit $\chi$. The ratio $r_{W_n}$ has
entropy $O(\log(n+1))$ since it is given by the counts of the
finitely many original letters. We do not assume a second
moment of either length.

\subsection*{Local dimension and interval entropy}

Use $Y_i=Y\circ\sigma^i$ for the coded points and
$\mathcal F_i=\sigma(A_j:j<i)$ for the past. For an invariant
direction $V$, write $\pi_V$ for projection with kernel $V$ and
$h_V=\HH(A_0\mid\mathcal F_0,\pi_V Y)$. We have
\begin{equation}\label{sim:eq:dimension}
       D=\dim\mu=(\hn-h_0)/\chi,\qquad
       D_V=\dim(\pi_V\mu)=(\hn-h_V)/\chi.
\end{equation}
Both laws are exact dimensional, as are the conditional measures
over $\pi_V$, of dimension $D-D_V$.

Here are details of the countable version of the conditional
ball argument of \cite[Section~4]{DR}, following
\cite{FH,Feng}. Condition on $\mathcal F_i,\pi_VY_i$.
Write $\lambda_i$ for the point law and $\lambda_{i,a}$ for
its submeasure on $A_i=a$, of mass $p_i(a)$. For the realized
letter put $q_i(r)=\lambda_{i,A_i}(B(Y_i,r))/\lambda_i(B(Y_i,r))$.
Revealing it permits inversion of the quotient map, giving
\[
 \log\lambda_i(B(Y_i,r))=
 \log\lambda_{i+1}(B(Y_{i+1},r/r_{A_i}))
                         +\log p_i(A_i)-\log q_i(r).
\]
By differentiation $q_0(r)$ tends to the conditional probability
of the actual letter given the past and the point. At a fixed
conditioning value, the set of centers admitting a radius
$0<r\le 3R$ with
$\lambda_{0,a}(B)<u p_0(a)\lambda_0(B)$
has $\lambda_{0,a}$-mass at most $C_d u p_0(a)$ by the
Besicovitch covering theorem. Thus the supremum of
$-\log q_0(r)$ is integrable: subtract $-\log p_0(A_0)$
first and sum the resulting exponential tail over the
letters. The expectation of the subtracted term is at most
$\HH(A_0)$.

Iterate from radius $3Rr_{W_n}$ to $3R$. At all positions
except the last $j$ the radii are at most $3R e^{-j\ell_*}$.
Apply the ergodic theorem to the supremum of the ratio errors
at those radii and then let $j$ tend to infinity. Each fixed
number of terminal terms divided by $n$ tends to zero by
integrability and Borel--Cantelli. The limiting negative log
mass divided by $n$ is $h_V-h_0$. Consecutive logarithmic
radii differ by $o(n)$ almost surely since the losses are
integrable. This proves the asserted dimension on the fibres
with the past given. The same argument with the trivial point
quotient, also in each projected system, gives \eqref{sim:eq:dimension}
with the past given.

By \eqref{cut:reverse} the conditional point law $\mu_\omega$ for
almost every past $\omega$ is absolutely continuous with respect
to $\mu$. This passes to the conditional measures over a
projection for almost every pair of past and projected point,
by disintegrating the density. Local dimensions agree almost
surely for the smaller measure by differentiation, since its
density is positive and finite there. Averaging over the past
removes that conditioning and proves all the assertions.

Write $s=D\chi$, $P_w=b_w/r_w$ and $[y]_t=\lfloor e^t y\rfloor$.
For the grid entropy write $H_t(\lambda)$ or $H_t(Y)$.
We shall use
\begin{align}
 \MI(W_n;Y)&=ns+o(n),&
 \HH(r_{W_n},[P_{W_n}]_0)&=ns+o(n),\label{sim:eq:natural}\\
 H_{u+b}(Y)-H_u(Y)&\le Db+o(b)
                        &&(u\ge0),\label{sim:eq:window}\\
 D&\le\dim V+D_V,& \chi D_V&\le R_V .
 \label{sim:eq:upper}
\end{align}
Here $R_V$ is now the rate of the ordinary exact maps on the
invariant quotient of the countable system. For the first
line the chain rule gives
$\MI(W_n;Y\mid\mathcal F_0)=ns$ by \eqref{sim:eq:dimension}.
Adding the past to the observation gives the upper bound
since $\MI(W_n;\mathcal F_0)=\HH(W_n)-n\hn=o(n)$.
The natural label in that line and $[Y]_{n\chi}$ determine
each other, given the scalar, with mean log list size
$O(1)+d\E|\ell_{W_n}-n\chi|=o(n)$. Exact dimensionality on
bounded support gives $H_t(Y)=Dt+o(t)$.
Moreover $Y$ and the scalar give the label with bounded
ambiguity, proving the information lower bound.

For \eqref{sim:eq:window} give $W_n$ with $n=\lfloor b/\chi\rfloor$.
This costs at most $ns+o(n)$ in information about the fine
cell. Given the word and $[Y_n]_u$ the remaining entropy is
at most $O(1)+d\E(b-\ell_{W_n})_+=o(b)$.
For \eqref{sim:eq:upper} use the fibre dimensions and
$\MI(W_n;Y)\le \HH(f_{W_n})+\MI(W_n;Y_n)$, then apply the same
argument in each quotient. The latter information term is at
most $\HH(W_n)-n\hn=o(n)$ by the reversed entropy formula.
All grid comparisons allow bounded changes of scale, orientation
or shift at bounded cost.

We will also use $H_t(\lambda)=Dt+o(t)$ uniformly over
probabilities $\lambda\le C\mu$ at each fixed $C$. Indeed
$-t^{-1}\log\mu([Y]_t)$, with the argument of $\mu$ denoting
the cell, tends to $D$ in $L^1$. The ratio of the mass in a
ball of radius $2\sqrt d\,e^{-t}$ to that in the central cell
has bounded mean by counting neighboring cells, giving
convergence in probability. Counting the cells gives uniform
integrability. Integrate against $\lambda$ and subtract the
grid relative entropy, at most $\log C$. Likewise
$H_t(\mu_\omega)/t\to D$ almost surely and in $L^1$ of the past
by exact dimensionality and bounded support.

Choose an invariant $V$ of maximal dimension attaining equality
in the first bound of \eqref{sim:eq:upper} and work in its quotient.
It suffices to prove $R_0=s$ whenever $d>0$ and
\begin{equation}\label{sim:eq:strict}
                  D<\dim V+D_V
                         \quad\text{for all nonzero invariant }V .
\end{equation}
Indeed strictness holds in the chosen quotient by lifting
subspaces. The zero-dimensional case is immediate. Repeating
the dimension formula in any fixed quotient and using
\eqref{sim:eq:dimension} gives the fibre formula.

\section{One common restriction for many directions}\label{sim:sec:delete}

Assume \eqref{sim:eq:strict}. Write $p_\omega$ for the conditional
future given the past $\omega$. In this section all probabilities
over starting pasts are stationary. We give a version of
\cite[Section~14]{DR} with two changes. We count the number of
block starts instead of imposing a bound on every realized
duration. Also, a finite collection of actual bridges will supply
a common point law for a family of projections.

\begin{lem}\label{sim:lem:delete}
There is $\rho>0$ with the following property. Use the zero
kernel $J$ and $\kappa<D$, or line kernels $J$ and
$\kappa<D-1+\rho$. There are events $G_t$ of probability
$1-o(1)$ independent of the kernel in the indicated class.
For almost every starting past and every specified kernel
there are further events $B_{t,J}$ with
$p_\omega(B_{t,J})\le e^{-ct}$ such that
\begin{equation}\label{sim:eq:delete}
  \sup_z p_\omega\{G_t\setminus B_{t,J},\
                  |\pi_J Y-z|\le C e^{-t}\}\le e^{-\kappa t}.
\end{equation}
For each fixed $C$ the estimate holds at all sufficiently
large $t$, uniformly in the kernel. Both events are decided
by the starting past and letters up to the first crossing
of loss $t$. The kernel may be chosen from the starting past.
\end{lem}

\subsection*{A criterion in terms of one block}

For a fresh $m$-word $v$ define its projected label
$M_m(J)=(r_v,[\pi_J P_v]_0)$, using projected vectors
in ambient coordinates. Suppose that the kernels to be used
in successive blocks are known from the respective pasts.
Suppose also that, for some $\xi>\kappa>0$ and all large $m$,
there is a single bounded function $g_m$ of the past with
\begin{equation}\label{sim:eq:mean}
  \HH_\omega(M_m(J))\ge g_m(\omega)\quad\text{for every such }J,
                       \qquad \E g_m\ge \xi m\chi .
\end{equation}
The bounds on $g_m$ may depend on $m$. Here and below one can
cap conditional entropies or their lower bounds at a large
constant for each fixed $m$, at arbitrarily small mean cost,
since $\HH(W_m\mid\mathcal F_0)<\infty$.

Choose $L>\chi$. Write $I$ for the surprise of the second
coordinate given the ratio and the past. Use the bounded reward
\[
        I'=\1_{\{\ell_v\le Lm\}}\min(I,B_0)
\]
with $B_0$ chosen after $m$. Discarding the ratio costs a
past-dependent amount of mean $O(\log(m+1))$. The surprise
is bounded by the surprise of the actual word given the past.
On the event $\ell_v>Lm$ the mean loss is $o(m)$ by
\eqref{sim:eq:discard} and a binary flag, since the mean conditional
word surprise restricted to that event is at most the
unconditional entropy of the word there times its probability
plus $\log 2$. Finally the mean cost of clipping can be made
less than one at fixed $m$, using the same word surprise.
All these costs have conditional upper bounds independent of
the kernel. Thus for any fixed list cost $C_1$ and
$\kappa<\kappa'<\xi$ we can fix $m,B_0$ with
\[
           \E_\omega(I'-C_1-\kappa' m\chi)\ge g(\omega),
                            \qquad \E g>0
\]
for one bounded measurable $g$. If necessary bound the lower
estimate from below by $-C_1-\kappa'm\chi$, since $I'\ge0$.

Use all block starts at elapsed loss at most $t-Lm$, separately
on each residue of the letter index modulo $m$. On each residue
the $m$-blocks are disjoint and their use is predictable.
For any fixed small $\epsilon>0$ take $G_t$ to require that
each residue has at least $(1-\epsilon)t/(m\chi)$ retained
starts and that the sum of $g$ over all retained starts is
nonnegative. Then $p(G_t)\to1$ by the ergodic theorem. Indeed
all starts together are an initial interval and the counts
in the residues differ by at most one. For each residue subtract
the conditional expectations of the bounded rewards at the
retained starts. There are at most $1+t/\ell_*$ steps, so
conditionally on the initial past, outside an event of
probability at most $e^{-ct}$, each of the $m$ centered sums
is at least $-\epsilon t$ by the bounded differences inequality.
The discarded event is $B_{t,J}$. On $G_t$ some residue has
nonnegative sum of $g$. There we have
\[
                  \sum(I'-C_1)\ge
                 ((1-\epsilon)\kappa'-\epsilon)t .
\]
Both events are decided by first crossing $t$. Indeed if a
retained block has not ended by that time, its full loss
must exceed $Lm$, since the partial loss is at least $Lm$
and all remaining letters have positive loss. Its reward is
then already known to be zero. The centered terms use conditional
means fixed at the block starts.

For a fixed target of radius $e^{-t}$, pull the kernel back
by each prefix rotation. At a retained block of loss at most
$Lm$, given the preceding letters and the ratio, the target
requires the second coordinate of $M_m(J)$ to lie in a bounded
list. The magnified target radius is at most one, and the tail
has norm at most $R$. A longer block imposes no list and has
reward zero. Choose $C_1$ to dominate the log list size.
Multiplying by $e^{I'-C_1}$ on the successive list events
therefore gives an expectation at most one, by cancellation of
the probability of each listed label. Sum over residues and
choose $\epsilon$ small to obtain \eqref{sim:eq:delete}. A fixed
enlargement of the radius is absorbed by taking an intermediate
exponent. The nonpositive lower exponents need no argument.

\subsection*{Invariant directions and perturbations}

For an invariant kernel $V$ the mean of $\HH_\omega(M_m(V))$
is $D_Vm\chi+o(m)$ by \eqref{sim:eq:natural} on the quotient,
since conditioning on the past costs at most
$\HH(W_m)-m\hn=o(m)$. This proves the zero-kernel assertion.
It also gives the following useful uniformity. For each
$\eta>0$ there is a neighborhood of $V$ such that
\begin{equation}\label{sim:eq:near}
     H_t(\pi_{V'}\lambda)\ge (D_V-\eta)t
\end{equation}
for all kernels $V'$ in that neighborhood and all probabilities
$\lambda\le C'\mu$, at all sufficiently large $t$. The
neighborhood is chosen independently of $C'<\infty$.

To see this take the criterion for the single $V$ with exponent
strictly between $D_V-\eta$ and $D_V$ when needed. In the list
argument keep using the rewards for $V$. A target projected
off $V'$ also gives a bounded list for $V$ if
$\|\pi_{V'}-\pi_V\|\le e^{-Lm}$. In fact the pulled-back kernel
has the same distance to $V$ at every start. In block-start
units the current point has norm at most $R$, so the extra
error is at most $R e^{-Lm}$ before division by the block
ratio, hence bounded afterward. Allow this enlargement in
the fixed $C_1$ before choosing $m$. The events and estimates
therefore work for all these targets. Integrate over the past,
then weight by the density $d\lambda/d\mu$ evaluated at the
coded point. The retained mass tends to one uniformly for fixed
$C'$, and the cell bound changes by a factor at most $C'$.
This gives \eqref{sim:eq:near} by concavity of entropy.

\subsection*{Realizing several directions on the same law}

For a line $J$ let $V$ be the span of its $K$-orbit. Take
$l=\dim V$ rotations $k_i$ such that $k_i^{-1}J$ form a basis
of lines in $V$. For $J'$ in a small neighborhood and for
$U_i$ in fixed open neighborhoods of $k_i$, the lines
$J_i=U_i^{-1}J'$ form a uniformly conditioned basis of their
span $V'$, as close to $V$ as needed in \eqref{sim:eq:near}.
For a single probability $\lambda\le C'\mu$ we have
\[
       \sum_{i=1}^l H_t(\pi_{J_i}\lambda)
         \ge (l-1)H_t(\lambda)+H_t(\pi_{V'}\lambda)-O(1).
\]
In these coordinates one projection drops one coordinate
within $V'$, up to bounded grid ambiguity. Condition on the
complement of $V'$ and apply the chain rule in order, retaining
each coordinate $l-1$ times and conditioning on at most its
full past in that order. This proves the inequality.
By \eqref{sim:eq:strict} the quantity $l+D_V-D$ is positive.
Choose $\eta$ smaller than this gap. By \eqref{sim:eq:near} and the
uniform ambient estimate some term is at least
$(D-1+3\delta_J)t$ for a fixed $\delta_J>0$ and all sufficiently
large $t$. The neighborhoods and $\delta_J$ are independent of
$C'$. Take a finite cover of the line space and use all the
finitely many rotation neighborhoods just chosen.

By Corollary~\ref{sim:cor:bridge-targets}, for almost every
independent pair $(\omega,z)$ of past and future, each
neighborhood contains a rotation of a finite word $u_i$ with
$h_{u_i}(\omega,z)>0$. Here $h_u$ is the bridge density of
Section~\ref{sim:sec:bridge}. By countability one can restrict to
a finite list of tuples and a fixed lower bound on all their
densities, losing less than $1/4$ of the product mass.
Consequently for a set $\mathcal A$ of pasts of mass at least
$1/2$ there is one such tuple per past working on a common set
of futures of uniformly positive mass. Choose the first qualifying
tuple. Normalize the future marginal restricted to that set and
project to its point law $\lambda_\omega$. For fixed constants
$C',c>0$, on $\mathcal A$ this gives simultaneously
\[
       \lambda_\omega\le C'\mu,\qquad
       \mu_\omega\ge c(f_{u_i})_*\lambda_\omega
                                      \quad\text{for every }i.
\]
Indeed for each $i$ the conditional sublaw of the tail after
the specified word has density $h_{u_i}(\omega,\cdot)$ relative
to $p^+$. This is where common reference points for all the
directions are obtained. Choosing different tail laws for
the different projections would not give the preceding sum.

Moving the finitely many similarities past the projections costs
bounded grid entropy. Thus for each line $J$ one of the displayed
components has ambient entropy $Dt+o(t)$ and projected entropy
at least $(D-1+2\delta)t$ for a fixed small $\delta>0$.
Its conditional ambient cell entropy given the projected cell
is at most $(1-\delta)t$ for large $t$. For any probability in
the ball this entropy is at most $t+O(1)$ by counting cells
along a line. Splitting off that component with weight $c$
and paying for the mixture bit gives, simultaneously for all
lines,
\[
 H_t(\pi_J\mu_\omega)\ge
 H_t(\mu_\omega)-t+c\delta t\,\1_{\mathcal A}(\omega)-O(1).
\]
At $t=m\chi$ replacing the projected reading by $M_m(J)$
on the left costs at most
$O(1)+d\,\E_\omega|\ell_{W_m}-m\chi|$ in this direction
of the inequality, of mean $o(m)$. We now have
\eqref{sim:eq:mean} with some $\xi>D-1$ independently of the
kernel. Apply the criterion with a smaller $\rho>0$.
If $D<1$ one may also take $\rho<1-D$ and use the
trivial bound. This proves Lemma~\ref{sim:lem:delete}.\hfill$\square$

\section{Exchanges from a stationary endpoint}\label{sim:sec:backward}

We give the countable-alphabet version of the covering argument
of \cite[Section~15]{DR}. Only the absolute continuity of the
joint law with respect to the product is used here. We shall
compare words of the same color, where the number of colors is
bounded independently of the word length.

Let $p$ be a stationary ergodic law on a countable alphabet of
nonempty strings over a fixed finite alphabet. Write $|v|$ for
the number of letters in the new alphabet and $|v|_0$ for the
total length before grouping. We assume
\[
 p\ll q=p^-\otimes p^+,\qquad
 \E|A_0|_0<\infty,\qquad
 \ell_a=-\log r_a\ge\ell_*>0,\qquad \E\ell_{A_0}<\infty .
\]
Forbidden words are allowed. Use $f_v(y)=b_v+r_vU_v y$,
$\ell_v=-\log r_v$, $P_v=b_v/r_v$ and $F_v(y)=P_v+U_v y$.
Use the maximum of the translation and operator norms for
affine maps. Work in positive dimension. Take $R\ge1$ such
that the closed ball of radius
$R$ about zero is preserved by all the maps. Write $Y$ for
the coded point, $\mu$ for its law and $\mu_\omega$ for its
law given the past $\omega$. Assume that $\mu_\omega$ has
full affine span almost surely.

Here are the entropy inputs. The measure $\mu$ is exact
dimensional of dimension $D$, and for $[y]_t=\lfloor e^t y\rfloor$
in orthonormal coordinates and $H_t(Y)=\HH([Y]_t)$ we have
\begin{equation}\label{sim:back-interval}
       H_{u+b}(Y)-H_u(Y)\le Db+o(b)
                              \qquad(u\ge0)
\end{equation}
uniformly as $b\to\infty$. For some $\kappa>D-1$ there are
uniformly bounded nonnegative functions $d_b$ of the past,
with $\E d_b\to0$, such that almost surely, for every line $J$,
\begin{equation}\label{sim:back-proj}
       H_b(\pi_J\mu_\omega)\ge \kappa b-bd_b(\omega)-O(1).
\end{equation}
Here $\pi_J$ projects off $J$. For $D<1$ use $\kappa=0$.
In the other cases the common deletion estimate gives
\eqref{sim:back-proj} directly. A retained subprobability of mass
$u$ with cell masses at most $C e^{-\kappa b}$ gives the
lower bound $u\kappa b-O(1)$ by entropy concavity. The conditional
probability of the common deletion and the uniform bound on
the additional direction-dependent probability suffice for
$d_b$. No union over directions is taken.

\begin{prop}\label{sim:prop:backward}
Fix $0<c_1<C_1$ and $0<\zeta<1/2$. For each $n$ there is a
finite set $\mathcal A_n$ of $n$-words of $p_n$-mass at least
$1-\zeta$, colored with a bounded number of colors, such that
\[
       |v|_0+\ell_v\le C_\zeta n,\qquad
       p_n(v)\ge e^{-C_\zeta n}\qquad(v\in\mathcal A_n).
\]
At each integer $j\ge0$ join two words $v,v'$ of $\mathcal A_n$
of the same color if their ratios $r_v,r_{v'}$ are equal,
$\lfloor-\log p_n(v)\rfloor=\lfloor-\log p_n(v')\rfloor$ and
\[
          c_1 4^{-j}\le\|F_v-F_{v'}\|\le C_1 4^{-j}.
\]
There are vertex covers $B_j$ of these graphs such that
$\sum_j p_n(B_j)=o_\zeta(n)$, where the ratio to $n$ tends
to zero for each fixed $\zeta$.
\end{prop}

The color can be supplied once in the initial record, at cost
$O_\zeta(1)$. The cover is then available for all pairs sampled
in one node of the refinement tree.

\subsection*{Crossings with integrable loss}

For the forward first crossing of a fixed positive loss $u$,
the two-sided path recentered at the end has density at most
\[
                         W=1+\ell_{A_{-1}}/\ell_*
\]
against $p$. Indeed recenter each possible end by stationarity.
For any path the possible starting positions give total losses
in $[u,u+\ell_{A_{-1}}]$, separated by at least $\ell_*$.
This argument also works for an independent random threshold.
At a forward crossing, given the recentered past and the
length read, the future has the usual conditional law,
since the selection uses only the past at the end and the
independent threshold. Use the empty word for a zero threshold.
The overshoot $D_u$ is at most the last loss. In particular
\begin{equation}\label{sim:back-overshoot}
 \sup_u\pr\{D_u>B\}\longrightarrow0,\qquad
                   \sup_u\E\min(b,D_u)=o(b).
\end{equation}
The first bound follows by integrating $W$ on
$\{\ell_{A_{-1}}>B\}$, and the second by truncation.
The same bounds hold reading backwards from a stationary
endpoint by time reversal. We do not assume integrability
of the overshoot.

\subsection*{A displacement test for typical pasts}

Fix an annulus $0<c_2\le |z|\le C_2$. Given $\epsilon>0$
there is $\delta>0$ such that at every sufficiently large
deterministic $t$, except on a set of pasts of probability at
most $\epsilon$, no self-coupling $X_0,X_1$ of the law of
$e^tY$ given $\omega$ satisfies
\begin{equation}\label{sim:back-move}
                  \pr\{|X_1-X_0-z|\le\delta\}\ge1-\delta
\end{equation}
for any $z$ in this annulus. The exceptional set may depend
on $t$.

To prove this, put $b=\log M$ for a large integer $M$.
Uniformly for $t\ge b$ we have
\[
 X_\omega=\HH_{\mu_\omega}([Y]_t\mid [Y]_{t-b}),\qquad
                       \E|X_\omega-Db|=o(b).
\]
Indeed $\E X_\omega\le Db+o(b)$ by nesting, concavity and
\eqref{sim:back-interval}. For the negative part, additionally
give the first prefix $V$ crossing $u=t-b$. The coarse cell
then has bounded ambiguity. Write $\omega_V$ for the new past.
Undoing the similarity in the fine grid gives
\[
 X_\omega\ge
   \E_\omega\big[H_b(\mu_{\omega_V})-d\min(b,D_u)\big]-O(1),
\]
where $d$ is the ambient dimension. The fine depth after
inversion is $b-D_u$. For a negative depth simply use the
bounded support and $H_b\le db+O(1)$. Since $\mu_\omega\ll\mu$
almost surely, differentiation and exact dimensionality give
$H_b(\mu_\omega)/b\to D$ almost surely. The normalized entropies
are bounded, so this convergence holds in mean even with
weight $W$. The crossing bound and \eqref{sim:back-overshoot}
control the negative part, proving the claim.

Likewise, given $V$ use \eqref{sim:back-proj} on the pulled
back line. Thus
\[
 \HH_{\mu_\omega}([\pi_J Y]_t\mid[Y]_{t-b})
    \ge \kappa b-\E_\omega\big[b d_b(\omega_V)
                                +d\min(b,D_u)\big]-O(1).
\]
The error has mean $o(b)$ uniformly in $t$, since
$\E(Wd_b)\to0$ by truncating $W$. It is the same bound for
all $J$. An ambient cell meets boundedly many projected
cells. Hence for some fixed $\rho>0$, off a set of pasts
of probability at most $\epsilon$ for large $M$,
\[
 \HH_{\mu_\omega}([Y]_t\mid[Y]_{t-b},[\pi_JY]_t)
                                  \le (1-\rho)b
                                \qquad\text{for all }J .
\]
Set $\delta=M^{-2}$. A coupling as in \eqref{sim:back-move}
can be iterated as a stationary Markov chain for $M$ steps.
Except on probability at most $1/M$ the path stays within
distance one of $X_0+i z$ at each step $i$. For an independent uniform index
$i\in\{0,\ldots,M-1\}$, given the path on this event the
unit cell of $X_i$ determines $i$ up to bounded ambiguity,
whereas those of $X_i/M$ and $\pi_{\R z}X_i$ together
take boundedly many values. This gives a conditional entropy
lower bound $(1-1/M)(\log M-O(1))$ even after removing the
path from the conditioning, a contradiction.

\subsection*{One depth for all couplings}

From a stationary endpoint at zero read backwards to the
first crossing of $K>0$. Let $N$ be the number of letters
read and use the word $V=A_{-N:0}$ in forward order.
The whole past $\omega$ determines $V$. Take the actual
future point $Y$ and an independent uniform shift $S$
in $[0,1)^d$. For nonnegative multiples $t$ of $\log2$ set
\[
     O_t=[e^K f_V(Y)+S]_t,\qquad
     I_t=\MI((\omega,N);O_t\mid S).
\]
We claim that for $T\to\infty$ through such multiples,
\begin{equation}\label{sim:back-budget}
                 I_{3T}-I_T=o(T)\qquad(K\ge T)
\end{equation}
uniformly. The possibly very large entropy of the prefix
will not enter the estimate.

Fix $B\ge\ell_*$ and first use a forward crossing at an
independent uniform threshold in $[K-2B,K+2B]$, with
$T>2B$. Recenter at its end, keeping the length $N$
as well as the whole new past $\omega$. For this experiment
\[
     I^{\rm f}_t=H_{K+t}(\mu)-Dt+o_B(t)
\]
uniformly in $K$. In fact the unscaled point at the initial
position has law $\mu$. Given $\omega,N$ the continuation
has law $\mu_\omega$. Its grid depth differs from $t$ by at
most $2B$ plus the overshoot. The conditional entropy differs
from $H_t(\mu_\omega)$ by at most
$O(1+B)+d\min(t,D_u)$, with $u$ the forward threshold.
For a random threshold one may average this bound over
the threshold given $\omega,N$. The crossing and weighted
entropy bounds above give the formula. By \eqref{sim:back-interval}
the forward increment is $o_B(T)$.

On the event $\ell_V-K\le B$ the unnormalized backward
law of $(\omega,N,Y,S)$ is bounded by $4B/\ell_*$
times the forward law. Indeed for each backward choice
$N$ the forward threshold interval for the last letter
ends at $\ell_V\in[K,K+B]$ and has length at least
$\ell_*$. Its intersection with $[K-2B,K+2B]$ has
length at least $\ell_*$. Recenter and sum over $N$.
This comparison applies also if the last letter itself
has arbitrarily large loss.

The information increment is conditional mutual information
given $S,O_T$. For a law containing a component of mass $a$,
the increment is at least $a$ times the component increment
minus $\log 2$, by adjoining the component bit. Conversely
it is at most the weighted sum of the two increments plus
$\log 2$. Apply the lower estimate to the forward experiment
and the upper estimate to the backward one. On the omitted
backward event the increment is at most $2dT$ by the
number of fine cells per coarse cell. Thus
\[
 I_{3T}-I_T
   \le \log2+\frac{4B}{\ell_*}
         (I^{\rm f}_{3T}-I^{\rm f}_T+\log2)
           +2dT\pr\{\ell_V-K>B\}.
\]
First send $T$ and then $B$ to infinity, using
\eqref{sim:back-overshoot}. This proves \eqref{sim:back-budget}.

We give a precise form of the jump estimate. For the fixed
annulus and each $\epsilon>0$, take $\delta$ from the
displacement test. There is a fixed integer $L$ such that
for every sufficiently large $T$ and $K\ge T$ one can
choose a single $t\in[T,3T]$ for which every self-coupling
of the stationary past satisfies
\begin{equation}\label{sim:back-jump}
 \pr\left\{
 \begin{array}{c}
  \text{same last } L \text{ letters},\quad r_V=r_{V'},\\
  c_2\le e^t|P_V-P_{V'}|\le C_2,\qquad
  e^t R\|U_V-U_{V'}\|\le\delta/2
 \end{array}\right\}\le 5\epsilon .
\end{equation}
Here $V,V'$ are obtained separately from the two pasts.

Indeed, put $h=dp/dq$. Conditioning $h$ under $q$ on the
last $L$ letters of the past and the whole future gives
$L^1$ convergence to $h$. Projecting to the point, we get
\[
   \E\|\mu_\omega-\Law(Y\mid A_{-L:0})\|_{\tv}=o_L(1).
\]
In any coupling the expectation of
$\|\mu_\omega-\mu_{\omega'}\|_{\tv}$ on the event of equal
last $L$ letters is at most twice this quantity. Fix a small
$\alpha>0$ in terms of $\delta$ and choose $L$ so that
on this event a distance greater than $\alpha$ costs at
most $\epsilon$. Independently choose a fixed $B_1$ so
that backward overshoot greater than $B_1$ costs at most
$\epsilon$ at either endpoint, uniformly in $K$.

Select a past from the pair by a fair bit, then use its
true conditional point law. Consider a pair in
\eqref{sim:back-jump} with the first past good for the
displacement test at $t$, the two point laws within
$\alpha$ and both overshoots at most $B_1$. For a large
fixed multiple $b'$ of $\log2$ the two conditional laws
of $O_{t+b'}$ at each shift have TV distance at least
$\delta-\alpha$. To see this, first use the first point
law at both ends. A common fine cell would give a
displacement within $\delta/2+O(e^{B_1-b'})$ of
$z=e^t U_{V'}^{-1}(P_V-P_{V'})$ after undoing the common
scalar and one rotation. Maximal coupling of the cells
and lifting to the two point samples therefore give a TV
lower bound $\delta$ by \eqref{sim:back-move}. Restore the
second point law at cost at most $\alpha$.

For the coarse cells $O_{t-b'}$, couple the points to agree
except with probability at most $\alpha$. On agreement
the shifted cells disagree with probability $O(e^{-b'})$
averaged over $S$, since $e^K r_V\le1$. Giving this pair
of points, independent of the fair bit, bounds coarse bit
information by $(\alpha+O(e^{-b'}))\log2$. Fine information
is at least a constant times $(\delta-\alpha)^2$ by
Pinsker's inequality. Taking $\alpha$ small and $b'$ large
gives a strictly positive difference. Other pairs contribute
nonnegative differences by nesting.

Given the selected past, the observation is conditionally
independent of the pair and bit at fixed shift. Hence by
the chain rule the increment $I_{t+b'}-I_{t-b'}$ bounds
the mean bit increment given the pair from above.
By \eqref{sim:back-budget}, averaging over disjoint windows
in $[T,3T]$ gives a single $t$ with increment $o_T(1)$,
before choosing any coupling. At this $t$ the excluded
pairs above cost at most $4\epsilon$ in all. This proves
\eqref{sim:back-jump}, without a union of exceptional sets
over depths.

\subsection*{Common exterior mass}

\begin{proof}[Proof of Proposition~\ref{sim:prop:backward}]
For each positive-probability $n$-word $v$, let $R_v$
be its conditional law of the whole exterior $(x,y)$,
where $x$ and $y$ are the infinite past and future at
its two boundaries. Write $Y(y)$ for the point coded
by the right half. There are constants $c,a>0$ such
that except for $p_n$-mass at most $\zeta/4$,
\begin{equation}\label{sim:back-probe}
        R_v\{|A(Y(y))|\ge 2c\|A\|\}\ge a
                                 \qquad(A\ne0\text{ affine}).
\end{equation}
Indeed the minimum of $\int|A|\dd\mu_\omega$ over the
unit sphere of affine maps is positive almost surely by
compactness and full conditional affine span. Fix a
positive lower bound outside a set of pasts of mass
at most $\zeta/8$. Except for the stated mass of words,
given the last $n$ letters of the past equal to $v$,
at least half the pasts satisfy this bound. Average and
use boundedness on the support.

Fix $\tau>0$ with $5\tau<a/4$. There is a coloring by
a bounded number of colors and a constant $C$ such that
apart from mass at most $\zeta/4$, each $R_v$ is within
$\tau$ in TV of a probability depending only on the color
and bounded by $Cq$ on the exterior coordinates. To prove
this let $h_r$ be the conditional expectation of $h$
under $q$ on the closest $r$ letters on either side
of the cut. With $v_-,v_+$ the initial and terminal
$r$ letters of $v$, for $n\ge r$ we have
\begin{equation}\label{sim:back-color}
 \sum_v p_n(v)
 \left\|\frac{dR_v}{dq}
     -h_r(x;v_-)h_r(v_+;y)\right\|_{L^1(q)}
                              \le2\|h-h_r\|_{L^1(q)} .
\end{equation}
Indeed take density relative to $p^-\otimes p_n\otimes p^+$.
Its first factor is $h(x;vy)$ and the second is the
density of the joint law of $(v,y)$ against $p_n\otimes p^+$.
Replace the first factor by $h_r$ at the first cut.
The second factor restores the true marginal of $vy$.
Now replace the second factor by $h_r$ at the second cut.
The first replacement integrates to one in $x$, and
the second original factor is the projection of the
single-cut density to the last $n$ letters of the past
and the whole future. This gives the two errors in
\eqref{sim:back-color}. The product of the replacements
has integral one in the exterior variables. Choose
$r$ large, discard words with TV error above $\tau$
and restrict $v_-,v_+$ to a fixed finite list of
positive-mass $r$-words using stationarity. The product
is bounded by $1/(p_r(v_-)p_r(v_+))$ since the two
marginals of the single-cut law are unchanged. This
proves the assertion with color $(v_-,v_+)$ also for
the countable alphabet.

By integrability we can retain $|v|_0+\ell_v\le C_\zeta n$
at cost at most $\zeta/4$. There are only exponentially
many such words, counting the underlying symbols and
the cuts between them. Enlarging $C_\zeta$ in the
probability cutoff if needed gives the remaining
requirements on $\mathcal A_n$ at cost at most $\zeta/4$.
For $n<r$ use individual colors on the retained finite
sets. In particular for retained words of the same color
\[
 \|R_v-R_{v'}\|_{\tv}\le2\tau,\qquad
                       R_v(F)\le Cq(F)+\tau .
\]

Choose a fixed $B_2$ large enough that for every $u>0$
\begin{equation}\label{sim:back-window}
     C p^+\{y:\text{no prefix of }y\text{ has loss in }
                                  [u,u+B_2]\}\le\tau
\end{equation}
by \eqref{sim:back-overshoot}. Put
$M=2+\lceil B_2/\ell_*\rceil$. Each such window
contains the losses of at most $M$ prefixes, and the
same is true of suffixes at a fixed endpoint. We have
already chosen $\tau$ before $M$.

\paragraph{The trials.}
Take a maximal matching in each graph and let $v_j$
be its total endpoint mass. There are only finitely
many nonempty graphs at fixed $n$. Use \eqref{sim:back-jump}
with
\[
                  c_2=cc_1,\qquad C_2=(1+R)C_1 e^{B_2}.
\]
All constants so far are independent of the tolerance
$\epsilon$ in that estimate. Take $\epsilon$ sufficiently
small, then fix $\delta,L$ there. Choose $C_5$ large
enough that
\[
  Re^{-C_5}\le c,\qquad RC_1 e^{-C_5}\le\delta/2,\qquad
                 \pr\{\ell_{A_{-L:0}}\ge C_5\}\le\epsilon .
\]
Fix $T$ sufficiently large for \eqref{sim:back-jump}.
Omit indices $j\log4\le3T+C_5$. Distribute the others
into $O_\zeta(n+1)$ classes so that successive values
of $j\log4$ in a class are spaced by more than
$C_\zeta n+B_2$. Take $K\ge T$ larger than the largest
$j\log4$ plus $C_\zeta n+B_2$, then choose $t$ by
\eqref{sim:back-jump} for all classes at once.

In a class try indices in increasing order. At $j$
consider all suffixes $w=A_{-k:0}$ with
\begin{equation}\label{sim:back-eligible}
            j\log4-t\le\ell_w\le j\log4-t+B_2 .
\end{equation}
There is a success at $k$ if the $n$ letters $v$
immediately preceding $w$ have a partner $v'$ and
\begin{equation}\label{sim:back-hit}
             |(F_v-F_{v'})(b_w)|\ge c\|F_v-F_{v'}\| .
\end{equation}
For every eligible $w$, all earlier successes in this
class are decided by $w$ alone. Indeed each earlier
candidate suffix is contained in $w$, with more than
$C_\zeta n$ loss left before it inside $w$. If its
preceding $n$ letters extend past the beginning of $w$,
their loss already exceeds the cutoff and they cannot
be matched. This also rules out such a success after
any change to the earlier letters.

At a success exchange $v$ and $v'$, fixing the rest of
the past. Both backward crossings of $K$ occur strictly
to the left of the target and at the same length $N$.
The common outer prefix only rotates the difference
of normalized translations. Its norm in the whole
word is $|(F_v-F_{v'})(b_w)|/r_w$, and the rotation
difference is at most $C_1 4^{-j}$. Hence the two
numerical jump bounds hold. If $|w|<L$ then
$\ell_{A_{-L:0}}\ge C_5$. This last exception will
be paid only after forming a coupling.

\paragraph{Paying once for the first success.}
For a fixed matched pair at $j$, recenter about its
target and use the common exterior coordinates $(x,y)$.
Let $D_k$ require the first $k$ letters $w$ of $y$ to
satisfy \eqref{sim:back-eligible} and \eqref{sim:back-hit}.
Let $E_k$ require \eqref{sim:back-eligible} and some earlier
success when viewed at this endpoint. The latter is
determined by $w$ as just proved. Put
$R_\wedge=R_v\wedge R_{v'}$, taking the minimum of
the two densities. Then
\[
               R_\wedge\Big(\bigcup_k D_k\Big)\ge a-4\tau .
\]
In fact \eqref{sim:back-probe} with $A=F_v-F_{v'}$
has probability at least $a$ under $R_v$. The chance
of no eligible prefix there is at most $2\tau$ by
\eqref{sim:back-window}. For any such prefix
$|Y(y)-b_w|\le Rr_w\le c$, so the probe implies
\eqref{sim:back-hit}. Passing to the common part costs
at most another $2\tau$.

At any index $i$ the stationary chance of a success
is at most $M v_i$. To check this, sum over $k$ and
recenter the target separately for each $k$. Given
the matched word there are at most $M$ eligible
lengths on a fixed right half. Conversely under $q$
the right half has its stationary marginal, so by
moving the ends of the $k$-letter strings to one fixed
endpoint,
\[
      q\Big(\bigcup_k E_k\Big)
        \le\sum_k q(E_k)\le M\pr_p\{\text{earlier success}\}
                           \le M^2\sum_{i<j}v_i ,
\]
where sums over earlier indices are in the class.
Use the exterior comparison on the union just once.
Consequently
\begin{equation}\label{sim:back-reserve}
 \sum_k R_\wedge(D_k\setminus E_k)
          \ge a-5\tau-C M^2\sum_{i<j}v_i .
\end{equation}
In particular the additive TV errors are independent
of the multiplicity $M$.

For each unordered pair and $k$ use the same exterior
and put in each direction the mass
\[
      M^{-1}\min(p_n(v),p_n(v'))\,
                       \1_{D_k\setminus E_k}\dd R_\wedge .
\]
Insert the two words between $x$ and $y$, recenter
at the end of $w$ and project to the two pasts.
Before dividing by $M$, for a fixed $j,k$ the outgoing
mass is dominated by the true past restricted to a
first successful index $j$ and success there at $k$.
Indeed before recentering the mass on the $v$ side
is dominated by $p_n(v)R_v$, and the test is symmetric.
Each past has at most one first successful index,
at most $M$ qualifying lengths at that index, and at
most one partner for each length. Thus the sum has
outgoing marginal at most $p^-$, and the same incoming
marginal by symmetry. Complete this to a self-coupling
by leaving unused mass fixed. No unique choice among
overlapping suffix windows is needed.

Keep the class through the first index at which the
cumulative endpoint mass reaches $a/(8CM^2)$, or keep
the entire class if this never happens. On these trials
\eqref{sim:back-reserve} is at least $a/2$. The words in a
matched pair have probabilities within a factor $e$.
Hence the mass exchanged by this coupling is at least
\[
                 \frac{a}{M(1+e)}\sum_{\rm kept}v_j .
\]
Except on past mass at most $\epsilon$ for the last
$L$ letters all these exchanges are jumps in
\eqref{sim:back-jump}. Thus the displayed quantity is
at most $6\epsilon$. Choosing $\epsilon$ sufficiently
small precludes reaching the cutoff, so the bound
holds on the entire class. The endpoints of a maximal
matching form a vertex cover. Summing over classes
and restoring the omitted indices gives
\[
       \sum_j p_n(B_j)
          \le O_\zeta(\epsilon)(n+1)+O_{\epsilon,\zeta,T}(1).
\]
First let $n$ tend to infinity and then let $\epsilon$
decrease to zero. This proves the proposition.
\end{proof}

\section{One observation with actual connections}\label{sim:sec:tests}

We prove the two inputs for the entropy argument of
\cite[Sections~7--9]{DR}. The observation is common to all
scales. Its law, conditional on each retained target word,
will be controlled by a fixed finite sum of independent
experiments. All choices of connecting lengths and finite
lists below precede the choice of a testing scale.

\subsection*{Construction and cost}

Fix $0<\zeta<1/2$ and let $g=\lceil\sqrt n\rceil$.
Use a target $W$ of $n$ letters, two words $w,r$ of $g$
letters and a full future sequence. Use that sequence in the
comparison and in the posterior for the bridges. Denote its coded
point by $Y'$. Write $Q$ for the independent
law on these four pieces with marginals $p_n,p_g,\nu_g,p^+$,
using Theorem~\ref{sim:thm:rotate} on the third piece.
At three intervening positions insert bridges $u,v,z$ of one
fixed length $b$. For the unmodified process $p$ the entire
sequence then reads
\[
                    W\,u\,w\,v\,r\,z\,(\text{future}).
\]
Restrict each bridge to a fixed finite set of words and forget
the three bridges, calling the resulting sublaw on the four
pieces $P'$. We can ensure
$\sup_A |P'(A)-Q(A)|<\zeta/100$ for all large $n$. First choose
$b$ by Corollary~\ref{sim:cor:bridge-gaps} with no rotation test,
then truncate each bridge using its true marginal. Finally
$\|\nu_g-p_g\|_{\tv}\to0$.

Take the set where the density of the absolutely continuous
part of $P'$ relative to $Q$ is at least $1/2$, omitting a
support of the singular part of $P'$. This costs at most
$\zeta/50$ in $Q$-mass. Require also
$\ell_w+\ell_r\le C_*g$ for a sufficiently large fixed $C_*$,
losing $o(1)$ by the ergodic theorem and the variation bound.
Call the resulting set $\mathcal B$. Keep the targets of
Proposition~\ref{sim:prop:backward}, used with tolerance $\zeta/2$,
for which $Q(\mathcal B\mid W)\ge1/2$. This leaves a set
$\mathcal A_n$ of original probability $P_n\ge1-\zeta$.
The previous covers on the remaining vertices are still valid.

Give $W$ its original law restricted to $\mathcal A_n$ and
normalized. Given $W$, use the conditional law of the remaining
three pieces under $Q$ restricted to $\mathcal B$, and insert
the bridges by the actual posterior in the truncated experiment
defining $P'$. This law on all seven pieces is dominated by
$4p/P_n$. On the other hand, for each fixed retained $W$, the
probability of any event is at most twice the sum over the fixed
finite list of bridge triples of its probabilities with those
bridges fixed and $w,r,Y'$ independent as in $Q$. Indeed the
conditional bridge probabilities are at most one. This latter
estimate is used only for tests. It requires no lower bound
on the probability of any prescribed connection.

Set $G=uwvrz$, choose $C_2$ with $\ell_G\le C_2 g$ on this
experiment, and set $j_0=\lceil C_2g/\log4\rceil$.
Observe
\[
                         O=(G,f_W f_G(Y')).
\]
For every initial record $Q_0$ of $W$ specifying $r_W$ and
$[P_W]_0$ up to bounded ambiguity we have
\begin{equation}\label{sim:eq:budget}
                         \MI(W;O\mid Q_0)=o_\zeta(n).
\end{equation}
Extend the record outside the retained words by giving the
full word and a flag. Under $p$, $O=(G,Y)$, with
$\HH(G)\le(2g+3b)\HH(A_0)=o(n)$.
Equation~\eqref{sim:eq:natural} bounds $\MI(W;O)$ above by
$ns+o(n)$ and $\MI(Q_0;O)$ below by $ns-o(n)$, since giving
the scalar costs $O(\log(n+1))$ and the point and scalar give
the natural label up to bounded ambiguity. Now use the
domination by $4p/P_n$ once, for this entire observation.
Giving a binary mixture indicator changes conditional mutual
information by at most $\log 2$, and the contribution of
the other part is nonnegative. This proves \eqref{sim:eq:budget}.

\subsection*{The packet test}

Write $E_0$ for the space fixed pointwise by $H=[K^\circ,K^\circ]$
and $E_1=E_0^\perp$, with $K$ the closed rotation group
in the current space. Both are invariant. Use superscripts
$0,1$ for the corresponding output components. As in
Section~\ref{sim:sec:backward}, $F_x(y)=P_x+U_x y$.
Call words close at $j$ when their ratios agree and
$4^j\|F_x-F_y\|\le(d+1)^2$. The packet of a word is its
set of close neighbors at $j+L/2$, including itself.
Call two packets apart if some two of their members $x',y'$
satisfy
\[
               4^j|F_{x'}^1-F_{y'}^1|_\infty>e^{-128\tau L},
\]
using the maximum coordinate norm of the coefficients.

\begin{prop}\label{sim:prop:packet}
For some $\tau>0$ the following holds for every fixed $A>0$,
all sufficiently large $n$, $j\ge j_0$ and even $L$ in
$[L_0(A),A(1+\log(n+3))]$. Given a center $x$ and at most
$e^{16\tau L}$ centers close to it at $j$, there is an event
of $O$ of conditional probability at least $1/2$ under every
retained word in the packet of $x$, and at most $e^{-32\tau L}$
under every retained word in a listed packet apart from it.
\end{prop}

\begin{proof}
It suffices to consider $E_1\ne0$. We spell out the effects
of the bridges and the unbounded loss. Put
\[
 h=L(\log4)/4,\quad s_1=e^{-h},\quad
 a=j\log4-\ell_G,\quad X'=e^aY'.
\]
In each independent experiment restrict the estimate of failures
or false positives to $\ell_G\le C_2g$, which is automatic
under the actual observation. For a given $a\ge0$, in each
unit cell of $X'$ use the true point marginal to list the
intersections with mesh-$s_1^2$ cells having conditional probability
at least $e^{-B}$, omitting null unit cells. Use thresholds
\[
                       A_h=(2D+\delta)h,\qquad
                       B_h=(2D+2\delta)h
\]
with $0<\delta<\rho/12$ from Lemma~\ref{sim:lem:delete}.
Say a point is heavy at a threshold if it belongs to the
list, and hits the list if it lies within $C_3s_1^2$ of it,
for any sufficiently large fixed $C_3$.

Uniformly in $a$ the true point is $A_h$-heavy with probability
$1-o(1)$. In fact the conditional surprise has mean at most
$2Dh+o(h)$ by \eqref{sim:eq:window}. For every $\epsilon>0$
the probability of surprise below $(2D-\epsilon)h$ tends to zero.
Stop the future first at loss $a$ (use the empty prefix at zero).
The overshoot is at most $\eta h$ outside an event of probability
$o(1)$ for every fixed $\eta>0$, by the integrable recentering
bound in Section~\ref{sim:sec:backward}. Given the past there and
the elapsed length, the possible points occupy boundedly many
unit cells. Apply Lemma~\ref{sim:lem:delete} for the zero kernel
at depth $(2-\eta)h$. The common deletion still costs $o(1)$
after recentering, and the additional deletion costs exponentially
little before summing over cells. Choose the exponent close
enough to $D$ and $\eta$ small so the ball bound beats the
number $O(e^{(2D-\epsilon)h})$ of listed cells whenever this
threshold is positive. The lower tail follows. Since $\epsilon$
can be arbitrarily small, comparison with the mean proves the
claimed $1-o(1)$ probability. Also, for every fixed translation
$v'$,
\begin{equation}\label{sim:eq:off}
 \pr\{X'\text{ is not }B_h\text{-heavy},\
                  X'+v'\text{ hits the }A_h\text{-list}\}
                                  \ll e^{A_h-B_h}.
\end{equation}
Condition on the unit cell. Only boundedly many translated
unit cells are possible, each with at most $e^{A_h}$ listed
cells, and a bounded number of input cells per hit suffices.

We next need, for $|\theta|\le C_4$ and
$|\theta^1|\ge e^{-\delta h}$, a bound after averaging on a
coset. Use a two-sided realization of the future coding $Y'$.
Make the first cut at loss $a$ and the next at further loss
$h$ measured afresh from the first cut. At either cut we retain
the elapsed lengths and the entire past there. The stopping event
is then known and the continuation has its actual conditional law.
There is an event
$\mathcal D(a,h)$ of probability $1-o(1)$, independent of
$\theta$ and the rotation, for which
\begin{equation}\label{sim:eq:arc}
 \int_H\pr\{\mathcal D(a,h),\
             X'+U h'\theta\text{ hits the }B_h\text{-list}\}
                    \,\dd h'\le e^{-c_4 h}
\end{equation}
for every fixed $U\in K$. Require both overshoots at most
$\eta h$ and the common events of Lemma~\ref{sim:lem:delete}
at the first cut with the zero kernel at depth $(1-\eta)h$
and at the second with line kernels at depth $(1-2\eta)h$.
Two recenterings still transfer $o(1)$ errors uniformly.
Indeed a family of maps taking $p$ to laws uniformly absolutely
continuous relative to $p$ has the same property on composition
a fixed number of times, by truncation. Each further threshold
here is deterministic in the recentered coordinates.

For completeness use the arc argument of \cite[Section~8]{DR}.
Some element $T$ of the Lie algebra of $H$ with norm at most
one has $|v'|=|T\theta|\gg e^{-\delta h}$, since $H$ is
connected and the common fixed space is $E_0$. Take
$h_i=\exp(t_iT)$, $0\le t_i\le s_1$, with
$t_i v'$ spaced by a sufficiently large constant times $s_1^2$.
There are at least $e^{(1-2\delta)h}$ choices, with
$h_i\theta=\theta+t_i v'+O(s_1^2)$. Randomize $i$ uniformly.
For fixed $U,\theta$ pay for the two additional direction-dependent
deletions once. At the second cut pull back the line through
$Uv'$. This line is independent of $i$ and of the target cell.
Both costs are exponentially small under the actual point law
since the future conditionals at the cuts are the true ones.
The past at the second cut and the fixed vector $Uv'$ determine
the pulled-back line. We charge the two errors before summing
over target cells. Only the common restriction enters the function
to which we apply the rotation coupling.

Given the first past there are $O(e^{B_h})$ possible target
cells, with the constant allowing the short arc. For each such
cell an eligible second prefix places its whole scene within
$O(e^{-h})$ of that cell translated by $-U\theta$, in $X'$ units.
In first-cut units the radius is at most $O(e^{-(1-\eta)h})$.
The first deletion is decided by the second cut, so the mass
of these prefixes is at most
$O(e^{-(D-\delta)(1-\eta)h})$. Given each such second past,
projection off the indicated line removes the linear term
$t_i Uv'$. In second-cut units the transverse radius is at most
$O(e^{-(1-2\eta)h})$. Its restricted probability is at most
$O(e^{-(D-1+\rho-\delta)(1-2\eta)h})$. We may always use one
in place of a bound exceeding one. At most one arc index works
for a fixed final point and target. The total exponent divided
by $h$ is therefore at most
\[
  2D+2\delta-(D-\delta)(1-\eta)
        -(D-1+\rho-\delta)(1-2\eta)-(1-2\delta).
\]
It is negative for sufficiently small $\eta$, since at zero
it is $6\delta-\rho$. Integrating also over $U$ in an arbitrary
coset and using right invariance proves \eqref{sim:eq:arc}.

For fixed bridges and $w$, the parameter $a$ depends on $r$
only through its ratio, known from the counts. In
\eqref{sim:eq:arc} replace the rotation by $U_z^{-1}U_r^{-1}$
for $r\sim\nu_g$. The bound still holds with a smaller positive
exponent. Indeed replace the hit indicator by a majorant
decreasing linearly over an additional $s_1^2$, retaining
$\1_{\mathcal D(a,h)}$ before integrating over the point.
The resulting function has Lipschitz bound $O(e^{2h})$ in
the rotation. By Theorem~\ref{sim:thm:rotate} the error
$O(\exp(2h-g^\beta))$ is negligible in the required range.
The direction-dependent deletions never occur in this
Lipschitz test.

Finally take an apart listed center $y$ and put
\[
        \theta=U_v^{-1}U_w^{-1}U_u^{-1}U_y^{-1}
                      \big(4^j(F_x-F_y)(b_{uw})\big).
\]
The parameter is bounded. Its moving component is large with
the following uniform exceptions. By conditional full affine
span there are a fixed block length $b_0$, constants $c,c'>0$
and a positive-measure set of pasts where for every affine
map $M$ the probability of a $b_0$-word $a'$ satisfying
\[
            \inf_{|y'|\le R}|M(f_{a'}(y'))|\ge c\|M\|
\]
is at least $c'$. To see this, minimize the conditional mean
of $|M(Y)|$ over the compact unit sphere of affine parameters.
The minimum is positive almost surely. On a set where it is
bounded below use boundedness and take $b_0$ large by uniform
contraction. For a small fixed $c''>0$, among the first
$\lfloor c''h\rfloor$ starts of the $w$ path a positive
proportion have such pasts and the total loss up to these
starts is at most $2\chi c''h$, outside one event of
probability $o(1)$ by ergodicity. These auxiliary pasts are
drawn under a two-sided realization of the independent $w$.
The event is common to all affine maps. Some residue modulo
$b_0$ has at least a fixed multiple of $h$ such starts.
At each use apply the probe to the map composed on the
right by the prefix. Its norm is at least a fixed multiple
of the original norm times the prefix ratio, by bounded
translations and inversion. The probability of missing at
all these starts is exponentially small for each fixed
map: on each residue condition successively at the good
starts, and then sum over residues. Thus for every fixed
$\gamma>0$, after choosing $c''$ small, outside the common
exception and a further exponentially small event,
\[
           |M(b_w)|\ge e^{-\gamma h}\|M\|.
\]
There is room for the full probes since $h=O_A(\log n)$.

Apply this with $M=(F_x^1-F_y^1)\circ f_u$.
The bridges range over a finite list. Apartness implies
$4^j\|F_x^1-F_y^1\|\gg e^{-128\tau L}$ for small $\tau$,
since changing centers within their packets costs $O(s_1^2)$
in scaled units. The rotations preserve the two components.
Taking $\gamma<\delta/2$ and then $\tau$ small yields
$|\theta^1|\ge e^{-\delta h}$. If the same observed point
admits explanations from the $x,y$ packets with final points
$p',q'$ in the support, respectively, then
\[
              e^a q'=e^a p'+U_z^{-1}U_r^{-1}\theta+O(s_1^2).
\]
Indeed scale the equality by $4^j/r_x$, use the packet
bounds, and in the scaled affine difference replace
$f_G(p')$ by $b_{uw}$ at cost $O(r_w)=O(s_1^2)$.
The rotation order follows by undoing $U_y U_G$.

Accept when the $x$ packet has an $A_h$-heavy explanation
and none of the listed apart packets has a $B_h$-heavy one.
The event uses only $O$, since the bridge lengths are fixed
and candidate maps can be inverted. Under a retained true
word in the $x$ packet the common exceptions and the failure
of typical heaviness cost $o(1)$, uniformly in the stated
range as the lower scale grows. The remaining costs are
exponentially small per competitor by \eqref{sim:eq:arc}.
Under a listed apart word use only \eqref{sim:eq:off}, with
the opposite translation. No common exception is needed
for this upper bound. The finite sum over bridges is harmless
since all lengths and bridge lists are already fixed.
Choose $\tau$ sufficiently small compared to the exponential
rates, then $L_0(A)$ sufficiently large. This proves both
bounds.
\end{proof}

\section{The entropy sum for a countable source}\label{sim:sec:finish}

We complete the proof of Theorem~\ref{sim:main}. We give the details
that allow the finite refinement argument of \cite[Section~9]{DR}
to be used here. All word laws at the refinement stage have
finite support, though this support need not have the form
of a full shift on a fixed alphabet.

\subsection*{The initial record}

First,
\begin{equation}\label{sim:eq:countcost}
                 \HH(\xi_{W_a})=o(a).
\end{equation}
Indeed $K/H$ has a normal abelian subgroup $K^\circ/H$
of finite index. Write each letter in the quotient as an
abelian factor times one of finitely many representatives.
In multiplying, a running representative conjugates the
next abelian factor and contributes a correction from a fixed
finite list, then changes to a new representative. For a fixed
finite alphabet subset $S$, record at each position its letter
if outside $S$, or a single blank otherwise. The entropy is at
most $a$ times the entropy of this censored single letter,
which tends to zero per site as $S$ increases. Give also the
running representative at the exceptional sites, at cost at
most $a\,p(A_0\notin S)\log [K:K^\circ]$. The remaining
contributions are determined by their multiplicities in a fixed
finite list, at cost $O_S(\log(a+1))$. Give these, the counts
of the ordinary letters in $S$, and the final representative.
This proves \eqref{sim:eq:countcost}.

Fix $a$ and take $n$ through its multiples. Give the labels of
the successive $a$-blocks, the whole-word probability bin and
color of Proposition~\ref{sim:prop:backward}, and the mesh-$4^{-j_0}$
cells of $F_W^1$ and $P_W^0$. This is $Q_0$ in \eqref{sim:eq:budget}.
All block scalars and all rotations on $E_0$ are known.
The bin has $O_\zeta(n+1)$ values. The extra precision from
the natural translation grid and the cost of specifying the
moving rotation approximately are $O_d(j_0+1)=o(n)$.
Under the restricted target law we have
\begin{equation}\label{sim:eq:q0}
       P_n\HH(Q_0)\le ns+(n/a)\HH(\xi_{W_a})+o_\zeta(n).
\end{equation}
This follows by bounding the weighted conditional entropies
of the natural and block labels by the corresponding unrestricted
entropies, using \eqref{sim:eq:natural} and stationarity.

\subsection*{Refinements and delayed scales}

At each level $j\ge j_0$ refine first $F_W^1$ and then $P_W^0$
to mesh $4^{-(j+1)}$, permitting shifts and retaining all answers.
The arities are bounded independently of $n$. Words in one
parent are close at $j$ and have the same color, ratio and bin.
Because the rotations on $E_0$ have been given, the answers
eventually determine the exact product. Denote the two sums
of conditional entropies by $S_1,S_0$ respectively.

Apply Proposition~\ref{sim:prop:backward} to the annuli
$[(d+1)^2/4,(d+1)^2]4^{-l}$. With the resulting covers $B_l$
use the weights
\[
            w_j=(d+1)\sum_{l\ge j}2^{j-l}\1_{B_l}.
\]
They are bounded, $\sum_j\E w_j=o_\zeta(n)$, and inside
every parent
$\sqrt{4^j\|F_x-F_y\|}\le w_j(x)+w_j(y)$.
At a moving step choose the shift by averaging the charge
$1+u^{-1/2}$ at a threshold which separates two conditionally
independent words in the same parent, for coordinate distance
$u$ in units of $4^{-j}$. The mean separation price is
$O(\sqrt u)$. The resulting total mean charges $R_j$ satisfy
\begin{align}
 \sum_jR_j&=o_\zeta(n),\\
 \pr\{\text{different moving children},\
          4^j|F_W^1-F_{W'}^1|_\infty\le t\}
       &\le\sqrt t\,R_j. \label{sim:eq:charges}
\end{align}

Only polynomially many levels have a moving split. Each
separating pair has sampling weight at least $e^{-O_\zeta(n)}$
by the retained word bound, so at each such level some
coordinate difference has size in
$4^{-j}[e^{-O_\zeta(n)},1]$. All these differences are
polynomials in a fixed finite list of reals with integer
coefficients, degree $O_\zeta(n)$ and coefficient bit lengths
$O_\zeta(n)$. Indeed the raw word length is $O_\zeta(n)$.
Use the original translations, rotations and inverse scalars,
together with the fixed changes of coordinates for restriction
and quotient; every entry is obtained by products of matrices
of bounded size and the final normalization. Choose a maximal
set of levels separated by a sufficiently large multiple of
$n+1$. Their absolute differences decrease by factors at
least four, so all subset sums are distinct. There are at most
exponentially many of the differences by counting pairs of
retained words. The subset sums therefore still have polynomially
many monomials and coefficients with a linear number of bits.
Counting coefficient lists proves the polynomial bound, even
after restoring omitted levels.

\subsection*{The two entropy costs}

The fixed answers can be charged as in \cite[Section~9]{DR}.
Here is the countable-alphabet modification. Given the initial
block labels, color and bin, draw $k$ independent conditional
words and let $\Sigma$ be the sum of their $P^0$ translations.
For a finite list $S$ of $a$-words write $B_S$ for the
$a$-word with every member of $S$ replaced by a common blank.
At each block position give these censored blocks for the $k$
copies and the multiplicities of the members of $S$.
Together with the block labels this determines the sum, since
the preceding rotations on $E_0$ and the following scalars
are common to all copies. Thus, writing $\mathcal L$ for the
initial labels, color and bin, we have
\[
 P_n\HH(\Sigma\mid\mathcal L)
     \le(n/a)\big(k\HH_p(B_S)+|S|\log(k+1)\big).
\]
For the first term use the weighted conditional entropy bound
for each copy and then stationarity of the original law.
The list $S$ is a truncation of whole $a$-words, so no partial
product inside a block needs to be known.

The fixed shifts may be chosen successively with
\[
               k S_0\le \HH(\Sigma\mid\mathcal L)+o_{\zeta,k}(n).
\]
To see this we first recall the one-dimensional inequality.

For independent finitely supported real variables $X,Z$, the
threshold estimate of Kittle and Kogler \cite[Lemma~2.2]{KK},
in the geometric-mean form of \cite[Eq.~(23)]{EO}, gives
\[
 \int_{\R}\HH(\1_{\{X\le b\}}\mid X+Z)\,db
       \ll \sqrt{\E|X-X'|\ \E|Z-Z'|},
\]
where primes denote independent copies. Here is a short proof
of the form we use. For dyadic $r$ let
$A=\{|X-x|\ge r/2\}$ and $B=\{|Z-z|\ge r/2\}$ for fixed
centers $x,z$. Under the conditional law $P$ given the sum,
the binary entropy is $O(\sqrt{P(X\le b)P(X>b)})$.
Split the product according to the distance in $[r,2r)$
between the two conditionally independent draws of $X$.
Both draws belong to $I=\{|X-b|\le2r\}$, one realizes $A$,
and one realizes $B$ since their $Z$-distance is the same.
By subadditivity of the square root the contribution is
\[
 \ll\sqrt{P(I\cap A\cap B)P(I)}
       +\sqrt{P(I\cap A)P(I\cap B)} .
\]
Integrating in the sum and $b$, Cauchy--Schwarz bounds this by
$O(r\sqrt{\pr(A)\pr(B)})$ since $X,Z$ are independent before
conditioning. Sum again by Cauchy--Schwarz, using
$\sum_r r\1_A\le4|X-x|$ and its analogue for $Z$, and average
the centers over independent copies.

Before supplying $\Sigma$, condition on the initial labels
$\mathcal L$ and on all answers so far on the $k$ paths.
The copies are then independent, since the cuts, once fixed,
act on each path separately. For one coordinate take its value
on one path for $X$ and the sum of the others for $Z$.
The geometric mean is bounded by a constant times the sum
of the mean absolute pair distances on the individual paths.
In the scaled units these distances cost $O_k(\E w_j)$ on
averaging over the histories. A grid of mesh $1/4$ multiplies
the integral by four. Sum over the paths and coordinates by
subadditivity and average over shifts at this step before
choosing the next cuts. The joint reduction of the fixed costs
from supplying the sum is bounded by its conditional entropy
by the chain rule. This gives the inequality.

Here the shifts may depend on the number of copies. For fixed
$\zeta,a$ choose the trees by a diagonal argument. For tolerance
$2^{-i}$ first fix a finite $S_i$ and then $k_i$ so that
\[
 \frac{\HH_p(B_{S_i})+|S_i|\log(k_i+1)/k_i}{(1-\zeta)a}
                                                 <2^{-i}.
\]
This is possible since $\HH(W_a)<\infty$. Choose increasing
thresholds $N_i$ to make the remaining fixed-parameter error in
$S_0/n$ at most $2^{-i}$ for $n\ge N_i$. Use those choices for
$N_i\le n<N_{i+1}$. Then $S_0=o_{\zeta,a}(n)$. The bound on
splitting levels, the packet test and the observation budget
are uniform in these choices.

\subsection*{Moving components}

For clarity we verify the entropy estimate used at this step,
including its dependence on the range of tests. Number the
individual steps, two per level. At step $i$ let $p_i$ be
one minus the largest child probability in the current node,
and $J_i$ the negative log probability of the selected child
conditional on that node. By disagreement of two independent
answers and \eqref{sim:eq:charges},
\[
                  \E\sum_i p_i\le S_0+\sum_j R_j=:B_* .
\]
We claim
\begin{equation}\label{sim:rare}
               S_1\ll \MI(W;O\mid Q_0)+B_*+1 .
\end{equation}
For fixed $\zeta$ the constant is independent of $a,k,n$.
After all products are determined extend the refinements by
steps with only one child, so the run lengths below are always
available.

At a moving parent let $v$ be a child of probability $q>0$
and $u=\lceil-\log q\rceil$. The most probable child costs at
most $p_i$. Other children of bounded $u$ cost $O(p_i)$ together.
The polynomial bound on splitting levels and bounded arity
allow us to ignore $u>C_8\log(n+3)$ at total cost $O(1)$
for a sufficiently large fixed $C_8$. Take $0<\kappa<\tau$
and an even integer $M>16/\kappa$. Use $L=Mu$ steps starting
at this step, thus ending at resolution $j+L/2$ in the level
index. The constant $A$ in Proposition~\ref{sim:prop:packet} can now
be fixed at $A=C_8M$ and the bounded range of $u$ enlarged to ensure
$L\ge L_0(A)$.

Write $\nu$ for the conditional parent law and $T$ for the
union of its descendants at the end of the $L$ steps whose
conditional mass under $\nu$ is below $e^{-\kappa L}$. Retain $v$ for testing when
\begin{align}
 \nu(T\mid v)&\le1/8,\label{sim:condtail}\\
 \nu(T)&\le e^{-\eta L},\label{sim:alltail}\\
 (\nu(\cdot\mid v)\otimes\nu)
 \{(x,y): y\notin v,\ 4^j|F_x^1-F_y^1|_\infty
                     \le e^{-128\tau L}\}&\le e^{-2\kappa L},\label{sim:badpairs}
\end{align}
with $\eta>0$ to be chosen. We bound the cost of the rejected
children. By bounded arity
$\E(e^{J_i/2}\mid\text{past answers})\le1+C_9\sqrt{p_i}$.
On any run of at most $L$ steps starting with a given history,
\[
 \pr\left\{\sum J_i\ge\kappa L/2,\ \sum p_i<cL\right\}
                                                    \le e^{-c'L}
\]
for small fixed $c,c'>0$. Divide the exponentials by their
successive conditional means and use
$\sum\sqrt{p_i}\le\sqrt{L\sum p_i}$. By the same moment
bound, with conditional probability $1-O(e^{-L})$ all runs
from that start of lengths $m\ge L-1$ cost at most $C_{10}m$
in surprise, by geometric summation.

If \eqref{sim:condtail} fails, then given $v$ the next $L-1$ steps
have surprise at least $\kappa L-u\ge\kappa L/2$ with probability
greater than $1/8$. Mark the interval of $L$ steps on paths
where the sum of $p_i$ there is at least $cL$ and all runs
from the next step of lengths $m\ge L-1$ have surprise at most
$C_{10}m$. This happens with probability at least $1/16$ given
$v$ for large $u$. Pathwise the union of marked intervals
has length at most $3c^{-1}\sum_i p_i$. Take disjoint intervals
greedily in order of decreasing length and triple them. On
each component of the union use the earliest mark. The first
step costs at most $u$ and the remaining surprise is bounded
by $C_{10}$ times the component length. The sum of the marked
first-step surprises is therefore $O(\sum_i p_i)$.
Taking expectation bounds the discarded entropy by $O(B_*)$.

Choose $\eta<\min(c'/2,1/(2M))$. When \eqref{sim:alltail} fails,
the expected sum of the $p_i$ on the run, given its parent,
is at least $(c/2)Le^{-\eta L}$ by the moment bound.
The cost $qu\le ue^{1-u}$ is at most $O(e^{-u/2})$ times this
quantity. At fixed $u$ each position belongs to at most $L$
runs on a path, up to the arity factor. Sum over $u$.
When \eqref{sim:badpairs} fails, sum after weighting by the child
and parent probabilities at fixed $j,u$. By \eqref{sim:eq:charges}
the cost is at most $u e^{(2\kappa-64\tau)L}R_j$,
also summable. This proves the rejected-cost bound.

For a retained child take one center in each descendant outside
$T$. There are at most $e^{\kappa L}$ centers. Apartness
is tested on the whole packets of these centers. Since
the representatives are in one parent, all are close at $j$.
Each descendant is contained in its center's packet at
$j+L/2$ by the two successive mesh cuts per level. For each such
descendant inside $v$ use Proposition~\ref{sim:prop:packet} against the
others and take the union of the events. Given $v$ the union
has probability at least $1/3$. Under the parent its probability
is at most
\[
          q+e^{-\eta L}+e^{-\kappa L}+e^{-(32\tau-\kappa)L}.
\]
Indeed the first two terms pay for $v$ and $T$. Apart packet
pairs give the last term. For each tested descendant inside
$v$ its conditional mass given $v$ is at least $e^{-\kappa L}$.
Thus the total outside mass paired with any such descendant
in packets which are not apart is bounded by $e^{\kappa L}$
times the probability in \eqref{sim:badpairs}, since every word
of a descendant belongs to the packet of its center. Binary
data processing now gives relative entropy at least a fixed
positive multiple of $u$ for the observation law given $v$
against its law at the parent. Sum with the child probabilities
and apply the chain rule for this same observation throughout
the tree. The events used for testing are never included in
the history of answers. This proves \eqref{sim:rare}.

The copies in \eqref{sim:eq:charges} are draws from
the parent law. Testing uses only the conditional distribution
of $O$ given one target, and does not supply extra historical
answers. Thus the sum of the resulting information charges is
indeed bounded by \eqref{sim:eq:budget}. We get $S_1=o_{\zeta,a}(n)$.

Finally use \eqref{sim:eq:q0} and $\HH(f_W)\le\HH(Q_0)+S_0+S_1$
on the retained target law. Outside it use \eqref{sim:eq:discard};
after division by $n$ this costs at most $O(\zeta)+o(1)$,
since $\len{W_n}/n$ tends in $L^1$ to its mean. The restriction
flag costs at most $\log2$. Let $n\to\infty$ through multiples
of $a$, then $a\to\infty$ using \eqref{sim:eq:countcost}, and
finally $\zeta\downarrow0$. We obtain $R_0\le D\chi$. The
opposite inequality follows from \eqref{sim:eq:upper}. The
reductions in Sections~\ref{sim:sec:data} and~\ref{sim:sec:states}
now prove Theorem~\ref{sim:main}.\hfill$\square$

\section{Full support and the cost of a common state}\label{sim:sec:cost}

Return to the notation of Section~\ref{sim:sec:main} under
\eqref{cut:reverse}. Let $K$ be the
closed subgroup generated by the $U_a$. We will use the following
observations.

\begin{lem}\label{sim:lem:orbit}
For a full-support source with finitely many common states,
$L_s=E$ for every $s$. For each compatible family the table of
distinct subspaces $V_s$ is a single $K$-orbit. Its size is at
most $\min(m,[K:K^\circ])$, where $K^\circ$ is the identity
component.
\end{lem}

\begin{proof}
The attractor $X$ is the support of $\mu$. If all $L_s$ were
proper, their finite union would cover $X$. One of them would
contain a relatively open part of $X$ and hence a whole cylinder
$f_w X$, which has full affine span. The dimensions of all the
$L_s$ are equal, proving the first claim.

Positive products of the generators are dense in $K$ by compactness.
Choose an infinite spelling whose prefix rotations are dense, by
visiting in succession a countable base of open sets. Each prefix
occurs on a path of states. By finiteness, some starting state $s$
works for arbitrarily long prefixes and therefore for every prefix.
Consequently $U_w^{-1}V_s$ belongs to the table for every prefix
$w$. Taking limits gives the whole orbit. Conversely, ergodicity
gives a realized path from $s$ to every other positive state.
Connectedness makes $K^\circ$ act trivially on the finite table.
\end{proof}

For an invariant subspace $T$, write $\sr(T)$ for the rate of the
constant family when the spans are full. If the state entropy is
finite, $\sr(T)=R_T$ since giving the endpoints costs at most
$2\HH(\st_0)$. In particular $D\le B$ under the hypotheses of the
lemma. If $K$ is connected, all compatible families are constant.
Then Theorem~\ref{sim:main} gives the ordinary formula on $E$ and on
every invariant quotient.

\subsection*{The integer bound}

Let $V$ minimize \eqref{sim:eq:score}, put $k=\dim V$ and let
$W=\sum_s V_s$. By Lemma~\ref{sim:lem:orbit}, $W$ is invariant.
Given the endpoint states one can take a further quotient, so
$\sr(W)\le\sr(V)$. Hence
\begin{equation}\label{sim:eq:gapcost}
 D\le B\le\dim W+\sr(W)/\chi\le D+(m-1)k .
\end{equation}
One can use the number of distinct kernels in place of $m$
in the last bound.

If $k<d$, then $\sr(V)>0$. Indeed otherwise the projected
measure at a fixed return state has dimension zero by
\eqref{sim:eq:rel}. For the return process, \eqref{sim:eq:dimension}
and the chain rule show that its projected point has zero mutual
information with each finite initial word given the whole past.
By increasing the word it is conditionally independent of the
entire future. As a function of that future it is thus past
measurable, hence constant by (T). This contradicts full affine
span. In particular $D>0$ for $d>0$, and $k<D$ for $D<d$.
This proves $D=B$ when $D\le1$.

Put $c=\lceil d/m\rceil$. For $d,m\ge2$ one has $c<d$.
If $B=d$ and $D\le c$, then
\[
 m(c-1)+1\le d\le D+(m-1)k\le c+(m-1)(c-1)=m(c-1)+1 .
\]
Thus $D=c$, $k=c-1$ and $d=mk+1$. The cases $m=1$ or $d=1$
already follow from the preceding bounds.

Under $q$ the matching state rectangles have masses $p_s^2$
and under $p$ they have masses $p_s$. By Jensen's inequality,
for $u\ge2$,
\begin{equation}\label{sim:eq:state-moment}
 \int h^u\dd q\ \ge\ \sum_s p_s^{2-u}\ \ge\ m^{u-1},
\end{equation}
including the case of infinitely many states. For finite $m$,
equality at $u=2$ holds exactly when $h=1/p_s$ almost everywhere
on each matching rectangle, equivalently when the halves are
independent given the state. The essential supremum bound follows
from the same averages.

\subsection*{One-dependent examples in all dimensions}

Fix $m,d\ge2$. Let $r=d-m(c-1)$, so $1\le r\le m$. Take $c-1$
copies of the real regular representation of $\mathbb Z/m\mathbb Z$
and one real cyclic representation of dimension $r$. Write $U$
for the generator. The last representation can be taken from the
real Fourier decomposition of the regular representation, using
whole rotation planes and one-dimensional summands. Every dimension
from $1$ to $m$ occurs in this way. A vector $v$ with a nonzero
component in each selected summand is cyclic. If $c=1$ and $m>2$,
include the frequency-one plane to ensure that $v$ has period $m$.
For $c=1,m=2$ use the full regular representation.

For $s\in\mathbb Z/m\mathbb Z$ take a frame $v_{s,j}=U^s v_{0,j}$
for $1\le j\le c$. Its first $c-1$ vectors are the $s$th coordinate
vectors in the regular copies. Take the last to be $U^sv$ plus
the first of those coordinate vectors if $c>1$, and just $U^sv$
otherwise. Their spans $V_s$ have dimension $c$ and together
span $E$. The extra coordinate prevents repeated vectors without
changing these spans.

Take iid states $\st_i$ with any strictly positive law on the
cyclic group. Let $\Delta_i=\st_i-\st_{i+1}$ and let $b_i$ report
$\st_i$ with probability $1-\eps$, otherwise reporting a uniformly
chosen different state, where $0<\eps<1/2$. Choose independently
$j_i$ uniform on $\{1,\ldots,c\}$ and $a_i$ uniform on
$\{1,\ldots,M-1\}$, with fresh randomness at each position.
The visible letter is $(\Delta_i,b_i,j_i,a_i)$, acting by
\begin{equation}\label{sim:eq:examples-map}
               x\longmapsto \frac{(M-1)U^{\Delta_i}x+
                                     a_i v_{b_i,j_i}}{M}.
\end{equation}
Here $M\ge3$ is a large integer. These are distinct similarities,
and varying the translation at a fixed rotation gives full affine
span. Every letter string has positive probability, since one can
choose states realizing the increments and every report is possible.
The law is one-dependent, meaning that sets of letters at distance
at least two are independent.

Transporting the reports to time zero using the visible increments
makes $\st_0$ the strict majority value on each half-line, almost
surely. The halves are independent given $\st_0$, so these are
exactly the common states. The family $V_s$ is compatible. At
time zero a correct digit in a product contributes in the
direction $v_{\st_0,j_i}$. Given both endpoints, the rotation is
known, and modulo $V_{\st_0}$ it suffices to specify the record
which is blank for a correct report and gives
$(b_i-\st_i,j_i,a_i)$ otherwise. With $\chi=\log(M/(M-1))$,
\[
 D\le c+\frac{H_2(\eps)+\eps\log((m-1)c(M-1))}{\chi},
\]
where $H_2$ denotes binary entropy.

For a proper invariant kernel $T$, for every starting state $s$
at least one $v_{s,j(s)}$ survives in the quotient. Otherwise
its whole orbit of frames would vanish. Reveal the states,
the reports, all the indices, and every digit except those at
correct readings with $j_i=j(\st_0)$. The remaining digits are
independent and uniform. After subtracting known contributions,
the translation in the quotient is on one known nonzero line.
Multiplying the scalar by $M^n$ and reducing modulo $M$ reads
the last digit since $M-1$ is invertible modulo $M$. Use a zero
at revealed positions. Subtract the recovered term, divide
by $M$ and repeat. Consequently
\[
                 R_T\ge(1-\eps)\log(M-1)/c .
\]
Choosing $M$ large makes $B=d$ for all sufficiently small $\eps$.
Letting $\eps\downarrow0$ gives $D\to c$. For uniform states we
have $h\le m$. For $m=d$ concentrate the state probabilities at
one state while keeping them all positive. Then $D\to1$ and
\[
 \int |h-1|^u\,\dd q
    =1-\sum_s p_s^2+\sum_s p_s^{2-u}(1-p_s)^u\longrightarrow0
                 \qquad(1\le u<2).
\]
For $d=1$ or $m=1$ the claimed infimum with at most $m$ states
is attained already by an iid law. Use all coordinate directions
with equal weights and the same digits with no rotations, applying
the preceding argument with $c=d$. This completes the proof of
Theorem~\ref{sim:cost}.

\section{Attaining the integer boundary}\label{sim:s:sharp-equality}

Assume \eqref{cut:reverse}, full support and exactly $m$ common states.
At the only nontrivial integer boundary left open by the dimension
bound, essential boundedness of the cut density makes a difference.
Even uniform control of its moments on one side of the cut allows
equality. Write $p_y^-$ for the conditional past law given future $y$.

\begin{thm}\label{sim:t:sharp-equality}
Let $m\ge2$, $k\ge1$ and $d=mk+1$. If $B=d$ and $h\in L^\infty(q)$,
then $D>k+1$. In particular, equality is impossible when
$\int h^2\dd q=m$.

Conversely, for any finite-valued Young function $\Phi$ with $\Phi(0)=0$,
any $\delta>0$ and any integer $J\ge1$, there is a full-support
stationary ergodic example with exactly $m$ common states such that
$B=d$, $D=k+1$ and
\[
 \underset{y\sim p^+}{\operatorname{ess\,sup}}\int h(x,y)^2\dd p^-(x)
       <m+\delta,\qquad
 \underset{y\sim p^+}{\operatorname{ess\,sup}}\int\Phi(h(x,y))\dd p^-(x)
       <\frac{\Phi(m)}m+\delta .
\]
The same example has
$\operatorname{ess\,sup}_{y}\int h(x,y)^u\dd p^-(x)<\infty$
for every finite $u\ge1$. Its similarities are distinct and have a
common rational contraction ratio.

Moreover, on a single set of futures of full measure, every finite
collection of futures with the same common state has conditional
past laws dominating a common nonzero subprobability. For collections
of size at most $J$ its mass can be taken greater than $1-\delta$.
The subprobability may depend on the chosen futures.
\end{thm}

\subsection{When equality of rates determines every word}
\label{sim:s:sharp-obstruction}

We prove a rigidity statement for an arbitrary compatible family.
Write $\mathcal V$ for the table of distinct kernels,
$I=\bigcap_s V_s$ and $W=\sum_s V_s$. Both $I$ and $W$ are
invariant. For a word $w$, let $\sigma_w$ be the permutation
$J\mapsto U_w^{-1}J$ of $\mathcal V$, so
$\sigma_{uv}=\sigma_v\circ\sigma_u$. Put
\[
 \Delta=\sr(V)-R_W,\qquad
 d_-=\mathop{\rm ess\,inf}_{y\sim p^+}p^-\{x:h(x,y)>0\},
 \qquad
 d_+=\mathop{\rm ess\,inf}_{x\sim p^-}p^+\{y:h(x,y)>0\}.
\]
For $h\le C$ both infima are at least $1/C$ by the marginal
identities.

\begin{prop}\label{sim:prop:rigid}
Suppose $d_-d_+>0$. Then $\Delta=0$ if and only if for every
two words $u,v$, possibly of different lengths,
\begin{equation}\label{sim:eq:rigid}
               f_u^W=f_v^W\quad\Longrightarrow\quad f_u^I=f_v^I.
\end{equation}
The same equivalence holds if $h$ has all finite moments and
the word probabilities satisfy $p_w\ge e^{-A|w|}$ for some
$A<\infty$ and every $w$.
\end{prop}

\begin{proof}
If \eqref{sim:eq:rigid} holds, the exact maps in the quotients by
$W,V,I$ determine each other at every length given the endpoints.
Conversely suppose that $u,v$ violate \eqref{sim:eq:rigid}.
Let $\pi_J$ be the quotient by $J\in\mathcal V$ and call $J$
blind if $\pi_J f_u=\pi_J f_v$. At least one kernel is not blind.
For each nonblind kernel the coincidence set is empty or a proper
affine subspace. Their finite union cannot cover the attractor $X$,
by the argument of Lemma~\ref{sim:lem:orbit}. Take a short-diameter
cylinder $f_a X$ near one point outside the union so that
$f_{ua}X,f_{va}X$ project to disjoint sets for every nonblind kernel.

The positive words realize all permutations in the group they
generate, since it is finite. Extend $a$ to a word $w$ with
$\sigma_w=\sigma_u^{-1}$. Consider
\[
                           uwv,\qquad vwu .
\]
These words have equal length, the same map modulo $W$ and the
same permutation $\sigma_v$. At each nonblind kernel they give
disjoint projected cylinders. At a blind kernel $J$ the linear
parts give $\sigma_u(J)=\sigma_v(J)$, so
$\sigma_{vw}(J)=J$. Thus
$\pi_J f_{uwv}=\pi_J f_{vwv}=\pi_J f_{vwu}$.
In particular, the two maps between the indicated quotients
are identical and invertible there.

Append to the two words a common connector followed respectively
by another copy of this pair. By transitivity choose the connector
to take one remaining blind initial kernel, after its current
permutation, to a nonblind one. Disjoint projected cylinders stay
disjoint under extension. Wherever the previous quotient maps
agreed, their common inverse reduces the test to the next pair.
After at most $|\mathcal V|$ copies we have two words of the same
length $b$ with the same permutation and map modulo $W$, separating
at every kernel. Concatenate them in all $M=2^r$ ways to obtain
a family $\mathcal C$ of length $L=rb$. The same properties hold
for the whole family, using the first difference to separate
each pair.

Let $A$ be a block of length $L$, $J$ its label merging the
members of $\mathcal C$ and keeping every other word separate,
and $x,z$ its left and right exterior half-lines. Then
\begin{equation}\label{sim:eq:ext-charge}
                 L\Delta\ \ge\ \HH(A\mid J,x,z).
\end{equation}
Indeed take $t$ consecutive blocks. Given their labels and the
whole exterior of the long word, their conditional entropy is
at least $t\HH(A\mid J,x,z)$ by the chain rule, revealing all
other blocks in each summand. The exterior gives the endpoint
states and the coding point at the end. Supplying $Z_{tL}(V)$
therefore gives the initial point modulo its kernel. The first
label and this point identify the first word. Invert its quotient
map, update the kernel by the permutation and continue. We need
only the kernel even if several states give it. The labels alone
determine the map modulo $W$. Hence the same entropy is bounded
above by $\HH(Z_{tL}(V)\mid Z_{tL}(W),\st_0,\st_{tL})$.
Divide by $t$ and pass to the limit to get \eqref{sim:eq:ext-charge}.

Write $k_w$ for the density of $(x,z)$ given $A=w$ relative to
the reindexed product $q$, and $k_w^-,k_w^+$ for its marginal densities.
They exist by \eqref{cut:reverse} and conditioning on the word. At the two
cuts respectively,
\begin{equation}\label{sim:eq:two-cut}
 k_w(x,z)=h(x,wz)k_w^+(z)=k_w^-(x)h(xw,z).
\end{equation}
For example $wz$ under $k_w^+(z)\dd p^+(z)$ has the future law given
its prefix $w$. On a zero marginal take the corresponding product
to be zero. If $\Delta=0$, \eqref{sim:eq:ext-charge} implies that the
supports $\{k_w>0\}$ for $w\in\mathcal C$ are disjoint modulo $q$.
The second expression in \eqref{sim:eq:two-cut} gives
$p^+\{k_w^+>0\}\ge d_+$, and the first then gives
$q\{k_w>0\}\ge d_-d_+$. This is impossible for $M$ large.

For the moment variant take $u>1$, $Z_u=\int h^u\dd q<\infty$,
$t=(u-1)/2$ and $D_w=\int k_w\log k_w\dd q$. We claim
\begin{equation}\label{sim:eq:moment-cost}
             \sum_{|w|=L}p_w e^{tD_w}\le Z_u .
\end{equation}
Indeed, under the conditional exterior law given $w$ the expectation
of $\log h(x,wz)+\log h(xw,z)$ equals $D_w$ plus the mutual
information between the exterior halves, by \eqref{sim:eq:two-cut}.
All terms are finite since $\log h$ is integrable under $p$ and
$k_w^-,k_w^+\le1/p_w$. Apply conditional Jensen and Cauchy--Schwarz
to the two cuts, using stationarity at each. This gives
\eqref{sim:eq:moment-cost} without any independence between the cuts.
If $\Delta=0$, put $q_w=q\{k_w>0\}$ and use
$D_w\ge-\log q_w$ and $\sum_{w\in\mathcal C}q_w\le1$. With
$\beta=1/(1+t)=2/(u+1)$, H\"older's inequality yields
\begin{equation}\label{sim:eq:rare-code}
 \sum_{w\in\mathcal C}p_w^\beta
    \le\Big(\sum_{w\in\mathcal C}p_w q_w^{-t}\Big)^\beta
                  \Big(\sum_{w\in\mathcal C}q_w\Big)^{1-\beta}
    \le Z_u^\beta .
\end{equation}
For $p_w\ge e^{-AL}$ choose a fixed $u$ so large that
$\beta A b<\log2$, then let $r\to\infty$. The left side tends to
infinity, a contradiction.
\end{proof}

Suppose $d=mk+1$, $B=d$ and $D=k+1$. By the equality conditions
in \eqref{sim:eq:gapcost}, a minimizing family has dimension $k$,
$W$ is the direct sum of its $m$ members, and
$\sr(V)=R_W=\chi$. Thus $I=0$ while $R_0\ge d\chi>R_W$.
Proposition~\ref{sim:prop:rigid} rules this out for bounded $h$,
including equality in \eqref{sim:eq:state-moment} at $u=2$.
It also explains why an example with all finite moments must
use exceptionally small word probabilities.

\subsection{Finite intersections and a common past}\label{sim:s:sharp-intersection}

There is a distinction between positive overlap for each finite
collection and a positive limit of the average overlap. Let $Y_s$
be the event that the future reads state $s$, and let
$\lambda_s=p^+(\cdot\mid Y_s)$. Write $K_y=\{x:h(x,y)>0\}$ and
\[
 w_s(j)=\int p^-\Big(\bigcap_{i=1}^j K_{y_i}\Big)
                         \dd\lambda_s^{\otimes j}(y_1,\ldots,y_j).
\]
Here $K_y$ refers to positive density, with no topological closure.

\begin{prop}\label{sim:prop:sharp-intersection}
Suppose that on a single conull set of futures any two with the same
state satisfy $p^-(K_y\cap K_{y'})>0$. If $\lim_j w_t(j)>0$ for
even one state $t$, then $\Delta=0$ is equivalent to
\eqref{sim:eq:rigid}. In particular, positive limits for all states
suffice on their own.
\end{prop}

\begin{proof}
By Fubini,
\[
 w_t(j)=\int\lambda_t\{y:h(x,y)>0\}^{\,j}\dd p^-(x)
       \longrightarrow p^-(A_t),\qquad
 A_t=\{x:\lambda_t\{y:h(x,y)>0\}=1\}.
\]
Thus $h>0$ almost everywhere on $A_t\times Y_t$. If all limits
are positive, these rectangles give the stated pairwise property.

Here and below a possible event means one of positive probability.
Shrink the conull set so that for each remaining $y$ the path
identities at all nonnegative cuts hold for $p^-$-almost every
$x\in K_y$. For a given initial state $s$ and word $w$ the terminal
state is then unique whenever this combination occurs. Indeed, for
two such futures beginning with $w$ we can choose a common past $x$
on which both identities hold. Both terminal states are read from
the same past $xw$. Denote this partial transition by $\tau_w(s)$.

In fact every word is possible from every state. Write $T(a)$ for
the possible terminal states of a word $a$ and minimize $r=|T(a)|$
over all words. Full support and determinism give for every $w$
\[
 r\le |T(aw)|\le
 |\tau_w(T(a)\cap\operatorname{dom}\tau_w)|\le r.
\]
Thus $w$ is possible from every member of $T(a)$ and
$T(aw)=\tau_w(T(a))$ is again minimal in size. Every positive
state is reachable from a member of $T(a)$ by ergodicity, hence
belongs to some such minimal set. This proves the claim.

Suppose \eqref{sim:eq:rigid} fails. Among more than $m^m$ separating
words from the proof of Proposition~\ref{sim:prop:rigid}, choose two,
$B_0,B_1$, with the same function $\tau$ on all states.
Almost every past contains $B_0$ by ergodicity and full support.
Since $p^-(A_t)>0$, a positive part of $A_t$ ends in $u=B_0v$
for some fixed suffix $v$ and reads some fixed state $s$ just
before $u$. By positivity on $A_t\times Y_t$, for $\lambda_t$-almost
every $z$ we have $k_u^+(z)>0$ and $uz$ reads $s$.
The word $u'=B_1v$ is possible from $s$ and ends in $t$ as well.
Thus on a set of positive $\lambda_t$-measure we also have
$k_{u'}^+(z)>0$ and $u'z$ reads $s$.

By the marginal observation after \eqref{sim:eq:two-cut}, both $uz$ and
$u'z$ lie in the chosen conull set for almost every such $z$.
Apply the pairwise property there, then \eqref{sim:eq:two-cut} and
Fubini. The positive sets of $k_u$ and $k_{u'}$ overlap in positive
product measure. These words still have a common map modulo $W$ and
separate at every kernel, so \eqref{sim:eq:ext-charge} for this pair
gives $\Delta>0$. The converse follows as in
Proposition~\ref{sim:prop:rigid}.
\end{proof}

In particular, if a nonzero past subprobability for each state works
simultaneously for almost all its futures, every limit is positive.
In the example below $w_s(j)>0$ for every finite $j$ and every
state, but the proposition forces $w_s(j)\to0$ for every state.

\subsection{A full-support record of zero extra entropy rate}
\label{sim:s:sharp-record}

The record specifies every incorrect transverse digit. Two values
of the common digit carry no transverse digit at all. At those
positions the record must be zero. Every other finite prescription
is possible, yet the future digits alone determine the current
record. We generate the process from right to left. Most steps erase
the state, which gives uniform estimates even after conditioning
on the whole future.

\begin{lem}\label{sim:l:sharp-record}
Let $\mathcal E$ be a finite record alphabet with a distinguished
symbol $0$. Fix $\epsilon,\tau>0$ and integers $J\ge1$, $N\ge5$ with
\[
            N/(N-1)<1+\epsilon,\qquad J/N<\min(\tau,1).
\]
Let $\log N<\chi<\log(2N)$, and let $\Omega$ be any finite increasing
function on $[1,\infty)$ satisfying $\Omega(t)\ge e^t$.
For some two-element subset $\mathcal P$ of
$\mathcal B=\{0,\ldots,2(N+3)-1\}$ there is a stationary factor
$(C_i,E_i)_{i\in\mathbb Z}$ of an iid process with full support on
\[
 ((\mathcal B\setminus\mathcal P)\times\mathcal E)
           \cup(\mathcal P\times\{0\}).
\]
It satisfies $\pr(C_0\in\mathcal P)\le1/N+\tau$,
$\pr(E_0\ne0)<\tau$ and
\[
 \lim_{n\to\infty}n^{-1}\HH(C_{[0,n)})=\chi,\qquad
 E_i\text{ is measurable from } C_{[i,\infty)} .
\]
Its law $p_*$ has density $g$ against the product of its two halves.
Writing $P$ for the past marginal and $P_y$ for the past law given
the future $y$, one has on a set of futures of full measure
\begin{equation}\label{sim:e:sharp-small}
 \int_{\{x:g(x,y)>1+\epsilon\}}\Omega(g(x,y))\dd P_y(x)
                       \le \tau .
\end{equation}
Any finite collection of futures in this same set has past laws
dominating a common nonzero subprobability, with mass greater than
$1-\tau$ for collections of size at most $J$.
\end{lem}

\begin{proof}
Use a raw digit $T_i$ with alphabet $\{0,1,2\}\cup\mathcal A$,
where $\mathcal A$ consists of $N$ other symbols. Fix a distinguished
$z_*\in\mathcal A$. A pair $(a,e)$ of raw digit and record is allowed
unless $a=z_*$ and $e\ne0$. Generate $(T_i,E_i)$
in state $S_{i+1}$, then move to $S_i$. There are two kinds of states.
\begin{itemize}
\item A writing state stores a finite binary string, with $o$ denoting
the empty string. Digits $0,1$ append a bit and $2$ switches a nonempty
string to a reading state by a fixed bijection from nonempty binary
strings to nonempty finite lists of allowed pairs.
All other moves return to $o$. The record is always zero.
\item In a reading state with first pair $(a,e)$, digit $a$ outputs
$e$ and removes that pair, returning to $o$ if the list is exhausted.
Any other digit outputs zero and returns to $o$.
\end{itemize}
In state $s$, all digits of $\mathcal A$ except a currently requested
$a$ are called safe. A safe digit always outputs zero and resets to
$o$. Give the safe digits total probability $1-\eta_s$, equally
divided, and the remaining digits total probability $\eta_s$, also
equally divided. Here $0<\eta_s\le\eta_o=\eta<1$.

Use fresh iid uniforms at each step, arranging that a uniform below
$1-\eta$ always selects a safe digit. The last such reset in the
generating direction gives the stationary iid factor. In particular
$\pi_o\ge1-\eta$ for $\pi_s=\pr(S_0=s)$. Every state has positive
mass by reachability from $o$. Loading a prescribed list and reading
it gives every finite string of allowed pairs in reverse order
with positive probability.

The state $S_0$ is measurable from $T_{[0,\infty)}$ alone. Replay the
digits from $n-1$ down to $0$ starting in $o$. Given all later
randomness, a digit safe for both states has probability at least
$(1-\eta)/N$, since $N\ge3$. Once the two states agree they stay
together. The error probabilities are summable in $n$, proving the
claim and the analogous recovery of $E_i$ from $T_{[i,\infty)}$.

For now write $P,P_y$ for the past laws of $(T,E)$ and $P_s^0$ for
the past law from state $s$. The negative-time
uniforms are independent of the future, so $P_y=P_s^0$ whenever
the recovered state is $s$, with $P=\sum_s\pi_sP_s^0$.
In particular $g(\cdot,y)=\frac{\dd P_s^0}{\dd P}\le1/\pi_s$.
For $z\in\mathcal A$ let $\nu_z$ put $(z,0)$ at $-1$ with the
remaining past generated from $o$. Whenever $z$ is safe for $s$,
the restriction of $P_s^0$ to that digit is a multiple of $\nu_z$
with coefficient between $(1-\eta)/N$ and $1/(N-1)$.
The mixture $P$ contains $\pi_o(1-\eta)\nu_z/N$ for each $z$.
Consequently on every safe move, and everywhere from $o$,
\[
            g(\cdot,y)\le \frac{N}{(N-1)(1-\eta)^2}.
\]
Any $J$ states share at least $N-J$ safe digits. Summing
$(1-\eta)\nu_z/N$ over these digits gives a common subprobability
of mass at least $(1-\eta)(1-J/N)$.

For an arbitrary finite collection of states take $L\ge1$ larger than
all the lengths of their reading lists. From every one of these
states, $L$ successive copies of $z_*$ have positive probability,
produce only zero records and leave the state $o$. Indeed a
requested $z_*$ removes a pair with record zero, and in every
other case $z_*$ resets the state. The smallest of these finitely
many probabilities times the law of this fixed string followed in
the generating direction by $P_o^0$ gives a common nonzero
subprobability.

As $\eta\downarrow0$, the entropy rate of $T$ tends to $\log N$
uniformly in the other parameters. Indeed, by recovery from the
future and independence of the next uniform, the rate is
$\HH(T_0\mid T_{[1,\infty)})=\HH(T_0\mid S_1)$. State $o$ has mass
at least $1-\eta$, its digit law converges to the uniform law on
$\mathcal A$, and every emission entropy is at most $\log(N+3)$.
Choose $\eta<\tau$ so small that the rate lies in
$(\chi-\log2,\chi)$, the density bound above is below $1+\epsilon$,
and the common mass bound exceeds $1-\tau$.

In each state $s\ne o$ only the unsafe moves remain to be charged
in \eqref{sim:e:sharp-small}, at cost at most $\eta_s\Omega(1/\pi_s)$.
In increasing order of binary length, treat each nonempty writing
string and then its associated reading list. Before choosing $\eta_s$,
the path from $o$ which writes that string and, if needed, switches
to the list gives a known positive lower bound for $\pi_s$, namely
$1-\eta$ times the path probability. Thus $\eta_s>0$ can be taken
so small that this cost is at most $\tau$. This is a separate
estimate for each future and requires no summation over states.

Finally $\pr(E_0\ne0)\le1-\pi_o\le\eta$ and
$\pr(T_0=z_*)\le1/N+\eta$ by conditioning on the state.
Adjoin an independent iid bit
of entropy $\chi$ minus the entropy rate of $T$. Both bit values have
positive probability. Encoding the resulting pairs bijectively as
$C_i$, with $\mathcal P$ the two digits above $z_*$, gives precisely
the claimed support and preserves recovery and the density estimate.
Tensoring with the independent past bits preserves the common mass.
\end{proof}

\subsection{The example at equality}\label{sim:s:sharp-example}

Choose $\epsilon,\tau>0$ so small that $\tau<\min(1/8,\delta)$ and
\[
 m(1+\epsilon+\tau)<m+\min(1,\delta),\qquad
 \frac{\Phi(m(1+\epsilon))}{m(1+\epsilon)}+\tau
                                  <\frac{\Phi(m)}m+\delta .
\]
This uses continuity at $m>0$. Now choose $N$ as in
Lemma~\ref{sim:l:sharp-record}. For a sufficiently large integer $t$ put
\[
 M=6Nt+1,\qquad c=4t,\qquad \chi=\log(M/c).
\]
Then $\gcd(c,M)=1$, $M\ge 2(N+3)$, $\log N<\chi<\log(2N)$ and
$\log(M-1)/(2k)>d\chi$, since $M/c\to3N/2$.
Apply the lemma with
\[
 \mathcal E=\{0\}\cup
 \{(t',j,a):t'\in(\mathbb Z/m\mathbb Z)\setminus\{0\},\
       1\le j\le k,\ 1\le a<M\},
\]
\[
 \Omega(x)=e^x+\frac{\Phi(mx)}{mx}\quad(x\ge1).
\]
The function $\Omega$ is increasing by convexity of $\Phi$.

Write the ambient space as the orthogonal sum of $m$ blocks of
dimension $k$ and one common axis, with basis $e_{s,j}$,
$s\in\mathbb Z/m\mathbb Z$, $1\le j\le k$, and $e_*$. Let $U$ cycle
the blocks by $s\mapsto s+1$ and fix $e_*$.
Use independent iid uniform states $\st_i\in\mathbb Z/m\mathbb Z$,
independent of the record process. At time $i$ always emit
$\Delta_i=\st_i-\st_{i+1}$ and $C_i$. If $C_i\in\mathcal P$, emit
nothing else and set the transverse translation $v_i=0$.
Otherwise emit also $(b_i,j_i,a_i)$ as follows.
If $E_i=0$, put $b_i=\st_i$ and choose $(j_i,a_i)$ independently
and uniformly over its whole range, using fresh randomness at each
correct reading. If $E_i=(t',j,a)$, put
$(b_i,j_i,a_i)=(\st_i+t',j,a)$. In both of these cases put
$v_i=a_i e_{b_i,j_i}$. The visible similarity is
\begin{equation}\label{sim:e:sharp-map}
 x\longmapsto \frac cM U^{\Delta_i}x+
              \frac{v_i+C_i e_*}{M}.
\end{equation}
Every visible word is possible. Choose a state path for its
increments, prescribe the digits and the required records, then
use the independent choices on correct readings. The maps are
distinct and their translations for fixed rotation affinely span
the ambient space. The process is stationary and ergodic as a
factor of an iid process.

A correct reading, meaning $C_i\notin\mathcal P$ and $E_i=0$, has
probability $p_{\rm cor}\ge1-1/N-2\tau>1/2$. Transporting the
available $b_i$ to time zero with the observed increments thus gives
$\st_0$ at a frequency greater than $1/2$ among all sites on each half,
by the ergodic theorem. Hence both halves recover $\st_0$. They then
recover their own state paths and records. Given the matching state,
the remaining state coordinates on the two sides are independent,
and the extra digit choices on correct readings have the same
independent kernels under the joint law and the product law.
It follows that $p\ll q$ with density $h=mg$ on matching state
rectangles and zero elsewhere, evaluating $g$ on the recovered
record process. More precisely, if the visible future $y$ recovers
the record future $y_*$ and state $s$, then $p_y^-$ is obtained
from $P_{y_*}$ by the same probability kernel for every such $y$
with state $s$. This kernel adjoins the independent past states
and digit choices and forms the visible past with terminal state $s$.
On a single conull set this transfers the common subprobability
assertions of the lemma to all finite collections with matching state.

For any nonnegative measurable $f$ with $f(0)=0$, on this set we have
\[
 \int f(h(x,y))\dd p^-(x)
       =\int \frac{f(mg(x_*,y_*))}{mg(x_*,y_*)}\dd P_{y_*}(x_*).
\]
Only positive values of $g$ enter the right side. Take $f(z)=z^2$
and $f=\Phi$. On $g\le1+\epsilon$ the respective integrands are at
most $m(1+\epsilon)$ and $\Phi(m(1+\epsilon))/(m(1+\epsilon))$.
On the remaining part the integrals are at most $m\tau$ and $\tau$
by \eqref{sim:e:sharp-small}. This proves both strict uniform bounds,
and the term $e^x$ in $\Omega$ gives every finite conditional moment
uniformly. Since $\int h^2\dd q<m+1$, the common-state bound shows
that the $m$ states already generate the maximal common variable.

Let $V_s$ be block $s$ and $W$ the sum of all blocks. The family is
compatible. In a product starting at $\st_0$ the digit at time $i$
is rotated by $U^{\st_0-\st_i}$. Every correct horizontal digit
therefore vanishes modulo $V_{\st_0}$, while an incorrect digit
is determined there by $\st_0$ and the full triple $E_i$.
The terminal rotation is determined by the two endpoint states.
Consequently
\[
 \sr(V)\le\lim_{n\to\infty}n^{-1}
 \HH(C_{[0,n)},E_{[0,n)})=\chi .
\]
Indeed for fixed $r$ the conditional entropy of the records given
the digits is at most
$r\log|\mathcal E|+n\HH(E_0\mid C_{[0,r]})$.
First let $n$ and then $r$ tend to infinity.
Thus $D\le k+1$.

For every proper invariant space $T$ containing $W$ one has $T=W$.
The common coordinate then determines all the digits $C_i$ at
fixed length. Multiply the translation by $M^n$ and read the last
digit modulo $M$, using invertibility of $c^{n-1}$ modulo $M$.
Subtract its contribution, divide by $M$, and repeat.
Thus $\sr(W)=\chi$. For any other proper invariant $T$ and each
starting state $s$, some $e_{s,j(s)}$ survives modulo $T$, since
otherwise the entire orbit of the block would lie in $T$.
Reveal the states, records, common digits, all available indices $j_i$, and
all horizontal digits except those on correct readings with
$j_i=j(\st_0)$. The remaining digits are independent uniform choices
on $\{1,\ldots,M-1\}$. After subtracting the revealed contributions
they lie on a single surviving line and are again readable modulo $M$
at their known positions. Hence
\[
 \sr(T)\ge \frac{p_{\rm cor}}{k}\log(M-1)>d\chi .
\]
This proves $B=d$. The dimension bound now gives $D\ge k+1$,
completing the proof of Theorem~\ref{sim:t:sharp-equality}.

\section{The critical weak second moment}\label{sim:sec:tail}

For any function $Z$ on the product space put
\[
                       \mathcal W(Z)=\sup_{t>0}t^2q\{|Z|>t\}.
\]
Suppose there are infinitely many common states. A matching
rectangle of mass $p_s^2$ under $q$ has integral $p_s$ of $h$.
If $q\{h>t\}\le C/t^2$ for $t\ge t_0$, with $C>0$, take
$p_s\le\sqrt C/t_0$. Integrating the distribution function on
this rectangle gives
\[
           p_s\le\int_0^\infty \min(p_s^2,C/t^2)\dd t
                              =2\sqrt C\,p_s .
\]
Thus both $\limsup_{t\to\infty}t^2 q\{h>t\}$ and
$\mathcal W(h-1)$ are at least $1/4$. This proves the implication
in Theorem~\ref{sim:thm:tail} by Lemma~\ref{sim:lem:orbit}.

We give the examples in that theorem, with the additional property
$\mathcal W(h-1)\to1/4$. The tail upper limit will be \emph{equal}
to $1/4$ for each individual example. All maps and the visible
alphabet remain fixed.

\subsection{States and digits on two tracks}

Let $S$ be a finite symmetric subset of $\mathrm{SO}(d)$ containing
the identity and generating a countable dense group $\Gamma$.
For example take rotations by an irrational multiple of $\pi$ in
the coordinate planes and their inverses, together with the
identity. The closure contains all rotations in those planes,
which generate $\mathrm{SO}(d)$ by elimination.
Enumerate the group as $g_0,g_1,\ldots$ in nondecreasing word
length $l_j$, starting at the identity. Join $g$ to $s^{-1}g$
for every $s\in S$ and choose a shortest path tree rooted at the
identity. Write $P$ for the parent function, extended by $P(g_0)=g_0$.

Take a stationary reversible Markov chain $(G_i)$ with probabilities
$\pi_j$ at $g_j$ and positive transitions on every edge, including
every loop. Choose $\pi_0$ close to one and the other probabilities
decreasing rapidly, as specified below. We require, for $j>0$,
\[
   \pr\{G_{i+1}=P(g_j)\mid G_i=g_j\}
       =1-\delta_j,\qquad \delta_j=\eta\exp(-(l_j+1)^2).
\]
Here $\eta>0$ will be small. Assign flow $(1-\delta_j)\pi_j$
in both directions on each tree edge to the parent. We can
require $\sum_{l>j}\pi_l\le\delta_j\pi_j/3$ for $j>0$.
Use sufficiently small symmetric positive flows on all other
nonloop edges and put the remainder on loops. The root loop
probability then tends to one as $\pi_0\to1$.
The chain is irreducible, stationary and ergodic.

Fix a large integer $b$, put $M=b^2+1$, and encode every digit
$a_i\in\{1,\ldots,M-1\}$ by a pair of base-$b$ digits. These
are the two tracks. The visible letters are $(U_i,a_i)$, where
$U_i=G_i G_{i+1}^{-1}$, with distinct maps
\begin{equation}\label{sim:eq:tailmap}
                   x\longmapsto \frac{(M-1)U_i x+a_i e_1}{M}.
\end{equation}
Both half-lines recover $G_0$: on either side the increments
give $G_0G_i^{-1}$, whose unique most frequent value in the
limiting empirical distribution is $G_0$ by ergodicity and
$\pi_0>1/2$.

For an integer $R\ge1$ put $r_j=\max(R,\lfloor l_j/2\rfloor)$
for $j>0$. At $i$ with $G_i=g_j$, $j>0$, declare a peak if
\[
                  G_{i-t}=G_{i+t}=P^t(g_j)\qquad(1\le t\le r_j).
\]
Each step of a leg corresponds to the letter on the traversed
edge, the letter at $k$ labelling the edge from $k$ to $k+1$.
Use the first track on $[i-r_j,i)$ and the second on $[i,i+r_j)$.
Two left legs cannot share an edge: to approach the later peak
from at or before the earlier centre one would have to ascend
on the first descending edge of that earlier peak. The same
holds for two right legs. Opposite legs can share edges only on
loops at the root, and they use different tracks. Thus every
digit on each track is used at most once.

Conditionally on the chain, give each pair of legs an independent
coupling of its two uniform strings. Read each as an integer modulo
$N_j=b^{r_j}$. If their difference is $k-1$ modulo $N_j$, use
density relative to independent uniform strings
\begin{equation}\label{sim:eq:discrete-tail}
 K_j=c_{N_j}\sqrt{N_j/k},\qquad
 c_N=\frac{\sqrt N}{\sum_{k=1}^N k^{-1/2}}\longrightarrow\tfrac12 .
\end{equation}
The row and column averages are one. Under independent uniform input
\[
 K_j\ge\tfrac12,\qquad
 \sup_{t>0}t^2\pr\{K_j>t\}=c_{N_j}^2,\qquad
 \E K_j^2\le1+\log N_j .
\]
Use independent uniform digits on all unused tracks. The law
is stationary and ergodic: one may use an independent sequence
of fresh uniforms for sampling the peaks and the unused digits
over the ergodic chain. Each finite visible word has positive
probability from every state, since every required finite path
has positive probability and each coupling has full support.

\subsection{The cut inside a pair}

Fix a matching state $g_j$ at the cut just before position zero.
Use a reference law $\nu_j$ which draws the two halves of the
chain independently given $G_0=g_j$. On each side use all
couplings entirely on that side, and independent uniform digits
elsewhere. These internal couplings are determined by the states
on that side including the endpoint. Thus $\nu_j$ is a product
law. The actual conditional law relative to $\nu_j$ has density
$K$, the product of the kernels of the peaks straddling the cut,
with empty product one. There are at most two, and at most one
at a nonroot state. Indeed each uses one track on the last left
edge and one on the first right edge. At a nonroot state, legs
of opposite directions cannot both cross the cut.
Conditional on the entire state path under $\nu_j$, no internal
coupling uses any track position assigned to a straddling peak.
These positions carry independent uniform digits, even for opposite
legs on different tracks of one root loop. This gives the stated
product for the conditional likelihood ratio.

Let $A,B$ be the two conditional expectations of $K$ under
$\nu_j$ given respectively the left and right data. They are
independent under $\nu_j$, each at least $1/4$. Consequently
on the matching rectangle
\begin{equation}\label{sim:eq:tail-cut}
          \dd p=\pi_j K\dd\nu_j,\qquad
          \dd q=\pi_j^2 AB\dd\nu_j,\qquad
          h=\frac{K}{\pi_j AB}.
\end{equation}
The two laws are equivalent on each such rectangle. In particular
there is no additional common information there. Off the matching
rectangles $h=0$.

Let $C_j$ be the event of a peak centred at zero, with $C_0$
empty. On $C_j$ both $A$ and $B$ are exactly one. To see this,
the final left edge is strictly ascending. For every compatible
completion of the left data any straddling peak must then have
centre at or to the right of zero. Its left data reveal at most
a part of one leg. For each fixed completion of the states the
other leg is uniform and independent under $\nu_j$. Integration
over it gives one, as does the absence of a straddling peak.
This proves the assertion for $A$. The first right edge gives
the corresponding argument for $B$. Hence on $C_j$ the density
is exactly $K_j/\pi_j$ and, under $\nu_j$ given the states,
the input strings to $K_j$ are independent uniform strings.

\subsection{The other cuts}

For $j>0$ a straddling peak with centre different from zero
must be at a strictly higher level $l_i>l_j$. By stationarity
its conditional probability for a given centre is at most
$\pi_i/\pi_j$. There are at most $2r_i$ possible centres for
each $i$. By \eqref{sim:eq:tail-cut} and the second moment of each
kernel, the part of the integral of $h^2$ on this rectangle
outside $C_j$ is at most
\begin{equation}\label{sim:eq:tail-error}
 16\left(\nu_j(C_j^c)+
       \sum_{i>j}2r_i(\pi_i/\pi_j)(1+\log N_i)\right).
\end{equation}
For $l_j\ge2R$ the first summand is at most
$2r_j\eta\exp(-l_j^2/4)$ by the two descent paths and reversibility.
These first-summand bounds sum to $O(\eta)$ since the number of states of
length $l$ is at most $|S|^l$. The double sum is controlled separately
below by the choices of $\pi_i$. For the finitely many other
nonroot states we can make the sum arbitrarily small at fixed
$R$ by first taking $\eta$ small and then the root loop probability
close to one.

At the root, every straddling peak has $l_i<R$ and $r_i=R$,
since the cut lies strictly inside its interval. Thus at fixed
$R$ the kernels are bounded, with at most two factors, and
\[
            \|K-1\|_{L^2(\nu_0)}^2
                     \ll_{R,b} (1-\pi_0)/\pi_0 .
\]
This uses a union bound over the possible centres. Conditional
expectation and independence of $A,B$ then give
$\|AB-1\|_{L^2(\nu_0)}\to0$ as $\pi_0\to1$. The integral
of $(h-1)^2$ on the root rectangle equals
$\int (K-\pi_0 AB)^2/(AB)\dd\nu_0$ and therefore tends to
zero. The off-diagonal contribution is $1-\sum_j\pi_j^2$.

\subsection{Separation of the levels and dimension}

Let $R\to\infty$, choosing $\eta$ and then the masses separately
for each $R$. Write $\Phi$ for the specified Young function.
Besides making the sum of \eqref{sim:eq:tail-error} and the root
error tend to zero, require for each $j>0$
\begin{equation}\label{sim:eq:tail-choice}
 \frac{N_j}{\pi_j^2}\sum_{i>j}\pi_i^2\le2^{-j}/R,\qquad
 \pi_j^2\Phi\left(\frac{R\sqrt{N_j}}{\pi_j}\right)\le 2^{-j}/R .
\end{equation}
All requirements are compatible. Choose $\pi_1,\pi_2,\ldots$
successively, using $\Phi(t)=o(t^2)$ for the second inequality.
For each previously chosen $j$ assign the $i$th term of the
first sum a fraction at most $2^{j-i}$ of the available bound,
and do the same for the upper bound on the total mass of the
children. Make the total contribution of each new $i$ to the
double sum in \eqref{sim:eq:tail-error} at most $2^{-i}/R$.
We may also require
\[
        \HH(\pi)+\sum_{i>0} r_i\pi_i\longrightarrow0 .
\]
The root mass is the remaining probability. In particular one
may impose any required lower bound strictly below one on $\pi_0$
before starting.

For $t>0$ take the first $j>0$ with $\sqrt{N_j}/\pi_j\ge t$.
The earlier central peaks cannot contribute to $q\{h>t\}$.
By \eqref{sim:eq:discrete-tail} the contribution of $C_j$ after
multiplication by $t^2$ is at most $c_{N_j}^2$. The later central
peaks together contribute at most $2^{-j}/R$ by
\eqref{sim:eq:tail-choice}. For each example $j\to\infty$ as
$t\to\infty$, and $N_j\to\infty$. All noncentral parts have
finite second moment, hence vanishing contribution in this limit.
This proves the required equality of the tail upper limit.
On central peaks $h\ge1$ and $N_j\ge b^R$. The same argument
uniformly in $t$, with the small second moment of $h-1$ on the
remainder, proves $\mathcal W(h-1)\to1/4$.

For every fixed $\epsilon>0$, \eqref{sim:eq:tail-choice} bounds
the integral of $\Phi(|h-1|/\epsilon)$ on central peaks by
$1/R$ once $R\ge1/\epsilon$. On the complement use convergence
to zero in $L^2$ there and $\Phi(t)\ll t+t^2$. This is convergence
in the Luxemburg norm. Since $\mathcal W(h-1)$ is bounded and
$h\to1$ in probability, the $L^u$ assertions for $1\le u<2$
follow by integration. In particular $\KL(p\Vert q)\to0$.

Finally each state's support is the entire attractor. Its affine
span is all of $\R^d$, by the translations and generation of
$\mathrm{SO}(d)$. The lines $V_g=g\R e_1$ form a compatible
family. The product rotation is given by the endpoints, and after
transport to time zero a digit used when $G_i=g_0$ vanishes
modulo $V_{G_0}$. Giving the state path and the other digits thus yields
\[
                  \sr(V)\le\HH(\pi)+(1-\pi_0)\log(M-1).
\]
Conversely, given the whole state path and all digits except
those at root positions untouched on either track by any peak,
the remaining digits are independent uniform. Their transported
directions are all $G_0e_1$. Reading modulo $M$ on this line as
in Section~\ref{sim:sec:cost} gives
\[
             R_0\ge\left(\pi_0-2\sum_{i>0}r_i\pi_i\right)\log(M-1).
\]
Choose the fixed $b$ large enough that $\log(M-1)>d\log(M/(M-1))$.
Then $R_0>d\chi$ for large $R$, and irreducibility gives $B=d$.
Since $\HH(\pi)<\infty$, $\sr(0)=R_0$. Every nonzero compatible
family has dimension at least one. Thus $1\le D\le1+\sr(V)/\chi$
and $D\to1$, proving Theorem~\ref{sim:thm:tail}.\hfill$\square$

\clearpage
\renewcommand{\area}{\hyperref[part:analytic]{\color{slate}Chapter 3\quad Stationary measures for analytic systems}}
\part{Stationary measures for analytic systems}\label{part:analytic}

We return to base two. We prove Theorems~\ref{line:th:analytic}
and~\ref{plane:th:analytic} under \eqref{cut:forward}. First identify
the cases already covered by the similarity theorem. Then we work
with two choices of analytic domain in a single proof. The
construction of the local comparisons depends on the domain.
Their use in estimating returns does not.

\section{Interval coordinates and a periodic criterion}\label{line:sc:first}

Assume \eqref{line:eq:hyp} in this section.

\subsection{Products, charts and inverse radii}

There is a fixed convex complex neighborhood of $I$ on which all
generators are holomorphic, univalent, strictly contracting
and preserve the neighborhood. One may take a small tube
about $I$, since after a possible sign change the derivative
of each generator has real part bounded below by a positive
constant there. Decrease $\sigma$ and increase $\rho<1$
to allow the same Lipschitz bounds there, including
$|W(z)-W(w)|\ge\sigma^{|W|}|z-w|$. Summing the chain
rule for $W''/W'$ gives a uniform bound for this
logarithmic derivative and hence uniform distortion.
On smaller fixed tubes, Cauchy's estimates bound the
derivatives of a product of every fixed order $k\ge1$ by
a constant times $\|W'\|_I$. We write $\|\cdot\|_I$ for
the supremum norm on $I$.

Write $s_P=\|P'\|_I$. The estimates on a fixed slightly
smaller tube include, for a product of length $b$,
\begin{equation}\label{line:geo}
  \sigma^b\le s_P\le\rho^b,\qquad
  \sigma^b|x-y|\le |P(x)-P(y)|\asymp s_P |x-y|,\qquad
  |P''/P'|\lesssim1.
\end{equation}

For the two-sided comparison, after division by $P'(x_0)$
at any fixed $x_0\in I$ the derivative is positive and
bounded below on $I$. Its derivative in turn is uniformly
bounded on a smaller tube, so one can integrate on segments.
A disk of radius $c\,s_P$ about $P(x)$ for $x$ in a further
smaller tube is contained in the preceding image. This follows
from univalence and the lower distance bound on its boundary.

We also need limits under \emph{left} extension. Center a product
$V$ at $x_0$ by subtracting $V(x_0)$ and dividing by $V'(x_0)$.
For $V_j=f_{i_j}\cdots f_{i_1}$ the logarithm of the normalized
derivative, zero at $x_0$, is
\[
 \sum_{k=1}^{j}\left(\log f_{i_k}'(V_{k-1}(z))
                    -\log f_{i_k}'(V_{k-1}(x_0))\right),
 \qquad V_0=\id .
\]
These complex logarithms are natural. Each summand is
$O(\rho^{k-1})$. The normalized charts converge uniformly with
error $O(\rho^j)$, including their derivatives of any fixed order
on smaller tubes. All the charts have the same two-point bounds
up to uniform factors. In particular repeating a single map $g$
and taking its fixed point as $x_0$ gives a univalent real chart
$h$ satisfying $h g=\lambda h$, where $\lambda=g'(x_0)$.
The same argument works with either sign of $\lambda$.

\subsection{When a single change of variable straightens the family}
\label{line:sc:straight}

Suppose a bi-Lipschitz change of variable $h$ on $I$ satisfies
$h f_i=S_i h$, where $S_i$ are contracting similarities of
the line, with either orientation allowed. Equality of the
products on $I$ is equivalent to equality of the corresponding
similarities, since they are determined by their restrictions
to $h(I)$. The coding is transported by $h$. By applying the
two-point bounds to the endpoints, the absolute slope of $S_w$
is comparable to $s_{f_w}$ with constants independent of $w$.
Thus $R$ is identical in the two systems, and so is $\chi$,
by taking expectations of logarithms, dividing by $n$ and using
distortion. The attractor has more than one point, so its affine
span after the change of variable is the line. Apply the
similarity formula of Theorem~\ref{sim:ordinary} with the two invariant subspaces
$0$ and $\R$. This proves Theorem~\ref{line:th:analytic} in the
straightenable case. Alternatively, the sequence of negative
log slopes has equivalent joint and independently spliced laws
at the cut by Lemma~\ref{cut:le:cuts} and passage to a factor, so
\cite[Theorem~1.1]{DC} applies with gap zero.

The need for a separate argument is already visible in the
middle-thirds Cantor measure. For the two equiprobable maps
$x/3,(x+2)/3$, the dimension is $1/\log 3<1$, yet every product
of length $m$ has derivative $3^{-m}$. At any resolution this
reading carries zero bits. With arbitrary affine maps, the
derivative of a product depends only on the letter counts. After a nonlinear change of variable that statement
is no longer automatic. The following substitute uses no
regularity of the conjugacy beyond the two distance bounds.

\begin{prop}[A derivative obstruction]\label{line:p:obstruction}
Suppose $h$ is a common bi-Lipschitz coordinate as above and let
$a(P)$ be the absolute slope of the similarity corresponding to
a product $P$. Put
\[
        b(P,x)=\log |P'(x)|-\log a(P).
\]
For all products $P,Q$ of possibly different lengths and $x\in K$,
\begin{equation}\label{line:eq:deviation}
       |b(P,x)-b(Q,x)|\le C\,|Px-Qx|.
\end{equation}
Fix $x\in K$. Let $G$ have any law on length-$m$ words and let
$\mathcal A$ be a spelling label such that the possible values of
$Gx$ given the label have diameter at most $2^{-L}$. Then
\begin{equation}\label{line:eq:angle-cost}
   \HH(\lfloor 2^L \log|G'(x)|\rfloor\mid\mathcal A)
                \le |\Lambda|\log(m+1)+O(1).
\end{equation}
The constants are independent of $m,L,x$, the label and the law.
\end{prop}

\begin{proof}
The secant comparison gives $|b(P,x)|=O(1)$ uniformly on $I$.
By distortion all $b(P,\cdot)$ have a common Lipschitz bound $C$.
At a fixed point $z$ of $P$ we have
$b(P^k,z)=k b(P,z)$, so $b(P,z)=0$.

Choose $A$ to be a long prefix of an address of $x$, so
$x\in A(I)$ and $\diam A(I)\le\delta$. The product $AP$ has
a fixed point in $A(I)$. Therefore
\[
          |b(A,Px)+b(P,x)|=|b(AP,x)|\le C\delta .
\]
Do the same for $Q$ with the \emph{same} prefix $A$. Subtraction
gives $|b(P,x)-b(Q,x)|\le 2C\delta+C|Px-Qx|$. Letting
$\delta$ decrease to zero proves \eqref{line:eq:deviation}.
For \eqref{line:eq:angle-cost}, there are at most $(m+1)^{|\Lambda|}$
letter-count vectors. Each fixes $a(G)$. Within a label and one
such vector the log derivatives lie in an interval of length at
most $C2^{-L}$, hence meet at most $\lceil C\rceil+2$ grid cells.
\end{proof}

\paragraph{A test using short tails.}
Algom, Ben Ovadia, Rodriguez Hertz and Shannon
\cite[Theorem~5]{ABRS} study smooth conjugacy to pseudo-affine
systems under a prescribed multiplier law on all words of a
two-generator family. Here analyticity lets us test a single
sequence of powers with one tail per letter, allowing overlaps
and different contraction ratios.

\phantomsection\label{line:periodic-proof}
We prove Proposition~\ref{line:p:periodic}. Recall that $P_i=f_i$
if $f_i(c)\ne c$, and $P_i=u f_i$ otherwise, with $u(c)\ne c$.

\begin{proof}
Under the first condition, at a fixed point the absolute
multiplier equals the absolute slope in the common coordinate
by the proof of Proposition~\ref{line:p:obstruction}. Hence the
quotient in \eqref{line:eq:periodic} equals $a(P_i)$ for \emph{all}
$n$.

Conversely let $h$ linearize just $g$ as above, with $h(c)=0$
and $h g=\lambda h$, $\lambda=g'(c)$. Fix a tail $P=P_i$.
We have $P(c)\ne c$. The fixed points $x_n=x_{n,i}$ satisfy
$h(x_n)=\lambda^n h(Px_n)$. Consequently $x_n\to c$, and
$x_n\ne c$ by injectivity. At these points the chain rule gives
\[
    \frac{|(g^n P)'(x_n)|}{|\lambda|^n}
              =\left|\frac{(hP)'(x_n)}{h'(x_n)}\right|.
\]
This test also works with a weaker recurrence hypothesis. Write
$M_n$ for the left side. It suffices that for each $N$ some
$m>n\ge N$ satisfy $M_m=M_n$. To see the distinction, put
$y=h(x)$ and $Q=hPh^{-1}$. The fixed point equation in this
coordinate is $y=tQ(y)$ with $t=\lambda^n$. At $(t,y)=(0,0)$
the derivative of $y-tQ(y)$ in $y$ is one. Thus the solution
$y(t)$ is analytic at zero, with $y'(0)=Q(0)\ne0$. It agrees
with $h(x_n)$ for large $n$. Since $Q'$ is nonzero,
$M_n=|Q'(y(\lambda^n))|$ is the restriction of an analytic germ.

If the germ is nonconstant, its first nonconstant term gives
\[
 M_n=D+a\lambda^{kn}+O(|\lambda|^{(k+1)n}),
 \qquad D>0,\quad a\ne0,\quad k\ge1 .
\]
Consequently $|M_n-D|$ is eventually strictly decreasing, and
\[
       \frac{M_{n+2}-M_{n+1}}{M_{n+1}-M_n}\longrightarrow\lambda^k .
\]
The sign matters for a reversing generator. Repeated pairs
arbitrarily far out therefore force a constant germ. Since
$y'(0)\ne0$, $Q'$ is constant near zero, hence on $h(I)$
by analyticity. This argument uses a neighborhood even when
$c$ is an endpoint.
Integration gives $hP=m_P h+b_P$, $m_P\ne0$.
This applies to $u$ itself. Whenever $P_i=u f_i$, cancel the
affine map corresponding to $u$. Thus $h$ works for every
generator. The absolute slopes are less than one by taking
derivatives at the individual fixed points. The analytic
coordinate is bi-Lipschitz by compactness.
\end{proof}

The ratio on the left of \eqref{line:eq:periodic} always converges,
as the proof shows. The test requires exact repetition. It
uses finitely many families of words, with no bound on the
lengths one must inspect.

Proposition~\ref{line:p:obstruction} rules out the nearly full entropy
in \eqref{joint:angle} for $m=O(L)$ even after arbitrary changes to the
word law. Section~\ref{line:s:fine} constructs that experiment in the
other case. We henceforth assume that there is no simultaneous
analytic affine coordinate in the proof for projections.

For the holomorphic problem we must first decide when there
is a real invariant curve. We return to the interval model
in Section~\ref{joint:information}.

\section{Linearization and real multipliers in the plane}\label{plane:s:real}

We now assume the hypotheses of Section~\ref{plane:s:opening}.
We prove Theorem~\ref{plane:thm:real} before reducing the two
dimension problems to convenient coordinates.

Use any generator as a biholomorphic map of $\Omega$ onto a
bounded domain. The conjugated images are still relatively compact,
by continuity on the compact closures of the original images.
The multipliers, equality of products and the two alternatives
in Theorem~\ref{plane:thm:real} are unchanged. Thus we may suppose
$\Omega$ bounded. Write $\ph_i=f_i$, $\ph_{uv}=\ph_u\circ\ph_v$.

\begin{lem}\label{plane:lem:coord}
Products tend to zero in diameter exponentially in the word length.
Every nonempty word $f$ has a unique attracting fixed point $x$ in
$\Omega$. There is a bounded injective holomorphic function $h$ on
$\Omega$ with
\[
               h(x)=0,\quad h'(x)=1,\quad h f=\lambda h,
               \qquad \lambda=f'(x).
\]
Here and below a word can also denote its map.
On each compact subset of $\Omega$, for every product $g$, the
quantities $|g'|$ and $|g''/g'|$ have uniform upper bounds.
The same conclusions about compact subsets hold after conjugacy by $h$.
\end{lem}

\begin{proof}
Write $K_0=\bigcup_i\overline{\ph_i(\Omega)}$. For some $\eps>0$, for every $x\in\Omega$ the maps
\[
       z\longmapsto\ph_i(z)+\eps(\ph_i(z)-\ph_i(x))
\]
take $\Omega$ into $\Omega$. Indeed $K_0$ is a positive distance
from the complement and the domain is bounded. Follow a given orbit
by composing these maps, using the current point of the original
orbit for $x$ at each step. The modified composition has the same
final value at the initial point and its derivative at the initial point is multiplied
by $(1+\eps)^n$. The modified map is bounded by a constant independent
of the orbit. Put $r=(1+\eps)^{-1}$. By Cauchy's estimate on a disk
of fixed positive radius about each point of a compact subset,
products of length $n$ have derivatives $O(r^n)$ on
each compact set. Any two points in $K_0$ can be joined by paths of
bounded length in a larger fixed compact subset of $\Omega$, by a
finite disk cover and connectedness. Applying the derivative estimate
after the first map to act proves the diameter assertion. The nested
compacta $\overline{f^n(\Omega)}$ therefore give the unique fixed point,
and the derivative bound on iterates gives $|\lambda|<1$.

For completeness, take $|\lambda|<b<\sqrt{|\lambda|}$.
On a sufficiently small disk about $x$ we have
$|f(z)-x|\le b|z-x|$. Taylor's estimate shows that the differences of
successive functions $\lambda^{-n}(f^n(z)-x)$ are bounded by a constant
times $(b^2/|\lambda|)^n$. Their limit gives the stated equation
locally and is injective on a smaller disk. For a single sufficiently
large $n$, $f^n(\Omega)$ lies in a compact subset of that disk. The
formula $\lambda^{-n}h(f^n(z))$ extends the coordinate to the whole
domain and proves boundedness and injectivity.

Finally write $P_g=g''/g'$. The identity
$P_{gf}=(P_g\circ f)f'+P_f$ and the derivative bound give a geometric
series on compacta. The conjugated maps also have relatively compact
images in a bounded domain, so the same proof applies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{plane:thm:real}]
Suppose all multipliers are real. Choose any nonempty word $f$ and use
Lemma~\ref{plane:lem:coord}. Write $D=h(\Omega)$, so that in this coordinate
$f(z)=\lambda z$ with $\lambda$ real. We keep the same notation for
all conjugated products. If $x_n$ is the fixed point of $f^n g$, then
$x_n=\lambda^n g(x_n)\to0$ by boundedness. Consequently
\begin{equation}\label{plane:eq:test}
 g'(0)=\lim_{n\to\infty}\frac{m(f^n g)}{\lambda^n}\in\R,\qquad
 g'(w(0))=\frac{(gw)'(0)}{w'(0)}\in\R
\end{equation}
for all $g,w$. The orbit $\mathcal O=\{w(0)\}$, including $0$, is
relatively compact in $D$. There is a word $b$ with $b(0)\ne0$, and at
each $w(0)$ the distinct points $w(\lambda^n b(0))$ accumulate.

If $v''(0)=0$ for all words $v$, differentiating $gw$ twice shows
$g''(w(0))=0$ for every $g,w$. By the identity theorem all maps are
affine, with real slopes by \eqref{plane:eq:test}. Otherwise fix a word $v$
with $v''(0)\ne0$. For $y\in\mathcal O$ the numbers
\[
        \frac{v'(\lambda^n y)-v'(0)}{\lambda^n}
\]
are real by \eqref{plane:eq:test}. Taking the limit shows that
$\mathcal O$ lies on the line $L=\{y:\im(v''(0)y)=0\}$.

Take the union $S$ of the components of $L\cap D$ meeting $\mathcal O$.
There are only finitely many, since $\overline{\mathcal O}$ is compact
in $D$ and a disk in $D$ meets at most one such component.
This union is relatively closed in $D$, as $L\cap D$ is relatively
closed and every component is closed in $L\cap D$.
On any one of the selected intervals and for each generator $g$, the
real-analytic function $\im(v''(0)g(y))$ has zeros accumulating
inside the interval. Hence it vanishes identically on that interval.
The image is connected, lies on $L$ and meets $\mathcal O$, so it lies
in $S$. Thus $h^{-1}(S)$ is the required curve. This step avoids
any continuation across missing portions of $L$.

Conversely a homothetic coordinate makes every multiplier real.
A relatively closed invariant curve contains the fixed point of each
word by iteration of any of its points. At the fixed point multiplication
by $m(u)$ preserves the real tangent line. This also forces $m(u)\in\R$.
\end{proof}

\begin{ex}\label{plane:ex:common}
The assumption about common fixed points is necessary. On the unit disk
take $z/3$, $z/3+z^2/12$ and $z/3+iz^2/12$. All are injective strict
contractions with relatively compact images. All multipliers are positive.
Any affine coordinate would have to linearize $z/3$, and comparison of
Taylor coefficients forces that coordinate to be affine. An invariant
curve closed in the disk would contain $0$ and, by iterating $z/3$,
would lie on its tangent line there. For a unit direction $e$ of this
line the last two generators require both $e$ and $ie$ to be real,
which is impossible.
\end{ex}

By exponential decay, each infinite sequence gives one point
in the nested compact images. This gives a continuous coding map
with compact image $K$, invariant in the sense $K=\bigcup f_i K$.
The orbit of the fixed point of any one letter is dense there.
There are at least two such fixed points, and iterating a letter
on the other point gives infinitely many distinct points. Each
point of $K$ is accumulated by others by applying longer and
longer prefixes of its address to $K$.

\section{Holomorphic coordinates and the affine cases}\label{plane:s:reduction}

On the compact attractor a coordinate is bi-Lipschitz, by
continuity and nonvanishing of its divided differences, including
on the diagonal. In a product derivative the change occurs only
at the two ends. Hence pressure is unchanged and the single-step
log derivative changes by a coboundary of mean zero. Equality of
maps is also unchanged. For case III we can now apply the
stationary formula of Theorem~\ref{sim:ordinary} on the affine span,
which is the plane. Every real subspace is invariant under the
orthogonal parts $\pm\mathrm{id}$. For the set formula use
\cite[Theorem~1.3]{GW} at order zero, or the argument with
two block laws in Appendix~\ref{alt:plane}. This proves both
assertions in case III.

\paragraph{Computing the seven-map example.}
Here is a way to read the obstruction in
Example~\ref{plane:ex:seven} directly from the formula.
On the six rectangular digits take the uniform independent law.
Its full rate is $\log 6$ and $\chi=\log 3$.
For distinct real lines $U,V$ through zero, the two quotient
maps determine the full map, since its values are determined
modulo both lines. Hence $R_U+R_V\ge\log 6$. Given $V$, take
for $U$ either coordinate axis different from $V$. Then
$R_U\le\log 3$, so
\[
           1+\frac{R_V}{\log 3}\ \ge\
           1+\frac{\log 2}{\log 3}=\frac{\log 6}{\log 3}.
\]
The zero and full subspaces give the same lower bound.
This law is also admissible for the seven maps, with probability
zero on the extra digit. Conversely, for \emph{every} stationary
law on the seven maps the quotient by the horizontal axis sees
only two digits, and has rate at most $\log 2$. This identifies
both an optimizing law and an obstructing quotient. The pressure
zeros for the two systems differ because the word counts are
$6^n$ and $7^n$ while every derivative has modulus $3^{-n}$.

\paragraph{The scalar cases.}

In cases I and II, use Lemma~\ref{plane:lem:coord} to linearize
a word $f$ with nonreal multiplier if $d=2$, and any one generator
if $d=1$. Write $f(z)=\lambda z$, $0<|\lambda|<1$, so $0\in K$.
When $d=1$ rotate the coordinate so $K\subset\R$. Indeed
$\lambda$ is real and the sequence $\lambda^j x$ approaches the
fixed tangent direction for every $0\ne x\in K$. By reflection
the maps are real on real neighborhoods of points of $K$,
since $K$ has no isolated points. Take a large block length
$h=r|f|$ with $\lambda^r$ nonreal if $d=2$.
The linear word $f^r$ is one blocked letter. We use $f,\lambda$
again for that word and its multiplier. Blocking preserves $K$ and
multiplies pressure by $h$ since products are still counted as maps.

We may thus take $I$ the closure of a bounded connected open
neighborhood of $K$ with $0$ in its interior. There are fixed nested
slightly enlarged domains, each mapped by every letter into the
interior of $I$, on which we have the following bounds. With
$s_A=\|A'\|_I$, $L(A)=-\log s_A$,
\begin{equation}\label{plane:eq:geom}
 \sigma^{|A|}\le s_A\le\rho^{|A|},\qquad
 |A(z)-A(w)|\asymp s_A|z-w|,\quad |A''/A'|\le C ,
 \qquad 0<\sigma<\rho<1 .
\end{equation}
Each letter has Lipschitz constant at most $\rho$ and lower
Lipschitz constant at least $\sigma$ there, adjusting these constants.
One obtains exponential decay before blocking by slightly dilating
at the successive points of an orbit and using Cauchy's estimates.
After blocking, sum the logarithmic derivative chain rule on fixed
compacta. Normalize at zero and take limits of the univalent maps.
The limits are univalent since their derivative at zero is one,
giving the two-point bounds by compactness of the secant quotients.
See \cite[Section~1]{CM} for details. We can replace $\|A'\|_K$ by
$s_A$ in the pressure. In particular
$L(AB)=L(A)+L(B)+O(1)$ uniformly.

In choosing the nested domains one may start with any bounded
connected neighborhood of $K$ compactly contained in the
coordinate domain and take a finite number of small enlargements.
Exponential shrinking sends each enlarged compact set inside
the first neighborhood for all sufficiently long words, because
each image meets $K$. The secant estimates give the corresponding
exponential upper bounds on Lipschitz constants. For $d=2$ there
are arbitrarily large $r$ with $\lambda^r$ nonreal, since two
successive powers cannot both be real. We retain every spelling as a letter. The two
rates $R,\chi$ are multiplied by $h$, and the new source satisfies
the same conditions by Lemma~\ref{cut:le:cuts}.

Suppose the blocked system admits a common affine coordinate,
even just on the smaller connected domain. The coordinate
takes the linear word $f$ to an affine contraction. Centering
at its fixed point, its Taylor series intertwines $\lambda z$
with itself and is therefore linear. In case I the rotations
have no common invariant line, and the attractor spans the
plane. In case II we work on the invariant line, on which
equality of products still detects equality as maps. The similarity formula gives Theorem~\ref{plane:th:analytic} in both
affine cases. The argument for sets below also covers these
systems.

\subsection{How close can distinct products be?}\label{plane:s:example}

Given any positive sequence $(\epsilon_m)_{m\ge1}$ we construct
a free system for which the minimum distance between distinct
length-$m$ products on the closed unit disk is less than $\epsilon_m$
for every sufficiently large $m$. Following the sparse digit
construction in \cite[Section~13]{AO}, related to \cite{Ba,BK},
take $n_1=3$ and integers $n_{j+1}\ge 2n_j$ so large that
\[
        2\cdot 3^{-n_{j+1}}<\min_{1\le m\le n_j}\epsilon_m .
\]
Put
\[
       u=\sum_{j\ {\rm odd}}3^{-n_j},\qquad
       v=\sum_{j\ {\rm even}}3^{-n_j},\qquad
       f_a(z)=(z+a)/3\quad(a=0,1,u,v).
\]
The numbers $1,u,v$ are linearly independent over $\mathbb Q$.
Indeed in an integral relation the tail past $n_j$ multiplied by
$3^{n_j}$ would be an integer tending to zero. Successive vanishing
tails force the two coefficients to vanish. In a fixed length
product each of the three translation coefficients has a finite
base-three expansion using only zeros and ones. These expansions
recover the word, and slopes distinguish lengths.

For large $m$ let $j$ be least with $n_j\ge m$. The stream $a$
of parity opposite to $j$ has tail at positions $\ge m$ at most
$2\cdot 3^{-n_{j+1}}$. Compare the word with first digit $a$ and
all remaining digits zero to the word with first digit zero and
remaining digits given by the truncation of $a$ before position $m$.
The slopes coincide and the translations differ by less than
$\epsilon_m$.

Add one letter
\[
                      G(z)=c+i t(z+z^2/10)
\]
with $c,t\in(0,1/10)$ algebraically independent over $\mathbb Q(u,v)$.
All five letters map the closed unit disk strictly inside itself.
The last is univalent there by the two-point difference formula,
with derivative of strictly positive imaginary part and modulus
at most $0.12$. There is no common fixed point. There is also no
simultaneous holomorphic affine coordinate. For $f_0$ such a
coordinate, after translation at zero, would satisfy $h(z/3)=h(z)/3$,
so its Taylor expansion would be linear, impossible for $G$.

An equality of products is a polynomial identity in $c,t,z$ over
$\mathbb Q(i,u,v)$. Setting $t=0$ distinguishes a product containing
$G$ from a product without it. If both contain $G$, the resulting
polynomials are $A(c)$ and $B(c)$ for the two outer linear words,
possibly empty. Thus $A=B$ and their spellings agree. Cancel this
prefix and the first $G$ at the actual parameters by injectivity
and repeat. This proves freeness. The four original letters give
$P(1)\ge\log(4/3)>0$, while $4/9+0.12^2<1$ implies
$P(2)<0$. Hence Theorem~\ref{plane:t:formula} gives the dimension
$s_*$ strictly between one and two, despite the prescribed distances.

\section{A common information bound}\label{joint:information}
We now have two analytic models for the remaining measure problem.
In both we assume that there is no common analytic affine
coordinate. We use the following conventions until the conclusion
of the measure proof.
\begin{itemize}
\item In the interval model take $I=[0,1]$, $d_0=1$ and use
\eqref{line:geo} on a complex tube. In the holomorphic model
take the blocked alphabet of Section~\ref{plane:s:reduction},
still denoted by $\Lambda$, and use \eqref{plane:eq:geom}.
Here $I$ is the compact complex neighborhood specified there.
In case I put $d_0=2$. In case II put $d_0=1$ and retain the
complex neighborhood even though the points lie on a line.
\item In either model $s_P=\|P'\|_I$, $P_b=f_{W_b}$, and $Y_i$
is the point coded from time $i$. Grids of points have $d_0$
real coordinates. Estimates on a function use the supremum on
$I$. We refer to \eqref{line:geo} and \eqref{plane:eq:geom}
together as the distortion bounds. In particular on the
appropriate fixed enlargement
\begin{equation}\label{joint:geometry}
 \sigma^{|P|}\le s_P\le\rho^{|P|},\quad
 |P(z)-P(w)|\asymp s_P|z-w|,\quad |P''/P'|\lesssim1,
 \qquad 0<\sigma<\rho<1.
\end{equation}
\end{itemize}
The exact projection-entropy identity and the following profile
estimate will be used for both models.

Write $D=\dim\mu$ and $s=D\chi$. By \cite[Theorem~2.8]{FH}
the coding is exact dimensional with
$s=\MI(A_0;Y_0)-\MI(A_0;Y_1)$. Exact dimensionality applies
to the blocked system by Lemma~\ref{cut:le:cuts}. For $d_0=1$
we can work with the ambient complex system for this assertion
and then use that the measure is supported on a line. As in
\cite[Section~2]{QB},
\begin{equation}\label{joint:tel}
       \MI(W_b;Y_0)=bs+\MI(W_b;Y_b),\qquad
       \MI(W_b;Y_b)\le \HH(W_b)-b h_p=o(b),
\end{equation}
where $h_p$ is the source entropy rate. Indeed the increment
when revealing $A_i$ is
$s+\MI(W_{i+1};Y_{i+1})-\MI(W_i;Y_i)$ by invertibility.
The upper estimate uses the reverse chain rule
$\HH(W_b\mid A_{\ge b})=b h_p$. Since $Y_0=P_bY_b$,
$\MI(W_b;Y_0)\le\HH(P_b)+\MI(W_b;Y_b)$ and $s\le R$.

For $[x]_j=\lfloor2^jx\rfloor$ coordinatewise put
$H_j(X)=\HH([X]_j)$. We have
\begin{equation}\label{joint:profile}
 H_j(Y_0)=Dj+o(j),\qquad H_{v+L}(Y_0)-H_v(Y_0)\le DL+o(L)
                         \quad\text{uniformly in }v\ge0 .
\end{equation}

The first assertion follows from exact dimensionality.
For $Y\sim\mu$ the level-$m$ cell containing $Y$ lies in a ball
of radius $2\sqrt{d_0}\,2^{-m}$ about $Y$. The expected ratio
of the mass of this ball to the cell mass is bounded by a
constant, by summing over neighboring cells. Hence the cell
information divided by $m$ converges to $D$ in probability.
The tail above $t>d_0$ is $O(2^{(d_0-t)m})$ by bounded support,
giving convergence in mean. For the second assertion take
$b=\lfloor L/\chi\rfloor$, use \eqref{joint:tel} and condition
on $W_b$. By \eqref{joint:geometry} the remaining entropy costs
at most $H_v(Y_b)+O(1)+d_0\E(L+\log s_{P_b})_+$. The last term
is $o(L)$ by distortion and the ergodic theorem. All conditional
grid entropies refer to the indicated cell labels.

It remains to show $R\le s$ if $D<d_0$. We assume this strict
deficit from now on in the measure argument. A report is a
function of a spelling. Its accuracy is at most $r$ if all
products in any one fibre have diameter at most $r$ in the
supremum norm on $I$.

\section{Reading a function at exponential accuracy}\label{line:s:exp}

\subsection{The interval test}
We first treat the interval model. The next step uses a bounded-degree polynomial near the last few
letters of the word. Its value at one point of the attractor is
known to carry little new information. Testing the polynomial after
each of a \emph{fixed finite list} of prefixes will give the same
conclusion for all its coefficients.

\begin{prop}\label{line:p:rough}
For each fixed $C_*>0$, words of length $n$ admit reports of
accuracy at most $2^{-C_* n}$ and entropy at most $ns+o(n)$.
\end{prop}

\begin{proof}
Fix a small $\delta>0$ and split
$P_n=GB$ where $B$ consists of the last $\lfloor\delta n\rfloor$
letters. Take $a=B(0)$ and $b=C_4 s_B$, where $C_4$ ensures that
$\psi=(B-a)/b$ maps a fixed enlargement of $I$ into the disk
of radius $1/2$. Put
\[
 j=\lfloor-\log s_G\rfloor,\quad l=b\,2^{-j},\quad
 v=\lfloor G(a)/l\rfloor,\quad R_0=(\text{spelling of }B,j,v).
\]
Both $\psi$ and $l$
are determined by $R_0$. Put $r=\lfloor n\chi\rfloor$ and
$m=\lceil(C_*+2)n\rceil$. Then $|Y_0-lv|\le C_5 l$ and
$\E|r+\log l|=o(n)$ by distortion and the ergodic estimate.
Comparing the two meshes gives
\[
          \HH(R_0)\le ns+\delta n\log|\Lambda|+o(n),\qquad
                     H_r(Y_0\mid R_0)=o(n).
\]
Here $j$ has $O(n)$ values, and given it and the inner word
the two labels $v,[Y_0]_r$ determine each other up to at most
$C_6 2^{d_0|r+\log l|}$ choices.

The normalized map $A(z)=(G(a+bz)-lv)/l$ is uniformly
bi-Lipschitz on the closed unit disk. Its Taylor polynomial $Q$
of a sufficiently large fixed degree $k$ approximates it there
with $C^1$ error $O_k(b^k)=o(2^{-m})$. Indeed apply Cauchy's
estimate to $(G-G(a))/s_G$ on a fixed disk about $a$.
The coefficients are bounded and $Q$ retains the two-point
bounds. They are real since $a\in I$.
Let $X=Q(\psi(Y_n))$. We have
\begin{align*}
 H_m(X\mid R_0)
 &\le H_{r+m}(Y_0\mid R_0)+o(n)\\
 &\le H_r(Y_0\mid R_0)+H_{r+m}(Y_0)-H_r(Y_0)+o(n)=Dm+o(n),\\
 H_m(X\mid Q,R_0)&\ge H_m(Y_n)-\MI(W_n;Y_n)-O(1)=Dm-o(n).
\end{align*}
The last inequality uses \eqref{joint:tel}. Given $Q,R_0$, the input
cells have bounded ambiguity from the output, by the two-point
bounds for $Q$ and $\psi$. The two labels are functions of $W_n$.

Thus $\MI_p(Q;[X]_m\mid R_0)=o(n)$. By \eqref{cut:transfer} this
also holds in the reference experiment with the same $W_n$
and an independent $Y_n$ of law $\mu$. We show in this
experiment that $H_m(Q\mid R_0)=o(n)$, where a polynomial
is observed by all its coefficient coordinates.

\paragraph{The finite table test.}

Let $U_h$ be independent uniform noise on $[0,h]$. Every sufficiently
long fixed interval of levels contains a $j$ where, with
$h=2^{-j}$, the law of $Y_n+U_h$ has total variation distance
at least $\gamma>0$ from its translate by $h$.
Indeed the differential entropy of the smoothed law is
$H_j(Y_n)-j+O(1)$, by conditioning on the cell for the upper
bound and recovering the cell to bounded ambiguity for the lower
bound. Doubling $h$ adds the information of the bit choosing
between these translates, at most their total variation distance
by splitting off the common part. Telescope and use
\eqref{joint:profile} with $D<1$.

Suppose $Q_0,Q_1$ are possible polynomials in the same report
and $P=2^u(Q_1-Q_0)$ has coefficient norm bounded above and
away from zero. There is a fixed finite table of words $J$
such that, for all large $u$, one table entry has a real test
$g$ satisfying
\begin{equation}\label{line:e:prefix}
 \|g\|_\infty\le C_7 2^{-u},\quad \operatorname{Lip}(g)\le C_7,\quad
 \left|\E\big[g(Q_1\psi J Y)-g(Q_0\psi J Y)\big]\right|
                      \ge c_7 2^{-u},\qquad Y\sim\mu .
\end{equation}
Use $k+1$ fixed distinct points of $K$. Interpolation on their
uniformly separated $\psi$-images makes $|P\psi|$ bounded below at
one, hence throughout the image of an enlarged compactum under
an appropriate fixed prefix $J$. Such prefixes can be chosen
before the experiment, one per interpolation point, by contraction.
Set $T=Q_0\psi J$ and $\beta=2^{-u}/s_J$. Its local inverse on
the image of a neighborhood of $I$ satisfies
\[
 S(x)=T^{-1} Q_1\psi J(x)=x+\beta w(x)+O(\beta^2),\qquad
 w(x)=s_J\frac{P\circ\psi\circ J(x)}{T'(x)} .
\]
The field $w$ is real, bounded away from zero and uniformly
Lipschitz on a slightly enlarged real interval.

Choose a good level with $\beta/h$ between two sufficiently
small fixed positive constants, possible by the bounded gap
of good levels. Smooth a total variation test first by the box
and then by a smooth kernel of radius a small fraction of $h$.
The resulting function $g_0$ satisfies
$\E[g_0(Y)-g_0(Y+h)]\ge\gamma/2$ with derivatives of orders
$j=0,1,2$ bounded by $O(h^{-j})$. Set
$H(x)=-\int_0^h g_0(x+t)\,dt$ and $a=1/w$. Then
\[
          (aH)(Sx)-(aH)(x)=\beta H'(x)+O(\beta h+\beta^2/h).
\]
Indeed $a$ is bounded Lipschitz and $H=O(h)$. The expectation
is bounded below by a positive multiple of $\beta$. Transport
$aH$ by $T^{-1}$, multiply by $s_J$ and extend with the same
uniform bounds on the supremum and Lipschitz constant. This proves
\eqref{line:e:prefix}. The constants and table depend on the lower
coefficient threshold but are independent of $u,n$.

\paragraph{Reading coefficient levels.}
Suppose $H_m(Q\mid R_0)\ge\alpha m$ on a subsequence.
Choose $u$ uniformly in $0,\ldots,m-e$ and, conditional on
$R_0,[Q]_u$, sample two independent polynomials. For some
fixed $b_0$, with probability bounded below their maximum
real coordinate difference is between $2^{-u-b_0}$ and $2^{-u}$.
Indeed the mean entropy after $b_0$ further levels is at least
$\alpha b_0-o(1)$ by telescoping for any fixed $e\ge b_0$.
Given the other sample and the bit indicating whether these
finer indices differ by at least two in some coordinate, the
first index has at most $3^a$ choices off this event and at
most $2^{ab_0}$ in all, with $a$ the coefficient dimension.
Choose $b_0$ large, then the table in \eqref{line:e:prefix}.

Now use a uniform independent choice from this table and
replace the independent input by $JY$ with $Y\sim\mu$ independent
of all choices. For a fixed entry $w$, split the true process
at $n$ and $n+|w|$. Condition the independent pieces on the
middle piece being $w$, an event of fixed positive probability.
Projecting to $(W_n,Y_n)$ gives $p_n\otimes w_*\mu$.
Consequently the table experiment, including the index $J$,
is uniformly absolutely continuous with respect to the true
experiment with an independent table index. By \eqref{cut:transfer}
and the bounded entropy of $J$ we have
\[
         \MI(Q;[Q\psi JY]_m,J\mid R_0)=o(m).
\]
Here and only here the observation is in this table experiment.
On a fixed positive proportion of pairs and table choices,
\eqref{line:e:prefix} applies, since the bounded initial levels have
vanishing probability. Replace the samples by their entire
conditional laws inside their level-$(u+e)$ children and round
the output to level $m$. Each expectation changes by at most
$C_8 2^{-u-e}$. Choosing $e$ sufficiently large forces total
variation distance bounded below between the two conditional
output laws. But the sum over $u$ of
\[
        \MI([Q]_{u+e};[Q\psi JY]_m,J\mid R_0,[Q]_u)
\]
is at most $e$ times the preceding information, by summing in
residue classes modulo $e$. By Pinsker's inequality the mean
distance from each child law to its parent law with $J$ given
tends to zero. This is a contradiction.

The conditional law of the coefficients given $R_0$ is
unchanged in all three experiments.
The report $(R_0,[Q]_m)$ locates $P_n$ with error $O_k(2^{-m})$
on $I$. Let $\delta$ tend to zero after minimizing the report
entropy for each $n$. This proves the proposition.
\end{proof}

\subsection{The test on a complex domain}
In cases I and II, for each $C_*>0$ there are reports of accuracy $2^{-C_* n}$
and entropy at most $ns+o(n)$. We explain precisely the changes
to \cite[Section~4]{QB}. That proof fixes a small proportion of
terminal letters, expands the remaining product on their image
and observes a polynomial $Q$ of bounded degree on the normalized
input $\psi(Y_n)$. The preliminary report $R_0$ consists of
spelling data, a scale and a location. In the lower bound for
the conditional entropy of the level-$m$ output, $m\asymp n$,
replace the fixed information cost by $\HH(W_n)-nh_p$.
Indeed, given $Q,R_0$, the input grid has bounded ambiguity,
and $Q,R_0$ are functions of $W_n$. Thus the lower bound is
$H_m(Y_n)-o(n)$, while the upper bound $Dm+o(n)$ uses
\eqref{joint:profile}. This gives
$\MI_p(Q;[Q\psi(Y_n)]_m\mid R_0)=o(n)$.
For the independent input use \eqref{cut:transfer} across one cut.
The finite table argument also replaces the input by $JY$ with
$J$ a random prefix from a fixed finite list and $Y$ independent
of law $\mu$. For each table entry $w$, split at $n,n+|w|$
and retain the middle word $w$, of fixed positive mass. This
realizes $p_n\otimes w_*\mu$ on the word and input. The table
is fixed before sampling these variables, so its finite mixture
is uniformly absolutely continuous as well. Apply \eqref{cut:transfer}
once to the full experiment. Giving the index $J$ costs $O(1)$.
The polynomial has at most exponentially many values.
These are the only changes. The separated input test in that
section uses \eqref{joint:profile} and the support, and the child-cell
information is summed under one fixed law before using its
sublinear bound. This proves the exponential assertion.

\section{Derivatives at many scales and localization}\label{line:s:fine}

We aim at a much smaller error, now in either model under $D<d_0$ and in the
absence of a simultaneous affine coordinate. On the interval call the family
\emph{projective} if an analytic change of variable with
nonvanishing derivative on a neighborhood of $I$ makes all
generators fractional linear. For the holomorphic measure proof
we use this term when the blocked generators are fractional
linear in the coordinate already chosen. No further change
of coordinates is assumed in this second application.

\begin{lem}\label{joint:le:exp}
For every fixed $a>0$ there are reports on length $n$ of accuracy
$2^{-2^{an}}$ and entropy at most $ns+o(n)$. In the projective
case one may report the exact product.
\end{lem}

We prove the lemma in Section~\ref{joint:sc:tree} together with an
estimate that can be summed over many refinements. The following
two constructions supply the geometric input.

\subsection{Producing variation in the log derivative}

This construction uses the absence of an analytic straightening
and the source assumptions. It needs no dimension deficit.

Put $\Theta_G(y)=\log|G'(y)|$ for $d_0=1$. For $d_0=2$
append the argument modulo $2\pi$, using dyadic cells also for
this coordinate. We shall use the derivative test
of~\cite[Section~5.1]{QB} with the following law of the words.

For every $\epsilon>0$ and all large $L$ there is a law on
words $G$ of length $m=O_\epsilon(L)$ with a spelling label
$\mathcal A$ such that
\begin{equation}\label{joint:angle}
       \inf_{y\in K} H_L(\Theta_G(y)\mid\mathcal A)
                                     \ge(d_0-\epsilon)L.
\end{equation}
Given the label all possible
$G(I)$ lie in a set of diameter at most $2^{-2L}$. The law uses only
a bounded number of independent pieces with original marginals,
and fixed positive-mass words selected from a fixed list.
In particular it is uniformly absolutely continuous with respect
to $p_m$.

\paragraph{A pair of words.}
For related nonlinearity tests in the study of Fourier decay see
Baker and Sahlsten~\cite{BS}. On the interval linearize any
generator $g$ by $h g=\lambda h$ as above. For a holomorphic
system take the linear letter of the blocked alphabet as $g$,
so $h$ is the identity. Put
$\mathcal P(F)=F''/F'$. Some letter $u$ has
$\Psi=\mathcal P(h u)-\mathcal P(h)\not\equiv0$, since otherwise
every $h f_i$ is affine in $h$. For an arbitrary outer product $A$,
\[
 \mathcal P(A g^j u)-\mathcal P(A g^{j-1}u g)
   \longrightarrow \Psi-(\Psi\circ g)g'
\]
locally uniformly, uniformly in $A$. Indeed
$\mathcal P(A g^k)\to\mathcal P(h)$ by bounded distortion
in the linearizing coordinate, and
$\mathcal P(hg)=\mathcal P(h)$. The limit cannot vanish
identically. Iteration would give
$\Psi=(\Psi\circ g^k)(g^k)'\to0$. Choose a small disk meeting
$K$ on which the limit is close to a nonzero constant. Fix $j$
large and append a common inner word $T$ carrying $I$ into that
disk. Thus
\[
                 L_0=g^{j-1}(g u)T,\qquad L_1=g^{j-1}(u g)T
\]
are words of the same length. On the interval
\[
               F_A=\Theta_{A L_0}-\Theta_{A L_1}
\]
is uniformly bi-Lipschitz on $I$. Indeed its derivative is the
preceding difference evaluated at $T(x)$, times $T'(x)/\ln 2$,
so has constant sign and modulus bounded above and away from zero.
For two distinct fixed $x_0,x_1\in K$, the distance between
$F_A(Px_i)$, $i=0,1$, is comparable to $s_P$ for every product
$P$. In the holomorphic model use the two-point test on the
real locus in case II and the simplex test in case I,
as in \cite[Section~5.1]{QB}. The uniform nonzero difference
on the small disk is precisely the nonlinearity input to
those tests.

On the interval this adjacent exchange actually characterizes
the absence of a common similarity coordinate. For the converse
suppose a coordinate exists. By Proposition~\ref{line:p:periodic}
choose an analytic one, $h$, and set $b=\log|h'|$. Since the
exchanged words have the same letter counts, the slopes in
that coordinate cancel, giving
\[
              F_A=b\circ A L_1-b\circ A L_0 .
\]
The Lipschitz constant tends uniformly to zero as the outer
length grows. This precludes a positive uniform lower bound.

Cut out the common outer and inner words and the two single
letters separately. Retain the two spellings shown. Their
probabilities are equal because $p(g)p(u)=p(u)p(g)$, and
their total mass is a fixed positive number. All the pieces
of a group $A L_i B R$ are sampled independently before
retention. This gives the fair bit even if the original length-two
marginal is asymmetric.

\paragraph{One entropy increment on the interval.}
Take $B$ of length $b_L=\lceil C_{10}L\rceil$ with its true
$p$-marginal, independent of a bounded real random variable $X$.
Choose $C_{10}$ so every such image has diameter at most
$2^{-3L}$. For any $x\in K$ and fixed $A$,
\begin{equation}\label{line:e:increment}
 H_L(X)\le(d_0-\delta)L\quad\Longrightarrow\quad
 \MI(B;[X+F_A(Bx)]_L)\ge c_\delta L .
\end{equation}
The estimate is uniform in the translation of $X$ and we will
only need random variables with range in intervals of length
$O(L)$.
Here is the relevant argument. Telescoping the differential
entropies of the box smoothings of $X$ as in
Section~\ref{line:s:exp} gives a positive proportion of levels
$u\in[1,L]$ with the translate by $2^{-u}$ separated from the smoothed law
by a fixed positive total variation distance. Indeed, writing
$h$ for differential entropy, we have $h(X+U_1)\ge0$ and
$h(X+U_{2^{-L}})\le H_L(X)-L+O(1)$. The sum of the $L$ gains
is thus at least $\delta L-O(1)$ and every gain is at most
the total variation distance, hence at most one. At such a level stop the prefix
$P$ of $B$ when $s_P$ first drops below $\beta 2^{-u}$ for
a small fixed $\beta$. The actual scale is comparable to this
threshold by \eqref{line:geo}. The difference $F_A(Px_1)-F_A(Px_0)$ has modulus
comparable to $\beta 2^{-u}$. An integer multiple of it with
multiplier $O(1/\beta)$ approximates $2^{-u}$ with error
$O(\beta 2^{-u})$. The residual costs $O(\beta)$ in total
variation after smoothing with the box. By the triangle inequality
the difference itself therefore has a fixed positive effect for
small fixed $\beta$. Choose a fixed continuation length $l$
so the two words approximating the vertices $x_i$ retain this
effect for every possible remaining input. Indeed a change of
$O(\rho^l s_P)$ costs $O(\rho^l s_P 2^u)$ after smoothing,
also for mixtures. Rounding at $L$ similarly costs $O(2^{u-L})$,
so omit the last bounded number of levels.

\paragraph{A discrete alternative.}
The useful levels above can also be found by a finite calculation.
Let $Y$ be integer valued with finite support. Use natural
logarithms in the following potentials, with entropies in bits.
For $d\ge1$ set
\[
 m_d(z)=\Pr(z-d<Y\le z),\qquad
 V_d(y)=\frac1d\sum_{i=0}^{d-1}\ln m_d(y+i),\qquad
 F_d(y)=\frac1d\sum_{i=0}^{d-1}\frac{m_d(y+i-d)}{m_{2d}(y+i)} .
\]
Use $V_d$ only on the support and assign zero to $0/0$ in $F_d$.
Sliding by one changes only the two boundary terms, so the linear
interpolant of $F_d$ is $1/d$-Lipschitz and takes values in $[0,1]$.
Pair the terms at $z=y+i$ and $z+d$ in $V_{2d}$. Apply
$\ln t\le t-1$ to $2m_d(z)/m_{2d}(z)$ and $2m_d(z)/m_{2d}(z+d)$.
Since $m_{2d}(z)=m_d(z-d)+m_d(z)$, averaging gives
\[
   \ln 2+V_d(y)-V_{2d}(y)\le F_d(y+d)-F_d(y).
\]
Now $\E V_1(Y)=-\HH(Y)\ln 2$ and $V_{2^L}\le0$. Thus
\[
  (L-\HH(Y))\ln 2\le
       \sum_{j=0}^{L-1}\E\bigl[F_{2^j}(Y+2^j)-F_{2^j}(Y)\bigr].
\]
Taking $Y=\lfloor 2^L X\rfloor$ produces bounded tests at a
positive proportion of levels $u=L-j$. Rounding costs at most
$O(2^{-j})$. In the preceding integer-multiple argument, telescope
the difference of this same test over successive translates.
At least one translated test detects the single step, and its
Lipschitz bound controls the residual and all continuation errors.
No bound on the diameter of the support enters this calculation.

For a pair of integer coordinates, use rectangular windows
and average over both phases. Double the first side and then
the second. At each doubling the calculation applies with the
other window fixed, since the two masses still sum to the
larger one. Each test has oscillation at most the reciprocal
side length for a unit move in that coordinate, by the same
boundary argument. The sum of the two families of differences
therefore dominates $(2L-\HH(Y))\ln2$ with the joint entropy,
even for dependent coordinates.

\paragraph{Passing from fixed cuts to stopping positions.}
This step applies to both models. For each prescribed length $l$
and each $\xi>0$, equation~\eqref{cut:tail} supplies $\kappa>0$
so that all length-$l$ continuations have conditional probability
at least $\kappa$ outside a set of prefixes of probability at
most $\xi$ at any deterministic prefix length. In both derivative
tests the prefix $P$ of a word of length $b_L=O(L)$ is stopped
when $s_P$ first drops below $\beta2^{-u}$.

By
bounded distortion, on decreasing $\sigma$ we have
$\sigma s_P\le s_{Pi}\le\rho s_P$ for each letter $i$. Write $J_u$
for the stopping length and $E_j$ for the event of a bad prefix
at deterministic length $j$. Each prefix is used by at most
$M_*=1+\lceil\log(1/\sigma)\rceil$ integers $u$. In particular
\[
 \sum_{u\ {\rm tested}}p(E_{J_u})
        \le M_*\sum_{j=0}^{b_L}p(E_j)\le M_*(b_L+1)\xi .
\]
This uses no absolute-continuity estimate at a random cut.

On the interval, at a detected level and a good stop, two continuations of
conditional probabilities at least $\kappa$ give uniformly
separated conditional laws of the smoothed rounded observation.
Pinsker's inequality thus gives a positive lower bound for the
conditional information in the next $l$ letters. Specifically,
at least one of the two laws is at half their distance or
more from the mixture, and smoothing is a common kernel.
For $q>(l+1)\log(1/\sigma)+1$, the stopped words with these
continuations are nested before the next stop in each residue
class modulo $q$. Leave room for the last continuation in $b_L$.
Choose $\xi$ so that $M_*(b_L+1)\xi$ is less than half the
number of detected levels. This is possible since the constant
in $b_L=O(L)$ is fixed independently of $\xi$. In each residue
class the chain rule bounds the sum of the conditional
informations by the left-to-right information obtained from
all of $B$. This proves \eqref{line:e:increment}.

\paragraph{Combining independent groups on the interval.}
Use a fixed number of independent groups of the form $A L_i B R$.
In each group $A,B,R$ are independent words of length $b_L$
with their original marginals, and $i$ is an independent fair
bit. Record $A,i,R$ in the label. To see why a bounded number
of groups suffices, fix $z_0\in K$ and form the coupled pair
\[
              Z_i=\Theta_B(R z_0)+\Theta_{A L_i}(B R z_0),
\]
so $Z_0-Z_1=F_A(BRz_0)$. Let $h_j$ be the mean conditional
level-$L$ entropy of the sum of $j$ selected terms, given
their labels. For independent sums $U,V$ with $j$ groups each,
the mean conditional entropy of $U-V$ is at most
$2h_{2j}-h_j+O(1)$. Indeed add a common third independent sum
to both terms and round on the lattice. The entropy of the
pair given its difference is at least the entropy of the third
sum up to $O(1)$, by also conditioning on $U,V$. Rounding
differences or sums before or after addition changes entropy
by $O(1)$. Also $h_{j+l}\ge h_j-O(1)$.

If $h_j<(d_0-\delta)L$ and $h_{2j}-h_j<\delta L/8$,
a positive proportion of labels give $U-V$ entropy below
$(d_0-\delta/2)L$. Given the old labels and $A,R$ of one
new group, compare
\[
 \MI(B;[U-V+Z_0-Z_1]_L)
        \le \MI(B;[U+Z_0]_L)+\MI(B;[V+Z_1]_L)+O(1).
\]
This follows by conditional independence given $B$ and bounded
rounding error. The left side on that positive proportion is
at least $c_{\delta/2}L$, by \eqref{line:e:increment}. The right side
averages to $2(h_{j+1}-h_j)+O(1)$.
Since $h_{2j}\ge h_{j+1}-O(1)$, for each fixed $\delta>0$
there is a gain bounded below by a positive multiple of $L$
upon doubling as long as $h_j<(d_0-\delta)L$. The entropy of
any fixed number of these terms is at most $L+O_j(\log L)$
by the range bound. Taking $\delta=\epsilon/2$ yields a bounded
number of groups with $h_j\ge(d_0-\epsilon/2)L$ for large $L$.
The sum represents the log derivative of the concatenation
up to a known shift and an $O_j(2^{-3L})$ error.
For the $R$ terms evaluate at the next $A z_0$, or at the known
argument $y$ for the last one. For the others use the displayed
$Z_i$, appealing to distortion on a neighborhood and the small
diameters. The outermost $A$ localizes the image. This proves
\eqref{joint:angle}, uniformly in $y$. Only a bounded number of
independent pieces and fixed positive-mass restrictions were
used. Uniform absolute continuity follows from
Section~\ref{cut:sc:cuts}.

\paragraph{The holomorphic test.}
In the real-curve case we use the same scalar increment on the
real support. In the planar case the two coordinates of the
logarithmic derivative are needed. For the smoothing and simplex
estimates we use \cite[Section~5.1]{QB}, with the fair bit and
the deterministic-cut estimate just proved. In the corresponding
$d_0$-dimensional test, $b_L$ again leaves room for a final
continuation of length $l$.

The next $l$ letters realize a simplex of translations.
For $q>(l+1)\log(1/\sigma)+1$, the stopped words with these
continuations are nested before the next stop in each residue
class modulo $q$. Leave room for the last continuation in $b_L$.
The set of levels with a detectable translation has a fixed positive
proportion, by the smoothing calculation in that section.
Choose $\xi$ small after that proportion and the continuation
length, then use $\kappa$ on the remaining stops. This gives
the same positive linear information increment. The doubling
of the number of independent groups and the alternating
coupling there require only this increment, and use a fixed
number of groups once $\epsilon$ is given. Hence the retained
mass is bounded below independently of $L$, and we have
\eqref{joint:angle} with a fixed bound on the number of cuts.

\subsection{Localizing all relevant differences}
Take $b\le N$ and consider all nonzero differences $F=P-P'$
of length-$b$ products. With $O$ a fixed connected open enlargement of $I$
inside the domain of the uniform estimates, write
\[
              b(F)=1+\log(\|F\|_O/\|F\|_I).
\]
For each $B_0$ we can find a constant $C_H$ such that for a
set of $H$ of length $\lceil C_H N\rceil$ of $p$-probability
at least $3/4$, simultaneously for all $b(F)\le2^{B_0 N}$,
\begin{equation}\label{joint:loc}
 F\circ H\ne0,\qquad |(F\circ H)'/(F\circ H)|\le1,\qquad
 |F(H(0))|\ge\|F\|_I\,2^{-C N b(F)}.
\end{equation}
The first two assertions hold on a fixed enlargement of $I$.
Only a fixed positive probability is needed.

Here are details of the zero estimates. Normalize $\|F\|_O=1$.
On a fixed finite connected cover of $I$ by overlapping disks, the
supremum on each small disk is at least $2^{-C b(F)}$ by
three circles, starting from a point realizing $\|F\|_I$.
Take radii $r,2r,4r,8r$ with the largest disks in $O$ and
successive centers along a chain spaced by at most $r$. The $r$-disk of the previous
center lies in the $2r$-disk of the next. Remove the zeros
in each $4r$-disk by Blaschke factors of the $8r$-disk.
Each factor there has modulus bounded strictly below one
on the $r$-disk, so the number removed is $O(b(F))$.
The quotient has modulus at most one and is zero-free in
the $4r$-disk. Harnack's inequality for the negative logarithm
of its modulus and the interior derivative estimate bound
that logarithm and its gradient by $O(b(F))$ on the $2r$-disk.
For the removed factors exclude disks of radius $2^{-C'N}$
around the zeros, with $C'$ as large as desired.
Off them the logarithmic derivative is
$O(b(F)2^{C'N})$ and the loss in log modulus is $O(C'N b(F))$.
There are at most $2^{C''N}$ disks in all, with $C''$
independent of $C'$. Take two continuations of fixed common
length with images of $K$ a positive distance apart.
At the beginning of each of $j=\lceil C_0N\rceil$ successive
trials, call a prefix good when both continuations have
conditional probability at least $\kappa$, chosen so the
expected number of bad trials is at most $j/16$.
With probability at least $7/8$ there are at least $j/2$
good trials. For any fixed doubled disk, one of the two
continuations misses that disk, by the lower distance bound
in \eqref{joint:geometry} if $C'$ is sufficiently large in terms of $C_0$.
The probability of never taking a missing continuation and
having at least $j/2$ good trials is at most $(1-\kappa)^{j/2}$.
Multiply the indicator of survival by $(1-\kappa)^{-1}$ at
each good trial to obtain a supermartingale. First choose
$C_0$ for a union bound over the disks, then $C'$, then
$C_H$ so that the entire enlarged image of $H$ is sufficiently
small. The cost $1/8$ is paid once before taking the union.
This proves \eqref{joint:loc}.

\paragraph{The projective improvement.}
On the interval, if $h$ is a simultaneous projective coordinate, then $b(F)=O(1)$
even when the products are measured in the original coordinate.
Shrink a tube on which $h$ is univalent and bi-Lipschitz.
Every conjugated product agrees with its fractional linear
expression on the image of this tube by the identity theorem,
so its pole avoids that image. Normalize each linear denominator
to have value one at $h(0)$. On the image of a smaller closed
tube the denominators are uniformly bounded above and bounded
away from zero, by separation from the possible poles including
the limiting pole at infinity. Clearing two denominators leaves
a polynomial of degree at most two. Equivalence of norms for
these polynomials on $h(I)$ and the smaller tube image, followed
by the two-point bounds for $h$, gives $\|P-P'\|_O\lesssim
\|P-P'\|_I$ for a fixed choice of $O$. This proves the claim.

For a holomorphic system already fractional linear, the same
proof uses $h=\id$. The poles avoid a fixed larger connected
neighborhood, and the two norms of the degree-two numerator
are equivalent. This again gives $b(F)=O(1)$.

\section{A summable estimate at remote scales}\label{joint:sc:tree}

We use either nonaffine model of the common information bound
and assume $D<d_0$. Take $S$ uniform on $[0,1)^{d_0}$ and independent of all letters.
Use $[x]^S_j=[x+S]_j$ and write $Z_j=[Y_0]^S_j$ under the true law.
Define
\begin{equation}\label{joint:ej}
            e_j=\HH(A_0\mid\past_0,S,Z_j)
                       -\HH(A_0\mid\past_0,Y_0).
\end{equation}
These numbers are finite and decrease to zero by martingale
convergence. This time the entire past is on the conditioning
side. Putting it on the information side could give infinite
information before and after subtracting the finite grid entropy.

\begin{prop}\label{joint:pr:tree}
Let $t=2^N$, $b\le N$, and $W=W_b$. Suppose $R_0$ is a report
of accuracy $2^{-t/2}$, and $\cC$ a partition of length-$b$
products with distances between different classes at least
$2^{-t^4}$. For every sufficiently small $\eta>0$ there are
events $B_-,B_+$ of probability at most $\eta$ each, independent
of $N,b,R_0,\cC$. For all large $N$ there is an event $A$
depending only on $W$ with
\begin{equation}\label{joint:good}
       A^c\subset B_-\cup\theta^{-b}B_+\cup
                        \{p_b(W)<2^{-a_0N}\},\qquad
                     a_0=2+\log|\Lambda|,
\end{equation}
and, writing $p_A=p(\cdot\mid A)$,
\begin{equation}\label{joint:treebound}
       \HH_{p_A}(\cC(P_b)\mid R_0)
       \le C_\eta\bigl(1+N(e_{\lfloor t/8\rfloor}
                                      -e_{\lceil t^7\rceil})\bigr).
\end{equation}
\end{prop}

\subsection{Tests and the cost of a tree}

Use the reference experiment
\[
         Q=p^-\otimes p_b\otimes p_{|H|}\otimes
                                   \Law(G)\otimes p^+
\]
on the past, $W,H,G$ and an infinite tail with point $Y$.
We write $P$ for the product of $W$, and $H,G$ for words or
their products as appropriate. Put $J=HG$ as a spelling,
$b'=b+|J|$, $Z=PHGY$, $M=\lceil t^6\rceil$. Under the actual
law $Z=Y_0$. The observation is $J,S,[Z]^S_M$. For
Lemma~\ref{joint:le:exp} we instead observe $J,Z$ exactly and set
$b=N=n$. Use $L=\lceil C_L N\rceil$ in \eqref{joint:angle} and
the word $H$ from \eqref{joint:loc}. Thus $b'=O(N)$. Call $H$ good
if \eqref{joint:loc} holds. For the exact observation take $B_0=a+2$
in \eqref{joint:loc}, and start from the exponential report with a
sufficiently large exponent, including $\lfloor-\log s_P\rfloor$
at cost $O(\log n)$. For the grid observation take $B_0=7$.
Inside a report cell all scales are comparable by the scale
label or, for the grid, by comparing two fixed points in
\eqref{joint:geometry}.

We give the testing argument of \cite[Section~5.2]{QB} in both
settings. Fix good $H$ and a representative $P_*$ of the report.
For products $P$ in this cell put
\[
                      x_P=P(H(0))/(s_{P_*}s_H).
\]
For a fixed small $\tau>0$ and some $\beta,\gamma>0$,
a proposed $P'$ has a test at each integer $j\ge C(m+L)$,
with one extra bit common to \emph{all} tests. Under $Q$ given
$W,H$ it succeeds with probability at least $\beta$ if $P=P'$.
It succeeds with probability at most $2^{-\gamma L}$ if
\[
                 2^{-j-\tau L}\le |x_P-x_{P'}|\le 2^{-j}
\]
and $F=P-P'$ satisfies \eqref{joint:loc}. In the grid case require
$M\ge 2j+C(N+m+L)$.

Indeed take $D<d<d_0$ and $\tau,\xi>0$ with $d+d_0\tau+\xi<d_0$.
By \eqref{joint:profile} the children of conditional mass at least
$2^{-dL}$ at the next $L$ levels carry a fixed positive mass
uniformly at every starting level $u$. More precisely let
$E_{u,L}$ be the union of the level-$(u+L)$ cells $C$ with
$\mu(C)\ge 2^{-dL}\mu(C^\uparrow)>0$, where $C^\uparrow$ is
the level-$u$ ancestor. The complement has mass at most
$D/d+o(1)$ by Markov's inequality for the conditional information.
The bit flags a cell of $\Theta_G(Y)$ of
conditional mass greater than $2^{-(d_0-\xi)L}$ given
$\mathcal A,Y$. Its probability can be made arbitrarily small
by \eqref{joint:angle}, since there are $O((1+L)2^{d_0 L})$ cells.
Take $v=\lfloor-\log s_G\rfloor$, $u=j-v$, and test for no flag
and compatibility of the observation with $P'HG(E_{u,L}\cap K)$.
For an exact observation this means membership in that image.
For a grid reading it means that the shifted level-$M$ cell
containing $Z$ meets the image. Since $u$ is fixed given $G$,
independence of $G,Y$ gives the true success bound after
subtracting the flag probability.
For a false proposal Taylor expansion puts a
compatible input $y'$ at distance between
$c2^{-u-\tau L}$ and $C2^{-u}$ from $Y=y$, with
\[
 y'-y=\frac{((P-P')\circ H)(Gy)}{(P'\circ H)'(Gy)G'(y)}
                     \big(1+O(2^{-u}+2^{-2L})\big).
\]
Indeed the change in the observed output due to grid
uncertainty is at most $\sqrt{d_0}\,2^{-M}$, whereas the mismatch at $y$
has size at least $c s_{P_*}s_H 2^{-j-\tau L}$ by \eqref{joint:loc}.
Their ratio is $O(2^{-2L})$ by the condition on $M$. The
two-point estimate gives the distance bounds first and bounded
distortion bounds the relative Taylor error by $O(2^{-u})$.
Here $u\ge2L$. By \eqref{joint:geometry}, \eqref{joint:loc} and the label,
the quotient before division by $G'(y)$ varies relatively
by $O(2^{-2L})$ given $y,\mathcal A$. For each listed $v$
there are $O(2^{dL})$ possible cells for $y'$ of mesh
$2^{-u-L}$ and each allows $O(2^{d_0\tau L})$ derivative
cells. Indeed the neighborhood of $y$ meets only a bounded
number of level-$u$ parents, each contributing at most $2^{dL}$
heavy children. Within one child the relative variation of the
vector $y'-y$ is $O(2^{-(1-\tau)L})$. Taking absolute values in
the expansion gives the same bound on the uncertainty of the
log modulus, for either orientation on the line. In the plane
we also take arguments modulo $2\pi$. The variation of the
argument is again $O(2^{-(1-\tau)L})$. Thus each real coordinate
of $\Theta_G(y)$ allows $O(2^{\tau L})$ cells, including cells
straddling the choice of argument. Sum over $O(m+1)$
possible $v$ before applying the unflagged bound. This proves the false success estimate.

We will also use the tests after restricting $Q$ to an event
$T$ which can involve all the variables except $S$. Suppose
only good $H$ and words with $p_b(W)\ge2^{-a_0N}$ are retained,
and for any retained pair $W,H$ the conditional mass of $T$
given that pair is at least $1-\beta/2$. Under $\nu=Q(\cdot\mid T)$
the same tests given $W,H$ now have true success at least $\beta/2$
and false success at most $2^{1-\gamma L}$. No independence under
$\nu$ is required for this comparison.

In each cell given $R_0,H$ under $\nu$, choose a real coordinate
of $x_P$ of greatest range and split at a largest gap in that
coordinate, as in \cite[Section~5.3]{QB}. Stop at
diameter $2^{-t^5}$ in the grid case, and at diameter
$2^{-T_0}$ for $T_0=\lceil2^{(a+1)n}\rceil$ in the exact case.
In the projective case with exact observation split to
single maps. The floor $j$ of
minus the log diameter at a split gives the required distance
range for all pairs across the split. In detail, there are
at most $|\Lambda|^N$ points, so the gap is at least a constant
times the diameter divided by $|\Lambda|^N$. Take $C_L$ large
enough for this and $|\Lambda|^N 2^{1-\gamma L}\le2^{-a_0N-1}$.
The initial precision ensures $j\ge C(m+L)$. For the exact
experiment choose the first exponential precision last.
An across-split pair in the grid experiment has
$|F(H(0))|\ge 2^{-t^5-O(N)}$, hence $b(F)\le t^7$.
Conversely different $\cC$ classes have $b(F)\le t^4+O(1)$,
so \eqref{joint:loc} separates them by more than the stopping
diameter. The grid precision requirement holds since $j\le t^5$.
In the exact experiment the same argument uses $T_0$ in place
of $t^5$ and $2^{an}$ in place of $t^4$. In the projective
case $b(F)=O(1)$ as shown above, so \eqref{joint:loc} separates every
distinct pair at some depth.

Each nonempty side at a split has relative probability at least
$2^{-a_0 N-1}$, by the retained conditional mass given $W,H$.
Test the less probable side by taking the union over its
proposals. Its conditional success on that side is at least
$\beta/2$, and on the other side is at most $2^{-a_0 N-1}$.
The information about the split is at least a constant times
its binary entropy. Indeed for small mass $z$ of that side,
its term in binary relative entropy gives
$z((\beta/2)\log(1/(2z))-1)$. On the remaining compact
interval use Pinsker's inequality. The same observation and
one flag serve the entire tree. Summing by the chain rule
and then removing the flag yields for its leaf $\mathcal L$
\begin{equation}\label{joint:leaf}
       \HH_\nu(\mathcal L\mid R_0,H)
              \lesssim 1+\MI_\nu(W;J,Z_*\mid R_0),
\end{equation}
where $Z_*$ is $Z$ or $(S,[Z]^S_M)$ respectively. Here $H$
is included in $J$, and the leaf is a function of $W,H$.

\subsection{The first refinement}

\begin{proof}[Proof of Lemma~\ref{joint:le:exp}]
For exact observation it suffices to use $T$ requiring good $H$
and a nonrare $W$. This has probability bounded below, and the two
restrictions are separate. Under $p$,
\[
 \MI_p(W;J,Z\mid R_0)
    =\MI_p(W;J\mid R_0)+\MI_p(W,J;Z)
                        -\MI_p(R_0;Z)-\MI_p(J;Z\mid R_0)=o(n).
\]
Indeed the first term is $o(n)$ by the reverse chain rule
in \eqref{joint:tel}, and the second equals $b's+o(n)$.
At resolution $\lfloor n\chi\rfloor$ the entropy of $Z$ left
given $R_0$ is $o(n)$ by the diameter estimate and $L^1$
convergence of normalized log scales. Thus the third information
is at least $ns-o(n)$. Given $R_0,Z$ two possible inputs after
$W$ have images under a representative within twice the report
accuracy. By \eqref{joint:geometry} they have bounded grid ambiguity at
$\lfloor |J|\chi\rfloor$ for the chosen large initial exponent.
So the last information is at least
\[
       \MI_p(J;[Y_n]_{\lfloor |J|\chi\rfloor})
                       -\MI_p(J;R_0)-O(1)\ge |J|s-o(n)
\]
by the same diameter argument and \eqref{joint:tel}.
Transfer the single $o(n)$ estimate to $\nu$ by \eqref{cut:transfer}.
By \eqref{joint:leaf}, independence permits fixing one good $H$
with leaf entropy given $R_0$ equal to at most $o(n)$ under the
nonrare word law. Give the remaining words separately, at a cost
at most one bit plus $n2^{-2n}\log|\Lambda|$. The leaf accuracy
just proved yields the lemma.
\end{proof}

\subsection{Restricting the experiment}

\begin{proof}[Proof of Proposition~\ref{joint:pr:tree}]
For grid observations the qualitative comparison \eqref{cut:transfer}
is insufficient. Apply Lemma~\ref{cut:le:ends} with
$\lambda_j=\Law(H)\otimes\Law(G)\otimes p^+$ and
$\epsilon=\beta/16$. The family is uniformly absolutely continuous
by the construction of $G$. Let $A$ require a nonbad word
in that lemma and $p_b(W)\ge2^{-a_0 N}$. Thus \eqref{joint:good}
holds, with $p(A)\ge1-2\eta-2^{-2N}$.
For each word in $A$ keep only good $H$ for which
\[
                   Q(f>D_*\mid W,H)\le\beta/2.
\]
The discarded $H$ have conditional mass at most $1/4+1/8$.
Finally impose $f\le D_*$, calling the resulting event $T$.
This event meets the conditions for \eqref{joint:leaf}. Write
$\nu=Q(\cdot\mid T)$ and $a=Q(T)$. We have
\[
      a\gtrsim1,\qquad
      \nu\le Q/a,\qquad \nu\le (D_*/a)p,\qquad
      \nu_W\ge c\, (p_A)_W
\]
for an absolute $c>0$ and small $\eta$. The last bound uses
the conditional retention for \emph{every} word in $A$.
The extra grid shift $S$ remains independent.

Under $\nu$ the mutual information of any two disjoint groups
of the independent reference pieces is at most $\log(1/a)$,
by comparison to the product law $Q$. In particular
$\MI_\nu(W;H\mid R_0)\le\MI_\nu(W;H)=O(1)$.
Since the leaf determines $\cC(P)$ given $R_0,H$,
concavity and \eqref{joint:leaf} imply
\[
  c\HH_{p_A}(\cC(P)\mid R_0)
  \le \HH_\nu(\cC(P)\mid R_0)
  \lesssim 1+\MI_\nu(W;J,S,[Z]^S_M\mid R_0).
\]

Put $v=\lfloor t/4\rfloor$, $v_-=\lfloor t/8\rfloor$,
$v_+=\lceil t^7\rceil$. On the common coding space write
$Z_j=[Z]^S_j$. Giving $J$ costs $O(1)$ information about $W$
even given $R_0$ under $\nu$. Given $R_0,J,S,Y$ the coarse
grid $Z_v$ has bounded ambiguity by report accuracy.
The information about $W$ from the addition of $Y$ given
$R_0,J,S$ is also $O(1)$, by $\MI_\nu(W;J,Y)=O(1)$.
Thus
\begin{align*}
 \MI_\nu(W;J,S,Z_M\mid R_0)
 &\le \MI_\nu(W,J;Z_M\mid S,Z_v)+O(1)\\
 &\le \MI_\nu(W,J;Z_M\mid\past_0,S,Z_v)+O(1)\\
 &\lesssim_\eta 1+\MI_p(W_{b'};Z_M\mid\past_0,S,Z_v).
\end{align*}
The first inequality adjoins $W,J$ on the information side
after using that $R_0$ is determined by $W$. The second uses
$\MI_\nu(\past_0;W,J,S,Z_v)=O(1)$ by comparison with $Q$.
The last step uses the mixture bit since $p\ge(a/D_*)\nu$.

Expand the last information into letters. The conditioning
past at the $i$-th term is exactly $\past_i$. Given this past,
$Z_v,S$ determine $[Y_i]^S_{v_-}$ with conditional entropy
$O(2^{-c't})$, and $[Y_i]^S_{v_+},S$ determine $Z_M$ with
the same entropy error. Indeed by \eqref{joint:geometry} the uncertainty
in the input from the first observation is at most
$C\sigma^{-b'}2^{-v}$, and in the second comparison the output
uncertainty is at most $C2^{-v_+}$. An ambiguity requires
the actual input or output to be that close to a shifted grid
boundary. Use independence of the shift and $b'=O(N)$.
Subtracting the coarse from the fine information, by nesting,
gives
\[
 \MI_p(A_i;Z_M\mid\past_i,S,Z_v)
 \le \MI_p(A_i;[Y_i]^S_{v_+}\mid\past_i,S,[Y_i]^S_{v_-})
                        +O(2^{-c't})
 = e_{v_-}-e_{v_+}+O(2^{-c't}).
\]
Summing proves \eqref{joint:treebound}.
\end{proof}

\section{Local disk actions for the interval}
\label{line:s:schottky}

The next two sections supply the disk actions for the two models.
Both will serve for stationary projections and for pressure.
In this section we suspend the probabilistic assumptions and retain only \eqref{line:eq:hyp}. The condition on
pairs of products below will be obtained separately in each
application.

A positive word is a composition of generators, with
no inverse letters. Products act from right to left. Suppose
there are distinct maps $P_j,Q_j$ represented by positive
words of the same length $n_j$ with
\begin{equation}\label{line:eq:sch-close}
      \frac{-\log \|P_j-Q_j\|_I}{n_j}\longrightarrow\infty .
\end{equation}
Here and below $\|\cdot\|_E$ denotes the supremum norm on $E$.
This assumption follows whenever the entropy of the actual
word maps has a strictly larger rate than the entropy of
reports at every fixed exponential precision. Indeed, a
strict entropy loss forces some cell to contain distinct maps.

Choose a real analytic coordinate $h$ linearizing one of the
generators at its fixed point, as in Section~\ref{line:sc:first}. We work
in this coordinate, writing the same letters for conjugated
maps, and put $J=h(I)$. A tube in this coordinate is the
image by $h$ of a sufficiently small open Euclidean tube
about $I$. In particular it is simply connected, symmetric
about the real axis and preserved by the generators.

\begin{thm}\label{line:t:sch-reach}
Suppose \eqref{line:eq:sch-close} holds and the system is not
projective. Fix a sufficiently small tube $\Omega$ and an
open disk $B$ compactly contained in its upper half. Choose
any four pairwise disjoint nondegenerate closed round disks
$D_s\subset B$, indexed by
$\mathcal S=\{a,\bar a,b,\bar b\}$ with the indicated
fixed-point-free involution. There are maps $g_s$ with
$g_{\bar s}=g_s^{-1}$ on the corresponding branches such that
for every $j\ne\bar s$
\[
 g_s(D_j)\subset\operatorname{int}D_s,\qquad
              0<\inf_{D_j}|g_s'|\le\sup_{D_j}|g_s'|<1/2.
\]
For a fixed $s$ the three images are pairwise disjoint.

All these maps are finite compositions of comparisons
\begin{equation}\label{line:eq:sch-factor}
             L=U^{-1}V,\qquad |U|=|V|=l ,
\end{equation}
where $U,V$ are positive words and one integer $l$ works
for all occurrences. Each comparison and its reverse
$V^{-1}U$ are univalent on a neighborhood of
$\overline\Omega$ and can be required to be as close to
the identity there as prescribed in advance. They need
not preserve the entire tube. On a neighborhood of each
specified input disk, all intermediate images in the
corresponding composition lie in a compact subset of
$\Omega$. This includes the reversed compositions for the
inverse branches on the three prescribed disks and holds
even when the comparisons are expanded into individual
letters and inverse letters.
\end{thm}

\begin{proof}
We give the construction, including the domain control
needed when comparisons are used one at a time.

\paragraph{Tubes and the linear coordinate.}
Use the nested convex tubes of Section~\ref{line:sc:first} and normalize
$h$ by $h(x_*)=0$, $h'(x_*)=1$ for a generator $f$ with fixed
point $x_*$ and multiplier $\lambda=f'(x_*)$. Shrink the tubes
so that $h'$
has positive real part bounded away from zero. Thus $h$
is univalent and bi-Lipschitz there. In the new coordinate,
products $A$ of $m$ letters have lower and upper Lipschitz
bounds $c\sigma^m$ and $C\rho^m$ on our tubes. Their
pre-Schwarzians are uniformly bounded, by the chain rule
in the initial coordinate and the fixed change of variable.
The comparison \eqref{line:eq:sch-close} persists with $J$ in
place of $I$.

\paragraph{An elementary estimate for small analytic functions.}
On a fixed larger tube $O$ let $W\not\equiv0$ be holomorphic
and bounded by one. Fix a compact set $K\subset O$ containing
$J$ in its interior, and use a slightly larger compact set
when needed. If $A=1-\log\|W\|_K$, there is a list $Z$
of at most $C A$ zeros, with multiplicities, such that on
$K$ off the zeros
\begin{equation}\label{line:eq:sch-blaschke}
 \left|\frac{W'}{W}(z)\right|
 \le C A\left(1+\frac{1}{\operatorname{dist}(z,Z)}\right),
 \qquad
 \int_J-\log|W(x)|\,dx\le C A .
\end{equation}
The reciprocal distance to the empty set is zero. To see
this, map $O$ conformally to the unit disk and contain the
image of $K$ in $|z|\le r_0<r_1<1$. Divide by the Blaschke
factors for all zeros in $|z|\le r_1$. The quotient still
has modulus at most one and is zero-free on $|z|<r_1$.
At a maximizing point of $K$ each removed factor has
modulus bounded above by a fixed number less than one.
This bounds their number. The nonnegative harmonic negative
logarithm of the quotient is $O(A)$ there, hence on an
intermediate disk by Harnack's inequality. The interior
gradient estimate and logarithmic differentiation of the
factors give the first estimate. Each factor contributes
a bounded integral on $J$ by integrability of a logarithmic
singularity and fixed local bi-Lipschitz bounds for the
coordinate. This proves the second estimate. In particular,
for any such compact $K$,
\begin{equation}\label{line:eq:sch-propagation}
       \|W\|_K\le C\|W\|_J^\theta\qquad(\theta>0).
\end{equation}
One can replace $J$ here by any fixed nontrivial segment
in $O$, by the same proof with a compact set containing
both sets.

\paragraph{Small comparisons and a constant field.}
By \eqref{line:eq:sch-propagation} the difference $Q_j-P_j$
is superexponentially small on a fixed enlarged tube.
The image under $P_j$ of a still larger tube contains a
$c'\sigma^{n_j}$-neighborhood of the image of the smaller
one, by univalence and the lower Lipschitz bound applied
to its boundary. Thus on a common tube strictly larger
than $\overline\Omega$ the branches
$R_j=P_j^{-1}Q_j$ and $R_j^{-1}=Q_j^{-1}P_j$ exist and
converge to the identity. Shrink enlarged tubes as needed,
always leaving room around $\overline\Omega$. Put
\[
 W_j=R_j-\mathrm{id},\qquad B_j=-\log\|W_j\|_J\longrightarrow\infty .
\]
The list in \eqref{line:eq:sch-blaschke} for $W_j$ has size
$O(B_j)$ since $K$ contains $J$.

There are two fixed positive words of equal length $p$
whose images of $J$ are disjoint. Indeed two generators
have distinct fixed points, so large equal powers work.
Products of $m$ such words give $2^m$ intervals separated
by at least $c_0\sigma^{pm}$, by applying the lower
Lipschitz bound to the common outer prefix. For
$m=\lceil 2\log_2(B_j+2)\rceil$, at least one such word
$A_j$ has its interval at distance $\ge B_j^{-C_0}$
from the entire list of zeros, for a fixed $C_0$. Each
disk about a listed zero of that radius meets at most
one interval. Take
\[
               G_j=A_j f^{k_j},\qquad
          k_j=\lceil C_1\log(B_j+2)\rceil .
\]
Since $f(z)=\lambda z$, for $C_1$ sufficiently large the
diameter of $G_j$ on a fixed enlarged tube is
$o(B_j^{-C_0-2})$, and $G_j(0)=A_j(0)\in J$.
Integration on the short straight segments from $G_j(0)$
using \eqref{line:eq:sch-blaschke}, and the bounded
pre-Schwarzian of $A_j$, give uniformly there
\[
 \frac{W_j(G_j(z))}{W_j(G_j(0))}=1+o(1),\qquad
                  \frac{G_j'(z)}{G_j'(0)}=1+o(1).
\]
All denominators are nonzero. The length of $G_j$ is
$O(\log B_j)$, hence inverse Lipschitz losses are at most
polynomial in $B_j$. Inverting on a slightly smaller tube
as above yields
\begin{equation}\label{line:eq:sch-translation}
 (P_jG_j)^{-1}(Q_jG_j)(z)
   =z+\tau_j(1+o(1)),\qquad
 \tau_j=\frac{W_j(G_j(0))}{G_j'(0)}\in\mathbb R\setminus\{0\},
                    \qquad \tau_j\to0 .
\end{equation}
Indeed the displacement in the image is at most
$2\|W_j\|_J$ for large $j$, and the relative variation
of $G_j'$ along the inverse displacement tends uniformly
to zero. The reverse comparison is $z-\tau_j(1+o(1))$
on a slightly smaller tube by inversion. Both estimates
hold on a neighborhood of $\overline\Omega$ fixed once
and for all.

\paragraph{Which vector fields occur.}
For each fixed positive word $F$, conjugating the comparisons
in \eqref{line:eq:sch-translation} by $F$ amounts to appending
$F$ to both words. It gives the infinitesimal field
$\mathcal T_F 1=1/F'$, where
\[
                      \mathcal T_F W=(W\circ F)/F'.
\]
Indeed $F$ maps the closure of a slightly enlarged tube
strictly inside it, and the inverse at $F(z)$ is available
on a uniform neighborhood for this fixed $F$. The expansion
is $z+\tau_j/F'(z)+o(|\tau_j|)$, with the analogous reverse
expansion. Include the empty word. Let $\mathfrak g$ be the
closed real Lie algebra of holomorphic fields on $\Omega$
generated by these functions, for convergence on compact
sets and bracket $[V,W]=VW'-WV'$. Each $\mathcal T_F$
preserves it, by continuity, preservation of brackets and
$\mathcal T_F\mathcal T_G=\mathcal T_{GF}$.

If a Taylor coefficient $c_m$ at zero of an element $W$
is nonzero, then $z^m\in\mathfrak g$. In fact
$\lambda^l\mathcal T_{f^l}W=W(\lambda^l z)$, so after
subtracting the lower Taylor terms and dividing by
$\lambda^{lm}$ one obtains $c_m z^m$ in the limit.
This proves the assertion by induction, since all
coefficients are real. A monomial of degree at least
three gives every real polynomial by bracketing with
$1$ and then using
$[z^2,z^m]=(m-2)z^{m+1}$ for $m\ge3$.

If no such monomial occurs, every element is a polynomial
of degree at most two, by analytic continuation. If only
constants occur then all generators are affine. If the
highest degree is one, both $1/F'$ and $F/F'$ are affine
for every generator, making $F$ fractional linear. If it
is two we have $1,z,z^2$ by bracketing with $1$. Hence
$1/F',F/F',F^2/F'$ are polynomials of degree at most two.
Write $F=p/q$ in reduced real polynomial form using the
first two functions. Then $q^2$ divides $1/F'$ as a
polynomial and $p^2$ divides $F^2/F'$. Thus $p,q$ have
degree at most one. In each exceptional case the same
coordinate $h$ works for all generators, contrary to the
hypothesis. We have proved that $\mathfrak g$ contains all
real polynomial fields.

\paragraph{Realizing flows with controlled intermediate paths.}
For clarity, a field is realizable here if every compact
family of its trajectories over a fixed real time interval
in $\Omega$ admits uniform approximation of its endpoint
map by finite compositions of the small comparisons above,
with every intermediate point within a prescribed positive
distance of the corresponding trajectory. More precisely,
one can assign nondecreasing times from start to finish to
the successive intermediate maps with uniformly small
tracking error. Negative time means following the negative
field. We can insist that each comparison and its reverse
are arbitrarily close to the identity on a neighborhood of
$\overline\Omega$ fixed before choosing the trajectory.
For the generators $1/F'$ this follows by iterating the
small steps of size $|\tau_j|$ with either sign, using
$\lfloor |t|/|\tau_j|\rfloor$ steps over time $t$.
The uniform local error $o(|\tau_j|)$ accumulates to
$o(1)$ by a fixed Lipschitz bound on a compact neighborhood
of the paths.

Realizable fields form a closed real Lie algebra. Here are
details of the path assertion. Real multiples amount to
rescaling time. A step of time $\delta$ for a sum is
approximated by the two successive flows of duration
$\delta$, with uniform error $O(\delta^2)$. For a bracket
use four times of magnitude $\sqrt{\delta}$ with signs
and order $V,W,-V,-W$ in the order applied, giving
\[
             z+\delta[V,W](z)+O(\delta^{3/2})
\]
by Taylor expansion, and interchange $V,W$ for the
opposite sign. All errors are uniform on a fixed compact
neighborhood of the target trajectories, with intermediate
displacements $O(\sqrt\delta)$. Over $O(1/\delta)$ full
steps compare each composed step to the true flow step
whose Lipschitz bound is $1+O(\delta)$. This gives endpoint
tracking error $O(\sqrt\delta)$ and all intermediate paths
remain inside the chosen neighborhood for small $\delta$.
After fixing this finite subdivision approximate each
constituent flow as accurately as necessary on a slightly
enlarged compact set, assigning its intermediate times to
the corresponding small step. Closure follows from uniform
continuous dependence of flows on fields on such compact
neighborhoods, by the elementary integral inequality for
the error using the Lipschitz bound of the limiting field.
These arguments also show that the approximations work
on slightly enlarged starting sets whenever the trajectories
have room to spare. Thus all real polynomial fields are
realizable.

\paragraph{Moving several disks independently.}
Consider any piecewise smooth motion of finitely many
pairwise disjoint closed disks inside $B$, in which each
disk is carried by an affine map of positive real linear
part and all disks remain disjoint. We use motions with
finitely many smooth pieces on closed time intervals.
The velocities on the moving disks are affine functions
of the current position with complex coefficients.
On the reflected disks prescribe the conjugate velocities.
These fields on disjoint disks can be uniformly
approximated by a single real polynomial, at each fixed
time and also on slightly enlarged disks.

For the approximation assertion, Cauchy's formula on
circles just outside the enlarged disks gives uniform
approximation by finite sums of simple fractions with
poles off the disks. Such a pole can be moved to infinity
in the connected complement. Along a compact part of the
path take finitely many steps shorter than half the
distance to the disks. Expand the old pole term in inverse
powers at the new pole by the convergent geometric series
and its powers, truncating with arbitrarily small error.
At a pole outside a large circle expand in powers of $z$.
Symmetrizing the resulting polynomial with its reflected
conjugate gives real coefficients.

Freeze the velocities on a sufficiently fine time
subdivision and approximate them there by such polynomials.
The motion has a positive uniform margin for enlargement,
so on each short step the perturbed paths stay in the
corresponding enlarged disks. More explicitly, on these
disks the error of a frozen polynomial field from the
instantaneous velocity is bounded by its approximation
error plus the modulus of continuity in time of the
prescribed velocity on that smooth piece. The uniform
Lipschitz bound of the prescribed fields propagates this
error over the whole interval, giving an arbitrarily small
tracking error. Apply realizability to the resulting
finitely many polynomial flows. The approximations hold
uniformly on slightly enlarged input disks, hence in
$C^1$ on the original disks by Cauchy's estimate. All
intermediate images stay in a compact subset of $\Omega$.

Any two configurations with labeled disks in $B$ as above
can be joined by such a motion, prescribing the affine
maps with positive real slopes taking the first disks to
the last ones. Shrink at the original centers, move the
centers along polygonal paths avoiding collisions, then
expand at the final centers. One may first move to
distinct auxiliary centers avoiding both lists and then
to the final centers, one center at a time. The finitely
many center paths have a positive minimum separation
from the other current centers and from the boundary,
so a common sufficiently small intermediate radius works.

\paragraph{Generators and inverse paths.}
For $s=a,b$ use six source disks. Three are the entire
$D_j$ for $j\ne\bar s$, and three are disjoint tiny disks
strictly inside $D_{\bar s}$. The first three target
disks are tiny disjoint disks strictly inside $D_s$.
The remaining three targets are small enlargements of
the $D_j$ for $j\ne s$, with all six targets disjoint
in $B$. Choose the sizes to make the first three affine
slopes less than $1/4$ and the other three greater than
$4$. Apply the construction with enough accuracy and
call the resulting composition $g_s$. Each of the three
expanding images covers its intended original closed
disk with a margin, by the strict enlargement and
Rouch\'e's theorem. Its inverse there maps strictly
inside the corresponding tiny source disk with derivative
modulus less than $1/2$. This gives $g_{\bar s}$, using
the reversed list of inverse comparisons. Its intermediate
points retrace the forward paths from these preimages,
which were controlled on the entire tiny source disks.
The three contracting images have the required strict
separation and derivative bounds by construction.
No global inverse on the whole tube for $g_s$ is used.

Finally each elementary factor is a quotient of two
positive words of equal length. There are only finitely
many factors after all approximations have been fixed.
Pad shorter pairs by the same outer positive word $Z$,
using $(ZU)^{-1}(ZV)=U^{-1}V$ on the specified branch.
If $z$ and $y=U^{-1}V(z)$ are in $\Omega$, all the
intermediate positive letters stay there by invariance.
The inverse letters retrace the positive path from $y$
to $U(y)=V(z)$, and the same holds for the padding.
The branches on a neighborhood of $\overline\Omega$
remain valid by using the enlarged invariant tubes for
the individual comparisons. This proves the common
length assertion and all the domain statements.
\end{proof}

\section{Local disk actions for a plane domain}\label{plane:s:cmp-disks}

We now handle the holomorphic model, including case II where
the real locus may be disconnected. For the next theorem we
use local notation, taken
from~\cite{CM}. In the applications $\Omega$ here will be
a domain after the reduction in Section~\ref{plane:s:reduction}.
Let $\Omega\subset\mathbb C$ be a bounded domain and let
$\Phi$ be a finite family of maps univalent on a common
neighborhood of $\overline\Omega$, with
$\varphi(\overline\Omega)\subset\Omega$ and
$0<|\varphi'|<1$ on $\overline\Omega$ for each $\varphi\in\Phi$.
We use juxtaposition for composition, with the rightmost map
applied first. Write $K$ for the attractor. In this section we
assume that the maps have no common fixed point, that some
nonempty positive word $f$ has a nonreal multiplier $\lambda$
at its fixed point, and that no univalent holomorphic coordinate
on $\Omega$ makes all the maps complex affine.

\begin{thm}\label{plane:t:cmp-disks}
Suppose there are positive words $P_j,Q_j$ of equal length
$n_j\to\infty$ representing distinct maps, with
\begin{equation}\label{plane:e:cmp-fast}
             -\frac{\log\|Q_j-P_j\|_K}{n_j}\longrightarrow\infty .
\end{equation}
Let $h$ be a Koenigs coordinate for $f$, univalent on a
neighborhood of $\overline\Omega$, and put $D=h(\Omega)$.
Write the generators in this coordinate. Fix any open round
disk $B\Subset D$, and four pairwise disjoint closed disks
$D_s\subset B$ of positive radii, with labels
$s=a,\bar a,b,\bar b$ and the indicated involution.

For every $\delta>0$ and every sufficiently large integer
$\ell$ there are four lists of comparisons
\[
                     U^{-1}V,\qquad |U|=|V|=\ell,
\]
with the following properties. Each comparison and its reverse
are univalent on a fixed neighborhood of $\overline D$ and
differ from the identity there by less than $\delta$.
The list for $\bar s$ reverses the list for $s$ and interchanges
$U,V$ in every comparison. For the resulting maps $g_s$ we have
\[
 g_s(D_j)\Subset\operatorname{int}D_s,\qquad
 0<\inf_{D_j}|g_s'|\le\sup_{D_j}|g_s'|<1/2
                  \quad (j\ne\bar s).
\]
For fixed $s$ the three images are pairwise disjoint.
On neighborhoods of the indicated inputs, all intermediate
points lie in a compact subset of $D$, even upon expansion
into individual generators and inverse generators. The inverse
list retraces the forward path on its image.

One can slightly enlarge the disks to closed disks $D_j^+$
without changing the output disks in the inclusions above.
For some $0<\lambda_0<\rho_0<1$, the upper Lipschitz bound
$\rho_0$ holds on each allowed $D_j^+$ and the lower bound
$\lambda_0$ holds on the union of the three allowed $D_j^+$
for each $s$.
\end{thm}

The affine exception is essential for this assertion.
For affine maps the derivative moduli of a comparison list
and its inverse are constant reciprocals. The argument below
also applies to nonaffine systems of complex M\"obius maps.

\begin{proof}
We first obtain three independent complex polynomial fields
from actual equal-length comparisons.

\paragraph{Domains and normalization.}
Choose nested bounded domains
$\overline\Omega\subset\Omega_1\Subset\Omega_2\Subset\Omega_3$
so that each generator is univalent on a neighborhood of
$\overline{\Omega_3}$, takes this compact set into $\Omega$,
and has derivative modulus at most some $\rho<1$ there.
By compactness of the extended secant quotients, all generators
have a common positive lower Lipschitz bound $\sigma<1$ there.
Any two points of $\overline{\Omega_2}$ can be joined in
$\Omega_3$ by a path of uniformly bounded length, by a finite
disk cover and fixed connecting paths. Thus images of
$\overline{\Omega_2}$ by words of length $m$ have diameter
$O(\rho^m)$.

In particular the iterates of $f$ converge uniformly there
to its fixed point $o$. Locally
$\lambda^{-k}(f^k(z)-o)$ converges to a linearizing coordinate
$h_0$ with $h_0'(o)=1$. Indeed, on a small disk where
$|f(z)-o|\le q|z-o|$ with $|\lambda|<q<\sqrt{|\lambda|}$,
successive differences are $O((q^2/|\lambda|)^k)$.
Shrink this disk so that $h_0$ is univalent, and extend by
$h=\lambda^{-k}h_0 f^k$ with one sufficiently large $k$.
This gives a univalent extension across
$\overline{\Omega_2}$ and $hf=\lambda h$.

From now on work in this coordinate, retaining the notation
for words and $K$, and writing $D_i^*=h(\Omega_i)$ for
$i=1,2$. Thus $f(z)=\lambda z$ and $0\in K$.
The change of coordinate preserves \eqref{plane:e:cmp-fast}.
On $D_2^*$ the derivative modulus of a word of length $m$
lies between $c\sigma^m$ and $C\rho^m$, its lower Lipschitz
bound is $c\sigma^m$, and its image diameter is at most
$C\rho^m$. All the pre-Schwarzians $N(A)=A''/A'$ are uniformly
bounded there by summing the chain rule
$N(AB)=(N(A)\circ B)B'+N(B)$.
Fix a compact set $L$ with
$\overline D\subset\operatorname{int}L\subset L\Subset D_1^*$.

\paragraph{Locating a short inner word.}
Put $\Delta_j=Q_j-P_j$ and
$b_j=1-\log\|\Delta_j\|_K$, so $b_j/n_j\to\infty$.
The functions $\Delta_j$ are uniformly bounded on $D_2^*$.
The set $K$ is infinite, since two generators with different
fixed points have large equal powers sending $K$ to disjoint
subsets of itself. Thus $\|\Delta_j\|_K>0$ by the identity
theorem.

On a fixed neighborhood of $K$, off a list $Z_j$ of $O(b_j)$
zeros counted with multiplicity, we have
\begin{equation}\label{plane:e:cmp-log}
 \left|\frac{\Delta_j'}{\Delta_j}(z)\right|
 \le C b_j\left(1+\frac1{\operatorname{dist}(z,Z_j)}\right).
\end{equation}
The last term is zero for an empty list. To see this, divide
by a uniform upper bound and cover $K$ by finitely many disks
$B(c,r)$ with $\overline B(c,4r)\subset D_2^*$. The normalized
function has modulus at least $\exp(-C b_j)$ somewhere in
each $B(c,r)$, by applying the three-circles theorem along
finitely many overlapping disks from that disk to a cover
of $K$ in the connected domain $D_2^*$. On $B(c,4r)$ remove
the Blaschke factors for zeros in $\overline B(c,3r)$.
Each factor has modulus bounded away from one in $B(c,r)$,
and the quotient is bounded by one. This gives the zero
count. The negative log modulus of the quotient is nonnegative
and harmonic in $B(c,3r)$. Harnack's inequality and the
interior gradient estimate bound its gradient by $O(b_j)$
in $B(c,2r)$. Adding back the logarithmic derivatives of the
factors gives \eqref{plane:e:cmp-log}. This uses no simple connectivity
of the original domain.

Choose the two separated words above of common length $p$.
All $2^m$ images of $K$ by products of $m$ of these words
are separated by at least $c_0\sigma^{pm}$, by the lower
bound for their common outer prefixes. Take
$m=\lceil2\log_2(b_j+2)\rceil$. For some fixed $C_0$, each
disk of radius $b_j^{-C_0}$ about a listed zero meets at
most one of these sets. For large $j$ we may therefore choose
a product $A_j$ with $A_j(0)$ at distance at least
$b_j^{-C_0}$ from all the zeros. Put
\[
 G_j=A_j f^{k_j},\qquad k_j=\lceil C_1\log(b_j+2)\rceil .
\]
On a fixed large disk centered at zero containing
$\overline{D_1^*}$ in its interior we may use the holomorphic
extension $G_j(z)=A_j(\lambda^{k_j}z)$, since the argument
of $A_j$ lies near zero. Choose $C_1$ so large that the
image of this disk has diameter $o(b_j^{-C_0-2})$.
Integrating \eqref{plane:e:cmp-log} along the short segments from
$G_j(0)$, and using the uniform bound on $N(P_j A_j)$, gives
\[
 \frac{\Delta_j(G_j(z))}{\Delta_j(G_j(0))}=1+o(1),\qquad
 \frac{(P_jG_j)'(z)}{(P_jG_j)'(0)}=1+o(1)
\]
uniformly on the large disk.

\paragraph{A complex linear space from real steps.}
Write $d_j=(P_jG_j)'(0)$ and $\tau_j=\Delta_j(G_j(0))/d_j$.
Then $\tau_j\ne0$ and $\tau_j\to0$ since $G_j(0)\in K$,
$|G_j|=O(\log b_j)$ and $|d_j|\ge c\sigma^{n_j+|G_j|}$.
After subtracting $P_jG_j(0)$ and dividing by $d_j$, the two
charts $P_jG_j,Q_jG_j$ have difference $\tau_j(1+o(1))$
in the order second minus first. Both normalized derivatives
are $1+o(1)$ on a slightly smaller disk, by Cauchy's estimate.
Consequently, uniformly near $L$,
\begin{align*}
 (P_jG_j)^{-1}Q_jG_j(z)&=z+\tau_j+o(|\tau_j|),\\
 (Q_jG_j)^{-1}P_jG_j(z)&=z-\tau_j+o(|\tau_j|).
\end{align*}
Indeed on a circle of radius $2|\tau_j|$ about the input
the normalized first chart differs from its value at the
center by the input increment plus $o(|\tau_j|)$. Rouch\'e's
theorem gives the inverse image inside that circle, and
integration along the increment gives the stated expansion.
The other direction is identical. The charts are univalent
on the enlarged domains, and all these inverse images lie
in $D_1^*$.

Pass to a subsequence with $\tau_j/|\tau_j|\to u$, $|u|=1$.
For each fixed positive word $F$, including the empty word,
append $F$ on the right to both words of the comparison.
For $t_j=|\tau_j|$ the resulting comparison and its reverse
are
\begin{equation}\label{plane:e:cmp-step}
             z\ \pm\ t_j\,\frac{u}{F'(z)}+o(t_j)
\end{equation}
uniformly near $L$. Indeed $F$ is univalent on $D_2^*$,
and its inverse is available on a neighborhood of $F(L)$.
Here the error may depend on the fixed word $F$.
All steps have real positive size $t_j$.

Let $\mathcal V$ be the closed real linear span of
$u/F'$ on $D$ for the topology of uniform convergence on
compacta. Each continuous operator $T_F V=(V\circ F)/F'$
preserves $\mathcal V$, since $T_F T_G=T_{GF}$.
The two constants $u,u/\lambda$ span $\mathbb C$ over
$\mathbb R$. Applying $T_F$ to $iu$ gives $iu/F'$, so
$\mathcal V$ is complex linear. This works even when the
phase of $\lambda$ is a root of unity.

Some positive word $g$ satisfies $g''(0)\ne0$. Otherwise
$(gw)''(0)=0$ would imply $g''(w(0))=0$ for every pair of
words. The orbit of $0$ is dense in $K$, by shrinking of
the cylinder diameters, so all $g$ would be affine.
Set $P=1/g'$. Since $\lambda^n T_{f^n}V=V(\lambda^n z)$,
\[
      \frac{P(\lambda^n z)-P(0)}{\lambda^n}\longrightarrow
                           P'(0)z,\qquad P'(0)\ne0.
\]
Hence $z\in\mathcal V$ and $Q=T_g z=gP\in\mathcal V$.
As $Q''=g'P'+gP''$, at least one of $P,Q$, say $R$,
satisfies $R''(0)\ne0$. Taking the limit of
\[
 \frac{R(\lambda^n z)-R(0)-\lambda^n R'(0)z}{\lambda^{2n}}
\]
gives $R''(0)z^2/2$. Both limits are locally uniform.
We have obtained every complex polynomial of degree at
most two using linear combinations alone.

\paragraph{Tracking quadratic velocities.}
A compact family of trajectories of a piecewise continuous
time-dependent quadratic field, with coefficients continuous
up to the ends of each of finitely many time intervals,
can be tracked by comparisons as long as the trajectories
stay in a compact subset of $D$. Here tracking includes
every comparison prefix, and we can require the elementary
comparisons and their reverses to be arbitrarily close to
the identity on $L$.

In detail, on a compact neighborhood of the trajectories
inside $D$, approximate $1,i,z,iz,z^2,iz^2$ by six fixed
finite real linear combinations of the fields in
\eqref{plane:e:cmp-step}. Take these accurate enough that the
velocity error is at most $\eta$ throughout. Freeze the
coefficients on a mesh of width at most $d$ respecting
the time intervals. In a step of duration $a\le d$, a real
coefficient $c$ of a field $u/F'$ is implemented by
$\lfloor a|c|/t_j\rfloor$ copies of the appropriate orientation
in \eqref{plane:e:cmp-step}. Use the finitely many fields in a fixed
order. For the chosen approximations the coefficients, fields
and their first derivatives are bounded on a neighborhood
of the compact set. Each prefix moves the input by $O_\eta(a)$.
Thus the increment differs from the frozen target velocity
times $a$ by at most
\[
         a\eta+O_\eta(a^2)+o_j(1)
\]
uniformly, where $j$ tends to infinity for a fixed mesh.
The quadratic target has a uniform spatial Lipschitz bound
independent of $\eta$. Its own step has Euler error
$O(a^2)+a\,o_{d\to0}(1)$, by continuity on each time interval.
Iterating the error inequality with multiplier $1+O(a)$
gives arbitrarily accurate tracking, by first taking $\eta$
small, then $d$ small and finally $j$ large. The same estimates
up to the first exit keep every prefix in the chosen
neighborhood, which has a positive margin about the trajectories.

\paragraph{Moving the pole inside a bounded construction.}
Slightly enlarge the four disks to pairwise disjoint closed
disks $E_s\subset B$ with the same centers $c_s$. For
$s=a,b$ separately take
\[
              M(z)=c_s+\frac{\xi}{z-c_{\bar s}},
        \qquad M^{-1}(z)=c_{\bar s}+\frac{\xi}{z-c_s}.
\]
For sufficiently small $|\xi|>0$, $M$ maps every $E_j$ with
$j\ne\bar s$ strictly inside $D_s$, with derivative modulus
below $1/4$. The same holds for $M^{-1}$ from $E_i$ with
$i\ne s$ to $D_{\bar s}$. Let
\[
 X=\bigcup_{j\ne\bar s}E_j\ \cup\
                  \bigcup_{i\ne s}M^{-1}(E_i).
\]
These are six pairwise disjoint closed round disks, with
$X,M(X)\subset B$ and $c_{\bar s}\notin X$.

There is a piecewise smooth path $J_t$ of M\"obius maps
from the identity to $M$ whose poles avoid $X$.
For large $|P|$ start with $z/(1-tz/P)$ for $0\le t\le1$,
ending at $-P-P^2/(z-P)$. Move just the pole in this last
expression from $P$ to $c_{\bar s}$ in the connected open
set $\mathbb C\setminus X$. Finally change the constant to
$c_s$ and the residue along a path in $\mathbb C\setminus\{0\}$
to $\xi$. The union of the sets $J_t(X)$ is bounded.
Writing $p$ for the center of $B$ and
$L_\alpha(z)=p+\alpha(z-p)$, take $0<\alpha<1$ small enough
that $L_\alpha J_t(X)\Subset B$ uniformly. First shrink
from the identity to $L_\alpha$, then follow $L_\alpha J_t$,
then expand from $L_\alpha M$ to $M$. All images stay
compactly inside $B$, by convexity on the first and last
pieces. This remains true on a slightly enlarged compact
neighborhood of $X$.

Each smooth piece $H_t$ has quadratic velocity
$\dot H_t\circ H_t^{-1}$. Indeed if a matrix representative
$A_t$ has $\dot A_t A_t^{-1}=\left(\begin{smallmatrix}
a&b\\c&d\end{smallmatrix}\right)$, the velocity is
$b+(a-d)z-cz^2$. We can therefore approximate $M$ uniformly
on that neighborhood by a single comparison list $G$ while
controlling every prefix. In particular $G$ is univalent
there and the approximation is in $C^1$ on $X$.

\paragraph{Returning along the same list.}
The three forward disks have the required images and derivative
bounds for sufficiently accurate approximation. For $i\ne s$,
$M$ maps the boundary of $M^{-1}(E_i)$ onto $\partial E_i$.
For every $y$ in a slightly enlarged $D_i$ still strictly
inside $E_i$, Rouch\'e's theorem gives a unique preimage
under $G$ in the interior of $M^{-1}(E_i)$. On that source
disk $|M'|>4$, so $|G'|>2$ there. The reversed list of
inverse comparisons retraces the exact forward path from
this preimage. This defines $g_s=G$ and $g_{\bar s}$ on the
required branches. Compactness and univalence give positive
derivative lower bounds as well as separation of the three
images in each direction.

After the lists are fixed, pad a pair $U,V$ by the same
outer positive word $Z$ to any desired common length at
least the maximum length used. On the specified branch
$(ZU)^{-1}ZV=U^{-1}V$. When $y=U^{-1}V(x)$ and $x,y\in D$,
the inverse letters retrace the positive path from $y$ to
$ZU(y)=ZV(x)$. All these intermediate points lie in $D$ by
invariance. The same reasoning in $D_1^*$ validates the
individual comparisons near $L$. Slightly enlarging the
original four inputs leaves compact margins for the finitely
many prefixes, including all inverse paths. Finally, for
each $s$ the secant quotient extends by the derivative to
a continuous nonvanishing function on the square of the
union of its three allowed enlarged disks. This gives the
joint lower bound. Convexity within each disk gives the
upper bound from the derivative estimate.
\end{proof}

\subsection{Real infinitesimal changes of variable}\label{plane:s:real-lists}

In case II assume the maps in the linearizing coordinate of
Section~\ref{plane:s:reduction} are not all fractional linear, and
\eqref{plane:e:cmp-fast} holds. We need comparison lists for four
disks lying strictly above the real line. The proof of
Theorem~\ref{plane:t:cmp-disks} through
\eqref{plane:e:cmp-step} uses only $0<|\lambda|<1$, not the direction
of $\lambda$. Here the linearizing coordinate can be the identity.
The numbers $\tau_j$ are real by evaluation at coding points
and $u$ can be taken to be one by reversing the pairs.
Let $\mathcal V$ be the closed real span of $1/F'$ as there.
It is invariant under each $T_F$. Each field has real Taylor
coefficients at zero.

In fact $\mathcal V$ contains every real polynomial field. First,
a monomial with a nonzero coefficient in any of these fields
belongs to $\mathcal V$. In increasing order, subtract the
lower terms from $V(\lambda^n z)$ and rescale by the appropriate
power of $\lambda^n$, taking the locally uniform limit.
If degrees so obtained were bounded, the space would be spanned
by finitely many monomials. Writing $d$ for the largest degree,
for each generator $g$ both $P=1/g'$ and $Q=g^d/g'$ would
be polynomials of degree at most $d$. For $d=0$ all generators
would be affine. Otherwise
\[
                    g(PQ'-P'Q)=d Q ,
\]
so $g=A/B$ is rational in lowest terms, and $QB^d=PA^d$
forces both degrees at most one. This contradicts the present
case. Now choose a word $g$ moving zero. For any fixed $j$
the coefficient of $z^j$ in $g(z)^m/g'(z)$ divided by $g(0)^m$
is a polynomial in $m$ of degree $j$ with leading coefficient
$(g'(0)/g(0))^j/(j!\,g'(0))$. Pulling back available monomials
of arbitrarily high degree therefore gives every $z^j$.

Use the tracking argument in Section~\ref{plane:s:cmp-disks} for any finite list
of real polynomial fields. Choose a disk $B$ strictly above
the real axis inside a small disk about zero whose closure is
in the domain. Take the four disks in $B$. The last two paragraphs
of the proof in \cite[Section~6]{AO}, on moving several disks
independently and on inverse paths, now apply inside $B$.
For clarity, on finitely many disjoint disks moving by affine
maps with positive real slopes, prescribe their affine velocities
and reflect them on the conjugate disks. Polynomial approximation
on their disjoint union and symmetrization approximate these
velocities by real polynomials. This approximation follows by
moving poles of rational approximants along the connected
complement to infinity, as detailed there. The disks can first
shrink and then move along paths avoiding collisions before
expanding. For a generator use three source disks outside the
forbidden disk and three tiny ones inside it. The first three
move to disjoint tiny disks in the target, and the latter three
cover slightly enlarged disks for the inverse inputs. Strict
margins, tracking and Cauchy estimates give both contractions,
using the reverse lists on the inverse inputs. All trajectories
lie in the small disk, and all intermediate letters are valid
on their neighborhoods as in Section~\ref{plane:s:cmp-disks}. No interval joining
the components of the original real set has been used.

\section{An edge bound for four disks}\label{joint:graph}

Let $\Omega\subset\mathbb C$ be a bounded connected open set,
$J\subset\Omega$ a nonempty compact set and $D_s\Subset\Omega$ four
pairwise disjoint closed disks of positive radius. Index them by
$s=a,\bar a,b,\bar b$ with the fixed-point-free involution
$s\mapsto\bar s$. For each $s$, the map $g_s$ is defined and univalent
on a neighborhood of each of the three disks $D_i$ with
$i\ne\bar s$. It has derivative of modulus below one on each of these
disks and maps them to disjoint compact subsets of the interior of
$D_s$. We impose these assumptions on the four local maps separately.

Consider a nonempty finite graph with $N$ vertices. Each unoriented
edge has both orientations, with inverse labels, and there is at most
one outgoing edge of each label at a vertex. Loops and parallel edges
are allowed. A loop contributes two to the degree and one to the count
of unoriented edges. Write $\|\cdot\|_K$ for the supremum norm on $K$.

\begin{thm}\label{line:thm:graph}
There exist $\delta_0>0$ and $C>0$ depending only on the fixed analytic
data with the following property. Let $0<\theta\le1$, $H\ge1$ and
suppose the vertices carry holomorphic $R_v$ on $\Omega$ satisfying
\[
     \|R_v-\id\|_\Omega\le\delta_0,\qquad
     \|R_v-\id\|_J\ge2^{-H}\qquad\text{for all }v.
\]
For every oriented edge $v\xrightarrow{s}w$, assume
\begin{equation}\label{line:eq:edge}
  \|R_w g_s-g_s R_v\|_{D_i}\le\eps\quad(i\ne\bar s),\qquad
                         \eps\le 2^{-C(H+1/\theta)}.
\end{equation}
Then the number of unoriented edges is at most $(1+\theta)N$.
\end{thm}

Both orientations in \eqref{line:eq:edge} are tested on their own three
allowed disks. The images in one direction need not cover the allowed
inputs in the other.

\begin{proof}
Write $F_v=R_v-\id$. We construct nonnegative weights $p_v(i)$ using
only $F_v$ and the fixed parameters. They satisfy
\[
  \sum_i p_v(i)\le1+\theta,\qquad
  p_v(\bar s)+p_w(s)\ge1\quad(v\xrightarrow{s}w).
\]
The second inequality uses both orientations. Summing it once per
unoriented edge gives the result, since distinct departures use
distinct weights. This also counts a loop correctly.

\smallskip\noindent
\emph{Geometry and scales.}
Choose $0<\kappa<1$ small enough that the concentric disks $D_i^+$ of
radius increased by $\kappa$ lie in $\Omega$. On each allowed $D_i^+$
we may arrange
\[
  2\kappa|x-y|\le |g_s(x)-g_s(y)|\le\rho|x-y|,\qquad \rho=1-\kappa .
\]
Indeed the upper bound follows by integrating the derivative.
Univalence makes the continuous secant quotient, extended by the
derivative on the diagonal, nonzero on a compact neighborhood of
$D_i\times D_i$. Also take $\kappa$ at most the distance between any two
distinct allowed images $g_s(D_i)$, $g_s(D_j)$ for the same $s$.
Set $\delta_0=\kappa$, and let $D\ge1$ bound the disk diameters.
If an oriented edge has error at most $\eta$, then for $x\in D_i$,
$i\ne\bar s$,
\begin{equation}\label{line:eq:transport}
  2\kappa|F_v(x)|-\eta\le |F_w(g_s x)|\le \rho |F_v(x)|+\eta .
\end{equation}

There is an integer $P$ such that every $D_i$ contains a point $x$
with $|F_v(x)|\ge U=2^{-PL}$, where $L=\lceil H\rceil+1$.
Indeed a bound $2^{-PL}$ throughout $D_i$ implies a bound $2^{-L}$
on $J$. To see this, join the center to each point of $J$ by a path
in $\Omega$. Along a finite chain of disks of radius $r$ with centers
at distance at most $r$, the three-circles inequality at radii
$r,2r,4r$ halves the exponent at each step. Choose $r$ separately
for each path so the first disk lies in $D_i$ and the quadrupled disks
lie in $\Omega$. A finite cover by the terminal neighborhoods and the
bound $\|F_v\|_\Omega\le1$ give the claim.

Put $A=1+2D/\kappa$. Choose fixed positive integers $n,S$ with
$\rho^n\le \kappa/2$ and $nA^n2^{-S}\le1/4$. Set
\[
 T=\lceil4n/\theta\rceil+1,\qquad K=PL+S,\qquad
 \sigma=2^{-K}\kappa^{(T+K)n+K},\qquad d_j=\kappa^{j+1}.
\]
We will allow $\eta=4\cdot 2^{-C(H+1/\theta)}$. Increasing $C$ once
ensures $\eta\le \kappa\sigma/2$, since
$\log(1/\sigma)=O(H+1/\theta)$. Call $x$ quiet at $v$ if
$|F_v(x)|\le\sigma$. By \eqref{line:eq:transport} an allowed image of
a quiet point is quiet.

\smallskip\noindent
\emph{Clusters with a displaced witness.}
For integers $0\le k\le K$, disk $i$ has a level $k$ witness if it
contains a point $x$ with $|F_v(x)|\ge \kappa^kU$ and also $n$ quiet
points at distance at most $D\rho^k$ from $x$, pairwise separated
by at least $d_{T+k}$. If $k<K$ and $i\ne\bar s$, their images under
$g_s$ give a witness at level $k+1$ in disk $s$ at $w$. For the
displacement use \eqref{line:eq:transport} and
$\eta\le \kappa\sigma\le \kappa^{k+1}U$.

Level $K$ is impossible. In fact, given $n$ quiet nodes in $D_i$ at
distance at most $d$ from $x\in D_i$ and separated by at least $a$,
interpolation gives, for $B\ge\max(1,2d/a)$,
\[
                   |F_v(x)|\le nB^n\sigma+(2d/\kappa)^n .
\]
The Lagrange basis polynomials at $x$ have modulus at most
$(d/a)^{n-1}$. For the remainder, successively replace a function $f$
by $(f(z)-f(z_j))/(z-z_j)$ for the nodes $z_j$, filling in the
removable singularity. Each step costs at most $2/\kappa$ in supremum norm
on $D_i^+$ by the boundary estimate and the maximum principle. After
$n$ steps the remainder is this divided difference at $x$ times the
product of the $n$ distances in modulus. Now take $d=D\rho^K$,
$a=d_{T+K}$, $B=A/\kappa^{T+K}$. The data term is
$nA^n2^{-S}\kappa^K U$, and the remainder is at most
$A^n(\kappa/2)^K$. Each is at most $\kappa^KU/4$.

Whenever a vertex has witnesses, put weight one on a disk
if it alone attains the largest level. Give all other disks weight
zero, including every disk in case of a tie. For any edge with at least one such
endpoint, choose a witness at the highest level over both endpoints.
All witnesses of that level at the chosen endpoint must be in its
forbidden disk for the edge. Otherwise a higher level would occur at
the other endpoint. Thus the chosen endpoint pays the entire edge.

\smallskip\noindent
\emph{Counts across scales.}
Consider vertices without witnesses. Let $c_i(j)$ be the maximum
number of $d_j$-separated quiet points in $D_i$ at the given vertex,
for $0\le j\le T$. This number is less than $n$, since $n$ such
points together with the displaced point found above would give a
witness at level zero. Write
\[
     a_v(i)=\sum_{j=0}^{T-1} c_{v,i}(j),\qquad M_v=\sum_i a_v(i).
\]
When a quiet point exists in some disk, $M_v\ge T$. Set
$p_v(i)=(a_v(i)+n)/M_v$ in that case.
The total weight is at most $1+4n/T\le1+\theta$.

For an edge between vertices without witnesses, take maximizing
sets in all allowed disks at scale $j<T$ and map them by $g_s$.
Within one disk separation becomes at least $2\kappa d_j$, and between
disks it is at least $\kappa$. Both bounds imply separation by $d_{j+1}$.
Consequently
\[
  \sum_{i\ne\bar s} c_{v,i}(j)\le c_{w,s}(j+1),\qquad
  M_v\le a_v(\bar s)+a_w(s)+n.
\]
Reversing the edge gives the same upper bound for $M_w$. If both
totals are positive, use $\max(M_v,M_w)$ as a common upper bound for
the two denominators to obtain the edge inequality. If exactly one
is positive, the corresponding endpoint alone pays at least one.

\smallskip\noindent
\emph{No quiet points.}
At a remaining vertex disk $i$ attains integer level $k\ge0$ if it
contains $x$ with $|F_v(x)|\le\sigma/2+\rho^k$. Level zero is attained on
every disk and sufficiently high levels are absent. By
\eqref{line:eq:transport} an allowed image attains the next level.
Use the same highest-level rule as for witnesses. It pays every
edge between two remaining vertices, which completes the proof.
\end{proof}

\subsection{Couplings and the endpoint}

\begin{cor}\label{line:cor:copies}
On a probability space with law $\nu$, let $R_v$ be a family as in
Theorem~\ref{line:thm:graph} satisfying the two displacement bounds
almost surely. Assume each evaluation is measurable. For each
$s=a,b$ let $\gamma_s$ be a positive measure on pairs of states,
both marginals dominated by $\nu$. Assume that $\gamma_s$-almost
every pair satisfies \eqref{line:eq:edge} in the indicated direction
and in the reverse direction with label $\bar s$.
For $C$ sufficiently large the sum of the two masses is at most
$1+\theta$.
\end{cor}

\begin{proof}
Let $\tau=2^{-C(H+1/\theta)}$ and $K_0=\bigcup_i D_i$. The restrictions
to $K_0$ of maps satisfying the two displacement bounds form a
separable subspace of $C(K_0,\mathbb C)$. Choose a countable dense
sequence of such restrictions, retaining a genuine representative for
each. Assign to a state the first representative within uniform distance
$\tau$, using a default on any exceptional states for which none exists.
This can be done measurably by testing distance at most $\tau$ at a
fixed countable dense set in $K_0$. The tests give uniform distance at
most $\tau$ on all good states by continuity.

Use the weights of these representatives, which are now measurable in
the state. For almost every coupled pair both states are good by
marginal domination. Substitution increases the edge error by at most
$(1+\rho)\tau$, since $g_s(D_i)\subset K_0$ and both images of a
point of $D_i$ under the maps being compared lie in $D_i^+$.
Thus the new error in each direction is at most $4\tau$, already
allowed in the proof of Theorem~\ref{line:thm:graph}. Integrating its
edge inequality yields
\[
 \sum_{s=a,b}\|\gamma_s\|
 \le \sum_{s=a,b}\int \bigl(p_v(\bar s)+p_w(s)\bigr)\,d\gamma_s(v,w)
 \le \int\sum_i p_v(i)\,d\nu(v)\le 1+\theta .
\]
\end{proof}

\paragraph{One edge per vertex.}
Take $\Omega=\{|z|<6\}$, $J=[0,1]$ and disks of radius $1/10$
centered at $1,-1,3,-3$. Label by the centers, with inverse label
$-r$ for $r$. For $0<e<10^{-2}$ put
\[
                   g_r(z)=r-\frac{e}{z+r}
                     \qquad(r=\pm1,\pm3).
\]
The allowed inputs have $|z+r|\ge1.9$, so the derivative bounds and
strict image conditions hold. The three images are disjoint by
M\"obius injectivity and $g_{-r}=g_r^{-1}$. At a vertex bearing a
single loop labelled $r=1$ in the positive orientation take
\[
                    R(z)=\frac{z+t(1-e)}{1+tz}.
\]
It commutes with both loop orientations, as their matrices and
the matrix of $R$ are linear combinations of the identity and
$\left(\begin{smallmatrix}0&1-e\\1&0\end{smallmatrix}\right)$.
For nonzero real $t$ sufficiently small, $R$ is holomorphic and
arbitrarily close to the identity on $\Omega$, but $R(0)\ne0$.
Choose $H$ large enough to meet the lower displacement bound.
This gives density one and zero error. A second isolated vertex
with a loop labelled $3$ and $9-e$ in place of $1-e$ gives the
same density with both labels present. These are examples for
the abstract disk hypotheses. We make no assertion that they
arise as the nonprojective comparison family of Theorem~\ref{line:t:sch-reach}.
The location of the lower displacement bound matters as well.
For instance, adjoining a vertex with both loops and the identity
map to the one-loop example gives density $3/2$ with a nonzero
displacement at just the original vertex.

\section{Two histories and the cost of the remaining letters}
\label{joint:s:both}

We apply the same graph bound to both models. In each one take
a family of comparison words of common length $\ell$ as specified
below. The probability law $q$ in this section is any strictly
positive law on $\Lambda^\ell$. All random steps are independent.
Here $q$ has no connection with the stationary cut law.

\paragraph{Interval data.}
Suppose the system is nonprojective and satisfies
\eqref{line:eq:sch-close}. Take the data of Theorem~\ref{line:t:sch-reach},
writing $\ell=l$ for the common length in the lists of comparisons
$U^{-1}V$ realizing the two disk transformations and their inverses.

We use a fixed complex tube $O$ about $I$ whose closure is in a
slightly larger tube of univalence and contraction. Shrink the
lower bound $\sigma$ if necessary for the complex lower Lipschitz
bound. When passing to the linearizing coordinate use the
image of a slightly smaller tube for $\Omega$, chosen before
fixing the disk data. All intermediate compact sets needed for
the comparisons lie strictly inside the domain of the states.
In particular if the latter are near enough to the identity,
conjugation into this coordinate is well-defined on $\Omega$.

\paragraph{Holomorphic data.}
Return to the coordinates and the nested neighborhoods of
Section~\ref{plane:s:reduction}. Suppose that the letters are not
all fractional linear and that \eqref{plane:e:cmp-fast} holds.
Apply Theorem~\ref{plane:t:cmp-disks} in case I or
Section~\ref{plane:s:real-lists} in case II on an enlargement of
$I$. In case I an affine coordinate on the enlargement would
be affine by the linear word and Taylor expansion.
These results give four disjoint closed disks $D_i$ in a small
round disk, indexed by $a,a^{-1},b',b'^{-1}$, and maps $g_s$ on
the three disks with $i\ne s^{-1}$. They map those disks into
disjoint compact subsets of the interior of $D_s$. They are
univalent on slightly enlarged disks with derivative moduli
less than $1/2$. The maps use fixed finite lists of comparisons
$U^{-1}V$ of positive words of one length $\ell$, with reversed
lists for inverses. The forward and reverse paths on their
designated inputs stay in compact subsets of the domain, with
room for small perturbations.

Here $h=\id$ in the chosen coordinate. Choose a bounded connected
neighborhood $O$ of $I$ and the comparison compacta, with closure
in a larger domain of the geometric bounds. For the graph use
a slightly smaller domain $\Omega$ containing $I$ and all the
compacta. In both models the compact test set for
Theorem~\ref{line:thm:graph} is $h(I)$, and the four disks satisfy
its hypotheses. In particular Corollary~\ref{line:cor:copies}
applies with $\theta=1/2$.

\subsection{The cost of propagation}

For the interval model, given a holomorphic function $f$ bounded by one in the tube, a
closed interval $J\subset I$ of length at least $\sigma^m$,
and any of the required inner compact sets $K$ (local notation
in this proof), we have
\begin{equation}\label{line:eq:continue-once}
                   \|f\|_K\le\|f\|_J^{c_0/(m+1)} .
\end{equation}
To check this one may enlarge $K$ to contain $I$, and take
a symmetric disc coordinate. The real length of the image of
$J$ is at least $c_1\sigma^m$. Take concentric subdiscs of
radii $r_0<r_1<1$ with $K$ in the smaller one. Unless $f$ is
identically zero, evaluation at a maximum on $K$ shows that
at most $O(-\log\|f\|_K)$ zeros lie in the larger subdisc,
by removing their Blaschke factors. The remaining factor
has modulus at most one on the whole disc and its negative
log modulus on the smaller subdisc is $O(-\log\|f\|_K)$ by
Harnack's inequality. Each removed factor contributes at most
$O(m+1)$ to the mean negative log modulus on the transformed
interval, by integrating the logarithmic singularity. This proves
\eqref{line:eq:continue-once}, including the constant case.

For the holomorphic model, let $F$ be holomorphic on $O$ with $|F|\le1$.
For a fixed compact $L\subset O$ and a word $T$ of length at
most $m$ we have
\begin{equation}\label{plane:eq:propagate}
                  \|F\|_L\le\|F\|_{T(I)}^{c_L/(m+1)} .
\end{equation}
Indeed $T(I)$ contains a disk of radius $c\sigma^m$ about
$T(0)\in K$, by the two-point lower bound and the interior disk
at zero. Apply the three-circles theorem there to reach a uniform
small radius. A bounded chain of overlapping disks compactly in
$O$ propagates to $L$ with fixed extra exponent, by connectedness
and compactness of $L$ and $K$. Similarly information on any one
fixed disk propagates to $I$ with a fixed exponent.

\subsection{One estimate for both models}
We use either \eqref{line:eq:continue-once} with $J=T(I)$
or \eqref{plane:eq:propagate}. The exponent in each case is a
fixed positive constant divided by $m+1$.

In two strings read from the outside, each step is either a fixed
pair of nonempty words of equal length or a common random word
of length $\ell$ drawn independently with law $q$. Denote the two
words used by $A_j,A'_j$, the two prefixes by $P_j,P'_j$, and
the total length by $m$. Define the state
\[
  R_j=(P'_j)^{-1}P_j,\qquad R_0=\mathrm{id},\qquad
               R_{j-1}A_j=A'_j R_j .
\]
The assumptions below refer only to paths in the event of interest.

For step $j$ write $d_j$ for the number of \emph{letters} strictly
after it. A final accuracy on the scale of the whole string will
give a correspondingly better approximation at steps near the
end. This bookkeeping allows a different displacement threshold
at every step.

\begin{prop}\label{joint:p:two}
There are constants $C,c,\delta>0$ with the following property.
Select $g$ of the random steps and fix numbers $E_j\ge1$ at the
selected steps. Suppose on an event all states exist on
$O$, satisfy the state equations and are within $\delta$ of
the identity there. Suppose also that at every selected step
\begin{equation}\label{joint:eq:remaining}
 \|R_j-\id\|_I\ge 2^{-E_j},\qquad
 \|R_{\rm last}-\id\|_I\le 2^{-C(d_j+1)(E_j+1)} .
\end{equation}
Then the probability of the event is at most $2^{-cg}$.
The constants are uniform in the fixed steps, the placement
of the selected steps and the thresholds.
\end{prop}

\begin{proof}

Condition on the event of positive probability $p_*$. At a selected
step write $H,B,F$ for the whole strict past, the present common
word and the whole strict future respectively. The state $S=R_{j-1}$
is a function of $H$. For each possible future $F$ choose one
witnessing path and let $R=R(F)$ be its state just after the step.
If $T,T'$ are the two future products, the identity
$R_j T=T'R_{\rm last}$ shows that on $T(I)$ any two post-step
states with that future differ by at most twice the terminal
tolerance, since $T'$ has Lipschitz constant at most one on
the enlarged domain. Propagate from $T(I)$ with length
$d_j$ as above, using the bound $2\delta\le1$ for the
difference on $O$. Taking $K$ here to denote a compact set
containing all required comparison paths gives
\[
       \|R_j-R\|_K\le 2^{-C_2(E_j+1)}
\]
for arbitrarily large fixed $C_2$ by increasing $C$. The empty
future is allowed. All representatives retain the lower
displacement bound. On the comparison domains we therefore have
\begin{equation}\label{joint:eq:forward}
                        S B=B R+O(2^{-C_2(E_j+1)}) .
\end{equation}
The change of analytic coordinates affects only fixed constants.

Write $e_j^-,e_j^+$ for the conditional mean relative entropies
of $B$ given $H$ and given $F$, respectively, against $q$.
The two chain rules give
\[
            \sum_{j\ {\rm random}}(e_j^-+e_j^+)
                              \le 2\log(1/p_*).
\]
Each chain is the relative entropy of the conditioned word
sequence against its independent law. Extra external randomness
can only decrease this information. We show that each selected
summand is at least a fixed $\xi>0$.

Suppose it is below $\xi$. Write $\lambda,\nu$ for the laws
of $S,R$ after conditioning on the event. Pinsker's inequality
applied to $(B,H)$ and $(B,F)$ gives for every $b$
\[
 \|\mathcal L(S\mid B=b)-\lambda\|_{\rm TV}
  +\|\mathcal L(R\mid B=b)-\nu\|_{\rm TV}\le C_q\sqrt{\xi}.
\]
Indeed the unconditional $B$ masses in this law are within
$O(\sqrt{\xi})$ of $q$, so each is at least half its positive
reference value for small $\xi$. Couple each marginal separately
to the desired law by a maximal coupling. This produces for each
$b$ a coupling of $\lambda,\nu$ obeying \eqref{joint:eq:forward} with
$B=b$ outside an exceptional mass $O_q(\sqrt{\xi})$.

Glue the couplings at $U,V$ over the common first marginal.
For $L=U^{-1}V$, evaluate the first equation at $L(z)$ and
the second at $z$, on the compact sets fixed for this comparison.
The resulting post-step representatives satisfy
\[
             R_U L=L R_V+O(2^{-C_3(E_j+1)})
\]
except on mass $O_q(\sqrt{\xi})$. This uses the lower Lipschitz
bound of $U$ and the validity of the inverse on the enlarged
comparison domains. The same two equations give the reverse
relation on its allowed domains. The fixed lists realizing the
two generators of the disk action can now be glued over their
common marginal $\nu$ at each join. Retain the good part of
each final coupling, of mass $1-O(\sqrt{\xi})$ and with each
marginal bounded by $\nu$. The relations in both directions
hold with the stated error after a fixed loss of constants.

In the comparison coordinate $h$, the states in the support of $\nu$ have
displacement at most $O(\delta)$ on $\Omega$ and at least
$c'2^{-E_j}$ in supremum norm on $h(I)$. First choose $\delta$
small enough for Corollary~\ref{line:cor:copies}. Use $\theta=1/2$
and $H=E_j+C_4$ to allow the fixed loss from $c'$. Taking $C$
large enough makes the two coupling errors meet \eqref{line:eq:edge}.
Their total mass is therefore at most $3/2$, impossible for
small fixed $\xi$. This proves the lower bound on each selected
summand. Summing gives $p_*\le 2^{-\xi g/2}$.
\end{proof}

In particular, when $E_j=E$ for all the selected steps it
suffices to require final displacement at most
$2^{-C(m+1)(E+1)}$. This is the form used for the two attractor problems.
The first application needs the dependence on $d_j$.

\section{Returns and the sum over refinements}\label{joint:sc:returns}

Return to the dependent source of Section~\ref{joint:information}.
Suppose $D<d_0$ and $R>s$. By Lemma~\ref{joint:le:exp} some
distinct products of equal lengths are closer than any fixed
exponential along a sequence of lengths. Indeed an injective
report on the distinct products would cost at least $nR$ bits.
The exact assertion of the lemma rules out the projective case
in the relevant model. In the interval case we have
\eqref{line:eq:sch-close}. In cases I and II we have
\eqref{plane:e:cmp-fast} since $K\subset I$. Thus we can apply
Proposition~\ref{joint:p:two} in both models. Use the uniform
law on words of comparison length $\ell$.

\subsection{The ambiguity event}

Given $L\ge2$ pairs of
length-$n$ targets at distances at most $2^{-t}$ within each
pair, put a common guard of length $K_0 n$ between consecutive
targets. Assume $m_L=nL+K_0n(L-1)\le\log t$. The comparison at
a target end $d$ is $R_d=(U'_d)^{-1}U_d$ for the two prefixes.
A return means
\[
                   \|R_d-\mathrm{id}\|_I\le2^{-2B^d t^3}.
\]
There exist a fixed comparison length $\ell$, $B>1$ and $c_0>0$
such that the event of first return at the last target satisfies
the section bound of Lemma~\ref{cut:le:resample}, for any subset of
the consecutive length-$\ell$ slots in the guards except their
first slots. Here guard lengths are multiples of $\ell$.
The constants work for all sufficiently large $n$, all such
guards and all $L,t$ in the indicated range.
To prove this, prescribe all unselected common slots and resample
any fixed $g$ of the eligible ones. Take one step per target and
one per slot. At each step boundary the two prefix products have
distance at most $L2^{-t}$ on $I$, by telescoping. On the closure
of $O$ they are within $2^{-c't}$, by propagation with length
zero on a larger neighborhood. The inverse radii are at least
$c'\sigma^{m_L}$ by the two-point estimates and the fixed margin
of this closure in the larger domain of univalence. Since
$m_L\le\log t$, all states are defined, satisfy the equations
by univalence and are uniformly as close to the identity as needed.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.94cm,y=.84cm,font=\small,>=stealth]
\fill[ink!8] (0,0) rectangle (2.55,.82);
\fill[sea!7] (2.55,0) rectangle (8.55,.82);
\fill[sea!72!ink] (5.55,0) rectangle (6.55,.82);
\fill[ink!8] (8.55,0) rectangle (10.65,.82);
\fill[ink!8] (12.7,0) rectangle (14.65,.82);
\draw[slate,thin] (0,0) rectangle (10.65,.82);
\draw[slate,thin] (12.7,0) rectangle (14.65,.82);
\foreach \x in {2.55,3.55,4.55,5.55,6.55,7.55,8.55}
    \draw[slate,thin] (\x,0)--(\x,.82);
\node[ink] at (1.275,.41) {$X_i,X'_i$};
\node[white] at (6.05,.41) {$j$};
\node[ink] at (9.6,.41) {$X_{i+1},X'_{i+1}$};
\node[slate] at (11.65,.41) {$\cdots$};
\node[ink] at (13.675,.41) {$X_L,X'_L$};
\foreach \x in {2.55,6.55,14.65}
    \draw[sea,thick] (\x,-.5)--(\x,1.08);
\draw[<->,sea] (2.55,-.36)--node[below] {$u$ letters} (6.55,-.36);
\draw[<->,sea] (6.55,-.36)--node[below] {$d_j$ letters left} (14.65,-.36);
\node[ink,above] at (2.55,1.02) {$d$};
\node[ink,above] at (6.55,1.02) {$d+u$};
\node[ink,above] at (14.65,1.02) {$m$};
\end{tikzpicture}
\caption{A selected common slot $j$ in a guard. There is no return at
$d$ and the first return is at $m$. Propagation across the common
prefix of length $u$ gives the lower displacement bound.
The precision required at $m$ depends on the remaining $d_j$ letters.}
\label{joint:fig:remaining}
\end{figure}

As in Figure~\ref{joint:fig:remaining}, let a selected step $j$ end
$u$ letters after a target end $d$,
and put $m=m_L$, $d_j=m-d-u$. Here $u$ counts only the common
letters since that target. The state $S$ at $d$ and the state
$R_j$ satisfy $S A=A R_j$ for the intervening word $A$. Since
$S$ did not return, we have
\[
        \|R_j-\id\|_I\ge2^{-E_j},
        \qquad E_j=C_1(u+1)B^d t^3
\]
for a fixed large $C_1$. Indeed a smaller displacement would
bound $S-\id$ by $2^{-E_j}$ on $A(I)$ by contraction. In the interval
case $A(I)$ has length at least $\sigma^u$. In the holomorphic
case it contains a disk of radius $c\sigma^u$. Propagating once
with length $u$ gives a return at $d$ if $c_0C_1>2$, where
$c_0$ here is the propagation constant for $I$.
Choose $B>1$ sufficiently large, independently of all lengths,
so that
\[
  C(d_j+1)(E_j+1)
       \le C(C_1+1)(d_j+1)(u+1) B^d t^3
       \le 2 B^m t^3.
\]
Indeed $(d_j+1)(u+1)\le 2^{d_j+u}$ and $d_j+u\ge1$.
Thus the first return at $m$ meets \eqref{joint:eq:remaining}
at every selected step simultaneously. Proposition~\ref{joint:p:two}
bounds its probability by $2^{-cg}$. This gives the asserted
section estimate with $c_0=c$, for every assignment outside
the resampled slots.

Take $h,\gamma,\mathcal G_a$ from Lemma~\ref{cut:le:resample}.
Use $n$ a large multiple of $h$. Choose a multiple $K_0\ge8$ of $\ell$
large enough that $\gamma K_0/h>3\log|\Lambda|+4$, and then an
integer $a_1\ge4(K_0+1)\max(1,\log B)$. Put
\[
   k=2^r,\qquad N=a_1nk,\qquad t=2^N,\qquad b=m_k,
               \qquad r=0,1,\ldots .
\]
The $k$ targets start at $i S_n$, $0\le i<k$, where
$S_n=(1+K_0)n$. For length $l$ let $\cC(l,u)$ be the partition
into components joining products at distance at most
$|\Lambda|^{-l}2^{-u}$. It has diameter at most $2^{-u}$
in each component. Write
\[
      Q_r=\cC(n,t)(P_n),\qquad Q_{r+1}=\cC(n,t^2)(P_n),
          \qquad Z=\cC(b,t^{7/2})(P_b).
\]
The partitions $Q_r$ are nested as $r$ increases.
Let $F_0$ give all guard spellings and the $Q_r$ labels of
each target. This report has accuracy at most
$k2^{-t}\le2^{-t/2}$. Different $Z$ classes have distance
at least $2^{-t^4}$.

For each target $i$, let $E_i$ be the event that its refined
label $Q_{r+1}$ is ambiguous given $Z,F_0$ and the preceding
true target products. Here we test ambiguity on the whole
finite word space. Let
\[
        G_n=\bigcap_{a\ge n/h}\{W_{ah}\in\mathcal G_a\}.
\]
This event has probability tending to one and does not depend
on $r$. Then
\begin{equation}\label{joint:amb}
 p(E_i\cap\theta^{-iS_n}G_n)
       \le\sum_{L\ge2}|\Lambda|^{nL} 2^{-\gamma m_L/h}
       \le |\Lambda|^{-n}2^{-2n}.
\end{equation}
To see this, cancel the common prefix up to target $i$ in
any alternative with a different refined label. The displacement
at the first target end exceeds the return threshold by separation
of refined classes. At the end of the remaining list it is
$O(\sigma^{-2b}2^{-t^{7/2}})$ by two inversions, below the
return threshold since $B^b t^3\le t^{13/4}$. Thus a first return
occurs at some $L$ from the starting target, $L\ge2$.
For each possible list of alternative spellings through this
first return, require the target pairs to be in the same
coarse classes and the indicated first return. Fixing all
letters outside the selected slots fixes the true targets.
The section estimate therefore holds even without conditioning
the original process on the targets. The center slots within
the guards are all eligible, because $n$ is a multiple of $h$
and the center skips the first $\ell$ letters. Their proportion
among the $m_L/h$ slots is at least $K_0/(K_0+2)>3/4$.
Apply Lemma~\ref{cut:le:resample} to this length-$m_L$ segment
and sum over the alternatives. This proves \eqref{joint:amb}
without specifying later targets or later guards.

\subsection{Charging the discarded words only once}

Use $A=A_r$ given by Proposition~\ref{joint:pr:tree} for this $F_0,Z$.
Let $X$ be the vector of refined labels of the $k$ targets.
Define the random variables, at the origin,
\[
       u_r=-\log p(Q_{r+1}\mid Q_r),\qquad
       h_r'=\HH_p(Q_{r+1}\mid Q_r,\mathcal O_n).
\]
Here the first expression is evaluated at the realized pair of
labels. In particular
\begin{equation}\label{joint:surp}
        \sum_r u_r\le -\log p_n(W_n),\qquad
        \sum_r h_r'=\HH(P_n\mid Q_0,\mathcal O_n).
\end{equation}
The partitions eventually separate all the finitely many products.

First $\HH(X\mid F_0)\ge k h_r'$ by the chain rule and further
conditioning each target on its whole exterior. Giving the
event $A$ costs at most one bit. On $A^c$ use the product of
the individual fine-given-coarse probabilities as a prediction
for the vector. Thus
\[
 p(A)\HH_{p_A}(X\mid F_0)\ge
 k h_r'-1-\sum_{i<k}\E[\ind_{A^c}u_r\circ\theta^{iS_n}].
\]
For the upper estimate after giving $Z$, the chain rule for
refined labels would not yet give the preceding \emph{products}
used in $E_i$. Accordingly we use the chain rule for information
about the entire vector of products $P^{(i)}$, and reduce
each increment to the corresponding refined label $X_i$. This gives
\[
 \HH_{p_A}(Z\mid F_0)
 \ge\sum_{i<k}
   \left(\HH_{p_A}(X_i\mid F_0,P^{(<i)})
         -\HH_{p_A}(X_i\mid F_0,P^{(<i)},Z)\right).
\]
For the first sum the same lower bound just given for $X$
holds with the same one-bit cost. Indeed apply the inequalities
to the full expansion in the true law. Giving $A$ at term $i$
costs at most $\MI(P^{(i)};A\mid F_0,P^{(<i)})$ and these sum to
at most one. On the discarded part again predict the individual
refined labels from their own coarse labels. For the second sum
use exact prediction when there is no ambiguity, and the same
individual predictor on $E_i$, which is known from the conditioning
variables. By \eqref{joint:treebound} we conclude
\begin{equation}\label{joint:charge}
 h_r'\le C_\eta\bigl(k^{-1}+a_1 n(e_{v_-}-e_{v_+})\bigr)
  +\frac1k\sum_{i<k}\E[(\ind_{A^c}+\ind_{E_i})u_r\circ\theta^{iS_n}],
\end{equation}
with $v_-=\lfloor t/8\rfloor$, $v_+=\lceil t^7\rceil$.
All constants are independent of $r,n$.

Sum \eqref{joint:charge} only over strict refinements, at most $|\Lambda|^n$.
The geometric sum is bounded. Splitting into four residue classes
of $r$, the differences telescope as an upper bound by
$4e_{\lfloor 2^{a_1n}/8\rfloor}=o(1)$. To handle unbounded
surprises, put $V_n=-\log p_n(W_n)$ and
$L_n=(2+3\log|\Lambda|)n$. Counting words gives
$\E[V_n\ind_{\{V_n>L_n\}}]\lesssim L_n|\Lambda|^n2^{-L_n}$.
By \eqref{joint:surp} the total contribution from this tail is $o(1)$
after recentering each target by stationarity.
On $V_n\le L_n$, the contribution from the last event in
\eqref{joint:good} and from \eqref{joint:amb} is $o(1)$ after summation,
using $p\{p_b(W)<2^{-a_0 N}\}\le2^{-2N}$ and $N\ge a_1 n$.
The remaining contribution from ambiguity is bounded by
$\E[\ind_{G_n^c}V_n]=o(n)$, since $G_n$ is common to all
refinements.

It remains to charge the two exceptional ends in \eqref{joint:good}.
After centering at the $i$-th target, these terms are bounded by
\[
 \E\left[u_r
   \left(\frac1k\sum_{i=0}^{k-1}\ind_{B_-}\circ\theta^{-iS_n}
      +\frac1k\sum_{j=0}^{k-1}\ind_{B_+}\circ\theta^{n+j S_n}
   \right)\right].
\]
For the second sum use $b-iS_n=n+(k-1-i)S_n$. Take the supremum
in $k$ inside each parenthesis. For any measure-preserving $T$ and $p(B)\le\eta$ the mean of
$\sup_{k\ge1} k^{-1}\sum_{i<k}\ind_B\circ T^i$ is at most
$\eta(1+\ln(1/\eta))$. Indeed, set
$F_m=\max_{0\le j\le m}\sum_{i<j}(\ind_B-\lambda)\circ T^i$.
On $E_m=\{F_m>0\}$ we have
$F_m=\ind_B-\lambda+F_{m-1}\circ T$. Since $F_m\ge F_{m-1}\ge0$,
integration gives $\lambda p(E_m)\le p(B)$. Let $m\to\infty$
and integrate $\min(1,\eta/\lambda)$ over $0<\lambda<1$.
Apply this with $T=\theta^{\pm S_n}$ and the corresponding
events $B_-$ and $\theta^{-n}B_+$. Hence by \eqref{joint:surp} the
cost over all refinements is at most
$O(L_n\eta(1+\ln(1/\eta)))+o(1)$ uniformly in $n$, and
\[
         \limsup_{n\to\infty,\ h\mid n}
                  \HH(P_n\mid Q_0,\mathcal O_n)/n
                            \lesssim\eta(1+\ln(1/\eta)).
\]
Let $\eta\downarrow0$ and use \eqref{cut:out}. Lemma~\ref{joint:le:exp}
at a fixed exponent $a>a_1$ gives $\HH(Q_0)\le ns+o(n)$, since that
report determines the first component label. We obtain $R\le s$
along these multiples and hence in the limit, a contradiction.

Together with $s\le R$ and the affine cases this proves
Theorems~\ref{line:th:analytic} and~\ref{plane:th:analytic}.
The two places where uniformity in the length was essential
were the choice of the typical set before the resampling event
and the control of discarded words at the two ends. Neither
step used a uniform comparison of cylinder probabilities.

\subsection{What changes for an attractor?}\label{bridge:pressure}

For a fixed stationary process we could discard a set of small
probability at the two ends and then let that probability tend
to zero. If we choose one spelling of each length-$n$ product
and give it its pressure weight, the resulting law can vary
with $n$. Even after we make the blocks independent, a comparison
word of fixed length need have no useful lower probability
inside one such block.

There is one part of the preceding proof that can be used
unchanged. Proposition~\ref{joint:p:two} is an estimate on
two fixed strings with prescribed random positions. It puts
no distributional hypothesis on the pair of fixed words. In
the measure problem we obtained the estimate on \emph{sections}
of a first-return event, then used Lemma~\ref{cut:le:resample}
to get back to the original process. For the set problem we
are free to put independent uniform words in the gaps. We
can then condition on two candidate strings directly. What we
need from their collision probability is a bound on the loss
of entropy of the vector of labels. This is exactly the
purpose of Lemma~\ref{line:l:collision}.

The distinction also explains the form of the tolerance in
\eqref{joint:eq:remaining}. In a first return we know very
different lower bounds on the displacements at different
slots. In a collision test a common threshold is sufficient,
at the price of using the whole length in place of $d_j$.
Both applications start from the same disk action.

The notation now changes. In the pressure proofs $D$ is the
Hausdorff dimension of the set, the law on products is chosen
as part of the argument, and $s$ is available as a pressure
parameter. The measure theorems apply to auxiliary systems only
after their hypotheses have been checked.

\addtocontents{toc}{\protect\morecontents}
\clearpage
\renewcommand{\tocjump}{\hyperlink{continuation}{Contents}}

\clearpage
\renewcommand{\area}{\hyperref[part:interval]{\color{slate}Chapter 4\quad Real analytic attractors}}
\part{Distinct products and real analytic attractors}\label{part:interval}

\phantomsection\label{pressure:guide}
\noindent Both pressure proofs start from the loss across joins illustrated
in the \hyperref[intro]{Introduction}. We need to control that loss for laws
whose support and weights can change with the length. We give
the interval argument first. The following table pairs the
steps that have a holomorphic counterpart. The last column
indicates why we return to these steps in Chapter~\ref{part:complex}.

\medskip
\begingroup\small
\noindent\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}llp{.39\linewidth}@{}}
\toprule
Step & Interval & Plane & Additional feature in the plane\\
\midrule
Projective selection & \S\ref{line:s:mobius-free} & \S\ref{plane:sec:complex-projective} &
Preserving a nonreal multiplier\\[4pt]
Collisions & \S\ref{line:s:many} & \S\ref{plane:sec:guards} &
Propagation from an image disk\\[4pt]
Inner map & \S\S\ref{line:s:direct}--\ref{line:s:transfer} & \S\ref{plane:sec:reverse} &
Complex coefficients and directions\\[4pt]
Observation & \S\ref{line:s:packet-clock} & \S\ref{plane:sec:clock} &
Two adjacent powers in the planar test\\[4pt]
Change of scale & \S\S\ref{line:s:gate}--\ref{line:s:long} & \S\ref{plane:sec:long} &
A choice of orientation\\[4pt]
Refinement & \S\S\ref{line:s:info}--\ref{line:s:telescope} & \S\ref{plane:sec:one} &
The angular coordinate\\[4pt]
Final deficit & \S\S\ref{line:s:base}--\ref{line:s:recycle} & \S\ref{plane:sec:splice} &
The cap determined by the geometry\\
\bottomrule
\end{tabular*}
\endgroup

\section{The pressure deficit to exclude}
\label{line:s:pressure}

We now prove Theorem~\ref{line:t:formula}. Return to the original
family \eqref{line:eq:hyp}, with \emph{no} restriction on the
distances of distinct products. In the rest of the proof
$D=\dimh K$ and $s$ will be available as a variable, in
particular for the pressure $P(s)$. Recall that $M=|\Lambda|$
and $L(W)=-\log\|W'\|_I$. We continue to use the distortion and
chart estimates of Section~\ref{line:sc:first}.

For the upper bound, if $s>s_0$ then $\sum_n Z_n(s)<\infty$.
Stop each address when the norm first falls below $r<1$.
Its immediate parent has norm at least $r$. Each distinct
parent admits at most $M$ children, even if it has many
spellings. Counting parents separately at each length
therefore gives a cover by intervals of length at most
$r$, of cardinality at most
$M r^{-s}(1+\sum_{n\ge1}Z_n(s))$. This gives the upper box bound. Taking high powers of
two generators with different fixed points gives a separated
pair, so $D>0$. It remains to rule out
\begin{equation}\label{line:eq:contrary}
                         D<1,\qquad P(D)>0 .
\end{equation}

For any law on $\mathcal D_n$ the relative entropy inequality
gives $\HH(W)-D\E L(W)\le\log Z_n(D)$, with equality for
probabilities proportional to $2^{-D L(W)}$. In particular,
when $D<1$ the theorem is equivalent to
\begin{equation}\label{line:eq:variational}
 \limsup_{n\to\infty}\ \sup_{\mathcal L(W)\ {\rm on}\ \mathcal D_n}
            \frac{\HH(W)-D\E L(W)}{n}\le0 .
\end{equation}
Here the law need have no compatibility across lengths.

\paragraph{Structure of the proof.}
The projective
case is treated in Section~\ref{line:s:mobius-free}. For the
nonprojective case we use three estimates.
\begin{enumerate}
\item Sections~\ref{joint:s:both} and~\ref{line:s:many} control
collisions within prescribed coarse classes when independent
words are placed between the targets. They use the local
transformations of Theorem~\ref{line:t:sch-reach}. This is the
only point where we need a pair of distinct maps as close
as desired on an exponential scale.
\item Sections~\ref{line:s:direct}--\ref{line:s:packet-clock} recover
information available at exponential precision. Finite sets
of changes of coordinate give independent polynomial
directions. Varying the length of a power of a generator
then lets us pass from a report of a product to its value
at one random point.
\item Sections~\ref{line:s:gate}--\ref{line:s:telescope} give an
estimate with leading constant arbitrarily close to one at
all finer precisions. A separated subsystem supplies enough
randomness for this test while losing arbitrarily little
entropy relative to its contraction.
\end{enumerate}
Sections~\ref{line:s:base}--\ref{line:s:recycle} combine these
estimates and prove the theorem in the nonprojective case.
The key comparison is between the information deficit of
the new system and that of a previously chosen block law,
both divided by the number of retained independent words.
All choices except the number of such words needed per
target letter may be made anew for each old law.

\section{Summing over collisions}\label{line:s:many}

\begin{lem}\label{line:l:collision}
Let $X,G$ be independent finite random variables and
$V=V(X)$ a vector of $k$ labels, with at most $R_i$
possible values in coordinate $i$. Write $d$ for the number
of differing coordinates. If a report $Z=Z(X,G)$ satisfies
\[
  \pr_G\{Z(x,G)=Z(x',G)\}\le a^{d(V(x),V(x'))}
                          \quad(x,x'\in\supp X)
\]
for some $a\ge0$, with $0^0=1$, then
\[
             \HH(V)-\HH(Z\mid G)
                      \le \sum_{i=1}^k\log(1+(R_i-1)a).
\]
\end{lem}
\begin{proof}
Put $p_x=\pr(X=x)$, $m_v=\pr(V=v)$ and
$r_g(x)=\sum_{x'}p_{x'}\mathbf1_{\{Z(x',g)=Z(x,g)\}}$.
These masses are positive at sampled values. By concavity,
\begin{align*}
 \HH(V)-\HH(Z\mid G)
    &=\E\log\frac{r_G(X)}{m_{V(X)}}\\
    &\le\log\sum_{x'}p_{x'}\sum_{v:m_v>0}
              \sum_{x:V(x)=v}\frac{p_x}{m_v}a^{d(v,V(x'))}\\
    &\le\log\prod_{i=1}^k(1+(R_i-1)a).
\end{align*}
For the last step the inner weights sum to one. Enlarge the
remaining sum to the product of the individual label sets
and sum in each coordinate.
\end{proof}

Take $k$ targets $X_i$ with at most $M^n$ possible distinct
maps in each position, using one spelling per map, and
form a product
\[
                        P=X_1G_1\cdots X_kG_k .
\]
Assume each target in a given slot has the same positive
length, at most $2n$. The guards $G_i$ are made by first
choosing template data independent of the targets. These
specify all guard letters except at prescribed disjoint
slots, at least $L$ slots per guard, including the last one.
Fill all those slots with independent words of law $q$,
independently of the targets and template. The total
original length is at most $m$ for every choice.
A common prefix specified by the template may also be
included in this bound.

For $v>0$ write $\cC_v$ for the connected-component
partition of a fixed target support, joining maps of
uniform distance at most $M^{-n}2^{-v}$. Then each class
has diameter at most $2^{-v}$, and two classes at the same
level have distance greater than the edge threshold.
Take $u\ge t\ge C m$. Give in $F$ the template, all
inserted words and the labels $\cC_t(X_i)$. Let $Z$ be a
finite report such that given $F,Z$ the product $P$ has
uniform diameter at most
\begin{equation}\label{line:eq:collision-scale}
                             2^{-C(m+1)^2(u+n+1)} .
\end{equation}
The report can be any function of these records, including
the targets.

\begin{prop}\label{line:p:many}
For $C$ sufficiently large and $c>0$ depending only on the
original system and the fixed comparisons and law $q$,
\begin{equation}\label{line:eq:many}
 \HH((\cC_u(X_i))_{i=1}^k\mid F)
 \le \HH(Z\mid F)+k\log\big(1+(M^n-1)2^{1-cL/2}\big).
\end{equation}
The law of the target vector may be arbitrary.
\end{prop}
\begin{proof}
Fix the template and the coarse labels. Compare any two
possible target vectors with the same guard choices. Write
$d$ for the number of different $\cC_u$ labels. Remove
any initial common prefix, with inverse cost at most
$2^{O(m)}$. Use the steps of Proposition~\ref{joint:p:two},
each target being one step. At all step boundaries the
prefix maps differ on $I$ by at most $k2^{-t}$ and on a
smaller fixed complex tube by $2^{-c_1 t}$, by
\eqref{line:eq:continue-once} on the full interval after
normalizing by a common bound. Here the length parameter
in \eqref{line:eq:continue-once} is zero since $J=I$, so the
exponent is fixed independently of the word length. The states $R_j$ therefore
exist on a fixed tube and are uniformly close to the
identity, for $C$ large. Indeed on a slightly larger tube
a product maps a disk of fixed radius about each permitted
input onto a set containing a disk of radius at least
$c_2\sigma^m$ about its image, by the lower Lipschitz bound.
Choose the comparison tube inside these domains from the
start. The state equations follow by univalence. When the
reports coincide the terminal displacement is at most
$2^{-C(m+1)^2(u+n+1)+O(m)}$.

At a differing position with targets $X,X'$ we have
$\|X-X'\|_I>M^{-n}2^{-u}$. Since $R_{\rm in} X=X'R_{\rm out}$,
one of the two adjacent states has displacement on $I$
greater than $M^{-n}2^{-u}/3$. Choose such a side for
each difference. The first target can only choose its right.
Every selected guard is adjacent to at most two targets,
so at least $d/2$ distinct guards are selected.

Throughout each selected guard the displacement at every
step boundary is at least $2^{-E}$, for
$E=C_3(m+1)(u+n+1)$. To verify this, for any common
subword $B$ in a guard the states satisfy $S B=B R$.
If the terminal state $R$ has large displacement, the
initial displacement is at least $\sigma^m$ times as
large. If the initial state $S$ has large displacement,
a small terminal displacement bounds $S-\mathrm{id}$ on
$B(I)$ and \eqref{line:eq:continue-once} applies with
$|B(I)|\ge\sigma^m$. This gives the claimed bound in
both directions.

For each prescribed side assignment, Proposition~\ref{joint:p:two}
applies with all the inserted slots of the selected guards
and this value of $E$, by increasing $C$ in
\eqref{line:eq:collision-scale}. The collision probability is
therefore at most $2^d 2^{-cLd/2}$ after the union over
assignments. Apply Lemma~\ref{line:l:collision} to the target
vector and the independent guard fillings on the fixed
fiber, then average. This proves \eqref{line:eq:many}.
\end{proof}

In particular fix $b\ge1$ large enough in terms of $c,M$.
For independent identically distributed targets with law
that of $X$, and $L\ge bn$, we have
\begin{equation}\label{line:eq:split}
 \HH(\cC_u(X)\mid\cC_t(X))\le \frac1k\HH(Z\mid F)
                   +e_n\,\mathbf1_{\{\cC_u\ne\cC_t\}},
      \qquad e_n=2^{-(2+\log M)n}
\end{equation}
for all sufficiently large $n$. When there is no change
on the support the left side vanishes. Along any nested
sequence of levels the number of strict refinements is at
most $M^n-1$, so the entire error over consecutive levels
is at most $2^{-2n}$. This bound requires no lower estimate
on the nonzero masses and no upper estimate on the last
level needed for exact separation.
\section{Independent finite families of infinitesimal coordinate changes}
\label{line:s:direct}

Let $f_*$ be any generator and let $h$ be its real analytic
linearizing coordinate, with $hf_*=a h$, $0<|a|<1$, and
$h'$ nowhere zero on $I$. Such a coordinate including a neighborhood
of the whole interval is constructed in Section~\ref{line:sc:first}. For an analytic change of variable $C$
the pullback of a real analytic vector field $p$ is
\[
                   C^*p=(p\circ C)/C'.
\]
We use the real vector space of real analytic germs on $I$,
and denote by $\mathcal P_d$ its subspace of real polynomials
of degree at most $d$.

\begin{lem}\label{line:l:orth}
If the generators are not simultaneously projective in an
analytic coordinate, then for every two positive integers
$d,s$ there are positive words $B_1,\ldots,B_s$ such that
\[
                  (hB_1)^*\mathcal P_d,\ldots,
                  (hB_s)^*\mathcal P_d
\]
are in direct sum.
\end{lem}

\begin{proof}
First, the operators $T_i=f_i^*$ are injective. We claim there
is no nonzero finite dimensional subspace $E$ with $T_i E=E$
for all $i$. In the coordinate $h$, the operator of $f_*$
is $p(z)\mapsto p(az)/a$. On an invariant finite dimensional
space the characteristic polynomial of this operator vanishes.
Applied to the power series at zero, this allows only the
finitely many monomials whose distinct eigenvalues $a^{j-1}$
are roots of the characteristic polynomial. Analytic continuation
and interpolation in the operator show that the space is spanned
by monomials. A branch $g=hf_i h^{-1}$ moving zero exists,
and pulling back any monomial by this branch gives a nonzero
constant term. Thus the space contains $1$. Write $D_0$ for
its largest degree. For every branch $g$,
\[
             P=1/g',\qquad Q=g^{D_0}/g'
\]
are polynomials of degree at most $D_0$. For $D_0=0$ each
branch is affine. For $D_0\ge1$ differentiate $Q/P=g^{D_0}$
to get $g(PQ'-P'Q)=D_0 Q$. The factor multiplying $g$ is
not identically zero, so $g=A/B$ with coprime polynomials
$A,B$. The identity $QB^{D_0}=PA^{D_0}$ forces
$A^{D_0}\mid Q$ and $B^{D_0}\mid P$. Thus both $A$ and $B$
have degree at most one. In either case the same coordinate
makes every branch fractional linear, contrary to hypothesis.

For the next step let $U$ be the random limiting normalized
chart of a sequence of independent positive-probability
letters extended on the left as in Section~\ref{line:sc:first}.
Write $\mathcal L=U^*\mathcal P_d$. The law of $\mathcal L$
is stationary for the injective operators $T_i$, since
postcomposition by an invertible affine map preserves the
polynomial space under pullback. Given a finite dimensional
space $E$, $\dim(E\cap\mathcal L)$ is measurable, as can be
seen from minors of the evaluation matrix on a countable
dense set. In fact we claim
\[
                 \mathbb E\dim(E\cap\mathcal L)=0 .
\]
If this fails, for small $\theta>0$ the functional
\[
   \mathfrak f(H)=\mathbb E\dim(H\cap\mathcal L)-\theta\dim H
\]
has a positive supremum $v$ over finite dimensional subspaces.
It is bounded above by $d+1-\theta\dim H$. Moreover
\[
        \mathfrak f(H\cap H')+\mathfrak f(H+H')
                  \ge \mathfrak f(H)+\mathfrak f(H'),
\]
by the dimension formula inside $\mathcal L$. Let $d_0$ be
the least dimension in which the supremum is approached.
For sufficiently small $\epsilon>0$ two subspaces of dimension
$d_0$ within $\epsilon$ of $v$ must coincide. Indeed their
intersection is within $2\epsilon$ of $v$, whereas the supremum
over smaller dimensions is strictly lower. Hence a unique
maximizer $H$ of that dimension exists. For each $i$ put
$H_i=T_i^{-1}H$ with preimage taken on the space of germs.
Then $\dim H_i\le d_0$, and stationarity and injectivity give
\[
           v\le\sum_i p_i\mathfrak f(H_i)\le v .
\]
All the $H_i$ therefore equal $H$, giving $T_i H=H$,
a contradiction.

Finally the normalized maps $hB$ for finite prefixes $B$
of the random sequence converge on $I$, together with their
first derivatives, to $U$ after affine normalization. This
follows from bounded distortion and the shrinking diameter
of $B(I)$, since postcomposition by $h$ only changes the
normalized maps by $O(\rho^{|B|})$. If $(hB)^*\mathcal P_d$
met a given $E$ nontrivially for every $B$, the limiting
space would do so as well, by vanishing of all full-size
evaluation minors. This contradicts the claim. Choose each
next $B$ with $E$ the sum of the previously chosen spaces.
\end{proof}

\section{Recovering the inner map of a composition}
\label{line:s:transfer}

For a finite string $W$ put $D_n=f_*^{\lceil\epsilon n\rceil}$
where $\epsilon>0$ is fixed. We use such a contraction on each
side of a segment. Allow $W$ to have any law on maps of
length at most $C_0 n$, and put $X=W D_n$. Let $R(X)$ denote
a label with the property that
\begin{equation}\label{line:eq:label}
          \|X-X'\|_I\le2^{-C_1 n}\ \Longrightarrow\
                                   R(X)=R(X').
\end{equation}
In particular one may take connected components at this
distance. We will observe a word having the form
\[
                         A D_n B_i X S ,
\]
where $A$ is an unknown outer product and $S$ a known inner
product. Both may be very long. The choice $i$ is uniform
among $s$ possibilities, independent of $X,S$, and $X,S$
are independent. We do not assume independence of $A$.
The law of the variables may depend on the choice of a
positive integer $u$.

\begin{prop}\label{line:p:transfer}
Given $\epsilon,C_0,C_1,s$ there are fixed marker words
$B_1,\ldots,B_s$ with the following property. Given $C_2$
there is a constant $C_3$ such that for every $u\ge1$ and
$|A|,|S|\le C_2 u n$ a report $P$ of the whole word of
uniform diameter at most $2^{-C_3 u n}$ satisfies
\begin{equation}\label{line:eq:transfer}
     \HH(R(X)\mid P,S,i)\le \HH(X)/s+O(\log(n+1)).
\end{equation}
The estimate holds for all sufficiently large $n$, uniformly
in $u$. Reports may use additional randomness, provided the diameter
bound for a given report value holds across all its realizations.
\end{prop}

\begin{proof}
We work on fixed complex neighborhoods of $I$, shrinking them
finitely many times. Products in the original coordinate have
uniformly bounded distortion on these tubes, by Section~\ref{line:sc:first}. In particular after normalizing by their derivative
at a point of $I$ they are uniformly bi-Lipschitz on a smaller
tube. This follows by the uniform bounds on the normalized second
derivative and the positive lower derivative on $I$, using the
real part of the derivative on the convex tube. Around zero
the maps $F_A=A h^{-1}$ have the same uniform derivative and
inverse bounds after affine normalization at zero. Write
$\lambda=a^{\lceil\epsilon n\rceil}$ and $C_i=hB_i$.

Fix $E>C_1+10$. Choose $d$ so large that
$|\lambda|^d\le2^{-(E+10)n}$, and take the $s$ words of
Lemma~\ref{line:l:orth} for this $d$. We record some finite dimensional
bounds before making any choices of auxiliary bins.

For a tuple of polynomials $p_i\in\mathcal P_d$ close to the
identity in coefficient norm, define
\[
   \psi_{i,p_i}=C_i^{-1}p_i C_i,\qquad
   \Psi_{\mathbf p}=\psi_{s,p_s}\cdots\psi_{1,p_1}.
\]
They are well defined on a fixed complex tube, including all
intermediate points, since each $C_i$ is univalent on an enlarged
tube. The differential of $\mathbf p\mapsto\Psi_{\mathbf p}$
at the identity tuple is
$\sum_i C_i^*\dot p_i$. It is injective. For each $z\in I$,
Taylor coefficients through some finite order at $z$ already
give an injective differential, by analyticity and finite
dimension. By continuity and compactness an order $J$ works
simultaneously on $I$ with a uniform lower singular value.
After shrinking the coefficient ball, for every $z\in I$
we have
\begin{equation}\label{line:eq:jets}
   |\mathbf p-\widetilde{\mathbf p}|
       \le C_4 \max_{j\le J}
        |\Psi_{\mathbf p}^{(j)}(z)-\Psi_{\widetilde{\mathbf p}}^{(j)}(z)|.
\end{equation}
Indeed subtract the differential at the identity and use
the uniform derivative estimate for the remainder along a
straight segment.

We adjoin to $P$ a label $D(X)$ giving the sign of $X'(0)$,
the bin of $X(0)$ of a small fixed width $\eta$, and the bin
of $\log|X'(0)|$ of the same width. The cost is $O_\eta(\log(n+1))$.
Fix $i,S$ and take two realizations with the same enlarged
report. Use stars on the second realization. We will obtain a
map $\varphi$ with
\begin{align}
  &\|X^*-\varphi X\|_I\le 2^{-C_5 n},\label{line:eq:link}\\
  &\varphi=C_i^{-1}p C_i,\qquad
       p\text{ analytic near }C_i(I),\quad
       \|p-p_{\le d}\|\le 2^{-En}.
       \label{line:eq:expand}
\end{align}
Here $p_{\le d}$ is the degree $d$ Taylor polynomial at zero.
The bound in \eqref{line:eq:expand} holds on a fixed complex
neighborhood containing zero and $C_i(I)$. The polynomial
can be required to be in the coefficient ball used in
\eqref{line:eq:jets}. The value $C_5$ is a sufficiently large fixed
constant chosen after $J$.

We give the details of this continuation since the initial
observation is on a very short interval. With $x_0=S(0)$ put
$v_0=C_i X(x_0)$, $v_0^*=C_i X^*(x_0)$ and define
\[
                p(v)=\lambda^{-1}(F_{A^*})^{-1} F_A(\lambda v)
\]
on the branch at $\lambda v_0^*$. First the ratio
$|F_A'(\lambda v_0)/F_{A^*}'(\lambda v_0^*)|$ lies between two
fixed positive constants, and the signed ratio is $1+O(\eta)+o(1)$.
In fact, equality of the reports gives value error at most
$2^{-C_3 un}$ and derivative error at most $O(2^{-C_3 un/2})$
at zero for the whole products by a one-sided difference and
uniform second derivative bounds. The derivatives of both
whole products are bounded below by $2^{-C_6 un}$ in modulus
for a fixed $C_6$ independent of $C_3$. Divide using the chain
rule, in which $S'(0)$ and $\lambda$ cancel. The ratio of
$(C_i X)'(x_0)$ and $(C_i X^*)'(x_0)$ is $1+O(\eta)+o(1)$,
because $X(I),X^*(I)$ have diameter $O(\rho^{\epsilon n})$,
and the logarithmic derivative of $W$ is uniformly bounded
on $D_n(I)$. In this comparison the possibly nonconstant
ratio $D_n'(x_0)/D_n'(0)$ cancels as well. This proves the assertion, taking $C_3$ large.
Also $p(v_0)=v_0^*+o(1)$ since $|F_{A^*}'|$ and
$|\lambda|$ have the stated exponential lower bounds.

Normalize $F_A,F_{A^*}$ at $\lambda v_0,\lambda v_0^*$
by affine maps. The inverse for the latter exists on a fixed
disk in its normalized coordinate. Thus $p$ exists throughout
any prescribed fixed disk containing all $C_i(I)$ for sufficiently
large $n$, with $p(v_0)-v_0=O(\eta)+o(1)$ and
$p'(v_0)=1+O(\eta)+o(1)$. In the normalized inverse composition
the input changes by $\lambda(v-v_0)$ with uniformly bounded
linear factors. Cauchy's bounds there give
$p^{(j)}(v)=O_j(|\lambda|^{j-1})$ for each fixed $j\ge2$
on this disk. Taylor's formula proves \eqref{line:eq:expand}, and
choosing $\eta$ sufficiently small gives the coefficient
condition and the asserted domains for $\varphi$. On $S(I)$
inversion of the original report yields
$\|X^*-\varphi X\|_{S(I)}\le 2^{-(C_3-C_7)un}$ for a fixed
$C_7$.

We will use the following elementary observation twice. A real
analytic function with uniform derivative bounds up to order
$j+1$ which has modulus at most $2^{-L}$ on an interval of
length at least $2^{-M_1}$ has at either endpoint derivative
of order $j$ bounded by
\[
                   O_j(2^{-L/(j+1)})
       \quad\text{if}\quad L/(j+1)\ge M_1+\log(j+1).
\]
Take the one-sided difference of step $2^{-L/(j+1)}$.
The same bound holds at an interior point with one extra unit
in the scale condition.

Apply this observation to $W^*-\varphi W$ on $D_n S(I)$,
whose length is at least $2^{-C_8 un}$. On a fixed tube
around $I$ the function is uniformly bounded. Choose $J_1$
so that $\rho^{\epsilon n(J_1+1)}\le2^{-(C_5+2)n}$ and
then $C_3$ large enough to recover its derivatives through
order $J_1$ at $D_n S(0)$ to within $2^{-(C_5+2)n}$.
Taylor expansion over $D_n(I)$ gives \eqref{line:eq:link}.
The word $B_i$ and the constants do not depend on $u$.

It remains to turn this comparison into an entropy estimate.
For each fixed $S$, start $X_0$ with the original law of $X$.
At step $i=1,\ldots,s$ draw the joint enlarged report with
the conditional law given $X_{i-1},S,i$ and then sample $X_i$
from the conditional law given that enlarged report, $S,i$.
Use fresh conditional randomness at every step. Each $X_i$ has
the original law, and
\[
  \HH(R(X_i)\mid X_0,\ldots,X_{i-1},S)
              \ge \HH(R(X)\mid P,D(X),S,i)
\]
with $i$ fixed on the right. This follows by additionally
revealing the sampled report. Both points of each transition
are compatible with one enlarged report for marker $i$.

We claim that $X_0,X_s$ determine all the intermediate labels.
Along a possible path let $\varphi_i$ be furnished by
\eqref{line:eq:link}. The composition $\Phi=\varphi_s\cdots\varphi_1$
is bounded on a fixed tube, and differs on $X_0(I)$ from
the analogous composition for another path with identical endpoints
by at most $O(2^{-C_5 n})$. This follows from the bounded
Lipschitz constants and the fixed number $s$ of steps.
The interval has length at least $2^{-C_9n}$. By the difference
estimate the jets through order $J$ at $X_0(0)$ for the two
compositions are within $2^{-En}$, for $C_5$ sufficiently
large in terms of $J,C_9,E$. Replace all $p_i$ by their Taylor
polynomials in the compositions. Their jets through order
$J$ change by $O(2^{-En})$, by \eqref{line:eq:expand} on the
fixed enlarged tube and Cauchy's bounds on an inner one.
Now \eqref{line:eq:jets} implies that each pair of corresponding
polynomials differs by $O(2^{-En})$. Hence even the intermediate
maps $X_i$ on $I$ agree up to $O(2^{-En}+2^{-C_5 n})$.
Taking $C_5>E$ gives equality of their labels by \eqref{line:eq:label}.

By the chain rule the sum of the $s$ conditional entropies is
therefore at most $\HH(X_s\mid X_0,S)\le\HH(X)$. Divide by $s$
and pay for the bins. This proves \eqref{line:eq:transfer}.
\end{proof}
\section{From reverse tests to the forward point in one packet}
\label{line:s:packet-clock}

Assume $D=\dimh K<1$. Write $[x]_r=\lfloor 2^r x\rfloor$
coordinatewise, $H_r(X)=H([X]_r)$, and $L(A)=-\log\|A'\|_\infty$.

For each $n$ take a random packet $T=T_n$ of the form
\begin{equation}\label{line:eq:clock-packet}
                    T=M_n U_n f^{J_n}B_n .
\end{equation}
The pair $(U_n,B_n)$ may have an arbitrary joint law on products
of the original generators, including the empty product.
The auxiliary marker $M_n$ is a word of $\lceil\sqrt n\rceil$
independent letters of a fixed positive law. The clock $J_n$
is uniform on $0,\ldots,\lfloor\epsilon n\rfloor$ for a fixed
$\epsilon>0$, and $f$ is one fixed generator. The marker and
clock are independent of each other and the pair. Assume
every packet has length between $c_0n$ and $C_0n$ in original
letters, for fixed $0<c_0<C_0$. All fixed constants may depend
on these choices. A packet record $A$ includes the spelling,
cuts and any further finite labels needed. We require
$H(A)=O(n)$. Take independent records $A_i$ and associated
packets $T_i$. Write $Y$ for their stationary point,
$\mu_n$ for its law and $\chi_n=\mathbb E[-\log|T'(Y')|]$
for an independent $Y'\sim\mu_n$. Thus
$c_1 n\le\chi_n\le C_1 n$.
A report of accuracy $2^{-r}$ for a product is a finite-valued
function of its records such that all maps giving the same
value are within $2^{-r}$ in uniform distance on $I$.

\begin{thm}\label{line:t:clock-transfer}
Let $L_n$ be any finite label of one record, and write
$L_{n,i}$ for its copies. Suppose the following hold with
fixed $\delta_f,\delta_r\ge0$.
\begin{enumerate}
\item For each fixed $C>0$ there is a one-packet report $F$
of accuracy $2^{-Cn}$ with
$H(F\mid L_n)\le\delta_f n+o_C(n)$.
\item For some fixed $C'>0$, every fixed positive integer
$l$ and any report $R$ of $T_1\cdots T_l$ of accuracy
$2^{-C'ln}$,
\[
                 H(R)\ge l H(L_n)-\delta_r ln-o_l(n).
\]
\end{enumerate}
Couple the first label to $Y=T_1T_2\cdots$ in the natural order.
Then
\begin{equation}\label{line:eq:clock-single}
   \lim_{K\to\infty}\limsup_{n\to\infty}
        \frac1n H(L_{n,1}\mid [Y]_{\lceil Kn\rceil})
                          \le \delta_f+\delta_r .
\end{equation}
\end{thm}

A sufficient condition for the second assumption is
\[
  \sum_{i=1}^l H(L_{n,i}\mid R,A_{i+1},\ldots,A_l)
                        \le\delta_r ln+o_l(n).
\]
Indeed expand information by the independent true records
from the right, retaining just the information of the current
label in each term. This permits the test for a slot to use
every letter of its true suffix. The constant $C'$ must be
independent of $l$. There is no separation or stationarity
assumption on the inner records in \eqref{line:eq:clock-packet}.

\subsection{Entropy profiles and stopping}

We first give an elementary entropy identity. For any fixed
finite law of nonempty products from $\Phi$, with any finite
record determining the product, write $T_i,A_i,Y,\mu,\chi$
for the products, records, stationary point, its law and
the mean logarithmic derivative loss at the independent tail.
We have
\begin{equation}\label{line:eq:clock-ratio-info}
     \lim_{v\to\infty}\frac{H_v(\mu)}{v}
                       =\frac{\MI(A_1;Y)}{\chi}\le D .
\end{equation}
This also follows from projection entropy~\cite{FH}. The
following argument only uses finite observations.

First $H_v(\mu)\le Dv+O(1)$ for every probability on $K$.
Indeed take a maximal $4r$-separated subset with $N$ points.
Stop an address of each point upon first reaching derivative
norm at most $r$. The $N$ image intervals have mutual gaps
at least $2r$, and the minimum derivatives are at least $cr$
for a fixed $c>0$. Their subsystem has a uniform probability
law. After $j$ steps the intervals have gaps at least
$2r(cr)^{j-1}$ and mass $N^{-j}$ each. Comparing an arbitrary
ball with this sequence of scales gives Hausdorff dimension
at least $\log N/\log(1/(cr))$ for the subsystem by the
mass distribution principle. Thus $N\le (cr)^{-D}$.
Taking $r=2^{-v}$ and using maximality proves the bound.

Fix $j$ and write $L_j=\lfloor L(T_1\cdots T_j)\rfloor$.
Given these records, the unread point has law $\mu$.
The two Lipschitz bounds for the prefix, after scaling by
$2^{L_j}$, give
\[
 \MI(A_1,\ldots,A_j;[Y]_v)=H_v(\mu)-
             \E H_{(v-L_j)_+}(\mu)+O(1)
\]
with the same absolute error bound for all $j,v$.
Indeed the two meshes under comparison determine each other
up to bounded multiplicity, also when $L_j>v$.
The left side tends to $j\MI(A_1;Y)$ as $v\to\infty$.
For the convergence use the increasing dyadic partitions
generating the Borel sets and the finite record alphabet.
For additivity use injectivity of the prefix and independence
of the remaining records.

Take a subsequence with $H_N(\mu)/N\to d$ and average the
last display over $v=1,\ldots,N$ along it. For each of the
finitely many values of $L_j$ the sum of differences cancels
except at its ends. The last $L_j$ entropies differ from
$H_N(\mu)$ by at most $L_j$, so
\[
            |j\MI(A_1;Y)-d\,\E L_j|\le C
\]
with $C$ independent of $j$. By stationarity and distortion,
$\E L_j=j\chi+O(1)$. Letting $j$ tend to infinity identifies
every subsequential limit and proves \eqref{line:eq:clock-ratio-info}.

Return to the packet law for fixed $n$. A stopping time $\tau$
of the packet string, bounded by a deterministic integer,
satisfies
\begin{equation}\label{line:eq:clock-stop}
 \MI(A_1,\ldots,A_\tau,\tau;Y)
       =\MI(A_1;Y)\,\E\tau
       \le D\big(\E L(T_1\cdots T_\tau)+O(1)\big).
\end{equation}
Here the decision to include each next packet uses only
earlier records. Apply the same chain rule, now summing
over the included records. Independence of the unread
sequence in the derivative chain rule similarly gives
$\chi_n\E\tau=\E L(T_1\cdots T_\tau)+O(1)$.
The distortion constant is that of the original system.

For integers $u,v\ge0$ it follows that
\begin{align}
 H_{u+v}(\mu_n)-H_u(\mu_n)&\le Dv+C_2 n,\label{line:eq:clock-upper}\\
 H_{u+v}(\mu_n)&\ge H_u(\mu_n)+H_v(\mu_n)-C_2 n .
                                                    \label{line:eq:clock-lower}
\end{align}
For the first stop on reaching loss $v$, with overshoot $O(n)$.
The stopped prefix and the level $u$ input cell determine
the level $u+v$ cell up to bounded multiplicity. For the second
stop on reaching loss $u$. The level $u$ cell has bounded
entropy given the stopped prefix, while the level $u+v$ cell
given this prefix has entropy at least $H_v(\mu_n)-O(n)$
by bounded distortion and the overshoot. Apply the chain rule.
These stopping times are deterministically bounded, because
each packet costs at least $c_1 n$ in derivative loss, after
decreasing $c_1$ if necessary.

Pass from any sequence $n\to\infty$ to a subsequence on which
\[
 \frac{\chi_n}n\to\lambda>0,\qquad
             n^{-1}H_{\lfloor tn\rfloor}(\mu_n)\to h(t)
                    \quad(t\ge0).
\]
Existence follows from the entropy bound by the number of added
binary digits. The convergence is locally uniform and $h$ is
nondecreasing and $1$-Lipschitz. By \eqref{line:eq:clock-lower},
$h(t)-C_2$ is superadditive, so that
\begin{equation}\label{line:eq:clock-profile}
                        h(t)=d_*t+o(t)\quad(t\to\infty)
\end{equation}
for some $0\le d_*\le D$. One can use the superadditive lemma
on integers and then the Lipschitz bound.

\subsection{A moving scale test}

We record a quantitative observation independent of $n$.
For a probability law $\mu$ on $I$ put
\[
 \Delta_j=h_{\rm diff}(X+U_{2r})-h_{\rm diff}(X+U_r),
       \qquad X\sim\mu,\quad r=2^{-j},
\]
where $U_s$ is independent uniform noise on $[0,s]$ and
$h_{\rm diff}$ is differential entropy in bits. This lies
in $[0,1]$ and is at most the total variation distance of
$X+U_r$ from its translate by $r$. Indeed it is the information
of the fair bit selecting between those laws, and one may expose
their common part first. For integer $j\ge0$,
\[
                h_{\rm diff}(X+U_{2^{-j}})=H_j(X)-j+O(1).
\]
Condition on the level $j$ cell for the upper bound. For the
lower bound this cell has at most two possibilities given the
noisy value, and conditional differential entropy is at least
$-j$ by further conditioning on $X$. Consequently for $\mu=\mu_n$
every interval of integers $j\ge1$ of length at least $C_3 n$
contains a fixed positive proportion of indices with
$\Delta_j\ge\gamma$, where $C_3$ is sufficiently large and
$\gamma>0$ is fixed. This follows by telescoping and
\eqref{line:eq:clock-upper}.

Suppose $\Delta_j\ge\gamma$. Let $S:I\to\mathbb R$ have
$S(x)=x+b w(x)$ where $|w|$ lies between two fixed positive
constants and $\operatorname{Lip}(w)$ is bounded. If
\begin{equation}\label{line:eq:clock-ratio}
                      c_4 r\le b\le c_5 r
\end{equation}
with $c_5$ sufficiently small in terms of the fixed bounds and
$\gamma$, and $c_4>0$ fixed, there is a bounded test $G$ with
\[
 \operatorname{Lip}(G)\le C_4,\qquad
 \|G\|_\infty\le C_4 r,\qquad
             |\mathbb E(G(SX)-G(X))|\ge \gamma b/2 .
\]
To prove this, choose a $[0,1]$-valued test for the indicated
total variation distance with difference at least $3\gamma/4$.
Smooth it by $U_r$ to obtain a function $g$ with Lipschitz
constant at most $1/r$ and
$\mathbb E(g(X)-g(X+r))\ge 3\gamma/4$, changing sign if needed.
Extend $w$ constantly beyond the endpoints. Take a primitive
of $(g(x)-g(x+r))/w(x)$ on $[-1,2]$, zero at the left endpoint,
and extend it constantly beyond this interval. Its size is
$O(r)$ by integration by parts, since $g-g(\cdot+r)$ has
a primitive of size $O(r)$ and $1/w$ is uniformly Lipschitz.
Its derivative on the interval is $O(1/r)$-Lipschitz.
Integration over the displacement $bw(x)$ gives the claimed
inequality with error $O(b^2/r)$.

\subsection{An independent short string puts the test at the required scale}

Fix $k$ and bounds on coefficients and first two derivatives
in the following argument. Let $\psi:I\to I$ and two real
polynomials $Q_0,Q_1$ of degree at most $k$ have uniform
upper and positive lower bounds for the moduli of their first
derivatives, and bounded second derivatives for $\psi$ and
bounded coefficients for the polynomials. For some fixed $b_0$
suppose
\[
      2^{-b_0}\le\|2^u(Q_0-Q_1)\|_{\rm coeff,\infty}\le1.
\]
There are fixed $m,C_6,c_6>0$ with the following property.
For $u\ge C_6 n$ and $n$ sufficiently large, take an independent
product $J$ of $m$ packets. For a set of $J$ of probability
at least $c_6$ the two laws of $Q_i(\psi(J X))$ for
$X\sim\mu_n$ admit a common test $g_J$ with
\begin{equation}\label{line:eq:clock-test}
 \|g_J\|_\infty\le C_7 2^{-u},\qquad
 \operatorname{Lip}(g_J)\le C_7,\qquad
 |\mathbb E[g_J(Q_0(\psi(JX)))-g_J(Q_1(\psi(JX)))]|
                       \ge c_7 2^{-u}
\end{equation}
for fixed constants $C_7,c_7>0$.

Indeed the first outer marker of $J$ sends $I$ into an
interval on which $|2^u(Q_0-Q_1)\circ\psi|$ is bounded
below by a fixed positive number with probability at least
one half. By compactness of the polynomial class away from
zero, the small sublevel sets are covered by at most $k+1$
intervals of arbitrarily small fixed length for a sufficiently
small fixed threshold. The cover after pullback by $\psi$
has the same property. The independent original marker
contracts to a point with a limiting nonatomic law. This
last claim follows since a finite set of atoms of maximal
mass would be permuted by all generators and hence would be
a common fixed point. Coupling the marker to its independent
infinite continuation proves the assertion uniformly over the
covers. This good marker condition is independent of all clocks.

Set $J_0=Q_0\psi J$, $J_1=Q_1\psi J$ and $b=2^{-u+L(J)}$.
On the indicated event $S=J_0^{-1}J_1$ satisfies the moving
scale test hypotheses $S(x)=x+bw(x)$ with uniform constants,
provided $u\ge C_6n$ with $C_6$ sufficiently large after $m$.
Use the extension of $J_0$ by its endpoint tangent lines if
necessary. Its derivative modulus is comparable with
$2^{-L(J)}$ and its derivative has Lipschitz constant
$O(2^{-L(J)})$. The difference $J_1-J_0$ has modulus
comparable with $2^{-u}$ and derivative $O(2^{-u-L(J)})$
by the polynomial bounds. The mean value theorem and
$S'=J_1'/J_0'(S)$ now give both bounds for $w$.
When \eqref{line:eq:clock-ratio} holds at a good index $j$, use
$g_J=2^{-L(J)}G\circ J_0^{-1}$ in the preceding test.
This gives \eqref{line:eq:clock-test}.

It remains to ensure \eqref{line:eq:clock-ratio} with probability
bounded below. Condition on the independent markers and the inner pairs
of all $m$ packets. By bounded distortion and the fixed point
multiplier of $f$,
\[
        L(J)=L_0+a\sum_{i=1}^m J_{n,i}+O(m),
             \qquad a=-\log|f'(\operatorname{fix}f)|>0,
\]
where $L_0$ is given and the error bound is uniform. Indeed
the loss of a product differs from the sum of factor losses
by a bounded amount per factor. For fixed $m$, the sum of the
uniform integer clocks gives mass at least $c_m/n$ at each
integer in the middle third of its range for all large $n$.
For example keep the first $m-1$ clocks in intervals of
length $\epsilon n/(20m)$ about the desired mean and
determine the last one. Take $m$ large enough that the
corresponding interval of levels $u-L_0-a\sum_i J_{n,i}$
has length at least $2C_3 n$. Its lower endpoint is positive
and arbitrarily large on increasing $C_6$. A fixed positive
fraction of its integer levels have the prescribed deficit.
For each such level $j$ choose a clock sum for which
$u-L_0-a\sum_i J_{n,i}$ is above $j$ by a fixed large
constant within rounding error $a$. Discard the bounded
endpoint losses. The constant can be chosen after $m$
to dominate the $O(m)$ uncertainty and ensure $b/r\le c_5$,
and the ratio still has a fixed positive lower bound $c_4$.
Only boundedly many levels choose the same integer sum.
This proves the positive probability assertion.

\subsection{An exponential report on a row of packets}

Fix $C'>0$. Along the chosen subsequence the bound for reports of
$P=T_1\cdots T_l$ that we will prove is
\begin{equation}\label{line:eq:clock-row}
 \limsup_{l\to\infty}\limsup_{n\to\infty}
 \frac{\inf H(R)-H_{\lfloor l\chi_n\rfloor}(\mu_n)}
                         {ln}\le0 ,
\end{equation}
where the infimum is over accuracy $2^{-C'ln}$. In this
subsection negligible errors relative to $ln$ are in the
order of these two limits.

Write $P=G B$ with $B$ the innermost $\lfloor\delta l\rfloor$
packets for fixed small $\delta>0$. Let $B(I)=[a,a+b]$ and put
\[
 j=\lfloor-\log|G'(0)|\rfloor,\quad s=b2^{-j},\quad
 w=\lfloor G(a)/s\rfloor,\quad v=\lfloor l\chi_n\rfloor .
\]
The coarse data $R_0$ consist of the records of $B$, $j,w$.
Using an independent $X\sim\mu_n$, put $Z=P X$ so $Z\sim\mu_n$.
Then $|Z-sw|\le C_8 s$ and
\[
            \mathbb E|v+\log s|=O(n\sqrt l+l).
\]
Indeed $-\log s$ differs from the sum of the independent
packet losses by $O(l)$ and each such loss is $O(n)$ with
mean $\chi_n+O(1)$. Comparison of the two meshes gives
\begin{align}
 H(R_0)&\le H_v(\mu_n)+O(\delta ln)+O(n\sqrt l+l+\log(ln+1)),\\
 H_v(Z\mid R_0)&=O(n\sqrt l+l+1).
\end{align}
For example given the records of $B$, $j$ and the level $v$
cell of $Z$, there are $O(1+2^{-v}/s)$ possibilities for $w$.
The converse estimate uses $O(1+2^v s)$ possibilities.

Take $N=\lceil C_9 ln\rceil$ with $C_9>C'+2$,
$\psi(x)=(B(x)-a)/b$, and let $Q$ be the Taylor polynomial
of $(G(a+bt)-sw)/s$ at zero of a sufficiently large fixed
degree $k$ depending on $\delta,C_9$. Then
\[
      Z_*:=Q(\psi(X))=(Z-sw)/s+o(2^{-N}).
\]
The error holds in $C^1$ for the underlying polynomial
approximation. Indeed the normalized derivatives of $G$ of
each fixed order are bounded by the common complex contraction
and Cauchy estimates, so the error is $O_k(b^k)$, where
$b$ decays exponentially in $\delta ln$ for large $l$.
Consequently $Q,\psi$ satisfy the uniform bounds in the
moving scale test. The input $X$ is independent of $(Q,R_0)$
and $\psi$ is given by $R_0$. Hence
\begin{align*}
 I(Q;[Z_*]_N\mid R_0)
 &\le H_{v+N}(\mu_n)-H_v(\mu_n)-H_N(\mu_n)
                         +O(n\sqrt l+l+1).
\end{align*}
For the first entropy compare the mesh for $Z_*$ with that for
$Z$ at level $v+N$ and use the bound on $H_v(Z\mid R_0)$.
For the subtracted term use the uniform bi-Lipschitz bounds
given $Q,R_0$. Dividing by $ln$ and taking $n\to\infty$,
the profile difference becomes
\[
       \frac{h((\lambda+C_9)l)-h(\lambda l)-h(C_9 l)}l .
\]
It tends to zero as $l\to\infty$ by \eqref{line:eq:clock-profile}.
The same negligible information estimate holds on giving
also the first $m$ independent packets of $X=J X'$ with
$X'\sim\mu_n$ independent, for each fixed $m$, because
their records cost $O(mn)$.

We claim
\begin{equation}\label{line:eq:clock-small}
           \limsup_{l\to\infty}\limsup_{n\to\infty}
                         \frac{H_N(Q\mid R_0)}{ln}=0 .
\end{equation}
Otherwise on suitable arbitrarily large $l$ and then
arbitrarily large $n$ we have $H_N(Q\mid R_0)\ge\alpha N$
for fixed $\alpha>0$. Choose a level $u$ uniformly in
$\{0,\ldots,N-e\}$, condition on $R_0,[Q]_u$, and draw
two independent actual polynomials inside this parent.
For some fixed $b_0$ and any fixed $e\ge b_0$, with probability
at least $\kappa>0$ their coefficient distance is at least
$2^{-u-b_0}$, with $b_0,\kappa$ independent of $e$ and the thresholds for
$l,n$ allowed to depend on $e$. Indeed the mean level $u+b_0$ entropy given the
parent is at least $b_0\alpha-o(1)$ by telescoping. Given
an independent sibling and the indicator that the level
$u+b_0$ indices differ by at least two in a coordinate,
there are at most $3^{k+1}$ choices off this event and at
most $2^{(k+1)b_0}$ in all. Take $b_0$ large.

Use the $m$ and constants given by the moving scale test for
this separation. In the successive limits the conditional
laws of $[Z_*]_N$ given a sampled level $u+e$ child and its
parent, both given the same $J$, differ in expected total
variation by a quantity tending to zero. Indeed by the
chain rule in residue classes modulo $e$ the sum over $u$
of the conditional informations of the children is at most
$e I(Q;[Z_*]_N,J\mid R_0)$. Independence gives the same
parent and child sampling before seeing $J$. Apply Pinsker's
inequality. This estimate holds for both sampled children.

The probability of $u<C_6 n$ goes to zero as $l$ increases.
On a fixed positive fraction of sampled pairs and $J$, the
test \eqref{line:eq:clock-test} therefore separates the two actual
polynomial output laws at level $u$. Replacing each polynomial
by the conditional mixture in its level $u+e$ child and rounding
to level $N$ changes the test expectation by at most
$O_k(2^{-u-e})$ by the uniform Lipschitz bound, since
$u+e\le N$. Choose $e$ large after all test constants.
The two child laws must then have total variation distance
bounded below by a fixed positive constant by the sup norm
bound in \eqref{line:eq:clock-test}. This contradicts the preceding
mean estimate and proves \eqref{line:eq:clock-small}.
Now $(R_0,[Q]_N)$ specifies $P$ up to uniform error
$O_k(2^{-N})$. Letting $\delta\downarrow0$ proves
\eqref{line:eq:clock-row}.

\subsection{Transfer to one slot}

\begin{proof}[Proof of Theorem~\ref{line:t:clock-transfer}]
For a row of length $l$ take a report from \eqref{line:eq:clock-row}.
By the second assumption
$H(R)\ge lH(L_n)-\delta_r ln-o_l(n)$.
For $v=\lfloor l\chi_n\rfloor$ the forward reports at exponent
$C=(C_1+2)l$ determine $P$ up to $l2^{-Cn}$ by telescoping.
Recording the derivative loss bin at logarithmic cost, the
conditional entropy of $[Y]_v$ given those reports is
$O(n\sqrt l+l+\log(ln+1))$. Indeed $Y$ lies in $P(I)$ and
one uses the same expected scale error as above. It follows
that
\[
 H_v(Y\mid L_{n,1},\ldots,L_{n,l})
           \le \delta_f ln+o_l(n)+O(n\sqrt l+l+\log(ln+1)).
\]
Combine these estimates by expanding
$H(L_{n,1},\ldots,L_{n,l}\mid[Y]_v)$ and using
\eqref{line:eq:clock-row}. The resulting upper limit after division
by $ln$ is at most $\delta_r+\delta_f$.

For the reverse inequality expand this conditional entropy
from the left, conditioning further on all previous true
records in each term. Let $Y_i=T_i T_{i+1}\cdots$ denote
the unread stationary point. Given the previous records
and $[Y_i]_v$, the cell $[Y]_v$ has at most two possibilities
by contraction. Thus
\[
 H(L_{n,1},\ldots,L_{n,l}\mid[Y]_v)
 \ge\sum_{i=1}^l H(L_{n,i}\mid [Y]_v,A_1,\ldots,A_{i-1})
 \ge l\big(H(L_{n,1}\mid[Y]_v)-1\big).
\]
This proves the required bound in the two limits along every
subsequence with a profile. To check the uniform conclusion,
if \eqref{line:eq:clock-single} failed one could choose an increasing
sequence $n_j$ with a fixed positive excess already at level
$\lceil j n_j\rceil$. Pass to a further subsequence with a
profile. For each fixed $l$ that excess persists at
$\lfloor l\chi_{n_j}\rfloor$ by monotonicity for large $j$,
contradicting the bound just proved on letting $l\to\infty$.
\end{proof}
\section{A low-cost random change of scale}\label{line:s:gate}

Assume $0<D<1$ and that no analytic coordinate makes all
generators affine. Write $L(A)=-\log\|A'\|_\infty$, with logarithms
to base two. A product acts on its right. We use the uniform bounds
\[
   \left\|A''/A'\right\|_\infty\leq C_0,\qquad
   \inf_I |A'|\geq c_0\|A'\|_\infty
\]
for products $A$. They follow by summing a geometric series in the
chain rule. Put $[X]_v=\lfloor 2^v X\rfloor$ and
$H_v(X)=H([X]_v)$. In particular replacing a variable by one within
$O(2^{-v})$ changes its entropy at level $v$ by $O(1)$.

\begin{prop}\label{line:p:gate}
For every $\varepsilon>0$ there is an integer $C$ with the following
property. Given any $\zeta>0$ and all sufficiently large integers $N$,
one can choose a random product $G$ and a finite auxiliary label $E$
such that
\begin{enumerate}
\item $L(G)=CN+O_{\varepsilon,\zeta}(1)$ for every realization.
For fixed $E$ the distinct choices of $G$ have disjoint image
intervals, and $H(G\mid E)\geq DCN-\zeta N$.
\item There is an enlargement $\mathcal A$ of $E$ such that, for
every fixed $y\in I$,
\[
 H_N(\log|G'(y)|\mid\mathcal A)\geq(1-\varepsilon)N.
\]
Conditional on $\mathcal A$, all $Gy$, for all $y$ and all remaining
randomness, lie in one interval of diameter at most $2^{-2N}$.
\end{enumerate}
The constant $C$ is independent of the entropy loss $\zeta$.
\end{prop}

Here and below estimates are for fixed parameters as $N\to\infty$.
In particular, for a given $\alpha>0$ and a fixed $y$, except on
a set of probability at most $\varepsilon/\alpha+O_{\varepsilon,\zeta}(1/N)$,
the level $N$ cell of $\log|G'(y)|$ has conditional mass at most
$2^{-(1-\alpha)N}$ given $\mathcal A$. Indeed the variable ranges
over an interval of bounded length, and one can split entropy according
to membership in the set of heavier cells. Use the heavy cells of the original logarithm as the
exceptional event. On the complementary subprobability, the mass
of any cell after an $\mathcal A$-measurable translation and a
perturbation $O(2^{-N})$ is at most $O(2^{-(1-\alpha)N})$. Indeed
its preimage fits into a bounded number of cells. With a uniform
perturbation bound we can sum these estimates over all the tests
and pay for the original exceptional event only once.

\subsection{An elementary growth estimate}

We first record an estimate in one real variable. All the variables in the lemma
have bounded support for each $N$. Constants in the
estimate do not require a uniform bound on the diameter.
\begin{lem}\label{line:l:gate-growth}
Fix $0<d,\delta<1$ and a sufficiently large integer $F$ in terms of
$d$. Suppose a random choice of a law $\beta$ satisfies
\[
 \mathbb E_\beta\big(H_{m+F}(Y)-H_m(Y)\big)\ge dF
 \quad (J\le m\le N-F),\qquad Y\sim\beta,
\]
where $J$ is fixed as $N$ increases. If $X$ is independent of this
choice and sample, and $H_N(X)\le(1-\delta)N$, then
\[
 \mathbb E_\beta I(Y;[X+Y]_N)\ge cN
\]
for all sufficiently large $N$, with $c>0$ depending only on
$d,\delta,F$.
\end{lem}
\begin{proof}
For $r=2^{-u}$ let $U_r$ be uniform on $[0,r]$ and independent of
$X$. With $h$ denoting differential entropy,
\[
 \Delta_u=h(X+U_{2r})-h(X+U_r)\in[0,1].
\]
It is the information of a fair bit selecting the law of $X+U_r$
or its translate by $r$. This information is at most the total
variation distance between these laws, by exposing the common part
of the two laws first. Also $h(X+U_1)\ge 0$ while
$h(X+U_{2^{-N}})\le H_N(X)+1-N$ by conditioning on $[X]_N$.
Thus for at least $\delta N/3$ values $1\le u\le N$, for large
$N$, we have $\Delta_u\ge\delta/2$.

Fix such a $u$ and put $\nu=\mathcal L(X+U_r)$. Choose the integer
$a$ with $2^{-a}\le\delta/8$ as small as possible.
For every $b$ with $2^{-a-F}r\le |b|\le 2^{-a}r$,
\[
       \|\nu-\tau_b\nu\|_{\rm TV}\ge c_1
                  \quad\text{where }c_1=(\delta/4)2^{-a-F}.
\]
Indeed use successive shifts by $|b|$ and a remaining shift smaller
than $|b|$ to reach $r$. The latter costs at most $|b|/r$ by the
uniform smoothing. Here $\tau_b$ denotes translation.

Take $m=u+a$. Given $\beta$ and a level $m$ cell of $Y$, draw
$Y,Y'$ independently with the conditional law. Averaged over
$\beta$ and cells, the event $|Y-Y'|\ge 2^{-m-F}$ has probability
at least $d/2$ when $F$ is large. Otherwise, conditioning on $Y'$
and the indicator of this event, the level $m+F$ entropy inside
the parent is on average at most $1+\log 3+(d/2)F<dF$.
Choose a fixed integer $e$ so that $2^{-e}\le c_1/16$. Use only
$u$ with $m\ge J$ and $m+F+e\le N$. Given a level $m+F+e$ cell
of $Y$, the law of
\[
                  2^{-N}[X+Y]_N+U_r
\]
is at total variation distance at most
$(2^{-N}+2^{-m-F-e})/r\le c_1/8$ from $\tau_y\nu$ for any $y$
in that cell. Here the added uniform variable is fresh. Hence two
children drawn independently inside the parent have output laws
at mean total variation distance bounded below by a positive
constant, averaging also over parents and $\beta$. By the triangle
inequality, Pinsker's inequality and data processing this gives
\[
 \mathbb E_\beta I([Y]_{m+F+e};[X+Y]_N\mid [Y]_m)\ge c_2>0 .
\]
Select a positive fraction of the retained $u$ with intervals
$[m,m+F+e)$ disjoint. The chain rule proves the lemma.
\end{proof}

\subsection{Two tests and independent sums}

We will use two fixed products $L_0,L_1$ for which
\[
 f_A(x)=\log|(A L_0)'(x)|-\log|(A L_1)'(x)|
\]
is uniformly bi-Lipschitz on $I$ for every product $A$. To see
existence, extend words by composing on the left and take limits
of $P''/P'$ on a common complex neighborhood of $I$. They exist
by the geometric series argument, shrinking the neighborhood so
each generator is a strict contraction there. If there is one
limit $V$, it satisfies $V=f_i''/f_i'+f_i' V\circ f_i$ for every
generator. A primitive of $\exp(\int V)$ gives a simultaneous
affine coordinate. Otherwise two limits differ throughout a
relative open interval meeting $K$, by analyticity and infinitude
of $K$. Precompose both on the right by one product taking $I$
into that interval. Sufficiently long approximating products,
with this common right factor, give the required $L_0,L_1$.
The error from an arbitrary further left factor tends uniformly
to zero in the logarithmic derivatives.

We explain a general procedure for independent summation. Consider
a random environment $e_0$ with two real random variables $Z_0,Z_1$
on a common conditional probability space. Let $i$ be a fair bit
independent of everything else. Draw independent copies of
$(e_0,i,Z_0,Z_1)$, and write $S_j$ for the sum of $j$ selected
variables $Z_i$. Put
\[
 h_j=H_N(S_j\mid\text{the }j\text{ environments and bits}).
\]
Suppose the conditional laws of $Z_0-Z_1$ given $e_0$ satisfy
the hypothesis of Lemma~\ref{line:l:gate-growth}. Then for each
$\epsilon>0$ some fixed $M=M(d,F,\epsilon)$ has
$h_M\ge(1-\epsilon)N$ for all large $N$.

Here are details that allow arbitrary dependence between $Z_0$
and $Z_1$. In what follows we always condition on the environments
and bits of previously drawn sums and average afterwards. Let
$S,S',S''$ be independent copies of $S_j$. By the triangle
inequality for entropy of differences,
\[
 \mathbb E H_N(S-S')\le 2h_{2j}-h_j+O(1).
\]
Indeed first round the three variables to the lattice at level $N$.
The pair $(S+S'',S'+S'')$ determines $S-S'$ and, given $S,S'$,
retains the entropy of $S''$. Undoing the rounding costs $O(1)$.
Also $h_{j+k}\ge h_j-O(1)$ by independence. Suppose
$h_j<(1-\epsilon)N$. Either $h_{2j}-h_j\ge\epsilon N/8$, or
with probability bounded below in terms of $\epsilon$ the conditional
law of $S-S'$ has level $N$ entropy at most $(1-\epsilon/2)N$.
In the second case draw a fresh pair $Z_0,Z_1$ with common
randomness $B$, independent of both sums given its fresh
environment. The observation of $[S+Z_0]_N,[S'+Z_1]_N$ determines
$[S-S'+Z_0-Z_1]_N$ up to two choices. Thus, suppressing the
conditioning on all environments and on the old bits,
\begin{align*}
 I(Z_0-Z_1;[S-S'+Z_0-Z_1]_N)
 &\le I(B;[S+Z_0]_N,[S'+Z_1]_N)+1\\
 &\le I(B;[S+Z_0]_N)+I(B;[S'+Z_1]_N)+1 .
\end{align*}
The latter inequality uses conditional independence given $B$.
The left side averaged over environments is at least $c'N$ by
Lemma~\ref{line:l:gate-growth} on the indicated positive fraction,
whereas the right side averages to at most $2(h_{j+1}-h_j)+O(1)$.
Since $h_{2j}\ge h_{j+1}-O(1)$, both alternatives give a fixed
positive increase as a fraction of $N$. Use $\epsilon/2$ in
place of $\epsilon$ and double $j$ a bounded number of times,
starting at one. If the threshold is reached early, the same
monotonicity up to $O(1)$ suffices.

\subsection{Assembly of the product}

Choose a strongly separated finite subsystem of products with
a Bernoulli law $p$ whose entropy divided by its Lyapunov exponent
is $d_0\ge D-\eta$, for $\eta>0$ as small as desired. To see
this directly, take a maximal $4r$-separated set in $K$ and a
product around each point, stopping its address when the derivative
norm first falls below $r$. The image intervals are disjoint and
the derivative norms are between $cr$ and $r$. The uniform law
has the asserted ratio for small enough $r$, since otherwise the
corresponding covers would give Hausdorff dimension less than $D$.
Let $\mu_0$ be this Bernoulli projection. For $v\ge0$ write $P_v$
for the random product stopped when the derivative norm first
falls below $2^{-v}$. Then
\begin{equation}\label{line:eq:gate-stopped}
 L(P_v)=v+O_\eta(1),\qquad
 H(P_v)=d_0v+O_\eta(1),\qquad H_v(\mu_0)=d_0v+O_\eta(1).
\end{equation}
Indeed the expected logarithmic derivative loss at the unread
tail equals the Lyapunov exponent times the expected stopping
length, since the decision to include each next symbol depends
only on preceding symbols. Bounded distortion and bounded
overshoot give the first two assertions by the same computation
for the information of the stopped spelling. Disjointness and
the uniform lower length bound at a stop imply bounded
multiplicity in the level $v$ mesh, proving the last assertion.
All constants marked by $\eta$ may depend on the chosen subsystem.

For $j\ge0$ fix a pure power $T_j$ of one original generator with
$L(T_j)=j+O(1)$. Let $A,B,R$ be independent copies of $P_{2N}$.
Take an independent $j$ uniform on $0,\ldots,J-1$, where $J$ is
fixed below, and set
\[
 Z_i=\log|(T_jB)'(R(0))|
             +\log|(A L_i)'(T_j B R(0))|,\qquad i=0,1 .
\]
The environment is $(A,R,j)$ and the common randomness is $B$.
Their difference is $Y_j=f_A(T_j B R(0))$. For each fixed $A,R$,
\[
 H_u(Y_j)=H_{u-j}(\mu_0)+O(1)\qquad (j\le u\le N).
\]
The constant here is independent of the separated subsystem.
Indeed $B R(0)$ lies within $2^{-2N}$ of a point with law $\mu_0$
by using a fresh tail after $B$, and $f_A T_j$ is bi-Lipschitz
after rescaling by $2^j$, with uniform constants. Therefore,
for any $J\le m\le N-F$ and $J\ge F$,
\[
 \frac1J\sum_{j=0}^{J-1}
       (H_{m+F}(Y_j)-H_m(Y_j))
       =d_0 F+O(1)+O_\eta(F/J).
\]
In fact the differences for $\mu_0$ telescope leaving $F$
terms at each end, to which \eqref{line:eq:gate-stopped} applies.
Take $\eta<D/4$, then $F$ sufficiently large depending on the
original system and $D$, and $J$ sufficiently large depending
on the subsystem and $F$. The growth lemma applies with
$d=D/3$. Consequently the required number $M$ of independent
copies in the sum for entropy $(1-\varepsilon/2)N$ is
independent of $\eta$.

Take independent copies indexed by $b=1,\ldots,M$, including
the fair bits $i_b$, and form the product in the displayed order
\[
              G=\prod_{b=1}^M A_b L_{i_b} T_{j_b}B_b R_b .
\]
Give the indices $(i_b,j_b)$ as $E$, and add all $A_b,R_b$
to obtain $\mathcal A$. For fixed $E$, the first differing
stopped product separates image intervals. Thus
\[
 L(G)=6MN+O_{\eta,M}(1),\qquad
 H(G\mid E)=6Md_0N+O_{\eta,M}(1).
\]
For every $y\in I$ the chain rule yields
\[
 \log |G'(y)|=
       \sum_{b=1}^M Z_{i_b}^{(b)}
      +\sum_{b=1}^{M-1}\log |R_b'(A_{b+1}(0))|
      +\log|R_M'(y)|+O_M(2^{-2N}).
\]
Indeed the input to $T_{j_b}B_b$ is within $2^{-2N}$ of $R_b(0)$
and the input to $R_b$ for $b<M$ is within $2^{-2N}$ of
$A_{b+1}(0)$. Logarithmic derivatives have uniformly bounded
variation per unit length. The two terms outside the selected
sum are known given $\mathcal A$ and $y$, up to the stated error.
The first $A_1$ gives the diameter condition.
Now $C=6M$ is fixed independently of $\eta$ and we may choose
$\eta<\zeta/(2C)$. This proves Proposition~\ref{line:p:gate}.
\hfill$\square$
\section{Independent packets with a long separated segment}
\label{line:s:long}

We now prepare packets which will be used at two different
ranges of precision. All constants in this section are uniform
in the contents of their unprescribed parts. Fix a small error
parameter $\beta>0$, and choose
\[
         D<d'<1,\qquad \alpha,\tau>0,\qquad
                           d'+\alpha+\tau<1.
\]
Fix $0<\epsilon_0<\alpha\beta/8$ and use
Proposition~\ref{line:p:gate} with error $\epsilon_0$. Write $C_g$
for its integer $C$. For a positive integer $B_0$ and a large integer
$\lambda$ set
\[
 S_n=H G,\qquad H=P_{B_0 n},\qquad
     G\ \text{as in Proposition~\ref{line:p:gate} at level }\lambda n,
 \qquad b_n=(B_0+C_g\lambda)n .
\]
Use independent choices in $H,G$ and the same separated subsystem.
Its letters have disjoint image intervals and can be chosen
uniform with
\begin{equation}\label{line:eq:ss-letters}
        p_U\le(\inf_I |U'|)^{D-\eta}
\end{equation}
for arbitrarily small $\eta>0$. In fact at small scale $r$ we
can take at least $r^{-(D-\eta/2)}$ intervals in the construction
of Proposition~\ref{line:p:gate}, each having minimum derivative at
least a fixed multiple of $r$. Write $E_G$ for the fixed finite
index data of $G$. Thus
\[
 L(S_n)=b_n+O(1),\qquad
       \HH(S_n\mid E_G)\ge (D-\eta)b_n-O(1).
\]
The last assertion follows from the stopped entropies in
\eqref{line:eq:gate-stopped}. For fixed $E_G$, the possible
$S_n(I)$ are disjoint and have comparable lengths. Constants
in $O(1)$ throughout this construction may depend on the chosen
separated alphabet. The coefficient $C_g$ does not.

We use independent packets $T$ having one copy of $S_n$.
Outside it there are at most $C_0 n$ original letters, for a
fixed $C_0$ independent of $\lambda,\eta$. The other factors
are independent of the separated choices. Somewhere outside
$S_n$ at a prescribed cut we require a factor
$L_i T_j$ with an independent fair bit $i$ and $j$ independent
uniform on $0,\ldots,J-1$, in the notation of
Proposition~\ref{line:p:gate}. The two sides of this cut are independent
of each other and jointly independent of $(i,j)$. The fixed $J$
can depend on the separated alphabet. The constants $C_0$ can absorb any fixed
number of further bounded-length words by taking $n$ sufficiently
large. Choose $B_0$ and $\lambda$ before $\eta$. We require
$\lambda$ sufficiently large, then $\eta$ as small as needed,
in particular $\eta b_n\le n$. Write $\mu$ for the stationary law
of the whole packet and $Y\sim\mu$. A packet has
\[
          b_n-O(1)\le L(T)\le b_n+C_1 n+O(1)
\]
with $C_1$ independent of $\lambda,\eta$.

\subsection{Uniform lists and power bounds}

The following estimates apply also to $Y^*=A Y$ with $A$
any independent product of length at most $C_0 n$.
Constants may depend on $C_0$ and the original system.
For the unshifted law we have
\begin{equation}\label{line:eq:power-macro}
 \sup_{|I'|\le 2^{-v}}\pr(Y\in I')
                          \le 2^{-Dv/2+C_2 n+O(1)}
                    \quad(v\ge0).
\end{equation}
For every pair of integers $u\ge0,\ N\ge\lambda n$, there
are lists $\mathcal E_{u,N}$ depending only on the law in
question, formed by selecting at most $2^{d'N}$ children
of level $u+N$ in each cell of level $u$, with
\begin{equation}\label{line:eq:lists-macro}
                     \pr(Y^*\in\mathcal E_{u,N})\ge1-\beta .
\end{equation}

For the lower estimates below allow any integer $N\ge0$.
Expose all the factors except the independent
separated letters. In particular expose the finite auxiliary
indices of each $G$. Within each stopped separated segment we
use the original letter law until its local stopping rule fires.
Reveal the resulting sequence up to the first global crossing
of derivative loss $u$, splitting fixed factors into original
letters. The overshoot is bounded by a constant for the fixed
subsystem. Between this stop and the first crossing of $u+N$,
the sum of the losses $-\log\inf |U'|$ contributed by
nonseparated factors is at most
\begin{equation}\label{line:eq:det-time}
                  C_3(n+1)(1+N/b_n)
\end{equation}
for all sufficiently large $n$, with $C_3$ independent of
$\lambda,\eta$. Indeed each complete packet costs at least
$b_n-O(1)$, and the fixed intervening index words within $G$
cost only $O(1)$ per packet. The same allowance covers $A$.
The sum of the losses of the separated letters is at least
$N-O(1)$ minus \eqref{line:eq:det-time} by the derivative lower
bound for compositions. Given the exposed data and the first
stopped prefix, distinct possibilities at the second stop
give disjoint intervals of length comparable with $2^{-u-N}$.
They differ first at an independent separated letter, since
all switches are decided from the data and the preceding letters.
Thus each level $u+N$ cell has conditional mass at most
\[
   2^{-(D-\eta)N+C_4(n+1)(1+N/b_n)+O(1)}
\]
by \eqref{line:eq:ss-letters}. At $u=0$ this proves
\eqref{line:eq:power-macro} for sufficiently large $\lambda$ and
small $\eta$. It also gives for the realized conditional
surprise $Z=-\log\pr([Y^*]_{u+N}\mid [Y^*]_u)$
\begin{equation}\label{line:eq:lower-macro}
 \mathbb E(DN-Z)_+\le
       \eta N+C_4(n+1)(1+N/b_n)+O(1).
\end{equation}
Indeed giving the extra data in the conditioning can raise
the realized information by more than $a$ with probability
at most $2^{-a}$, by summing the conditional probabilities.
The coarse cell has bounded entropy given the extra data
because it meets the stopped image.

For the upper bound the information in one packet is at most
$D\,\mathbb E L(T)+O(1)$ by \eqref{line:eq:clock-stop}.
For any integer $v\ge0$ we claim
\begin{equation}\label{line:eq:upper-macro}
       H_{v+N}(\mu)-H_v(\mu)\le
                         DN+C_5(n+1)(1+N/b_n)+O(1).
\end{equation}
For $N=b_n$ this follows by additionally giving the packet,
as the level $v$ cell of the input then specifies the output
to bounded multiplicity. For $0<N<b_n$, subtract from this
the lower bound \eqref{line:eq:lower-macro} for the remaining
$b_n-N$ levels. This costs an extra $\eta b_n$, which we
absorb into $n$ by choosing $\eta b_n\le n$. Sum over whole
intervals and one remainder for general $N$. For $Y^*=A Y$
conditioning on $A$ gives the same estimate with an additional
$O(n)$ by bounded distortion, the $O(n)$ range of derivative
losses and $\HH(A)=O(n)$, using that these are original words.
Together with \eqref{line:eq:lower-macro} this bounds
$\mathbb E(Z-DN)_+$. For $\lambda$ sufficiently large and
then $\eta$ sufficiently small this is at most
$\beta(d'-D)N$ for $N\ge\lambda n$. Retain children of
conditional mass at least $2^{-d'N}$ and use Markov's
inequality to obtain \eqref{line:eq:lists-macro}.

\subsection{A random change of scale inside the packet process}

We will also need a version of the change of scale using only
whole packets as independent factors. For
\[
                      N/b_n\longrightarrow\infty
\]
there is a product $\widehat G$ of a deterministic number of fresh
packets, at most $C_6 N/b_n$, and a label $\mathcal A$ of those packets such that
for every fixed $y\in I$,
\begin{equation}\label{line:eq:radial-macro}
     H_N(\log|\widehat G'(y)|\mid\mathcal A)\ge(1-\epsilon_0)N.
\end{equation}
Conditional on $\mathcal A$ all the images $\widehat G(I)$
lie in a common interval of length at most $2^{-2N}$, and
$L(\widehat G)\le C_7 N$. The constants $C_6,C_7$ can be fixed
independently of $\lambda$ and $\eta$ once $\lambda$ is
sufficiently large. We give the details to avoid any reliance
on a uniform spectral gap for a changing alphabet.

We first check the entropy growth input. Start just after the
specified $L_i T_j$ in a packet. Consider a word $B$ made
of the remaining portion and $p=\lceil 4N/b_n\rceil$ more
whole packets, and evaluate it at an arbitrary fixed point.
All random factors on the two sides of the specified cut
must here be independent, as they will be in the application.
For clarity we require the location of the cut to be between
independent parts of the packet. Its random suffix is included
in the law of $B$. It has at most $O(b_n)$ loss. We claim
that the entropy profile
$h_v=H_v(B(y))$ satisfies
\[
          h_{v+J}-h_v\ge (D/2)J
\]
outside a prescribed small fraction of $v=0,\ldots,N$.
Fix this fraction first, take $\lambda$ large enough, then
choose $\eta$, the separated alphabet and a sufficiently large
fixed integer $J$. Finally take $n$ and $N/b_n$ large. More precisely the mean positive deficit below
$(D-\eta)J$ is bounded by
\begin{equation}\label{line:eq:bad-interval}
        O(Jn/b_n)+O(Jb_n/N)+O_\eta(1)+O_\eta(J^2/b_n).
\end{equation}
The constants in the first two terms are independent of the
separated alphabet and of $J,\lambda$.

To see this, disregard the first $O(b_n)$ levels to get
past the partial packet. Use the same stopped-interval argument
as above from $v$ to $v+J$, with $J$ fixed. All required stops
occur before the end since the full losses exceed $2N$.
If the window lies entirely in independent separated letters,
the entropy gain is at least $(D-\eta)J-O_\eta(1)$ in the
conditional estimate. More precisely one may discard
conditional histories whose current separated segment can end
within the next $J$ units of loss. This is decided by the
local loss still to be traversed at the first stop, allowing
a fixed additive distortion and overshoot margin. On retained
histories \eqref{line:eq:ss-letters} and disjointness give this
bound, including a bounded cost for the level $v$ parent.
Along each path, per whole packet at most
$O(n)+O_\eta(J+1)$ integer levels are discarded: the original
letters outside $S_n$ cost $O(n)$ and there are only a fixed
number of separated segments with fixed intervening words.
Since only $O(1+N/b_n)$ packets are met, averaging proves
\eqref{line:eq:bad-interval}. In particular the exceptional
proportion can be made as small as prescribed. An indexing
detail is that the fixed adjustment $T_j$ in the packet uses
the chosen $J$. Its maximum length is $O(J)$, and contributes
only to the last term, with a constant independent of $n$.

For every fixed preceding product $A$, replace $B(y)$ by
$f_A(T_j B(y))$ as in Proposition~\ref{line:p:gate}. The level
$v$ entropy differs from $h_{v-j}$ by $O(1)$ for $v\ge j$,
uniformly. For a fixed large $F$, averaging increments of
length $F$ over the uniform $0\le j<J$ reduces to $F$ differences
of length $J$ divided by $J$, up to $O(1)$ by telescoping.
Thus the lower bound in Lemma~\ref{line:l:gate-growth}, with
$d=D/4$, holds except for an arbitrarily small fraction of
levels, using \eqref{line:eq:bad-interval} and Markov's inequality.
Take $F$ large first in terms of $D$ and the fixed bi-Lipschitz
bounds, then $J$ large for the separated alphabet. The estimate
is uniform in the input point and the preceding product, so
also holds in the required averaged form in their laws.
The proof of Lemma~\ref{line:l:gate-growth} uses only a positive
fraction of the levels with $\Delta_u\ge\delta/2$. For any
fixed $\delta$ needed there, omission of at most
$\delta N/12$ levels leaves the conclusion with a constant
depending only on $D,\delta,F$. The independent summation
argument therefore gives entropy at least $(1-\epsilon_0/2)N$
with a fixed number of independent sums. All the deficits
$\delta$ used in that argument can be fixed in advance in
terms of $\epsilon_0$.

To realize a summand concatenate $p$ whole packets, one
packet containing the specified $L_iT_j$, and $2p$ more
whole packets. The first $p$ packets and the part before
$L_i$ give $A$, the part following $T_j$ and the next $p$
packets give $B$, and the last $p$ give the product denoted
by $R$ in Proposition~\ref{line:p:gate}. These three pieces are
independent. Their image diameters are below $2^{-2N}$.
Concatenate the fixed number of independent summands.
The derivative calculation at the end of
Proposition~\ref{line:p:gate} is unchanged. On revealing all $A,R$
and all $i,j$ one obtains \eqref{line:eq:radial-macro}, with the
claimed size and location bounds. This construction uses
whole packets and leaves their common law unchanged.
\clearpage
\section{Recovering nearly all the information of a fine label}
\label{line:s:info}

We give the observation argument in a quantitative form. All
parameters $d',\alpha,\tau,\beta,\epsilon_0$ have the meaning
of Section~\ref{line:s:long}. In particular $\beta$ can be made
arbitrarily small. Fix a large test resolution $N$. Let $P$
be a random product, with at most $2^{\kappa N}$ candidates
after a given coarse label $R$, where $\kappa$ is small
compared to $\tau$ and $1-\alpha-\tau-d'$. Consider
\[
                             Z=P H G Y
\]
where the three indicated factors after $P$ are independent
and independent of $P,R$. The law of $Y$ has the lists of
\eqref{line:eq:lists-macro} at window size $N$, at every starting
level. Suppose $L(G)\le C N$, the images $G(I)$ for fixed
auxiliary data lie in one interval of length $2^{-2N}$, and
\[
        H_N(\log |G'(y)|\mid\mathcal A)\ge(1-\epsilon_0)N
                           \quad(y\in I)
\]
for those auxiliary data. This applies both to the original
change of scale and to \eqref{line:eq:radial-macro}. The whole record of $G$ includes its auxiliary data and
is independent of $H,Y$ and $(P,R)$. We may give $H,G$
in full. The entropy inequality averages over $\mathcal A$
and is not required separately on each of its atoms.

Here are sufficient localization and resolution conditions.
Fix $R$ and a reference $P_0$ from the cell. We assume the
derivative norms of these candidates are comparable. Put
\[
      a_0=\diam P_0(I)\, |H'(0)|,\qquad x_P=P(H(0))/a_0.
\]
For each $R$ there is an event in $H$ of probability at least
$1-2^{-cN}$ on which the following hold. Starting with these
coordinates, split at the largest adjacent gap in each node
of diameter greater than $2^{-J}$, for a given $J$. In its
leaves a desired fine label $V$ is constant. For every
difference $F=P-P'$ across any split,
\begin{equation}\label{line:eq:loglocal}
     F\circ H\ne0\ \text{on }I,\qquad
         \|(\log|F\circ H|)'\|_I\le C .
\end{equation}
The diameter of the entire collection of coordinates is at
most $2^{-C' N}$ for sufficiently large $C'$ in terms of
the bound on $L(G)$. The observation $Z'$ is a deterministic
approximation satisfying $|Z-Z'|\le a_0 2^{-J-3N}$. Under
these conditions, for some $\omega(\beta)\to0$,
\begin{equation}\label{line:eq:all-test}
 \MI(P;H,G,Z'\mid R)
               \ge (1-\omega(\beta))\HH(V\mid R)-O(1).
\end{equation}
Only an upper bound on the number of candidates per cell is
needed. One may allow $R$ to specify additional independent data
on which the laws of the test factors depend, with the displayed
requirements holding conditionally. We take $V$ determined by
the product given $R$.

\begin{proof}
For a node with diameter in $(2^{-j-1},2^{-j}]$, all pairs on
opposite sides of the chosen gap satisfy
\[
                 2^{-j-\tau N}\le |x_P-x_{P'}|\le 2^{-j}
\]
for large $N$, by $\kappa<\tau$. Let $v=\lfloor L(G)\rfloor$,
$u=j-v\ge 2N$. Test the candidate $P'$ by asking whether
$P'HG(\mathcal E_{u,N})$ meets the closed interval of radius
$a_0 2^{-J-3N}$ about $Z'$. We may use closures of all the
list cells. A true candidate fails with probability at most
$\beta$ given $R,H,P$, because $v$ is independent of $Y$.
For a wrong candidate $\widetilde P$ in the opposite child,
acceptance gives a $y'$ in the list. Write $y=Y$,
$F=P-\widetilde P$ and $U=(F\circ H)/(\widetilde P H)'$. We have
\[
  c_1 2^{-j-\tau N}\le |U|\le C_1 2^{-j},\qquad
                              \operatorname{Lip}(\log|U|)\le C_1 .
\]
This follows from \eqref{line:eq:loglocal} and uniform distortion.
The mean value theorem and the uniform bound on the derivative
of the logarithm of a product derivative give
\begin{align*}
 c_2 2^{-u-\tau N}&\le |y'-y|\le C_2 2^{-u},\\
 \log|y'-y|&=\log|U(Gy)|-\log|G'(y)|+O(2^{-N}).
\end{align*}
Indeed the error in the original output is at most
$2a_0 2^{-J-3N}$, negligible compared with
$a_0 2^{-j-\tau N}$.

Except on one common event of probability at most $\beta$,
the level $N$ cell of $\log|G'(Y)|$ given $Y,\mathcal A$
has probability at most $2^{-(1-\alpha)N}$. Its range has
length $O(N)$, so splitting into light and heavy cells in
the entropy bound proves this, allowing $O(\log N)$ bits.
Fix $Y,\mathcal A,H,R,P$. The first term on the right in
the logarithmic formula is known to $O(2^{-2N})$ without
any further knowledge of $G$. For each of $O(N)$ possible
$v$, the list near $y$ uses at most $O(2^{d'N})$ cells.
On the displayed range of distances, each gives a log
interval of length $O(2^{-(1-\tau)N})$. Thus the probability
of false acceptance on the light event is bounded by
\[
                    O(N2^{-(1-\alpha-\tau-d')N})
\]
per candidate. This is a union bound over possible $v$,
not conditioning the light-cell estimate on $v$.

Give the light-event indicator for one bit. Its law does not
depend on the candidate, even within a node given $R,H$.
On its good part, test the less probable child of conditional
mass $q\le1/2$ by accepting if any candidate in it passes.
The mean binary error at the node is at most
$2\beta q+2^{-c_3N}$, with $c_3>2\kappa$ on making $\kappa$
sufficiently small. Thus the remaining entropy of the split
is at most
\[
 (2\beta+h_2(2\beta))h_2(q)+h_2(2^{-c_3N}),
\]
where $h_2$ denotes binary entropy. Indeed thin an event of
probability $q$ by an independent bit of mass $2\beta$.
The information between the event and its thinned version
is at most $2\beta h_2(q)$ on revealing the thinning bit and
the residual conditional entropy is $q h_2(2\beta)$.
Use also subadditivity of binary entropy for a sum of
probabilities in $[0,1]$. Sum over nodes by the chain rule
with the same observation, weighting by the probability of
reaching the node. The sum of additive errors is exponentially
small. On the heavy event lose at most the full leaf entropy,
weighted by the probability of that event, since the event
is independent of the candidate. It follows that for good $H$,
the information in $G,Z'$ about the candidate is at least
$1-\omega(\beta)$ times the leaf entropy minus $O(1)$.
The leaf determines $V$, and its entropy is at least that
of $V$ given $R$. Finally the cost of bad $H$ is exponentially
small since there are at most $2^{\kappa N}$ candidates.
This proves \eqref{line:eq:all-test}.
\end{proof}

\subsection{Supplying localization}

We spell out the estimates used below. Write
$b(F)=1+\log(\|F\|_{\mathcal D}/\|F\|_I)$ for a nonzero product
difference on a common complex tube. For a family of at most
$2^{2\kappa N}$ differences with $b(F)\le2^{c_4N}$, suppose
$H$ maps $I$ into an interval of length at most $2^{-C_4 N}$
and $H(0)$ obeys a power bound down to radius $2^{-C_5N}$
of exponent $\gamma>0$ with prefactor at most $2^{C_6N}$.
One can equivalently couple $H(0)$ to a point with that bound
within $O(2^{-C_4N})$. Take
\[
             \gamma C_5>2\kappa+c_4+C_6,\qquad
                           C_4>C_5+c_4 .
\]
Then, except with probability exponentially small in $N$,
\eqref{line:eq:loglocal} and
\begin{equation}\label{line:eq:bl}
                |F(H(0))|\ge\|F\|_I\,2^{-C_7 N b(F)}
\end{equation}
hold simultaneously. In disc coordinates the number of
relevant zeros is $O(b(F))$ per difference, by the argument
for \eqref{line:eq:continue-once}. Outside their $2^{-C_5N}$
neighborhoods the logarithmic derivative is
$O(b(F)2^{C_5N})$ and the negative log modulus after
normalization is $O(N b(F))$, by the explicit factors,
Harnack's inequality and its interior gradient bound.
Enlarge the neighborhoods by a fixed factor and apply the
power bound and a union bound. The small diameter and
distortion of $H$ give the assertion on its whole image.
The argument works with a smaller localization parameter
than $N$ if the number of differences and bound on $b(F)$
are adjusted accordingly.
\section{A refinement estimate with leading constant one}
\label{line:s:telescope}

The packet $T$ of Section~\ref{line:s:long} is now assumed to
contain one independent target $X=W D_n$ with $W$ of length
$n$ and $0<\epsilon<1/2$. All the letters before and after it are independent
of this choice. There are $bn$ or more distinguished blocks of
law $q$ after each target, conditionally independent in the sense
of Section~\ref{line:s:many}. They can be in an arbitrary further part
of length at most $C_0 n$, outside $S_n$. We distinguish the
packet record $A$ from its map $T$. Let
\[
 a(v)=\MI(A_1;[Y]_{\lfloor v\rfloor}),\qquad
  a(\infty)=\MI(A_1;Y),\qquad Y=T_1T_2\cdots .
\]
The final expression means the stationary point. We use
$\cC_t$ on $X$ with edge threshold $M^{-n}2^{-t}$, since
there are still at most $M^n$ choices. Proposition~\ref{line:p:many} applies to these
targets of length at most $2n$. Treat each target as one
prescribed pair and each intervening word between targets
as a guard, including the next packet's prefix. If there
is an initial common prefix, include it in the given data
and remove it at the start of the comparison. Its inverse
cost was already allowed in the total length bound.

Fix a small $\xi>0$. Choose $\beta$ sufficiently small for
\eqref{line:eq:all-test} to have coefficient at least $1-\xi/10$.
For sufficiently large $\lambda$, all sufficiently large $n$
and $t\ge2^n$, put $k=\lceil(\log t)^2\rceil$. Let $r(t)$ count the classes of $\cC_t$ on the support.
For each fixed $0<\zeta<1/20$ we claim
\begin{align}\label{line:eq:one-layer}
 \HH(\cC_{t^2}(X)\mid\cC_t(X))
    &\le (1+\xi)\big(a(t^{2+6\zeta})-a(t^{1-\zeta})\big)\\
    &\hspace{8mm}{}+O(1/k)+e_n(r(t^2)-r(t)).\nonumber
\end{align}
Here $\lambda$ can be chosen independently of $\zeta$ if
$\zeta$ is in the indicated range. The threshold on $n$ may
depend on all fixed parameters.

\begin{proof}
Take $k$ packets and call their product $P$. Give in $F$
all data other than the targets, and also their $\cC_t$ labels.
The support given $F$ has at most $M^{nk}$ possibilities and
diameter at most $k2^{-t}$. The total length of the $k$
packets is $O(b_n k)\le(\log t)^4$ for large $n$.
Join full products of uniform distance at most
$2^{-t^{2+\zeta}}/M^{nk}$ within each $F$ and take their
connected component as a label $V$. Thus $V$ has diameter
at most $2^{-t^{2+\zeta}}$ and distinct classes are separated
by more than $2^{-t^{2+\zeta}}/M^{nk}$. For $u=t^2$, the
resolution in \eqref{line:eq:collision-scale} holds for $V$
as $(\log t)^8(t^2+n+1)=o(t^{2+\zeta})$. Thus
\eqref{line:eq:split} gives
\[
  \HH(\cC_{t^2}(X)\mid\cC_t(X))
       \le \HH(V\mid F)/k+e_n(r(t^2)-r(t)).
\]

Take $N=\lceil C_8 nk\rceil$ with $C_8$ large so that
$M^{nk}\le2^{\kappa N}$ in Section~\ref{line:s:info}. After the
first $k$ packets use independent whole packets to give $H$,
then $\widehat G$ as in \eqref{line:eq:radial-macro}. For localization
take $\lceil C_9 N/b_n\rceil$ packets in $H$. In each fixed
$F$ apply \eqref{line:eq:bl} to all nonzero candidate differences
with $b(F_0)\le t^{2+3\zeta}$. Indeed this bound is below
$2^N$, there are at most $2^{2\kappa N}$ differences, and
$H(0)$ is within $2^{-(C_9/2)N}$ of a point with law $\mu$
using an independent continuation. By \eqref{line:eq:power-macro}
and $N/b_n\to\infty$, the required $C_9$ can be fixed
independently of $\lambda,\eta,\zeta$. Both test words together
use at most $C_{10} N/b_n$ packets, with $C_{10}$ independent
of those parameters. Fix $\lambda$ sufficiently large that
their number is at most $\xi k/10$.

The packet counts are deterministic, so the unread point
is independent and has the original stationary law.
Use $J=\lceil t^{2+2\zeta}\rceil$ for the coordinate tree.
The scale factor $a_0$ is at least $2^{-O(b_n k+N)}$. The
initial coordinate diameter is at most $2^{-t/2}$, and the
derivative norms in each cell are comparable by distortion
and the diameter estimate for the possible products. Distinct
$V$ labels have coordinate separation greater than $2^{-J}$
on the good localization event by \eqref{line:eq:bl}, since
$b(F_0)\le t^{2+\zeta}+O(nk)$ for those pairs. At every
actual split, even for pairs within one $V$ class, the absolute
difference at $H(0)$ is at least $a_0 2^{-J} M^{-nk}$.
Thus the retained range of $b(F_0)$ includes all such pairs.
Take the level $v=\lceil t^{2+4\zeta}\rceil$ observation of
the full stationary point. Its mesh satisfies the required
error bound. We have proved, writing $\mathcal B$ for the
records of the first $k$ packets and $\mathcal J$ for the
records of all extra packets,
\begin{equation}\label{line:eq:telescope-test}
 (1-\xi/10)\HH(V\mid F)-O(1)
     \le\MI(\mathcal B;\mathcal J,[Y]_v\mid F)
      =\MI(\mathcal B,\mathcal J;[Y]_v)
                   -\MI(F,\mathcal J;[Y]_v).
\end{equation}
The equality uses independence of the extra packets.

Put $w=\lfloor t^{1-\zeta/2}\rfloor$. Replacing $P$ by one
representative of its $F$ cell changes the level $w$ observation
with probability at most
\[
          (2^w+1)\,2^{-D t/5+C_2 n+O(1)}
\]
by \eqref{line:eq:power-macro} at the grid endpoints. The replacement
is independent of $\mathcal B$ given $F,\mathcal J$. Its
conditional entropy error, by recording the indicator and
the observed cell on a discrepancy, is $o(1)$. Hence the
subtracted term is at least
$\MI(\mathcal B,\mathcal J;[Y]_w)-o(1)$.

Expand the two informations in packet order. Let $p$ be
the total number of packets including the test words.
Knowing the preceding records, inverting the prefix on
the level $w$ cell places the next stationary input within
$2^{-w+O(b_n k+N)}$. By \eqref{line:eq:power-macro} its cell
at level $\lfloor t^{1-\zeta}\rfloor$ is then known up to
an entropy error $o(1/p)$, uniformly. Conversely the next
input cell at level $\lfloor t^{2+6\zeta}\rfloor$ and the
preceding records give the level $v$ output cell up to the
same entropy error: use contraction and
\eqref{line:eq:power-macro} for $Y$ at the output endpoints.
In both cases the reference point has stationary law after
averaging over prefixes, and $p=O(k)$ is polylogarithmic
in $t$. Since the unread records are independent of the past,
\[
 \MI(\mathcal B,\mathcal J;[Y]_v)
       -\MI(\mathcal B,\mathcal J;[Y]_w)
     \le p\big(a(t^{2+6\zeta})-a(t^{1-\zeta})\big)+o(1).
\]
Substitution into \eqref{line:eq:telescope-test} proves
\eqref{line:eq:one-layer}, using $p/k\le 1+\xi/10$ and taking
$n$ large, say for $0<\xi<1/2$.
\end{proof}

\begin{cor}\label{line:c:tail}
With these choices, by taking $\zeta$ sufficiently small after
$\xi$, for every $h\ge n$ we have
\[
 \HH(X\mid\cC_{2^{2h}}(X))
       \le (1+2\xi)\big(a(\infty)-a(2^{h/2})\big)+o(1).
\]
\end{cor}
\begin{proof}
Fix a large positive integer $l$ so that
$(1+\xi)(1+1/l)\le1+2\xi$. Choose $q_0>1$ with $q_0^l=2$,
and then $\zeta>0$ so small that
$2+6\zeta\le 2q_0(1-\zeta)$. For $i\ge0$ put
\[
        x_i=h q_0^i,\quad t_i=2^{x_i},\quad
        A_i=a(t_i^{1-\zeta}),\quad B_i=\HH(\cC_{t_i}(X)).
\]
We have $t_{i+l}=t_i^2$. Consequently \eqref{line:eq:one-layer}
yields
\[
 B_{i+l}-B_i\le (1+\xi)(A_{i+l+1}-A_i)
    +C x_i^{-2}+e_n(r(t_{i+l})-r(t_i)).
\]
Sum from $i=0$ to $p-1$ with $p$ large enough for the last
$l$ partitions to be exact. Such $p$ exists for each $n$
and each law since the support is finite. The left side is
at least $l\,\HH(X\mid\cC_{2^{2h}}(X))$. The first term on
the right sums to at most
$(1+\xi)(l+1)(a(\infty)-a(2^{h/2}))$. The remaining terms
sum to at most $4Cl/(3h^2)+e_n l M^n$, since
$x_{i+l}^{-2}=x_i^{-2}/4$ and $r(t)\le M^n$.
Divide by $l$. This proves the estimate uniformly for $h\ge n$.
\end{proof}
\section{The information already visible at exponential accuracy}
\label{line:s:base}

We continue in the nonprojective case, with $0<D<1$. We shall
repeatedly use a fixed finite law on nonempty words, with
the spelling and any auxiliary record retained. For such a
law $Q$, write $Y_Q$ for its stationary point, formed using
independent copies $Q_1,Q_2,\ldots$ in that order. Write
\[
 I_Q=\MI(Q_1;Y_Q),\qquad
 \chi_Q=\E[-\log|Q_1'(Y'_Q)|],\qquad
                    d(Q)=D\chi_Q-I_Q .
\]
Here $Y'_Q$ is the independent continuation. In particular
$d(Q)\ge0$ by \eqref{line:eq:clock-ratio-info}. Repeated spellings or records for
the same map do not affect this identity.

Fix $Q$, and take $m=m(n)$ with $m/n$ bounded above and
away from zero. Write $U=Q_1\cdots Q_m$. Independently
take a target $W$ of length $n$ with one spelling per map
and let $X=W D_n$, with $D_n=f_*^{\lceil\epsilon n\rceil}$
for fixed $0<\epsilon<1/2$. In this section, there is no
condition on the concentration or the smallest mass of $W$.
Use $S_n=HG$ and the independent $L_i T_j$ as in
Section~\ref{line:s:long}. Let $M_n,J_n$ be as in
\eqref{line:eq:clock-packet}, with $f=f_*$. Writing all factors in order, take the
packet
\begin{equation}\label{line:eq:new-packet}
 \begin{aligned}
  X_1&=X,\qquad X_2=S_nD_n,\qquad X_3=U D_n,\\
  T&=M_n f_*^{J_n}
          (D_n B_{1,i_1} X_1)\,L_i T_j\,
          (D_n B_{2,i_2} X_2)
          (D_n B_{3,i_3} X_3).
 \end{aligned}
\end{equation}
The three marker indices $i_a$ are independent uniform on
$s$ choices. The original choices in different factors are
independent. We use the full record $A$ of the packet.
All letters outside $S_n$ number at most $C_0 n$ for large $n$,
where $C_0$ can be chosen from $Q$, the bound for $m/n$ and
the original system, before fixing the separated alphabet
or any of the marker words.

\begin{prop}\label{line:p:base}
Fix $\delta>0$ and the parameters for the separated factors.
Along a subsequence of $n$ there are a fixed integer $C$, as
large as desired, and fixed markers in \eqref{line:eq:new-packet}
with the following property. A label $\mathcal L$ of the
packet contains
\[
 R_1=\cC_{Cn}(X),\quad S_n,\quad E_G,\quad
     M_n,J_n,i,j,i_1,i_2,i_3
\]
and one further label of $U D_n$. For every $v_n/n\to\infty$,
\begin{align}
 \HH(\mathcal L\mid [Y]_{\lfloor v_n\rfloor})
       &\le 3\delta n+o(n),\label{line:eq:base-loss}\\
 \HH(\mathcal L)&\ge \HH(R_1)+(D-\eta)b_n+m I_Q-o(n).
                      \label{line:eq:base-sum}
\end{align}
Here $Y$ starts with this packet. Apart from $R_1$ the
data in $\mathcal L$ are independent of $X$.
\end{prop}

\begin{proof}
For $X_1,X_3$ form nested component partitions of diameter
at most $2^{-Cn}$ at all positive integral $C$, using edges
of length $2^{-Cn}$ divided by an exponential bound for the
support size. Use $M^n$ for $X_1$. Pass to a subsequence on
which both normalized entropies converge for every $C$. Each
sequence of limits is increasing and bounded. Choose $C$
so that for both variables every further fixed refinement
costs at most $\delta n+o(n)$ in entropy. Denote the two
labels by $R_1,R_3$, and put $R_2=S_n$. For fixed $E_G$,
distinct $S_n$ have disjoint image intervals of length
comparable to $2^{-b_n}$. Thus $R_2$ satisfies
\eqref{line:eq:label} for $X_2$ within each such class, by the
minimum length of $S_n D_n(I)$, which is at least
$2^{-b_n-O(n)}$. The other two labels satisfy
\eqref{line:eq:label} by their construction.

Set $\mathcal L$ equal to the displayed data and $R_3$.
For every fixed accuracy exponent, a sufficiently large
fixed refinement of $R_1,R_3$ together with $\mathcal L$
is a report of the whole packet at that accuracy, by
contraction. This gives the first hypothesis of
Theorem~\ref{line:t:clock-transfer} with $\delta_f=2\delta$.

Choose $s$ large enough that
$\sum_{a=1}^3\HH(X_a)/s\le\delta n$ and use
Proposition~\ref{line:p:transfer} for each of the three
segments. The constant $C_0$ in that proposition for the
middle segment can depend on $B_0,\lambda$ and the separated
alphabet. It bounds the original length of $S_n$ divided by
$n$, independently of $s$. Consider any report of a row of
$u$ packets at the resulting common accuracy $2^{-C' u n}$.
For clarity, give all external data first, including $E_G$
and the marker indices in every packet. Their entropy is
$o(n)$ per packet. Given those data, the records inside the
three segments are mutually independent across the row.
Expand the information of the report about these records
from right to left. A term is at least the conditional
entropy of $R_a$ given the external data, less its remaining
entropy given also the report and the true later records.
The latter is at most
\[
                        \HH(X_a)/s+O(\log(n+1))
\]
after averaging. Indeed fix the external data except the
current marker index. The suffix is then known from the
later records, and the index is still uniform and independent
of the segment and suffix. Apply \eqref{line:eq:transfer}, which
conditions on this index in its conclusion. Conditioning
further on the later records can only reduce the entropy.
For $a=2$ we average the resulting bound over $E_G$.
All report diameters hold across the entire range of the
unreported variables. This proves the second hypothesis
with $\delta_r=\delta$ and $C'$ independent of $u$.
Theorem~\ref{line:t:clock-transfer} now gives \eqref{line:eq:base-loss}.
Its proof applies on any subsequence tending to infinity.

To estimate $\HH(R_3)$, let $z_*$ be the fixed point of
$f_*$. The label specifies $U(z_*)$ within $2^{-Cn}$.
With $w=\lfloor m\chi_Q\rfloor$, enlarge $C$ above $w/n+1$.
The point obtained by applying $U$ to an independent
continuation has law $Y_Q$, and is within $2^{-L(U)}$
of $U(z_*)$. Its level $w$ cell therefore has conditional
entropy given $R_3$ at most
\[
           O(\log(n+1))+\E(w-L(U))_+=o(n).
\]
Reveal $\lfloor L(U)\rfloor$ first and use the ergodic
theorem and bounded distortion for the last equality.
Applying \eqref{line:eq:clock-ratio-info} to $Q$ gives
$H_w(Y_Q)=m I_Q+o(n)$, also when the law is a point mass.
Consequently $\HH(R_3)\ge m I_Q-o(n)$. Independence and the
lower bound for $\HH(S_n\mid E_G)$ prove \eqref{line:eq:base-sum}.
\end{proof}

The same argument with a single segment gives a useful
special case. If products $W D_n$ in a law are pairwise
separated at $2^{-C n}$ for some fixed $C$, we can use
$T=M_n f_*^{J_n} D_n B_{1,i_1} W D_n$.
Keep the exact $W$ in the label and use no refinement.
Then
\begin{equation}\label{line:eq:one-segment}
                \MI(A_1;Y)\ge\HH(W)-\delta n-o(n).
\end{equation}
Here and below cancellation of a common inner factor is
valid by the identity theorem, since its image is a
nondegenerate interval.
\section{Joining the three ranges of precision}
\label{line:s:splice}

Suppose $Q$ contains $r\ge 1$ distinguished words of law $q$
in the sense of Section~\ref{line:s:many}. More precisely, $Q$
is made by sampling independent data which specify a template,
then filling $r$ disjoint slots with independent words of law
$q$. The remaining letters and the slots are fixed by the
template. We keep the template and the inserted words in the
record. Set $m=\lceil b n/r\rceil$ with $b$ as in
\eqref{line:eq:split}. This produces at least $bn$ such
slots in $U$.

\begin{prop}\label{line:p:splice}
For any $0<\delta,\xi<1/2$ we can choose the constants in
\eqref{line:eq:new-packet}, then $\eta>0$ as small as desired,
and lastly the markers and a subsequence as in
Proposition~\ref{line:p:base}, so that
\begin{equation}\label{line:eq:joined}
 I_T\ge \HH(W)+m I_Q+(D-\eta)b_n
             -(4\delta+2\xi\log M)n-o(n).
\end{equation}
The constants $B_0,\lambda,C_g$ in $b_n$ do not depend on
$\eta$. In particular $\eta b_n\le\delta n$ is allowed.
\end{prop}

\begin{proof}
Choose $\beta$ and $\zeta$ for the error $\xi$ in
Corollary~\ref{line:c:tail}, reducing $\beta$ also to ensure
$\omega(\beta)<\xi$. Fix an integer $J_0>(\log M)/\delta$.
For each $n$ consider $h=32^j n$ for $1\le j\le J_0$.
The level ranges $[2^{h/8},2^{2h}]$ are disjoint.
Consequently at least one of these $h$ satisfies
\begin{equation}\label{line:eq:short-gap}
 V=\cC_{2^{h/8}}(X),\quad V'=\cC_{2^{2h}}(X),
                    \qquad \HH(V'\mid V)\le\delta n .
\end{equation}
Indeed the sum of these increments is at most
$\HH(X)=\HH(W)\le n\log M$. Our choices below work
simultaneously for this finite list.

Write $v=2^{h/2}$. We claim that at this resolution
\begin{equation}\label{line:eq:intermediate}
       \MI(X;[Y]_{\lfloor v\rfloor}\mid\mathcal L)
             \ge (1-\xi)\HH(V\mid R_1)-O(1).
\end{equation}
To see this, remove the outer prefix $M_n f_*^{J_n}D_n B_{1,i_1}$
from the observed point. Its inverse costs at most $2^{O(n)}$
in accuracy, using nearest-point projection to its interval
before applying the inverse. The remaining product has the form
\[
 X H' G Y^*,\qquad
 H'=L_i T_j D_n B_{2,i_2} H,\qquad
 Y^*=D_n D_n B_{3,i_3} U D_n\,Y_{\rm next},
\]
where $Y_{\rm next}$ has the stationary law of $T$.
Here $X,H',G,Y^*$ are independent. Use the test of
Section~\ref{line:s:info}, with just $R_1$ and the removed
prefix data given initially. In particular we have not
conditioned on the label of $U D_n$. For $N=\lambda n$,
the lists for $Y^*$ follow from \eqref{line:eq:lists-macro},
and $G$ has the required log derivative entropy and
location property by Proposition~\ref{line:p:gate}.

Here are the localization details and order of the choices.
Use the localization estimate \eqref{line:eq:bl} with parameter
$n$ and at most $M^{2n}$ differences, retaining those with
$b(F)\le 2^{3h/8}$. The parameter $c_4$ there can be fixed
in terms of $J_0$. The point $H'(0)$ is within $O(2^{-B_0 n})$
of the image of the separated stationary point under
$L_i T_j D_n B_{2,i_2}$, by continuing the stopped product
$H$. The separated law has an interval mass bound of exponent
$D/2$, by \eqref{line:eq:ss-letters} and disjointness at a stop.
The indicated prefix changes its prefactor to at most
$2^{C_{11}n+O(1)}$, with $C_{11}$ independent of $B_0,\lambda$
and $\eta$. Indeed the only variable length in $n$ here comes
from $D_n$. Thus we may take $B_0$ large before $\lambda$
and $\eta$, allowing for the number of candidate differences
and $c_4$. With exponentially high probability in $n$ all
the retained estimates hold. Now fix $\lambda$ sufficiently
large for Corollary~\ref{line:c:tail}, for \eqref{line:eq:lists-macro}
and for $M^n\le 2^{\kappa N}$. An error exponentially small
in $n$ is still exponentially small in $N$ for this fixed
choice. Choose $\eta$ and the separated alphabet next.

In Proposition~\ref{line:p:base}, take $C$ large enough that
the coordinate diameter at $H'(0)$ within $R_1$ is below
$2^{-C' N}$ as required for the test. Indeed the denominator
$a_0$ there is bounded below by $2^{-O((B_0+1)n)}$, and
the norms of candidate derivatives are comparable since
their image lengths are comparable. These bounds follow
from the length of $X$, the fixed prefix structure of $H'$
and distortion, once $n$ is large enough for the fixed markers.
Take $J=\lceil 2^{h/4}\rceil$ in the coordinate tree.
Pairs with distinct $V$ have
$\|F\|_I>M^{-n}2^{-2^{h/8}}$, hence $b(F)\le 2^{h/8}+O(n)$.
By \eqref{line:eq:bl} they separate at more than $2^{-J}$ in
the coordinate. Every crossing pair has absolute difference
at $H'(0)$ at least $a_0 2^{-J} M^{-n}$, so is among the
retained differences as well. The observation error
$2^{-\lfloor v\rfloor+O(n)}$ is below $a_0 2^{-J-3N}$.

Finally $\mathcal L$ supplies $H',G$ in full, including their
indices. Indeed for fixed $E_G$ the first differing stopped
product separates the images of the entire $S_n$, so its
map and these indices determine its component choices.
By independence $\MI(X;\mathcal L\mid R_1)=0$. Therefore
the left side of \eqref{line:eq:intermediate} is
$\MI(X;\mathcal L,[Y]_{\lfloor v\rfloor}\mid R_1)$.
Keeping just the given prefix data and the test information
proves \eqref{line:eq:intermediate} by \eqref{line:eq:all-test}.

Both $\mathcal L$ and $X$ are functions of the first record.
By the chain rule, \eqref{line:eq:base-loss}, \eqref{line:eq:base-sum}
and \eqref{line:eq:intermediate},
\[
 a(v)\ge \HH(R_1)+(D-\eta)b_n+m I_Q
        -3\delta n+(1-\xi)\HH(V\mid R_1)-o(n).
\]
All original slots of $Q$ remain independent after fixing the
templates and other choices outside them and $W$. They lie
after $X$ in every packet. Hence Corollary~\ref{line:c:tail} gives
\[
             a(\infty)-a(v)
                  \ge (1-2\xi)\HH(X\mid V')-o(1).
\]
The labels $R_1,V,V',X$ are successively finer, for large
$n$. Adding the two inequalities, using \eqref{line:eq:short-gap}
and $\HH(X)\le n\log M$, proves \eqref{line:eq:joined}.
\end{proof}
\section{Reusing the independent words}
\label{line:s:recycle}

\begin{proof}[Proof of Theorem~\ref{line:t:formula} in the nonprojective case]
Assume \eqref{line:eq:hyp} and \eqref{line:eq:contrary}. Put $g=P(D)>0$.
At each $n$ choose
$W$ from $\mathcal D_n$ with probabilities proportional to
$\|W'\|_\infty^D$, and one spelling per map. Then
\begin{equation}\label{line:eq:gain}
             \HH(W)-D\,\E L(W)=\log Z_n(D)\ge gn .
\end{equation}

If distinct equal-length products are separated in uniform
distance by $2^{-C n}$ for some fixed $C$, the same holds with
a larger constant for $W D_n$, since these are distinct
products of the same length $n+\lceil\epsilon n\rceil$.
Apply \eqref{line:eq:one-segment}. The cost of the two short powers
and the clock in $\chi_T$ is at most
$3\epsilon n\log(1/\sigma)+o(n)$, and
$\chi_T\le\E L(W)$ plus this cost and $O(1)$ by distortion.
Choose $\epsilon,\delta$ sufficiently small compared to $g$.
Then \eqref{line:eq:gain} gives $I_T>D\chi_T$, a contradiction.
This part uses only Sections~\ref{line:s:direct}--\ref{line:s:packet-clock}
and the single-segment argument in Section~\ref{line:s:base}.

In the other case, Theorem~\ref{line:t:sch-reach} supplies the comparison
lists used in Sections~\ref{joint:s:both} and~\ref{line:s:many}. Indeed failure of
any such separation gives distinct equal-length products
at arbitrarily high exponential accuracy, along lengths
tending to infinity. Fix $l,q$ and $b$ as in \eqref{line:eq:split} once and for all.
Choose $\epsilon,\delta,\xi$ small enough that
\begin{equation}\label{line:eq:fixed-budget}
      7\epsilon\log(1/\sigma)+5\delta+2\xi\log M<g/3 .
\end{equation}

Now take \emph{any} fixed law $Q$ with $r$ independent slots
as in Section~\ref{line:s:splice}. By Proposition~\ref{line:p:splice}
choose $\eta b_n\le\delta n$ and the packet of
\eqref{line:eq:new-packet}. Its template gives all data other than
the $mr$ selected words in $U$. In particular $W$ and the
choices in the separated segment may be fixed in that template.
It is therefore another such law, with $mr$ independent slots.
The contraction cost satisfies
\begin{equation}\label{line:eq:chi-up}
 \chi_T\le \E L(W)+m\chi_Q+b_n+
                    7\epsilon n\log(1/\sigma)+o(n).
\end{equation}
Indeed the six copies of $D_n$ and one clock give the displayed
loss, the outer random marker costs $O(\sqrt n)$, and all
remaining fixed markers and cuts cost $O(1)$. For $U$ use
bounded distortion just once on the whole product to compare
its loss with its derivative at an independent continuation of
law $Y_Q$. The expected latter loss is $m\chi_Q$ by stationarity.
There is no distortion charge proportional to $m$.

Combining \eqref{line:eq:gain}, \eqref{line:eq:joined},
\eqref{line:eq:fixed-budget} and \eqref{line:eq:chi-up}, take one
sufficiently large $n$ on the given subsequence, with $n\ge r$.
We get
\[
 d(T)\le m\,d(Q)-gn/2,\qquad
       \frac{d(T)}{mr}\le \frac{d(Q)}r-\frac{g}{2(b+1)} .
\]
The second estimate uses $mr\le bn+r$. Crucially $b$ does
not depend on the old packet, its length or the density of
its slots. The other choices, including how far out to take
$n$, may depend on all these data. The infimum
\[
             \inf_{Q,r}\frac{d(Q)}r
\]
over the allowed finite laws and their positive slot counts
is nonnegative and finite. Indeed $d(Q)\ge0$, and a single
word of law $q$ gives one member with $r=1$. Choose a law
within $g/(4(b+1))$ of the infimum. The displayed decrease
contradicts its definition. This proves the required lower
bound in the nonprojective case.
\end{proof}
\section{Free products at polynomial cost in the projective case}
\label{line:s:mobius-free}

All products in this section are composed from the right, so that
a common connecting word $h$ is appended in the form $Xh$.
Zariski density refers to the projective group over an algebraic
closure. We use lifts of real projective matrices with determinant
$1$ or $-1$. Equality of their projective products then means
equality up to sign. In statements concerning their entries
we use the semigroup of these lifts. We select only one lift
of each projective element being counted.

\begin{thm}\label{line:t:mobius-selection}
Let $\Gamma$ be a finitely generated Zariski dense semigroup
in $\mathrm{PGL}_2(\mathbb R)$. There are constants $c>0$, $a<\infty$
and a finite list of words in the given generators with the following
property. Give arbitrary nonnegative weights to a finite set of
distinct elements representable by words of length at most $n$.
There is a subset $E$ of weight at least $c(n+1)^{-a}$ times the
total weight, and a word $h$ in the list, such that for every $k$
the products
\[
                 X_1 h\cdots X_k h,\qquad X_i\in E,
\]
are pairwise distinct for distinct ordered lists.
If $|E|\ge 2$, we may also require that two members of
$\{Xh:X\in E\}$ have no common complex eigenline.
\end{thm}

We prove a boundedness assertion simultaneously for several
absolute values, then reduce boundedness to finiteness in two
steps. The intermediate fields need not be locally compact.

\subsection{Simultaneous choices}

In the proof we use a semigroup of matrix words $\Delta$ with
finitely many representations into two by two matrices of
determinant $\pm1$. At a place $v$ the entries belong to an
algebraically closed field of characteristic zero with an absolute
value, either complex or non-Archimedean. We use maximum entry
norms on matrices and vectors. The representations used below
come from evaluating entries, so signs in a word identity are
preserved. We require that every projective image of $\Delta$ be
Zariski dense.

We use the following elementary boundedness observation.
If all positive products are bounded at one place, the group they
generate is bounded there. In the complex case the inverse of
each generator belongs to the compact closure after adjoining
the identity, by taking differences of indices in a convergent
subsequence of powers. In the non-Archimedean case, bounded
powers imply $|\operatorname{tr}A|\le1$ for each generator,
since otherwise one eigenvalue has modulus greater than one.
The identity
\[
              A^{-1}=(\operatorname{tr}(A)\,1-A)/\det A
\]
expands every group element as a sum of positive products and
the identity with coefficients of modulus at most one. The
ultrametric inequality gives the assertion.

\begin{lem}\label{line:l:mobius-places}
Suppose a finite list of representations is given on a finitely
generated matrix semigroup $\Gamma$, with all projective images
Zariski dense. Let $\Delta\subset\Gamma$ be a finitely generated
subsemigroup whose generated group contains a conjugate of the
group generated by $\Gamma$, with conjugating matrix a word
valid in all representations. Partition the elements of length
at most $n$ in $\Gamma$ into at most $C(n+1)^a$ classes. The
partition can be chosen so that each class has an associated
subsemigroup $\Delta'\subset\Delta$, from a fixed finite list,
again satisfying this group condition, and with the following
property. For every $h\in\Delta'$ and all $X_i,X_i'$ in the
class, a relation
\begin{equation}\label{line:eq:mobius-relation}
          X_1h\cdots X_kh=\pm X'_1h\cdots X'_kh
\end{equation}
in all representations implies
\[
                  \|(X'_1)^{-1}X_1\|_v\le C
                       \qquad\text{at every listed place}.
\]
The constant is independent of $n,k,h$.
\end{lem}

\begin{proof}
It suffices to treat one place at a time. Indeed, for each
subsemigroup on the finite list at the first step apply the
one-place result at the next place, with this subsemigroup in the
role of $\Delta$. Refine each old class by the corresponding new
partition of $\Gamma$ up to length $n$. Both the class and the
set of allowed connectors shrink, so every earlier bound persists.
The number of classes multiplies at most by the largest of finitely
many polynomial bounds, and the new list is again finite. We work
throughout with the original words, retaining the conjugating word
at each step.

Fix a place $v$ and suppress it in the notation. If $\Gamma$ is
bounded, use one class and keep $\Delta$, since the inverse has
the same entry norm. Otherwise $\Delta$ is unbounded by the group
condition and the boundedness observation. Its projective image is
Zariski dense. In fact, if $H$ is the Zariski closure of that image,
then for each $d\in\Delta$ the chain
$H\supset dH\supset d^2H\supset\cdots$ stabilizes, so $dH=H$.
Thus $H$ contains the generated group and hence a conjugate of
the image of $\Gamma$.

Choose four words of $\Delta$ spanning the matrix space.
The trace pairing is nondegenerate, so some $G\in\Delta$ has
$|\operatorname{tr}G|>2$. Otherwise the four traces of the products
of our spanning words with any $X\in\Delta$ would bound all entries
of $X$ uniformly. The two eigenvalues of $G$ have distinct moduli,
since their product has modulus one. For the larger one, say
$\lambda$, write
$\lambda^{-m}G^m\to u\ell$ with $\ell u=1$.

By density choose words $a_i,b_j\in\Delta$, $i,j\in\{1,2\}$,
so that the $u_i=a_i u$ form a basis, the $\ell_j=\ell b_j$
form a basis of the dual and every $\ell_j u_i$ is nonzero.
For each $X$ choose a pair $(i,j)$ maximizing $|\ell_j X u_i|$.
Then
\begin{equation}\label{line:eq:mobius-transverse}
                  |\ell_j X u_i|\gg\|X\|.
\end{equation}
Use this pair and $\lfloor\log_2\|X\|\rfloor$ to partition the
elements. There are $O(n+1)$ classes since $|\det X|=1$ and
the norms grow at most exponentially in $n$.

Fix the pair. Let $P$ be a sufficiently small cone about $u_i$.
There is a fixed $\epsilon>0$ such that, for every $X$ of the
class and also for $X=1$,
\[
     |\ell_j X y|\ge\epsilon\|X\|\,\|y\|\qquad (y\in P).
\]
Indeed, in a fixed affine chart the error from moving $u_i$ is
bounded by a constant times $\|X\|$ times the displacement.
Consequently $P$ and every $XP$ lie in
$Q=\{z\ne0:|\ell_j z|\ge\epsilon'\|z\|\}$ for some $\epsilon'>0$.
Every matrix sufficiently close projectively to $u_i\ell_j$
maps $Q$ into $P$, by the same estimate.

Let $D_1,\dots,D_b$ generate $\Delta$ and set $D_0=1$.
Choose $Z\in\Delta$ with $\ell D_tZu\ne0$ for every $t$,
by density. Put $A=a_iG^m$, $B=ZG^m b_j$. As $m$ increases,
the matrices $\lambda^{-2m}AD_tB$ tend to
$(\ell D_tZu)u_i\ell_j$. Fix $m$ large enough and take the
subsemigroup generated by all $AD_tB$. Every positive word
in these generators maps $Q$ into $P$. Moreover,
$(AD_tB)(AB)^{-1}=AD_tA^{-1}$ in the original words.
This gives the required group condition, with the previous
conjugating word multiplied on the left by $A$.

Finally, apply \eqref{line:eq:mobius-relation} to $u_i$.
Writing $X=X_1$ and $X'=X'_1$ gives $Xy=\pm X'y'$
with $y,y'\in P$ nonzero. By the cone bound and the common
norm bin, $\|y\|\asymp\|y'\|$. Normalize $\|y\|=1$ by a common
rescaling. Then $R=(X')^{-1}X$ is bounded on $y$.
For a row $(p,q)$ containing a largest entry $a$ of $X$, put
$z=(-q,p)^{\mathsf T}/a$. We have $\|z\|=1$ and
$\|Xz\|=1/\|X\|$, so $R$ is bounded on $z$ as well.
Complete $z$ to a basis with a coordinate vector $e$ for which
$|\det(z,e)|=1$. In $y=\alpha z+\beta e$ both coefficients
are bounded. Since $\|Xy\|\gg\|X\|$, we get $|\beta|\gg1$
when $\|X\|$ is sufficiently large. Hence $R$ is bounded on
a uniformly conditioned basis. For bounded $\|X\|$ the same
conclusion follows at once from the norm bin.
\end{proof}

\subsection{From boundedness to finiteness}

We give details of the specialization, since the generators may
have transcendental entries. One density criterion will be useful.
Suppose $A$ has eigenvalue ratio of infinite order and $B$
takes its two eigenlines off the pair. They generate a Zariski
dense semigroup. Indeed the closure is a group by the descending
chain argument above, and in an eigenbasis it contains the
diagonal torus and its conjugate by $B$. Write $D(t)$ for
$\operatorname{diag}(t,1)$. The matrices
\[
                 D(x) B D(y) B^{-1} D(z)
\]
fill a dense set. For a matrix with all entries nonzero,
the ratio of the product of its diagonal entries to the product
of its off-diagonal entries determines its orbit under the two
diagonal scalings, up to scalar. For $BD(y)B^{-1}$ that ratio
has the form $1+c y/(y-1)^2$ with $c\ne0$, since $B$ has all
four entries nonzero. This proves the criterion.

All discrete valuations below may be extended to algebraic
closures. For instance take a valuation ring dominating the
original valuation ring in the larger field
(\href{https://stacks.math.columbia.edu/tag/00I8}{Stacks Project,
Section 10.50, Lemma 10.50.2}). Its restriction is the original
ring, as an element of negative valuation has inverse in the
original maximal ideal. The value of every algebraic element
different from zero is a rational multiple of the original unit
of valuation, since in its polynomial relation the least
valuation occurs at least twice. Thus one obtains real absolute
values extending the given ones.

\begin{proof}[Proof of Theorem~\ref{line:t:mobius-selection}]
Choose determinant $\pm1$ lifts of the generators and let $K$
be the field of their entries. Write
\[
       K=K_0(\theta),\qquad K_0=\mathbb Q(t_1,\ldots,t_r),
       \qquad [K:K_0]=d ,
\]
using a transcendence basis and a primitive element. Choose
a nonzero $P\in\mathbb Z[t_1,\ldots,t_r]$ such that the monic
minimal polynomial of $\theta$ and the power basis coordinates
of all generators have coefficients in
$R_0=\mathbb Z[t_1,\ldots,t_r,1/P]$.
Every word, its inverse and every ratio of two words have
entries in $R_0[\theta]$, since determinants are units and the
monic relation reduces powers of $\theta$.

For the first application of Lemma~\ref{line:l:mobius-places} use
$\Delta=\Gamma$ and the following finite list. On $K_0$ take
the valuations at all nonconstant irreducible factors of $P$
over $\mathbb Q$ and at infinity in each variable separately,
treating the other variables as coefficients. For each such
valuation extend it once to an algebraic closure, and include
all $d$ embeddings of $K$ fixing $K_0$ in that closure. Each
is faithful and preserves density. If $r=0$ skip this step.

In a class so obtained let $R=(X'_1)^{-1}X_1$ be the ratio
in a relation \eqref{line:eq:mobius-relation} using any of the allowed
connecting words. An entry is $\sum_{i<d} r_i(t)\theta^i$.
Inverting the fixed Vandermonde matrices of the conjugates of
$\theta$ bounds $r_i$ at every listed valuation of $K_0$.
Consequently for fixed integers $D_1,D_2$,
\begin{equation}\label{line:eq:mobius-coeff}
                  r_i(t)=q_i(t)/P(t)^{D_1},
 \qquad q_i\in\mathbb Q[t_1,\ldots,t_r],\quad
                            \deg_{t_j}q_i\le D_2 .
\end{equation}
Indeed the only nonconstant denominator factors divide $P$,
the finite valuations bound their multiplicities, and the
valuations at infinity bound the remaining degrees. The bounds
are uniform over all classes, lengths, and allowed connectors.
When $r=0$ the coordinates are simply rational numbers.

We next describe a nonempty open set of rational parameter
values where all specializations of the original generators
are Zariski dense. Choose a word $A$ with two distinct eigenvalues
of ratio of infinite order. Such a word exists by density, since
a root of unity of degree at most $2d$ over $\mathbb Q$ has
only finitely many possibilities. Indeed the coefficients of
its monic minimal polynomial are integers bounded in terms of
that degree. Any torsion eigenvalue ratio here has this degree
bound, because the ratio has degree at most $2d$ over $K_0$
and adjoining independent variables preserves the degree of
an algebraic number. Avoiding the corresponding finitely many
values of $(\operatorname{tr}A)^2/\det A$ suffices.
Choose $B$ moving the two eigenlines off the pair, again by
density. This last condition is the nonvanishing of
\[
       \det\big(A(BAB^{-1})-(BAB^{-1})A\big)
\]
as is seen in the eigenbasis of $A$.
Keep $P$ and the discriminant of the polynomial of $\theta$
nonzero, and preserve the preceding conditions at every root
of that polynomial. This removes only proper algebraic subsets
of the parameter space. For example take norms of the nonzero
expressions over $K_0$, using a common power $A^m$ in the
discriminant test for non-torsion, where $m$ is a common
multiple of the finitely many excluded orders. After rational
specialization the degree bound for a torsion ratio is still
$2d$. The density criterion therefore applies to every root.

Select finitely many rational points of this open set giving
injective evaluation on the space of polynomials in
\eqref{line:eq:mobius-coeff}. This is possible since a nonzero
polynomial cannot vanish on all rational points of a nonempty
open set, and the dimension is finite. At each point $t=\xi$
and each root of the specialized polynomial of $\theta$, evaluation
defines a ring homomorphism on $R_0[\theta]$. Indeed division by
the monic relation gives the unique power basis expression.
Include the usual complex absolute value and, for all primes
$p$ in the numerators or denominators of $P(\xi)$ or in the
denominators of coordinates of $\xi$, an extension of the
$p$-adic absolute value. At each of these places include all
roots. In the case $r=0$ use the single empty parameter tuple.

Apply Lemma~\ref{line:l:mobius-places} with this second list, using
in each earlier class its allowed subsemigroup as the new
$\Delta$. The group condition survives evaluation, by its
explicit word identities. Intersect the classes from the two
steps. Their number is still at most polynomial in $n$, and
the new allowed subsemigroups, finitely many in number, remain
inside the old ones. In every relation the quantities $r_i(\xi)$
are now bounded in ordinary absolute value and at each listed
prime, by a second Vandermonde inversion. They belong to
$\mathbb Z[\xi_1,\ldots,\xi_r,1/P(\xi)]$, so no other primes
can occur in their denominators. They have only finitely many
possible values. Interpolation in \eqref{line:eq:mobius-coeff} shows
that $R$ belongs to one fixed finite set.

Keep a class of largest weight. Join distinct elements $X,X'$
if either ratio belongs, up to sign, to this finite set.
The degree is bounded by a constant, so a color class $E$ of
a greedy coloring retains a fixed fraction of the weight.
For any allowed connector a relation now forces $X_1=X'_1$.
Cancel the common first block and repeat. This proves freedom
for each fixed number of blocks.

For each of the finitely many final subsemigroups choose seven
words any four of whose matrices are linearly independent.
This is possible by density, since the generated group contains
a conjugate of the original group. If $X,Y\in E$ are distinct
and $Xh,Yh$ share an eigenline $z$, then $XY^{-1}$ fixes $z$
and $hz=X^{-1}z$ projectively. There are at most two choices
of $z$. For each, the second equality is a nonzero linear
condition on the four entries of $h$, ruling out at most
three of the seven words. Choose a remaining word, or any
word on the list for a singleton. The finite list so obtained
is independent of $n$ and of the weights.
\end{proof}

\subsection{Application to the distinct-map pressure}

\begin{proof}[Proof of Theorem~\ref{line:t:formula} in the projective case]
In the new coordinate the dimensions and the pressure are
unchanged. Each fractional linear generator has
an attracting fixed point in the interval and a second fixed point
outside, possibly infinity. Fix one generator $A$ with this pair
$x,y$. Some generator $B$ moves $x$. If some generator $C$ moves
$y$, the word $BA^j C$ takes both eigenlines off the pair for
large $j$, since $Cx,Cy\ne y$ and $Bx\notin\{x,y\}$. The density
criterion applies. Otherwise all generators fix $y$. Send $y$
to infinity to get affine maps on a compact interval. Their
absolute slopes are less than one by the fixed point multipliers.
Apply the line theorem at $q=0$ in \cite[Theorem~1.1]{GW}.
It counts distinct products and allows both signs of the
contraction ratios, as required.

In the dense case take $0<s<\min(1,s_0)$. Apply
Theorem~\ref{line:t:mobius-selection} to the weights
$\|X'\|_\infty^s$ in the original contracting coordinate.
Their sum grows exponentially, whereas the selection loses
only a polynomial factor. For large $n$ there are at least
two retained choices, and
\[
                      Z=\sum_{X\in E}(\inf_I|(Xh)'|)^s>1
\]
by uniform distortion and the fixed finite list of connectors.
The family $Xh$ has no common fixed point. Give these maps
probabilities $p_X=(\inf_I|(Xh)'|)^s/Z$. The exact entropy
rate of the product maps is $H(p)$ by freedom at equal block
lengths, and
\[
       H(p)=\log Z+s\sum_Xp_X(-\log\inf_I|(Xh)'|)
                      >s\chi_p
\]
for its Lyapunov exponent $\chi_p$. The measure formula for real
analytic contractions in Corollary~\ref{line:cor:iid} therefore
gives dimension at least $s$ on a subset of $K$.

Let $s$ tend to $\min(1,s_0)$. Together with the upper
box bound in Section~\ref{line:s:pressure}, this proves the result.
\end{proof}

\section{Shorter intervening words via two conditional samples}
\label{line:s:posterior}

The proof of the pressure formula used a bound with coefficient one
and a small additive error. Here is a complementary estimate for
the case when the number of independent slots is too small to
absorb the number of possible target maps in that error.

\subsection{A conditional collision estimate}

We next isolate the finite probability argument used for short
guards. Let $X$ be the full target vector, $B$ the template,
$Q=Q(B,X)$ the coarse labels and $V=V(B,X)$ a vector of $k$
fine labels. Suppose the fillings $G$ and $X$ are conditionally
independent given $B$. Write $F=(B,Q,G)$ and take a report
$Z=Z(B,X,G)$. All the variables in this argument are finite.
Let $d$ be Hamming distance. For every positive-mass template
$b$ and pair $x,x'$ in its conditional support with the same
coarse labels, assume
\begin{equation}\label{line:eq:collision}
 \pr_{G\mid b}\{Z(b,x,G)=Z(b,x',G)\}
       \le 2^{-\gamma L d(V(b,x),V(b,x'))}
 \qquad(\gamma,L>0).
\end{equation}

\begin{lem}\label{line:lem:posterior}
Sample $X'$ independently from the conditional law of $X$ given
$(F,Z)$, keeping the original $X$ as the first sample. Put
$V'=V(B,X')$ and $p_i=\pr(V_i\ne V'_i)$. Then
\begin{equation}\label{line:eq:post}
          \gamma L\sum_{i=1}^k p_i
                \le\MI(G;X,X'\mid B,Q)\le\HH(Z\mid F).
\end{equation}
\end{lem}
\begin{proof}
Given $B,Q,X,X'$ the conditional law $\pi$ of $G$ is supported
on the collision event in \eqref{line:eq:collision}. For any law
$\pi$ supported on an event $A$ and any reference law $\mu$,
$\KL(\pi\Vert\mu)\ge-\log\mu(A)$, by conditioning $\mu$ on $A$.
Here the reference law of $G$ given $B,Q$ is its law given $B$.
Thus the conditional relative entropy is at least $\gamma Ld(V,V')$.
Averaging proves the first inequality.

The marginals $(B,Q,G,X)$ and $(B,Q,G,X')$ agree, so each of
$X,X'$ is independent of $G$ given $B,Q$. The chain rule gives
\[
   \MI(G;X,X'\mid B,Q)
      =\MI(X;X'\mid F)-\MI(X;X'\mid B,Q)
      \le\MI(X;Z\mid F)\le\HH(Z\mid F),
\]
using conditional independence of the two samples given $F,Z$.
\end{proof}

\begin{prop}\label{line:prop:entropy}
Assume each $V_i$ has at most $M^n$ possibilities given the template,
with $M\ge2$, $n\ge1$. Let $s$ be the number of coordinates for
which $V_i$ is not determined almost surely by $B,Q_i$.
For every $a>0$,
\begin{equation}\label{line:eq:small}
 \HH(V\mid F)\le
   \left(1+\frac{(a+\log M)n}{\gamma L}\right)\HH(Z\mid F)
                     +s\log(1+2^{-an}).
\end{equation}
If the $X_i$ are independent of each other and jointly independent
of $B$, the labels $Q_i,V_i$ depend only on $X_i$, and every
positive atom of every $X_i$ has mass at least $2^{-b_0n}$, then
\begin{equation}\label{line:eq:pure}
       \HH(Z\mid F)\ge
       \frac{1-2^{-n}}{1+(b_0+2+\log M)n/(\gamma L)}
                   \sum_i\HH(V_i\mid Q_i).
\end{equation}
\end{prop}
\begin{proof}
Given $F,Z$, the second sample gives no extra information about
the first. Reveal whether $V_i\ne V'_i$, then send the label on a
mismatch. With $h_2$ denoting binary entropy this gives
\[
 \HH(V_i\mid F,Z)=\HH(V_i\mid F,Z,V'_i)
             \le h_2(p_i)+p_i n\log M .
\]
Relative entropy against a Bernoulli law of odds $2^{-an}$ gives
$h_2(p)\le anp+\log(1+2^{-an})$. Coordinates determined by $B,Q_i$
contribute zero. Sum the bounds, use Lemma~\ref{line:lem:posterior} and
$\HH(V\mid F)\le\HH(Z\mid F)+\HH(V\mid F,Z)$ to get
\eqref{line:eq:small}.

In the independent case $\HH(V\mid F)=\sum_i\HH(V_i\mid Q_i)$.
For each of the $s$ coordinates choose a coarse cell that splits and
a positive fine branch of conditional probability at most $1/2$.
Its joint mass with the coarse cell is at least $2^{-b_0n}$,
so $\HH(V_i\mid Q_i)\ge 2^{-b_0n}$. Since
$\log(1+2^{-(b_0+2)n})\le 2^{-n}2^{-b_0n}$, take $a=b_0+2$
in \eqref{line:eq:small} and rearrange.
\end{proof}

\subsection{Application to analytic products}

Take the nonprojective real analytic branch with distinct
equal-length products approaching one another faster than every
exponential along a sequence of lengths. Keep the fixed comparison
data and the full-support law $q$ on words of length $l$ from Section~\ref{joint:s:both} and the
notation of Section~\ref{line:s:many}.
Take products
\[
                      P=X_1G_1\cdots X_kG_k
\]
of original length at most $m$, including a common initial prefix
if present. Use one spelling per target map. In each position the
targets have a common positive length at most $2n$, with at most
$M^n$ possible maps. Given a template $B$ independent of the target
vector, each guard $G_i$, including the last, has at least $L$
prescribed disjoint slots. Fill them all independently with words
of law $q$, independently of the targets. The remaining guard letters
and the common prefix are specified by the template. Let $G$ be the
vector of all inserted words.

For each position use a fixed support at all levels. At level $v$
join maps at distance at most $M^{-n}2^{-v}$ in the uniform norm
on $I$, and write $\cC_v$ for the connected components.
Take $u\ge t\ge C m$, $Q_i=\cC_t(X_i)$ and $V_i=\cC_u(X_i)$.
Require that given $F=(B,Q,G)$ and $Z$ the diameter of the possible
products in uniform distance be at most
\[
                        2^{-C(m+1)^2(u+n+1)} .
\]
Here $C$ is sufficiently large in terms of the original system,
the fixed comparisons and $q$. The proof of
Proposition~\ref{line:p:many} gives for any fixed pair in a common
coarse cell, with $d$ differing fine labels,
\[
              \pr_{G\mid b}\{Z(b,x,G)=Z(b,x',G)\}
                          \le 2^d\,2^{-c_0 Ld/2}.
\]
Indeed each mismatch selects one adjacent guard, with the first
target allowed only its right guard. Each guard can be selected
twice at most. For each of at most $2^d$ assignments the two-history
estimate in Proposition~\ref{joint:p:two} applies to at least $Ld/2$
selected steps. This is the point in the proof before summing over
possible target vectors. Thus for $L\ge4/c_0$, \eqref{line:eq:collision}
holds with $\gamma=c_0/4$. Lemma~\ref{line:lem:posterior} and
\eqref{line:eq:small} apply also to correlated targets, and \eqref{line:eq:pure}
applies with its additional hypotheses.

For independent identically distributed targets of law that of $X$,
put $h(t,u)=\HH(\cC_u(X)\mid\cC_t(X))$. Dividing \eqref{line:eq:small}
by $k$ gives
\[
 h(t,u)\le
 \left(1+\frac{(a+\log M)n}{\gamma L}\right)\frac{\HH(Z\mid F)}{k}
  +\mathbf1_{\{h(t,u)>0\}}\log(1+2^{-an}).
\]
On any increasing sequence of levels, apply this to consecutive
pairs for which the hypotheses hold. A genuine split increases the
number of classes on the support by at least one, so there are at
most $M^n-1$ such splits. Taking $a=\log M+2$ bounds the sum of the
additive errors by $2\cdot2^{-2n}$, independently of the final
level and even if $k$ varies. There is no minimum-mass assumption
here. At $L=\lceil\epsilon n\rceil$ for any fixed $\epsilon>0$,
the multiplicative factor stays bounded as $n$ grows. This estimate
alone gives a factor approaching one when $L/n\to\infty$.

\clearpage
\renewcommand{\area}{\hyperref[part:complex]{\color{slate}Chapter 5\quad Holomorphic attractors}}
\part{Distinct products and holomorphic attractors}\label{part:complex}

The real homotheties spanning the plane were treated in
Section~\ref{plane:s:reduction}. In the other two cases the
attractor problem has the same scalar form as on the interval.
We begin with the free case, then arrange for the required
geometry to survive the selection of a free subsystem in the
projective case. Finally we revisit the collision and information
estimates for general holomorphic products. In this chapter $d$
is the cap of Section~\ref{plane:s:opening}.

\section{From the measure formula to the set problem}\label{plane:s:free}

We now prove Theorem~\ref{plane:t:formula} in cases I and II.
For the rest of the proof $D$ will denote the Hausdorff
dimension of the \emph{set} $K$. We keep the reduction in
Section~\ref{plane:s:reduction}, and return to the original unblocked
system where indicated.

If $s>s_*$, $\sum_n Z_n(s)<\infty$. Stopping at the first
$s_A\le r$ gives derivative norms comparable to $r$ and diameter
$O(r)$. Counting the distinct stopped maps at each length gives
$O_s(r^{-s})$ sets. This gives the upper box bound, together with
$K\subset\R$ in the curve case. Two generators have different
fixed points, so high powers give a separated pair and
$\dimh K>0$ by the lower Lipschitz bounds and separation.
Indeed, equip the binary addresses with equal independent weights.
If the first two pieces are at distance $\delta>0$ and the lower
Lipschitz constant of either map is $c>0$, a ball of diameter
less than $\delta c^{j-1}$ meets at most one level-$j$ piece,
of mass $2^{-j}$.

\begin{cor}[Free systems]\label{plane:cor:free}
The conclusion of Theorem~\ref{plane:t:formula} in cases I and II
holds if the maps freely generate a semigroup.
\end{cor}
\begin{proof}
Fix $0<t<\min(d,s_*)$. For $d=2$ take $n$ arbitrarily
large with $\lambda^n$ nonreal. For $d=1$ any sufficiently
large $n$ works. The length-$n$ words preserve the corresponding
geometric hypothesis. There are at least two fixed points by
taking powers of the original letters.
Give this block system weights
$q_A=\|A'\|_K^t/Z_n(t)$. Its random walk entropy is $\HH(q)$ by
freeness. Its Lyapunov exponent $\chi_n$ satisfies
\[
                   \HH(q)-t\chi_n\ge\log Z_n(t)-O_t(1)>0
\]
for large $n$, by \eqref{plane:eq:geom} and positive pressure.
Thus its stationary measure on $K$ has dimension at least $t$.
Letting $t$ increase to the upper bound and using the usual
inequalities between dimensions finishes the proof.
\end{proof}

For arbitrary relations it remains to exclude
\begin{equation}\label{plane:eq:gap}
                          D<d,\qquad g=P(D)>0.
\end{equation}
We first treat fractional linear systems. For the other
systems we will combine Proposition~\ref{joint:p:two} with a
construction of random words that can be used repeatedly.

\section{Projective systems and complex similarities}
\label{plane:sec:complex-projective}

We prove the distinct-map formula when a single univalent coordinate
on $\Omega$ makes every generator a M\"obius transformation. We allow
a meromorphic coordinate into the sphere. Its image omits a point,
since the coordinate is open and $\Omega$ is noncompact. Sending an
omitted point to infinity gives a holomorphic coordinate. We keep
the hypotheses of compact containment, no common fixed point in
$\Omega$, and a nonreal attracting multiplier for some nonempty word.
Products act on the rightmost argument first. The selection
statements in this section apply directly to the original unblocked
system. Only bounded distortion and exponential decay on $K$
are needed for the geometric estimates.

Write $\mathcal D_n$ for the distinct length-$n$ maps,
$M(X)=\sup_K |X'|$ and
\[
 P(s)=\lim_{n\to\infty}\frac1n\log\sum_{X\in\mathcal D_n}M(X)^s,
 \qquad P(s_*)=0 .
\]
The coordinate change preserves equality of maps, by the identity
theorem, and preserves multipliers. On $K$ it is bi-Lipschitz, as
the divided difference extends continuously across the diagonal
with no zeros. The derivative of a whole product changes by a factor
bounded above and below independently of the product, by the chain
rule at its two ends. Thus the pressure and the dimensions are
unchanged.

\begin{prop}\label{plane:prop:complex-projective}
In this case, with arbitrary relations among the maps,
\[
 \dim_{\rm H}K=\dim_{\rm P}K
   =\underline{\dim}_{\rm B}K=\overline{\dim}_{\rm B}K
   =\min(2,s_*).
\]
\end{prop}

\subsection{A common fixed point outside the domain}

Each nonempty word has an attracting fixed point in the coordinate
domain and a second fixed point outside it, possibly at infinity.
Indeed successive powers shrink every compact subset to the
attracting point. If all generators fix a point of the sphere, this
point is outside the domain. Send it to infinity. The generators
now have the form $z\mapsto a_i z+b_i$ with $0<|a_i|<1$, since
their slopes are their attracting multipliers. The affine span of
the attractor is the real plane. A singleton would give a common
fixed point in the domain and an invariant real line would force
every word multiplier to be real. Likewise the only invariant real
linear subspaces for the rotation group are zero and the plane.

The rotations commute. Apply \cite[Theorem~1.3, equation~(4)]{GW}
with the full rotation group as $H_0$, any strictly positive letter
law, and $q=0$. Using the identification at order zero in
\cite[Section~1]{GW}, we obtain
\[
 \dim_{\rm H}K=\dim_{\rm B}K
   =\sup_{\sigma\ {\rm ergodic}}\min\{2,R(\sigma)/\chi(\sigma)\}.
\]
Here $\sigma$ is a stationary law on the two-sided letter shift,
$R(\sigma)=\lim_n H_\sigma(f_{W_n})/n$ observes the whole exact map
of the first $n$ letters, and $\chi(\sigma)$ is the mean one-letter
time $-\log|a_i|$. The reference law has dropped out. The quotient
by the plane has zero entropy. This use of the variational theorem
requires no dimension formula for the projection of a dependent law.

For clarity, the pressure argument of \cite[Section~5, equations
(15)--(16)]{GW} applies in the plane as follows. Set
$T_w=-\log|a_w|$, with $a_w$ the product slope. The finite Gibbs
identity gives
\[
 \log\sum_{X\in\mathcal D_n}|a_X|^s
    =\max_{\nu}\big\{H_\nu(f_{W_n})-s\,\mathbb E_\nu T_{W_n}\big\}
\]
over laws on length-$n$ words, since one spelling per map realizes
any map law. Stationary laws give $P(s)\ge R(\sigma)-s\chi(\sigma)$.
Conversely extend optimizing words to two-sided sequences, average
their laws over the $n$ shifts starting at the word positions,
and write $\bar\nu_n$ for this average. For $1\le l\le n$,
\[
 \frac1n H_\nu(f_{W_n})\le
 \frac1l H_{\bar\nu_n}(f_{W_l})+\frac{2l}{n}\log|\Lambda|,
\]
where $\Lambda$ is the letter alphabet. Indeed the ordered maps
of consecutive $l$-blocks and the two end pieces determine the
whole map. Average over the $l$ offsets and use entropy concavity.
Along a subsequence $\bar\nu_n$ converges weakly to a stationary
law. The time term passes to the limit by additivity. First keep
$l$ fixed, then let it tend to infinity to get equality in the
pressure bound for the limiting law. The entropy rate is upper
semicontinuous by subadditivity and affine under finite mixtures,
since revealing the mixture label costs bounded entropy.
The compact maximizing face therefore has an ergodic extreme
point. Taking $s=s_*$ gives $s_*=\max_{\sigma\ {\rm ergodic}}
R(\sigma)/\chi(\sigma)$, proving the proposition in this case.

\subsection{The projective selection input}

Assume henceforth that the maps have no common fixed point on
the sphere. Lift the generators to determinant-one matrices and
let $\Gamma\subset\mathrm{SL}_2(\mathbb C)$ be their positive
semigroup. Identify the projective maps with the restrictions
of these transformations to the coordinate domain. Choose one
spelling of the required length and its lift for each map under
consideration. Projective equality is equality of lifts up to sign.

The projective image of $\Gamma$ is complex Zariski dense.
Indeed take a word $A$ with attracting and repelling points $x,y$.
Choose positive words $B,C$ moving $x,y$, respectively.
Then $Cx,Cy\ne y$ and $Bx\notin\{x,y\}$, so $BA^jC$ takes both
eigenlines off the pair for large $j$. The eigenvalue ratio of
$A$ has modulus different from one. The density criterion at
the start of \cite[Section~14.2]{DP} now applies. In an eigenbasis
the closure contains the diagonal torus and its conjugate by a
matrix with four nonzero entries. Left and right diagonal scalings
of the conjugate torus fill a dense set, since the ratio of the
products of the diagonal and off-diagonal entries is a nonconstant
rational function of the torus parameter.

\begin{lem}\label{plane:lem:complex-allowed}
There are constants $c>0$, $a<\infty$ and a fixed finite collection
of nonempty positive subsemigroups $\Delta\subseteq\Gamma$ with
the following property. Given nonnegative weights on any finite
set of distinct projective maps of length at most $n$, one may
retain a subset $E$ of weight at least $c(n+1)^{-a}$ times the total
and choose one $\Delta$ from the collection such that
\[
 (X_1,\ldots,X_k)\longmapsto X_1h\cdots X_kh
\]
is projectively injective on $E^k$ for every $k\ge1$ and every
fixed $h\in\Delta$. Each $\Delta$ has finitely many specified generating
words whose lengths have greatest common divisor one. Its group
contains a conjugate of the group generated by $\Gamma$.
\end{lem}

\begin{proof}
We use \cite[Lemma~14.2 and the proof of Theorem~14.1, pp.~31--33]{DP}
through its coloring step. We specify why that argument, whose final
theorem is stated for real matrices, gives this intermediate conclusion
over $\mathbb C$.

Lemma~14.2 there already permits complex and non-Archimedean
absolute values on algebraically closed fields of characteristic
zero. With the maximum entry norm, the contracting vector used
at the end of that lemma for a row $(u,v)$ containing a largest
entry $b$ is $(v,-u)^{\mathsf T}/b$. The image has norm
$1/|b|$ by the determinant, also for complex entries. The
subsemigroups in the lemma are generated by positive words of
the form $L D_i R$ with $D_0=1$ and the other $D_i$ the previous
generators. Right division by $L D_0 R$ gives $L D_i L^{-1}$.
Thus the group inclusion is an identity in the original lifts and
survives all specializations. Keep these spellings, including the
zeroth one. Subtracting its length from the others recovers the
old generator lengths. The greatest common divisor stays one,
starting with the original letters.

For the two applications of the lemma, the field of the lifts is
a finite extension of a purely transcendental field over $\mathbb Q$.
No real ordering enters the specialization in \cite[Section~14.2]{DP}.
The first list of places bounds the orders of nonconstant denominator
factors and the degrees in each variable of the power basis
coordinates of $(X'_1)^{-1}X_1$ in a collision. This gives
equation~(54) there by inversion over all conjugates. The degree
bounds are fixed before the second list is chosen. Rational
interpolation points can be taken where all roots retain projective
density, by the discriminant and nonvanishing tests on p.~33
of \cite{DP}. At those points use all roots, the usual complex
absolute value and the finitely many relevant prime places.
A second inversion bounds the rational coordinates at every
possible denominator prime and in ordinary absolute value.
Interpolation leaves a fixed finite list of possible first ratios.
For a number field only the second list is needed.

The two partitions have polynomially many classes and use only
finitely many nested choices of the allowed subsemigroup. For
every $h$ in the final choice both ratio bounds hold. In a class
of largest weight join distinct maps if either ratio, up to sign,
is on the finite list. The degree is bounded, so a heaviest color
in a greedy coloring retains a constant fraction of the weight.
A collision now forces equality of the first maps. Cancellation
and induction prove the assertion for every such $h$.
\end{proof}

\subsection{Keeping a nonreal multiplier}

The remaining choice concerns the original complex absolute value.
The single connector must preserve the nonreal multiplier hypothesis
as well as the absence of common fixed points.

\begin{lem}\label{plane:lem:complex-table}
Let $\Delta\subset\mathrm{SL}_2(\mathbb C)$ be a nonempty semigroup
whose generated group $H$ is projectively Zariski dense. Suppose
$H$ contains a matrix with eigenvalues $\lambda,\lambda^{-1}$
where $|\lambda|>1$ and $\lambda^2\notin\mathbb R$.
There is a set of at most $135$ elements of $\Delta$ such that
for every projectively distinct $X,Y\in\mathrm{SL}_2(\mathbb C)$
some $h$ in this set satisfies
\[
    \operatorname{tr}(Xh)^2\notin\mathbb R,\qquad
    Xh,\ Yh\ \text{have no common eigenline}.
\]
\end{lem}

\begin{proof}
Work in an eigenbasis of the specified matrix
$Z=\operatorname{diag}(\lambda,\lambda^{-1})$. Let $v_1,v_2$
represent the eigenlines of $XY^{-1}$, repeating the line if
there is only one. Consider the test
\[
 F(h)=
 \left(\operatorname{tr}(Xh)^2-\overline{\operatorname{tr}(Xh)^2}\right)
 \det(Xh v_1,v_1)\det(Xh v_2,v_2).
\]
A common eigenline would be fixed by $Xh(Yh)^{-1}=XY^{-1}$,
so nonvanishing suffices.

First find a nonzero evaluation in $H$. Choose $g\in H$ such that
$A=(Xg)_{11}\ne0$ and
\[
   \det(Xg Z^jv_i,v_i)\ne0\qquad(i=1,2,\quad 0\le j<5).
\]
Each requirement is a nonempty projective Zariski open condition
on $g$, so their intersection meets the dense group. With
$B=(Xg)_{22}$ we have $\operatorname{tr}(Xg Z^j)=
A\lambda^j+B\lambda^{-j}$. If all five squares were real, the
difference of this square and its conjugate would vanish for
$j=0,\ldots,4$. It is a linear combination of the five geometric
sequences with bases
\[
   \lambda^2,\quad\lambda^{-2},\quad 1,\quad
   \overline{\lambda}^{\,2},\quad\overline{\lambda}^{\,-2}.
\]
The first base differs from each of the others by the modulus and
nonreality hypotheses. Applying the four operators
$u_j\mapsto u_{j+1}-b u_j$, one for each other base $b$, gives
$A^2\prod_{b\ {\rm other}}(\lambda^2-b)=0$, a contradiction.
Thus $F(gZ^j)\ne0$ for some $j<5$. This test also works when the
rotation has finite order.

The five samples are necessary for this trace test in general.
Take $\lambda+\lambda^{-1}=1+i$ with $|\lambda|>1$. The two
roots are reciprocal and neither lies on the unit circle.
The real and imaginary parts of $\lambda$ are nonzero, so
$\lambda^2$ is nonreal. Choose
\[
 A=\frac{1-i\lambda^{-1}}{\lambda-\lambda^{-1}}\ne0,\qquad B=i-A .
\]
Then $T_j=A\lambda^j+B\lambda^{-j}$ is the trace of
$\left(\begin{smallmatrix}A&1\\AB-1&B\end{smallmatrix}\right)Z^j$.
By $T_{j+2}=(1+i)T_{j+1}-T_j$, its first five values starting
at $j=0$ are $i,1,1,i,-2+i$. Only the last square is nonreal.

To obtain a common finite list of positive words, take the complex
space $V$ of functions on $H$ spanned by monomials in the four
entries of $h$ and their conjugates of bidegrees $(4,0)$ and $(2,2)$.
It contains all the tests above, is invariant under both left and right translation
and has dimension at most
\[
                         \binom74+\binom52^2=135 .
\]
The subspace of functions vanishing on $\Delta$ is invariant
under $f(\cdot)\mapsto f(d\,\cdot)$ for each $d\in\Delta$.
These operators are injective, hence bijective on that subspace
by finite dimensionality. It is therefore invariant under $H$.
Since $\Delta$ is nonempty, such functions vanish on all of $H$.
Choose a basis of the span of the evaluations on $\Delta$ from
those evaluations. Its points form the desired list.
\end{proof}

\subsection{Selection at the original length}

We next remove any dependence of the connector length on the
selected class. In this step it is important to record lengths
of spellings, since equal maps need not have the same length.

\begin{lem}\label{plane:lem:complex-length}
Let $\Delta$ satisfy Lemma~\ref{plane:lem:complex-table}, with finitely
many specified generating words whose lengths have greatest common
divisor one. For every sufficiently large integer $l$ one can take
the entire table in that lemma among words of length exactly $l$.
\end{lem}

\begin{proof}
Let $\widehat H$ be the subgroup of $H\times\mathbb Z$ generated
by the pairs of generators and their lengths. Write
$H_0=\{g:(g,0)\in\widehat H\}$. It contains every commutator in
$H$ and is projectively Zariski dense. Indeed the commutator map
on the projective group takes all diagonalizable values, by using
a diagonal square root and a coordinate interchange in an eigenbasis.
The image of the dense set of pairs from $H$ is therefore dense.

We check the nonreal eigenvalue condition inside $H_0$.
Use $Z$ from the preceding proof and choose
$W=\left(\begin{smallmatrix}a&b\\ c&d\end{smallmatrix}\right)\in H$
with all four entries nonzero.
Write $u=\lambda^2$.
The commutators $C_j=Z^j W Z^{-j}W^{-1}\in H_0$ satisfy
\[
             t_j=\operatorname{tr}C_j=2ad-bc(u^j+u^{-j}).
\]
In fact $t_j^2$ is nonreal for some $1\le j\le4$. The difference
$t_j^2-\overline{t_j^2}$ is a linear combination of the geometric
sequences with bases $1,u^{\pm1},u^{\pm2}$ and the conjugates
of the four nonconstant bases. The base $u$ differs from every
other base by modulus or nonreality and has coefficient $-4adbc\ne0$.
The same finite difference argument as above excludes nine
consecutive zeros. Apply it from $-4$ to $4$, using $t_{-j}=t_j$
and $t_0=2$. The eigenvalues of the resulting $C_j$ are reciprocal,
with one of modulus greater than one and with nonreal square.

The bound four for these particular commutators is sharp. Take
$u+u^{-1}=-1+i$ with $|u|>1$, let $\lambda^2=u$, and put
\[
 W=\begin{pmatrix}1&1\\ q&1+q\end{pmatrix},\qquad
                      q=\frac{2}{-3+i}.
\]
The two roots for $u$ are reciprocal and neither is on the unit
circle, and all entries of $W$ are nonzero. The first four traces
are $0,-2i,4,-2+4i$. This example concerns the commutator test
in the matrix group, independently of any choice of positive words.

For $l\ge1$ let $\Delta_l$ consist of the elements represented by
the specified words concatenated to length $l$. This set is
nonempty for every large $l$, since the generator lengths span
all residues modulo any one of them. Use the space $V$ from
Lemma~\ref{plane:lem:complex-table}, now on $H$, and put
\[
       E_l=\operatorname{span}\{\operatorname{ev}_x:x\in\Delta_l\}
                   \subset V^* .
\]
Left and right multiplication on evaluations are invertible linear
actions, as $V$ is stable under both translations. If $g\in\Delta_d$
then $E_l g\subset E_{l+d}$ and $g E_l\subset E_{l+d}$.
After a length of maximum dimension, every sufficiently large
length attains this dimension too, by appending words. Thus both
inclusions are equalities for all $l$ beyond a fixed threshold.

In particular $E_l H_0=E_l$ for these $l$. To see this, write
$g\in H_0$ as a signed word of total length zero. Right multiplication
by its successive letters and inverses transports $E_l$ through
the indicated lengths if all intermediate lengths are above the
threshold. Otherwise first translate on the left by a sufficiently
long positive word, then undo that translation, which commutes
with the action on the right.

Fix $x\in\Delta_l$. For any test $F$ in the preceding proof,
$F(xg)$ is the test with $X,Y$ replaced by $Xx,Yx$, since
$(Xx)(Yx)^{-1}=XY^{-1}$. The group argument there, applied
in $H_0$, gives $F(xg)\ne0$ for some $g\in H_0$. Changing to
the new eigenbasis preserves trace and scales the two determinant
factors by nonzero constants. But
$\operatorname{ev}_{xg}\in E_l$. A basis selected from the
evaluations defining $E_l$ gives the asserted table.
\end{proof}

For selection we need only the bound $135$ from an evaluation
basis. For smaller tables in general position, the distinction
between eight and nine entries and bounds on the required word
length, see~\cite[Section~2]{HP}.

\begin{prop}\label{plane:prop:complex-full-length}
In the absence of a common fixed point on the sphere, there is
$a<\infty$ such that for each fixed $s\ge0$ and all large $n$
there exists $\mathcal B_n\subseteq\mathcal D_n$ satisfying
\[
 \sum_{X\in\mathcal B_n} M(X)^s\ \ge\
 c_s(n+1)^{-a} \sum_{X\in\mathcal D_n} M(X)^s,\qquad c_s>0.
\]
The maps in $\mathcal B_n$ freely generate a semigroup, have no
common fixed point on the sphere and include a map with nonreal
attracting multiplier.
\end{prop}

\begin{proof}
Each group in Lemma~\ref{plane:lem:complex-allowed} contains a conjugate
of the lift of the word with nonreal multiplier, which equals
$\lambda^{-2}$ in the notation of Lemma~\ref{plane:lem:complex-table}.
Fix one length $l$ large enough for
Lemma~\ref{plane:lem:complex-length} for all the finitely many choices.
Apply Lemma~\ref{plane:lem:complex-allowed} to $\mathcal D_{n-l}$ with
weights $M(X)^s$.

To see that the retained class has at least two elements even
for large $s$, let $m=n-l$ and choose a heaviest word at length
$m$. Choose
$d$ so large that two length-$d$ images of $K$ are separated
by more than the maximum diameter of any length-$d$ image.
This is possible by shrinking along addresses of two different
points of $K$. Divide the chosen word into $\lfloor m/d\rfloor$
blocks and a remainder. Give each block one alternative among
the two images, disjoint from its own image. Distinct patterns
of replacements give distinct maps, by the first differing block.
Each replacement decreases $M$ by at most a fixed factor
$\delta^{-1}\ge1$, by bounded distortion for the prefix and
the positive minimum of the finitely many block derivatives
on $K$. Thus the total weight exceeds the largest weight by
a factor of at least $(1+\delta^s)^{\lfloor m/d\rfloor}$.

For distinct $X,Y$ in the retained class $E$, use the corresponding
connector $h$ of length $l$ throughout $E$. The blocks
$\mathcal B_n=\{Th:T\in E\}$ have no common fixed point even
on the sphere. Moreover, for a determinant-one lift $U$ with
attracting multiplier $m_U$,
\[
               \operatorname{tr}(U)^2=2+m_U+m_U^{-1}.
\]
Thus $Xh$ has a nonreal multiplier. Equal numbers of blocks
give injective coding. If two lists of different lengths gave
the same map, concatenating the lists in either order would
give equal-length lists with equal maps. They must agree as
lists, so the shorter list is a prefix of the longer. Cancellation
would make a nonempty product the identity, which is impossible
by compact containment.

Finally $M(Th)\ge c_0 M(T)$ for a uniform $c_0>0$, by distortion
and the finite list of connectors. Submultiplicativity gives
\[
 \sum_{X\in\mathcal D_n}M(X)^s\le
 \left(\sum_{T\in\mathcal D_{n-l}}M(T)^s\right)
 \left(\sum_{Y\in\mathcal D_l}M(Y)^s\right).
\]
The second factor is fixed. This proves the estimate at length $n$.
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{plane:prop:complex-projective}]
For $0<s<\min(2,s_*)$ the level sum grows exponentially,
so Proposition~\ref{plane:prop:complex-full-length} and uniform
distortion yield
\[
                  \sum_{X\in\mathcal B_n}(\inf_K|X'|)^s>1
\]
for large $n$. The attractor of the blocks is contained in $K$.
On this smaller attractor the level sum for $k$ blocks is at
least the $k$-th power of the displayed sum, by the chain rule
and distinctness of the resulting maps for different strings of blocks. The pressure zero of the blocks
therefore exceeds $s$. They are in case I and have no exact overlaps. Corollary~\ref{plane:cor:free}
gives $\dim_{\rm H}K\ge s$.
The upper bound uses only the pressure.
If $s>s_*$, the sum of the level sums at $s$ is finite.
Stop each address the first time $M(X)<r$ for $0<r<1$.
The parent has derivative norm at least $r$ and each distinct
parent at each length has at most $|\Lambda|$ children, regardless
of its number of spellings. The number of stopped images is at most
\[
 |\Lambda|\,r^{-s}
 \left(1+\sum_{n\ge1}\sum_{X\in\mathcal D_n} M(X)^s\right).
\]
They have diameter $O(r)$ by uniform distortion, giving the upper
box bound. Together with the ambient bound and the dimension
inequalities this proves all four equalities.
\end{proof}

\subsection{Real sections}

We explain the reduction for $d=1$. If any coordinate, even
one on the smaller connected domain in the reduction, makes
the letters projective, the present coordinate already does so.
Indeed it suffices that the coordinate make $f$ projective.
After mapping the attracting and second fixed points to $0$
and $\infty$ respectively, the change of coordinates intertwines
$\lambda z$ with itself. The Taylor series at zero and the
identity theorem make this change linear as a meromorphic map.
Consequently the original change was fractional linear.
The same observation applies when $d=2$.

The projective letters for $d=1$ have real coefficients up to a
common scalar, since each maps three real points to real points.
A common fixed point in the sphere could only be $\infty$, since
the two fixed points of $f$ are zero and infinity.
In that case we have real similarities and apply
\cite[Theorem~1.1]{GW} at order zero. Otherwise we have Zariski
density over the algebraic closure by the argument above, which
uses only contraction and the absence of a common fixed point on
the sphere for this step. Apply \cite[Theorem~14.1]{DP} to the
level $n$ with weights $M(X)^s$ for $0<s<\min(1,s_*)$.
After at most polynomial loss, appending a common word of bounded
length gives a free family with no common fixed point. There
are at least two members for large $n$ by exponential growth
of the level sum and decay of individual weights.
The original invariant manifold is preserved by all these words,
viewed in the original domain. The preceding argument for
$\mathcal B_n$, now using case II of Corollary~\ref{plane:cor:free},
proves the desired lower bound.

\section{The cost of a collision}\label{plane:sec:guards}

For the rest of the proof assume nonprojectivity and
\eqref{plane:eq:gap}. We shall insert random words between independent
copies of a word of interest. Here we prove the estimate used at
all precisions finer than a sufficiently large exponential one.
We include the details concerning multiply connected domains.

Write $M=|\Lambda|$ after blocking. Our targets $X$ will be
products of one prescribed positive length at most $2n$, with at
most $M^n$ elements in their support, one spelling chosen per map.
For $t>0$ let $\mathcal C_t$ denote the components on this support
obtained by joining pairs at distance at most $M^{-n}2^{-t}$
in the supremum norm on $I$. Write $r(t)$ for the number of
classes. Their diameters are at most $2^{-t}$. A report of
accuracy $a$ for a product, given other data, is a finite random
variable such that the products compatible with this report
and the other data have diameter at most $a$.

\begin{prop}\label{plane:p:guard}
There are $\ell,b\in\N$ and $C>0$ with the following property.
Form
\[
                  P=X_1 G_1\cdots X_k G_k
\]
with independent copies of $X$. The guards $G_i$ have a template
independent of the copies, prescribing all letters except for at
least $bn$ disjoint slots of length $\ell$ per guard. Fill these
slots independently with uniform words, independently of the
template and copies. A common outer prefix given by the template
is allowed. Let $m$ bound the total length. For $u\ge t\ge Cm$
reveal in $\mathcal F$ the filled template and the $k$ labels
$\mathcal C_t(X_i)$. Let $Z$ be any report for $P$ given
$\mathcal F$ of accuracy
\begin{equation}\label{plane:eq:needed}
                         2^{-C(m+1)^2(u+n+1)}.
\end{equation}
For all sufficiently large $n$,
\begin{equation}\label{plane:eq:coll}
 \HH(\mathcal C_u(X)\mid\mathcal C_t(X))
 \le k^{-1}\HH(Z\mid\mathcal F)+e_n(r(u)-r(t)),
        \qquad e_n=2^{-(2+\log M)n}.
\end{equation}
\end{prop}

If distinct products at each length $j$ have mutual distances
at least $2^{-C_0 j}$ for some $C_0$, the left side vanishes
for large $C$. Otherwise we have distinct pairs superexponentially
close along a subsequence, also on $K$. Thus the hypotheses
of Section~\ref{joint:s:both} hold. Use the uniform law on the
length-$\ell$ words in Proposition~\ref{joint:p:two} and denote
the exponent in that estimate by $c_3$.

\begin{proof}[Proof of Proposition~\ref{plane:p:guard}]
Fix the template and the coarse labels. Compare two target
vectors differing in $h$ fine labels, with identical slot
fillings. Remove any common outer prefix at cost $2^{O(m)}$
in the final tolerance. At each step boundary the prefixes
differ by at most $k2^{-t}$ on $I$ by telescoping.
Apply propagation on a larger connected neighborhood to the
prefix difference divided by a fixed uniform bound. Reaching
$\overline O$ costs a fixed exponent. Hence all states exist
and are sufficiently close to the identity on $O$, since
the inverse domains have margin $\gtrsim \sigma^m$ and the
inverse Lipschitz cost is at most $\sigma^{-m}$ there.

At each differing target one adjacent state has displacement
on $I$ at least $M^{-n}2^{-u}/3$, by the step equation.
The first target can only use the right side. Select these
sides, so at least $h/2$ different guards are selected.
Throughout each selected guard displacement at every step is
at least $2^{-E}$ for $E=C_5(m+1)(u+n+1)$. Across a common
word $T$ use $S T=T R$, the lower Lipschitz bound in one
direction and \eqref{plane:eq:propagate} in the other.
A collision in the report implies the terminal tolerance in
Proposition~\ref{joint:p:two} by \eqref{plane:eq:needed} and inversion,
increasing $C$. A union over the side choices bounds the
probability of a collision by $a^h$, $a=2^{1-c_3bn/2}$.

For fixed coarse data write $V$ for the vector of fine labels
and $G$ for the random fillings. By Lemma~\ref{line:l:collision} with $R_i=M^n$,
\[
                \HH(V)-\HH(Z\mid G)
                 \le k\log(1+(M^n-1)a).
\]
Indeed average the mass of the report atom of a sampled target
vector divided by the mass of its label vector. The collision
bound gives at most $(1+(M^n-1)a)^k$ by summing over possible
label vectors relative to the other sample, and then use Jensen.
A report with extra randomization can be treated by fixing its
independent seed and then discarding that conditioning. Average
over coarse data. The left label entropy before division by $k$
is $k$ times the one-copy conditional entropy. Choose $b$ large
so $\log(1+(M^n-1)a)\le e_n$. If no class splits the conditional
entropy vanishes. This proves \eqref{plane:eq:coll}.
\end{proof}

\section{Reading a map from the inside}\label{plane:sec:reverse}

For fixed $\epsilon>0$ put $D_n=f^{\lceil\epsilon n\rceil}$,
so $D_n(z)=\gamma z$ with $\gamma=\lambda^{\lceil\epsilon n\rceil}$.
Let $X=W D_n$ where $W$ has any law on products of length at most
$C_0 n$. A label $R(X)$ is constant on pairs at distance at most
$2^{-C_1 n}$ on $I$.

\begin{prop}\label{plane:p:reverse}
For any fixed $s\in\N$ there are words $B_1,\ldots,B_s$ depending
only on $s,\epsilon,C_0,C_1$ and the system, with the following
property. Take $X,S,i$ independent, $S$ a product and $i$ uniform in
$\{1,\ldots,s\}$. Let $A$ be any possibly dependent product.
Here $S,A$ may be empty. For fixed $C_2$, if $|A|,|S|\le C_2 u n$,
$u\ge1$, a report $P$ for $A D_n B_i X S$ of accuracy $2^{-C_3 un}$
with $C_3$ sufficiently large gives
\[
             \HH(R(X)\mid P,S,i)\le \HH(X)/s+O(\log(n+1)).
\]
This holds uniformly in $u$ for all sufficiently large $n$.
\end{prop}

\begin{proof}
We give the complex form of Sections~\ref{line:s:direct}--\ref{line:s:transfer}. Use
$B^*p=(p\circ B)/B'$ on holomorphic functions on a connected
neighborhood of $I$ preserved by all letters. For every $j$ we
can arrange that $B_i^*\mathcal P_j$, $1\le i\le s$, are in
direct sum, where $\mathcal P_j$ consists of complex polynomials
of degree at most $j$.

To see this, no nonzero finite-dimensional space is invariant
under all pullbacks. Indeed the powers of $f^*$ distinguish all
monomials by the distinct eigenvalues $\lambda^{k-1}$. The
characteristic polynomial on such a space allows only finitely
many degrees at zero and interpolation shows that each occurring
monomial lies in the space. A letter moving zero then gives the
constant monomial. If the greatest degree is $j_0$, then for
each letter $g$ both $P_0=1/g'$ and $Q_0=g^{j_0}/g'$ have degree
at most $j_0$. If $j_0=0$ these maps are affine. Otherwise
$g(P_0Q_0'-P_0'Q_0)=j_0Q_0$. Writing the resulting rational
function $g=A_0/B_0$ in lowest terms gives
$A_0^{j_0}\mid Q_0$ and $B_0^{j_0}\mid P_0$, hence projectivity.

For a left extension by independent letters of positive law,
normalize the product by its value and derivative at zero.
The normalized maps converge locally uniformly to a univalent
$U$, since one outer letter changes the normalized function by
$O(\rho^k)$ on fixed compacta at length $k$, by Taylor expansion
and \eqref{plane:eq:geom}. The random space
$\mathcal L=U^*\mathcal P_j$ has stationary law for letter
pullbacks since affine normalization preserves the polynomial
space. For any fixed finite-dimensional space $E$,
$\E\dim(E\cap\mathcal L)=0$. Indeed if not, for small $\theta>0$
the functional
\[
        H\longmapsto \E\dim(H\cap\mathcal L)-\theta\dim H
\]
would have positive supremum. Intersections are measurable by
evaluation minors on a countable dense set. In the least dimension
approaching this supremum, a unique maximizer exists, since the
intersection of two $\eta$-maximizers is a $2\eta$-maximizer by
supermodularity. The dimension is bounded by the penalty.
For the maximizer all inverse images under letter pullbacks have
at most that dimension. Their average functional value is at least
the supremum by injectivity and stationarity, so every inverse
image equals the maximizer. This contradicts the preceding
paragraph. Approximation of $U$ by finite products and a nonzero
evaluation minor now give the direct sum by induction.

Fix $E>C_1+10$ and choose $j$ with $|\gamma|^j\le2^{-(E+10)n}$.
Use the resulting $B_i$. For polynomials $p_i$ close to the identity
in $\mathcal P_j$, form
\[
 \psi_{i,p_i}=B_i^{-1}p_i B_i,\qquad
 \Psi_{\mathbf p}=\psi_{s,p_s}\cdots\psi_{1,p_1}.
\]
All intermediate maps are defined on a fixed enlarged neighborhood.
The differential at the identity tuple is
$\sum_i B_i^*\dot p_i$, hence injective. A finite jet at each
$z\in I$ already detects this differential by analyticity. By
compactness and a uniform bound for the differential remainder,
for a fixed $J$ and all tuples in a sufficiently small ball,
\begin{equation}\label{plane:eq:jet}
 |\mathbf p-\widetilde{\mathbf p}|\le C
 \max_{a\le J}|\Psi_{\mathbf p}^{(a)}(z)-
                        \Psi_{\widetilde{\mathbf p}}^{(a)}(z)| .
\end{equation}

Adjoin to $P$ bins of fixed small width $\eta$ for $X(0)$,
$\log|X'(0)|$ and $\arg X'(0)$, costing $O_\eta(\log(n+1))$.
Compare two realizations, denoting the second by stars, with
identical enlarged reports and $i,S$. Put $v=B_i X S(0)$,
$v^*=B_i X^* S(0)$ and define
\[
                    p(z)=\gamma^{-1}(A^*)^{-1} A(\gamma z)
\]
using the inverse near $\gamma v^*$. Cauchy's estimate at zero
for the two whole products gives derivative error $O(2^{-C_3un})$.
The whole derivatives are at least $2^{-C_4un}$ in modulus.
The ratios of the derivatives of $B_i X$ and $B_i X^*$ at $S(0)$
are $1+O(\eta)+o(1)$ by the bins and uniform distortion on the
shrinking disk $D_n(I)$, using a disk around it if needed.
The chain rule therefore gives
$A'(\gamma v)/(A^*)'(\gamma v^*)=1+O(\eta)+o(1)$.
The value estimate gives $p(v)=v^*+o(1)=v+O(\eta)+o(1)$.
These bounds hold uniformly for large $C_3$.

Normalize $A,A^*$ at these points by their values and derivatives.
The second normalized map admits a uniformly bounded inverse on
a fixed disk about zero. Thus $p$ exists on any prescribed fixed
disk containing zero and all $B_i(I)$ for all large $n$, and
$p'(v)=1+O(\eta)+o(1)$, $p^{(a)}=O_a(|\gamma|^{a-1})$ there
for $a\ge2$. Its degree-$j$ Taylor polynomial at zero lies in
the required ball for small $\eta$, with error at most $2^{-En}$
on a fixed enlarged disk. In particular $\varphi=B_i^{-1}pB_i$
has the required domains. Inverting the report gives
\[
              \|W^*-\varphi W\|_{D_n S(I)}
                   \le 2^{-(C_3-C_5)un}.
\]
For any fixed large $C_6$, increasing $C_3$ gives
$\|X^*-\varphi X\|_I\le 2^{-C_6 n}$. Indeed the preceding small
set contains a disk about $D_n S(0)$ of radius $2^{-C_7un}$.
Recover the derivatives to fixed order $J_1$ there by Cauchy's
estimates, choosing $|\gamma|^{J_1+1}\le2^{-(C_6+2)n}$.
Taylor expansion on $D_n(I)$ suffices since the function is
uniformly bounded on a fixed neighborhood.

Fix $S$ and start with $X_0$ of the prescribed law. At step $i$
sample the enlarged report conditional on $X_{i-1},S,i$, then
$X_i$ conditional on the report and $S,i$, with fresh randomness.
The marginal law is unchanged. For two possible paths with identical
endpoints, the compositions of the $s$ maps $\varphi_i$ differ
on $X_0(I)$ by $O(2^{-C_6 n})$. This set contains a disk about
$X_0(0)$ of radius $2^{-C_8 n}$. Taking $C_6$ large in terms
of $J,C_8,E$ bounds the differences through jet order $J$ by
$2^{-En}$. Replacing each $p_i$ by its polynomial adds
$O(2^{-En})$ to these jets by the fixed margins. By \eqref{plane:eq:jet}
the polynomial tuples agree within $O(2^{-En})$, so all
intermediate maps agree within $O(2^{-En})$ on $I$. The endpoints
therefore determine all intermediate labels.

The sum over $i$ of the entropies of $R(X)$ given the enlarged
report and $S$ for index $i$ is at most
$\HH(R(X_1),\ldots,R(X_s)\mid X_0,S)$. This follows by the
chain rule, giving the full preceding path and current sampled
report at each step. The last entropy is at most $\HH(X)$ by
endpoint determination. Divide by $s$ and pay the cost of the bins.
\end{proof}

\section{From a row of words to a point}\label{plane:sec:clock}

A packet is a random finite word $T=T_n$ with a finite record $A$
specifying it, including its cuts and any auxiliary data. Let
$T_i,A_i$ be independent copies. For a point or coefficient vector
use $[x]_v=\lfloor 2^v x\rfloor$ coordinatewise in real coordinates
and $H_v(X)=\HH([X]_v)$. Write $Y=T_1T_2\cdots$ for the coded point,
$\mu_n$ for its law, and $\chi_n$ for the mean of $-\log|T'(Y')|$
with an independent $Y'\sim\mu_n$.

Suppose all lengths are between $c_0 n$ and $C_0 n$ for positive
fixed constants, $\HH(A)=O(n)$, and
\begin{equation}\label{plane:eq:packet}
                      T=M_n U_n f^{J_n} V_n .
\end{equation}
Here $M_n$ is a marker of $\lceil\sqrt n\rceil$ independent uniform
letters and $J_n$ is uniform on $0,\ldots,\lfloor\epsilon n\rfloor$.
Here $\epsilon>0$ is fixed. The joint law is the product of
these two laws and any joint law of $(U_n,V_n)$. The time $J_n$ is used to put a test at a
suitable scale. A single step of this time will also rotate the test
when $d=2$.

\begin{prop}\label{plane:p:clock}
Let $L_n$ be a label of one record, $L_{n,i}$ its copies. Suppose
that for some fixed $\delta_f,\delta_r\ge0$ the following hold.
\begin{enumerate}
\item For each fixed $C>0$ there is a report $F$ for $T$ of accuracy
$2^{-Cn}$ with $\HH(F\mid L_n)\le\delta_f n+o_C(n)$.
\item For some fixed $C'>0$, for every fixed positive integer $l$,
each report $R$ for $T_1\cdots T_l$ of accuracy $2^{-C'ln}$ has
$\HH(R)\ge l\HH(L_n)-\delta_r ln-o_l(n)$.
\end{enumerate}
Then
\begin{equation}\label{plane:eq:one}
 \lim_{K_0\to\infty}\limsup_{n\to\infty}
     n^{-1}\HH(L_{n,1}\mid [Y]_{\lceil K_0n\rceil})
                                      \le\delta_f+\delta_r .
\end{equation}
The same conclusion holds for an independent uniform translation
of the grid revealed to the observer.
\end{prop}

\subsection{The entropy profile}

We recall the argument of Section~\ref{line:s:packet-clock} with ambient
dimension $d$. Every probability on $K$ satisfies $H_v\le Dv+O(1)$
at integer $v\ge0$. To see this take a maximal $C2^{-v}$-separated
subset of $K$ and stop addresses of its points at $s_W\le2^{-v}$.
Each $s_W\asymp2^{-v}$, and for large fixed $C$ the sets $W(I)$
are separated by at least $2^{-v}$. The subsystem of these $N$
words has dimension at least
$\log N/\log(2^v/c)$ by the uniform law, since at depth $j$ the
sets have mutual distances at least
$2^{-v}(c2^{-v})^{j-1}$. This gives the bound by maximality.

For each fixed packet law,
\begin{equation}\label{plane:eq:rate}
              \lim_{v\to\infty}H_v(Y)/v
                         =\MI(A_1;Y)/\chi_n\le D.
\end{equation}
Here and below $\MI$ denotes mutual information.
For $L_j=\lfloor L(T_1\cdots T_j)\rfloor$, the information of
the first $j$ records about $[Y]_v$ equals
$H_v(Y)-\E H_{(v-L_j)_+}(Y)+O(1)$ by the two-point bounds.
It tends to $j\MI(A_1;Y)$ by increasing observations, injectivity
and independence. Average over $v=1,\ldots,N$ with
$H_N(Y)/N\to d_0$ along any subsequence. The differences telescope
for each of the finitely many shifts, giving
$j\MI(A_1;Y)=d_0\E L_j+O(1)$ with uniform error in $j$.
Now $\E L_j=j\chi_n+O(1)$ by distortion, proving \eqref{plane:eq:rate}.
For any bounded stopping time $\tau$ the information of the
stopped records about $Y$ is $\MI(A_1;Y)\E\tau$, and the expected
loss is $\chi_n\E\tau+O(1)$. For each next term the decision to
include it uses only earlier records, so both identities follow
from the same chain rules.

In particular for $u,v\ge0$ integers,
\begin{equation}\label{plane:eq:profile}
 H_v(Y)-C n\le H_{u+v}(Y)-H_u(Y)\le Dv+C n .
\end{equation}
For the upper bound stop at loss $v$, with overshoot $O(n)$.
Conditionally, the unread point at level $u$ suffices to recover
the output at level $u+v$ up to bounded multiplicity. Charge for
the stopped prefix by its information about the output. For
the lower bound condition on the prefix stopped at loss $u$.
It leaves bounded ambiguity at level $u$ and at least
$H_v(Y)-O(n)$ entropy at level $u+v$. The stopping times are
bounded by \eqref{plane:eq:geom}.

From any sequence $n\to\infty$ pass to a subsequence with
$\chi_n/n\to\lambda_0>0$ and $H_{\lfloor tn\rfloor}(Y)/n\to h(t)$
locally uniformly. Each added level costs at most $d$ bits.
Now $h$ is nondecreasing and $d$-Lipschitz, and $h-C$ is
superadditive by \eqref{plane:eq:profile}. Hence
\begin{equation}\label{plane:eq:h}
                       h(t)=d_* t+o(t),\qquad 0\le d_*\le D .
\end{equation}

\subsection{Two adjacent powers}

For a fixed degree $k$, consider polynomials $Q_0,Q_1$ with
bounded coefficients, uniformly bi-Lipschitz on the unit disk,
and a univalent $\psi$ mapping a fixed neighborhood of $I$ into
the disk of radius $1/2$ with uniform two-point bounds. The maps
are taken on slightly enlarged domains for derivative estimates.
In the real case the coefficients are real and $\psi(K)\subset\R$.
For fixed $b_0$ suppose
\[
    2^{-b_0}\le\|\Delta\|_{\rm coeff}\le 1,\qquad
                \Delta=2^u(Q_1-Q_0)
\]
in maximum real coordinate norm. There are $m,C,c$ depending only
on the fixed bounds and parameters so that, for $u\ge Cn$ and
all large $n$, with probability at least $c$ for the product $J$
of $m$ fresh packets, there is a real test $g$ with
\begin{equation}\label{plane:eq:clocktest}
 \|g\|_\infty\le C2^{-u},\quad \operatorname{Lip}(g)\le C,\quad
 \big|\E_{Y'}(g(Q_1\psi JY')-g(Q_0\psi JY'))\big|\ge c2^{-u}.
\end{equation}
Here $Y'$ is independent of the entire product.

Indeed for $r=2^{-j}$ let $U_r$ be independent uniform noise
on $[0,r]^d$. Its addition gives differential entropy
$H_j(Y)-dj+O(1)$. The entropy increase on doubling $r$ is bounded
by the sum over coordinate vectors $e$ of the total variation
distances between the laws of $Y+U_r$ and $Y+U_r+re$, by exposing
the other translation bits. Thus in every interval of at least
$C_1 n$ positive levels, a fixed positive proportion have such
a distance at least $\gamma>0$ on some axis. This follows by
telescoping, \eqref{plane:eq:profile} and $D<d$.

We use the following test at any such sufficiently fine level.
For $d$ uniformly bounded Lipschitz vector fields $w_i$ near
$K$ whose column matrix has bounded inverse, let
$S_i(x)=x+\beta w_i(x)+O(\beta^2)$ on $K$, with
$0<\beta\le c_1 r$ and $c_1$ sufficiently small. Then for some
$i$ there is a test $G_i$ with norm $O(r)$ and Lipschitz bound
$O(1)$ separating $S_iY'$ from $Y'$ in mean by at least $c_2\beta$.
For completeness, average a total variation test first against
the uniform box and then a smooth kernel of sufficiently small
fixed relative radius, giving $g_0$ with
$\E(g_0(Y')-g_0(Y'+re))\ge\gamma/2$ and derivatives of orders
one and two bounded by $O(r^{-1})$ and $O(r^{-2})$. Write
$e=\sum a_i w_i$, $H(x)=-\int_0^r g_0(x+te)\,dt$ and $G_i=a_iH$.
The $a_i$ are uniformly bounded and Lipschitz. The sum of the
mean changes is at least
$\beta\gamma/2-O(\beta^2/r+\beta r)$, by Taylor expansion of $H$
and its bound $O(r)$. Extend the real tests with the same Lipschitz
bound and truncate. This is the local test of \cite[Section~2]{CM}.

With uniformly positive probability, the first marker in $J$
ensures that $|\Delta(\psi J(x))|$ is bounded below throughout
a fixed neighborhood of $I$, irrespective of the other factors.
Choose $k+1$ fixed distinct points of $K$. Their $\psi$ images
are separated uniformly, so interpolation gives the lower bound
at one of them. A fixed initial piece of an address of that point
suffices by uniform contraction, and is present with fixed positive
probability.

Condition on the factors other than the clocks. Pair two values
of the first clock to obtain $J_i=A f^{p+i}B$, $i=0,1$, keeping
the other clocks fixed. Take $p$ larger than a fixed constant.
For $T_i=Q_0\psi J_i$, $\widetilde T_i=Q_1\psi J_i$ and
$\beta=2^{-u}/s_{J_0}$, inversion on the image neighborhoods gives
\[
 T_i^{-1}\widetilde T_i(x)
    =x+\beta w_i(x)+O(\beta^2),\qquad
 w_i(x)=s_{J_0}\frac{\Delta(\psi J_i(x))}{T_i'(x)} .
\]
The inverse is available on disks of radius $\gtrsim s_{J_0}$
about the images of points of $K$ by uniform two-point bounds.
These fields have uniform Lipschitz and upper and lower modulus
bounds. On a fixed neighborhood we have
\[
              w_1(x)/w_0(x)=\lambda^{-1}(1+O(|\lambda|^p)).
\]
Indeed the two arguments of $A$ are $O(|\lambda|^p)$ apart,
$A''/A'$ is uniformly bounded and $B'$ cancels.
For $d=2$ the columns therefore have uniformly bounded inverse.
For $d=1$ use the single field at $i=0$ on the real section.
Reflection near $K$ applies to $\psi$ and the relevant compositions
by perfection of $K$, with a fixed neighborhood margin.

Writing $a=-\log|\lambda|>0$, we have
$L(J_0)=L_0+a\sum J_{n,i}+O(m)$ for $L_0$ fixed given
the nonclock factors. Fix $m\ge2$ sufficiently large that the
middle third of the clock-sum range covers an interval of at
least $2C_1 n$ levels under this linear change. Take $C$ in
$u\ge Cn$ large so the corresponding levels $u-L(J_0)$ are
large and positive. For each level $j$ with a deficit in this
interval, choose a sum with $u-L_0-a\sum J_{n,i}$ a fixed
large amount above $j$, to within $a$. The offset dominates
the $O(m)$ uncertainty so that $c_3 r\le\beta\le c_1 r$
for fixed $c_3>0$. Discard a bounded number of endpoints.
There is bounded multiplicity in choosing these sums. Each
has probability at least $c_m/n$, even requiring the first
clock to be sufficiently large and below its maximum. Indeed
the first $m-1$ values may range within $\epsilon n/(20m)$
of their intended average and the last is determined.
Pairs obtained by advancing the first clock have equal masses
on the two sides, with multiplicity at most two per vector
apart from the bounded reuse of sums. The test just proved
on at least one side, transferred by $s_{J_0}G_i\circ T_i^{-1}$
and extended, proves \eqref{plane:eq:clocktest}.

\subsection{Reading coefficients}

Along the subsequence having the profile $h$, we claim
\begin{equation}\label{plane:eq:row}
  \limsup_{l\to\infty}\limsup_{n\to\infty}
  \frac{\inf_R\HH(R)-H_{\lfloor l\chi_n\rfloor}(Y)}{ln}\le0 ,
\end{equation}
where the infimum is over reports as in the second assumption
of Proposition~\ref{plane:p:clock}. Write $P=T_1\cdots T_l=G B$ with
$B$ the last $\lfloor\delta l\rfloor$ packets for fixed small
$\delta>0$ and large $l$. Put
\begin{gather*}
 a_0=B(0),\qquad b=C_2s_B,\qquad \psi=(B-a_0)/b,\\
 j=\lfloor L(G)\rfloor,\qquad s=b2^{-j},\qquad
 w=\lfloor G(a_0)/s\rfloor,\qquad v=\lfloor l\chi_n\rfloor ,
\end{gather*}
taking $C_2$ large enough for $\psi$ as above. Include the records
of $B$ and $j,w$ in $R_0$. For independent $X\sim\mu_n$ put
$Z=PX$. Then $Z\sim\mu_n$, $|Z-sw|=O(s)$ and
$\E|v+\log s|=O(n\sqrt l+l)$ by comparison with the sum of the
independent packet losses. Each is $O(n)$ with mean $\chi_n+O(1)$.
Thus with $E_l=n\sqrt l+l+\log(ln+1)$,
\[
         \HH(R_0)\le H_v(Y)+O(\delta ln+E_l),\qquad
                         H_v(Z\mid R_0)=O(E_l).
\]
Indeed use the records of $B$ and $j$ first. The two meshes
determine each other up to $O((1+\max(2^v s,2^{-v}/s))^d)$
possibilities.

Take $N=\lceil C_3ln\rceil$ with $C_3>C'+2$. The Taylor polynomial
$Q$ at zero of $(G(a_0+bt)-sw)/s$ of sufficiently large fixed
degree $k$ has $C^1$ error $O_k(b^k)=o(2^{-N})$ on the unit disk,
by Cauchy's estimates and exponential decay in $\delta ln$.
Its coefficients and two-point constants are uniformly bounded,
the latter also bounded below. For $d=1$, $w$ and the coefficients
are real. Write $Z_*=Q(\psi X)$. Comparing meshes conditionally
and using nesting gives
\[
 \MI(Q;[Z_*]_N\mid R_0)
     \le H_{v+N}(Y)-H_v(Y)-H_N(Y)+O(E_l).
\]
In fact $H_{v+N}(Z\mid R_0)\le H_v(Z\mid R_0)+H_{v+N}(Z)-H_v(Z)$,
and conditioning also on $Q$ gives $H_N(Z_*\mid R_0,Q)=H_N(Y)+O(1)$.
By \eqref{plane:eq:h}, after division by $ln$ the upper limit vanishes
in the order of \eqref{plane:eq:row}. The same holds upon including the
first $m$ packets of $X=JY'$ in the observation for any fixed $m$,
since they cost $O(mn)$.

It follows that $H_N(Q\mid R_0)=o(ln)$ in this order.
Otherwise suppose this entropy is at least $\alpha N$ for a
fixed $\alpha>0$ on arbitrarily large $l$ and then arbitrarily
large $n$. Choose $u$ uniformly in $0,\ldots,N-e$ and sample
two independent polynomials conditionally on $R_0,[Q]_u$.
For a fixed large $b_0$ and any fixed $e\ge b_0$, their coefficient
distance is at least $2^{-u-b_0}$ with probability bounded below.
Indeed telescoping gives average entropy of the level $u+b_0$
child at least $\alpha b_0-o(1)$. Given an independent sibling
and a bit indicating whether the finer indices differ by at
least two in some coordinate, off this event there are at most
$3^{d(k+1)}$ possibilities and in all at most $2^{b_0d(k+1)}$.

Choose $m$ as in \eqref{plane:eq:clocktest}. The probability of
$u<Cn$ tends to zero in the two limits. For a positive fraction
of pairs and $J$, the test applies. Replacing each polynomial
by its full conditional mixture within its level $u+e$ child
and rounding the output at level $N$ costs $O_k(2^{-u-e})$
in test expectation. For $e$ fixed large after the test constants
the two child output laws given $R_0,J$ thus have total variation
distance bounded below. But the sum over $u$ of
\[
          \MI([Q]_{u+e};[Z_*]_N,J\mid R_0,[Q]_u)
\]
is at most $e\MI(Q;[Z_*]_N,J\mid R_0)$ by the chain rule in
residue classes modulo $e$. By Pinsker and independence of $J$,
the mean distance from child to parent given $R_0,J$ tends to
zero for either sample, a contradiction. Finally $(R_0,[Q]_N)$
determines $P$ on $I$ to within $O_k(2^{-N})$. Let
$\delta\downarrow0$ to obtain \eqref{plane:eq:row}.

\begin{proof}[Proof of Proposition~\ref{plane:p:clock}]
The second assumption and \eqref{plane:eq:row} bound $l\HH(L_n)$
by $H_v(Y)+\delta_r ln+o(ln)$ in the two limits. One-packet
reports at exponent $C$ a sufficiently large fixed multiple
of $l$ give $P$ to within $l2^{-Cn}$ by telescoping. Add its
integer loss bin at cost $O(\log(ln+1))$. Since $Y\in P(I)$,
the same expected scale bound gives
\[
          H_v(Y\mid L_{n,1},\ldots,L_{n,l})
                          \le\delta_f ln+o_l(n)+O(E_l).
\]
Consequently $\HH((L_{n,i})_{i=1}^l\mid[Y]_v)/(ln)$ has upper
limit at most $\delta_f+\delta_r$. Expanding from the left and
giving all earlier true records bounds the numerator below by
$l(\HH(L_{n,1}\mid[Y]_v)-O(1))$. Indeed the earlier records and
the level $v$ cell of the unread point determine the output cell
up to bounded ambiguity by contraction. If \eqref{plane:eq:one} failed,
a subsequence with a fixed positive excess already at levels
$j n_j$ would retain that excess at $\lfloor l\chi_{n_j}\rfloor$
for every fixed $l$ and large $j$. Pass to a further subsequence
with a profile and use the preceding bound. This proves the claim.
Translating the grid costs at most $d$ bits in either direction.
\end{proof}

\section{A long separated part with derivative information}
\label{plane:sec:long}

We need high entropy of the derivative while paying arbitrarily
little loss in point entropy per unit of contraction. The point
dimension of a separated subsystem may be nearly optimal for $K$
even when that subsystem lies on a line. We therefore use two
orientations of a single displacement.

Write $\Theta_A(x)=(\log|A'(x)|,\arg A'(x))$ for $d=2$, with
angle modulo $2\pi$, and $\Theta_A(x)=\log|A'(x)|$ for $d=1$.
On the real section only the modulus is used.
Take $y\in K$ for derivative evaluations. For $0<\epsilon_0<1$
we shall construct a word $G$ with finite index data $E$ such that
\begin{align}
    L(G)&=C_gN+O(1),\qquad
    \HH(G\mid E)\ge (D-\eta)C_gN-O(1),\label{plane:eq:costG}\\
    H_N(\Theta_G(y)\mid\mathcal A)&\ge(d-\epsilon_0)N,\qquad
    \diam\bigcup_{G\mid\mathcal A}G(I)=O(2^{-2N}).
       \label{plane:eq:spread}
\end{align}
For fixed $E$ distinct choices have disjoint images of $I$.
Here $\mathcal A$ augments $E$. The integer $C_g$ is independent
of the arbitrarily small $\eta>0$, though additive constants and
the threshold for $N$ can depend on it. We also need
\eqref{plane:eq:spread} for a product of whole packets.

\subsection{Entropy growth with a choice of orientation}

There are fixed words $L_0,L_1$ such that
$F_A=\Theta_{A L_0}-\Theta_{A L_1}$ has, in the plane, a lift
with bounded angular coordinate and uniform two-point bounds
near $I$ for every outer word $A$. In the real case we need
these bounds on $K$ and a real neighborhood of zero.
Choose a nonaffine letter $g$. For $P_X=X''/X'$, put
$U_0=f^k g$ and $U_1=f^k$. By \eqref{plane:eq:geom},
\[
 P_{AU_0}-P_{AU_1}
     = P_g+\lambda^k\big[(P_A\circ f^kg)g'-P_A\circ f^k\big]
     = P_g+O(|\lambda|^k).
\]
The identity theorem gives $x_*\in K$ with $c=P_g(x_*)\ne0$.
Choose a small disk about $x_*$ and then fix $k$ so that the
difference on this disk is within $|c|/2$ of $c$ uniformly in $A$.
Set $L_i=U_i T$ for a fixed $T$ mapping an enlarged neighborhood
of $I$ into the disk. Take a logarithm of the derivative ratio
on the disk before composing with $T$. In the real case the
derivative of its real part along the real diameter is bounded
away from zero since the words are real there. This gives the
claimed bounds and uniform higher derivative bounds near zero.

Put $a=-\log|\lambda|$, and for $j\ge0$ set
\[
 T_{j,s}=f^{r_j+s},\qquad r_j=r_*+\lfloor j/a\rfloor,
                  \qquad s\in\{0,\ldots,d-1\}.
\]
For distinct $x,y\in K$ consider the $d$ vectors
\[
     v_s=F_A(T_{j,s}x)-F_A(T_{j,s}y).
\]
After division by $2^{-j}|x-y|$ their column matrix and its
inverse are uniformly bounded for sufficiently large fixed $r_*$.
Indeed in the plane, after restoring the natural logarithm in
the first coordinate and identifying the result with a complex
number, the differences equal
\[
              c_A\lambda^{r_j+s}(x-y)(1+O(|\lambda|^{r_j}))
\]
where $|c_A|\asymp1$. Integrate the derivative along the short
segment to get the relative error even for very close points.
The determinant in dimension two uses $\Im\lambda\ne0$.
In dimension one the same argument gives the scalar bound.

Suppose $X$ in $\R^d$ has support of bounded diameter and
$H_N(X)\le(d-\delta)N$ for fixed $\delta>0$. Allow a fresh
environment specifying $A,j$ and the law of $Y_0\in K$, with a
further independent uniform $s$. The entire fresh experiment is
independent of $X$. Write $Y_e=2^{-j}Y_0$ and suppose that,
except on at most $\delta N/20$ levels $m$,
\begin{equation}\label{plane:eq:growth-input}
       \E_e\big(H_{m+F}(Y_e)-H_m(Y_e)\big)\ge (D/4)F
\end{equation}
for a fixed sufficiently large $F$. Entropies inside the mean
are at fixed environment. Then, uniformly in this experiment,
\begin{equation}\label{plane:eq:growth}
 \MI\big(Y_0;[X+F_A(T_{j,s}Y_0)]_N\mid e,s\big)\ge c_\delta N .
\end{equation}
A bounded number of end levels may always be omitted.

To prove this, the box-noise argument of Section~\ref{plane:sec:clock}
gives at least $\delta N/5$ levels $u$ with total variation
distance at least $\delta/4$ from a coordinate translate by
$r=2^{-u}$ of the law of $X+U_r$. Put $m=u+a_0$ with $a_0$
fixed large. Given $e$, sample a level $m$ parent of $Y_e$
by mass, then two independent conditional points, denoting
their original values by $x,y$. For each retained $m$ we have
\[
          2^{-m-F}\le 2^{-j}|x-y|\le\sqrt d\,2^{-m}
\]
with probability bounded below on average. This follows from
\eqref{plane:eq:growth-input} by the sibling entropy estimate of
Section~\ref{plane:sec:clock}, with $d$ coordinates. For each such
pair, express the coordinate translate in the basis of the $v_s$,
then round the coefficients to integers. Their absolute sum is
$O(2^{a_0+F})$ and the residual has length $O(2^{-a_0}r)$.
Translation by this residual costs $O(2^{-a_0})$ in total variation
after box smoothing. By the triangle inequality some $v_s$
therefore gives a fixed positive distance. The sampled parent
was independent of $s$, so this persists on average over $s$.

Choose $F'$ fixed large. Given a level $m+F+F'$ child and
$s$, round the output at level $N$ and add independent box
noise of side $r$. Its law is within
$O((2^{-N}+2^{-m-F-F'})/r)$ in total variation of the translate
of the smoothed law of $X$ by any chosen displacement from this
child. Discard a fixed number of final levels so the error is
sufficiently small. The two sampled child output laws have
positive mean distance, and hence so do child and parent.
Pinsker and data processing give a positive lower bound for the
information in the rounded output about the child given the
parent, $e,s$. Take a positive proportion of the retained levels
spaced at least $F+F'$ apart. The chain rule proves
\eqref{plane:eq:growth}.

\subsection{Assembly}

Use independent groups of the form
\[
                    A L_i T_{j,s} B R .
\]
Here $A,B,R$ are independent, $i$ is an independent fair bit,
and $j,s$ are independent uniform choices, $0\le j<J$ and
$0\le s<d$. These indices are independent of the three words.
Give $A,R,j,s$ as the environment. For the same random $B$ put
\[
  Z_i=\Theta_{T_{j,s}B}(R(0))
              +\Theta_{A L_i}(T_{j,s}B R(0)),\qquad i=0,1 ,
\]
where the arguments belong to $K$. In the plane lift the angle of $Z_1$
to $[0,2\pi)$ and lift $Z_0$ so the difference is the specified
lift of $F_A(T_{j,s}B R(0))$. Assume \eqref{plane:eq:growth-input} for
$Y_0=B R(0)$, with $A,R,j$ given. For a suitable fixed number $m_0$ of
independent groups, the sum of selected $Z_i$ has entropy at
least $(d-\epsilon_0/2)N$ at level $N$, given the environments
and selecting bits. The number $m_0$ depends only on the
growth constants and $\epsilon_0$.

Here is the shared-sample argument of \cite[Section~3]{CM}.
For sums of $l$ groups write $h_l$ for this conditional grid
entropy. Take three independent copies $S,S',S''$ and condition
on their separate environments and bits. On average
\[
       H_N(S-S')\le 2h_{2l}-h_l+O(1),\qquad
                         h_{l+t}\ge h_l-O(1).
\]
Indeed after rounding, the pair $(S+S'',S'+S'')$ gives $S-S'$
and retains the entropy of $S''$ even given $S,S'$.
Suppose $h_l<(d-\delta)N$ with $\delta=\epsilon_0/4$. Either
$h_{2l}-h_l\ge\delta N/8$ or on a fraction bounded below the
conditional entropy of $S-S'$ is at most $(d-\delta/2)N$.
For the first application conditional supports have bounded
diameter for fixed $l$, so \eqref{plane:eq:growth} applies in the
latter case to $X=S-S'$ with a fresh group. Given all the
environments and old bits,
\begin{align*}
 \MI(B;[S-S'+Z_0-Z_1]_N)
 &\le \MI(B;[S+Z_0]_N,[S'+Z_1]_N)+O(1)\\
 &\le \MI(B;[S+Z_0]_N)+\MI(B;[S'+Z_1]_N)+O(1).
\end{align*}
The second inequality uses conditional independence given $B$.
The left side averages at least a fixed multiple of $N$ by
\eqref{plane:eq:growth} (use the smaller deficit $\delta/2$), while
the right side averages at most $2(h_{l+1}-h_l)+O(1)$.
Thus doubling $l$ increases entropy by a fixed fraction of $N$
until the threshold is met. The constants in the gain are
independent of $l$ for fixed $l$ as $N\to\infty$.
Monotonicity up to bounded error proves the assertion.
The same proof allows supports of diameter $O_l(N)$, since
the initial grid entropy costs only $O_l(\log N)$.

For the first application choose a strongly separated alphabet
of products with uniform probabilities
\begin{equation}\label{plane:eq:mass}
                         p_U\le(\inf_I|U'|)^{D-\eta},
                      \qquad 0<\eta<D/4.
\end{equation}
Use the separated construction of Section~\ref{plane:sec:clock} at
small $r$. There are at least $r^{-(D-\eta/2)}$ choices by the
covering definition of Hausdorff dimension and all minimum
derivatives are $\gtrsim r$. Let $P_v$ be the random product
of these letters stopped on crossing loss $v$, and $\mu_0$
their stationary law. Then
\begin{equation}\label{plane:eq:stopsep}
 L(P_v)=v+O_\eta(1),\qquad
 \HH(P_v)=d_0 v+O_\eta(1),\qquad
 H_v(\mu_0)=d_0v+O_\eta(1),\qquad d_0\ge D-\eta .
\end{equation}
Indeed $d_0$ is the letter entropy divided by the Lyapunov
exponent. Use the stopped spelling entropy and derivative
chain rule of Section~\ref{plane:sec:clock}. Disjoint stopped images
of $I$ have diameter $O(2^{-v})$ and contain disks of radius
$\gtrsim_\eta 2^{-v}$ by \eqref{plane:eq:geom}, giving bounded
multiplicity at each grid cell. This argument in the complex
neighborhood also applies to $d=1$.

Take $A,B,R$ independent copies of $P_{2N}$. Given $R$ the
point $B R(0)$ is within $O(2^{-2N})$ of a sample of $\mu_0$
by using a fresh tail after $B$. For $m\ge J$ and $m+F\le N$,
averaging in $j$ gives
\[
 \frac1J\sum_{j=0}^{J-1}
   (H_{m+F-j}(\mu_0)-H_{m-j}(\mu_0))
               =d_0 F+O_\eta(F/J)
\]
by telescoping into $F$ differences of length $J$. The mesh
error for $B R(0)$ is $O(1)$ independent of the chosen alphabet.
Fix $F$ large depending on the system and $D$, then $J$ large
for that alphabet. This gives \eqref{plane:eq:growth-input} with
$m_0$ independent of $\eta$.

Concatenate $m_0$ groups in order. Give $i,j,s$ in each group
as $E$ and add $A,R$ in each to get $\mathcal A$. The first
different stopped factor separates the images, so
\eqref{plane:eq:stopsep} gives \eqref{plane:eq:costG} with $C_g=6m_0$.
For any fixed $y\in K$ the derivative cocycle differs from
the selected sum by the known terms
\[
   \sum_{l<m_0}\Theta_{R_l}(A_{l+1}(0))+\Theta_{R_{m_0}}(y)
\]
up to $O_{m_0}(2^{-2N})$, reading angles modulo $2\pi$. Indeed
the inputs to $B_l$ and to $R_l$ are localized by $R_l$ and
$A_{l+1}$ respectively. Use \eqref{plane:eq:geom} on these short
distances. Folding the bounded number of angular lifts and
rounding cost $O_{m_0}(1)$. The outer $A_1$ localizes the
image. This proves \eqref{plane:eq:spread}.

\subsection{Lists of possible cells}

Fix a small $\beta>0$ and choose
\[
    D<d'<d,\qquad \alpha,\tau>0,\qquad
        d'+d\tau+\alpha<d,\qquad 0<\epsilon_0<\alpha\beta/8 .
\]
Use independent factors
\[
 S_n=H G,\qquad H=P_{B_0 n},\qquad
 G\text{ at level }\Lambda_0 n,\qquad
                 b_n=(B_0+C_g\Lambda_0)n
\]
with the same separated alphabet. Here $B_0,\Lambda_0$ are
positive integers. With $E_G$ denoting the finite indices of $G$,
\begin{equation}\label{plane:eq:long}
 L(S_n)=b_n+O(1),\qquad
 \HH(S_n\mid E_G)\ge(D-\eta)b_n-O(1).
\end{equation}
For fixed $E_G$ all possible $S_n(I)$ are disjoint.
We place one $S_n$ in each independent packet. The other words
are independent of it and total at most $C_0 n$ letters, with
$C_0$ independent of $\Lambda_0,\eta$. Require among them a
factor $L_iT_{j,s}$ as above between independent parts, jointly
independent of these indices. In this construction $B_0$ may
be fixed first, then $\Lambda_0$ sufficiently large, then
$\eta$ small enough that $\eta b_n\le n$, and finally $J$
sufficiently large. For fixed choices and large $n$,
\[
                  b_n-O(1)\le L(T)\le b_n+C_1n+O(1)
\]
with $C_1$ independent of $\Lambda_0,\eta$.

For the stationary packet point $Y$ and $Y^*=A Y$ with any
independent product $A$ of length at most $C_0 n$, we have
\begin{equation}\label{plane:eq:power}
        \sup_x\pr(|Y^*-x|\le2^{-v})
                         \le 2^{-Dv/2+C_2 n+O(1)}\quad(v\ge0).
\end{equation}
For integers $u\ge0,\ N\ge\Lambda_0 n$, choose in each level $u$
cell at most $2^{d'N}$ children of level $u+N$. There are such
lists $\mathcal E_{u,N}$ with
\begin{equation}\label{plane:eq:lists}
                  \pr(Y^*\in\mathcal E_{u,N})\ge1-\beta .
\end{equation}

We justify both uniformities, following \cite[Section~8]{DP}.
Expose the independent external factors and indices, leaving the
separated choices and their future stopping lengths hidden. Reveal the
prefix up to global loss $u$, splitting fixed words into original
letters. The overshoot is bounded for the fixed alphabet.
Until crossing loss $u+N$, the contribution of nonseparated
letters, measured by negative log minimum derivative, is at most
$C_3(n+1)(1+N/b_n)$, allowing the first and last partial packets.
The fixed intervening indices cost $O(1)$ per packet.
The separated letters therefore contribute at least $N-O(1)$
minus this bound. Possible continuations to the second stop
differ first at a separated letter, since the switches depend
only on the data and preceding choices. They have disjoint images
of $I$ of scale comparable to $2^{-u-N}$. The same disk packing
and \eqref{plane:eq:mass} give conditional mass in each fine cell at
most
\[
           2^{-(D-\eta)N+C_4(n+1)(1+N/b_n)+O(1)} .
\]
This proves \eqref{plane:eq:power} on taking $u=0$ and choosing
$\Lambda_0$ large. For the realized information
$Z=-\log\pr([Y^*]_{u+N}\mid [Y^*]_u)$ it gives
\begin{equation}\label{plane:eq:surprise}
      \E(DN-Z)_+\le \eta N+C_4(n+1)(1+N/b_n)+O(1).
\end{equation}
Indeed the parent costs bounded entropy given the exposed data
and first stop. Adding those data to the conditioning increases
the realized information by more than $a$ with probability
at most $2^{-a}$, by summing conditional probabilities.

For $Y$ the increment $H_{u+N}-H_u$ is at most
$DN+C_5(n+1)(1+N/b_n)+O(1)$. First take $N=b_n$ and reveal
one packet, charging at most $D\E L(T)+O(1)$ by \eqref{plane:eq:rate}.
A level $u$ input then suffices up to bounded ambiguity.
For $N<b_n$ subtract the lower estimate \eqref{plane:eq:surprise}
on the remaining levels, using $\eta b_n\le n$. For general
$N$ sum whole intervals and one remainder. For $Y^*$ conditioning
on $A$ and changing the grid levels by at most $O(n)$ adds
$O(n)$ including the entropy of $A$. All leading constants
$C_i$ here can be fixed independently of $\Lambda_0,\eta,J$
for sufficiently large $n$. Combining with \eqref{plane:eq:surprise}
gives $\E(Z-DN)_+\le\beta(d'-D)N$ when $N\ge\Lambda_0 n$,
by the indicated choices. Retain children of conditional mass
at least $2^{-d'N}$ to get \eqref{plane:eq:lists}.

\subsection{An independent product of whole packets}

For $N/b_n\to\infty$ there is a product $\widehat G$ of at most
$C_6 N/b_n$ fresh whole packets, a deterministic number, such that
\eqref{plane:eq:spread} holds with $\widehat G$ in place of $G$ and
$L(\widehat G)\le C_7 N$. The constants can be fixed independently
of $\Lambda_0,\eta,J$. We give the argument since the packets
change with $n$.

Put $p=\lceil4N/b_n\rceil$. For one group use $p$ packets,
one packet containing the specified $L_iT_{j,s}$, and $2p$
more packets. Take $A$ up to this cut, $B$ the suffix after
the specified factor followed by $p$ packets, and $R$ the last
$p$ packets. They are independent, with image diameters
$O(2^{-2N})$. For fixed $y\in K$ put $h_v=H_v(B(y))$.
Averaged over $0\le v\le N$, the positive deficit of
$h_{v+J}-h_v$ below $(D-\eta)J$ is at most
\begin{equation}\label{plane:eq:windows}
       O(Jn/b_n)+O(J b_n/N)+O_\eta(1)+O_\eta(J^2/b_n).
\end{equation}
The first two constants are independent of the separated
alphabet, $J$ and $\Lambda_0$. To check this ignore the initial
$O(b_n)$ levels covering the partial packet. From the stop at
$v$ to the stop at $v+J$, use the lower conditional estimate
above on histories that stay in one separated segment. Retain
histories according to the remaining local loss at the first
stop, allowing a fixed distortion and overshoot margin. There
the conditional gain is at least $(D-\eta)J-O_\eta(1)$ by
\eqref{plane:eq:mass} and packing, including the bounded parent cost.
All stops occur before the end. Along each path, per packet
there are at most $O(n)+O_\eta(J+1)$ discarded levels from
the nonseparated part and from being too near any segment end.
The shift word itself has length $O(J+1)$. Since the number of
packets is $O(1+N/b_n)$, averaging gives \eqref{plane:eq:windows}.

Averaging increments of length $F$ for the rescaled point
$2^{-j}B(y)$ over $j$ again gives $F$ differences of length
$J$ divided by $J$. Thus \eqref{plane:eq:windows} and Markov's
inequality give \eqref{plane:eq:growth-input} outside as small a
fraction as needed, also on averaging over $y=R(0)$.
Fix the required deficit $\delta/2$ in the summation proof first,
then $F$, then $\Lambda_0$ large, then $\eta$ and the separated
alphabet, then $J$ large, and finally $n,N/b_n$ large. The
summation and derivative calculation now apply with a fixed
number of groups. The possible log moduli in a group have range
$O(N)$, which suffices as observed above. This proves the
whole-packet assertion.

\section{A single observation and the cost of refinement}
\label{plane:sec:one}

We adapt the estimates of Sections~\ref{line:s:info}--\ref{line:s:telescope}.
Work in $\R^d$ on the image of $K$, and use complex neighborhoods
for all analytic estimates. We will observe a point in grids
translated by the same independent $S$ uniform on $[0,1)^d$,
writing $[Y]^S_v=[Y+S]_v$. The translation is revealed.

\subsection{The observation test}

Suppose that a random product $P$, given a coarse label $R$,
has at most $2^{\kappa N}$ candidates of comparable derivative
norms, with $\kappa>0$ sufficiently small in terms of $\tau$
and $d-d'-d\tau-\alpha$. We use
\[
                            Z=P H G Y .
\]
The three factors following $P$ are independent of one another
and of $(P,R)$. The point $Y\in K$ admits \eqref{plane:eq:lists}
for window size $N$ at every starting level, using lists
intersected with $K$. The random word $G$ has $L(G)\le C_G N$
and \eqref{plane:eq:spread}. Its record includes $\mathcal A$.
One may also condition on extra independent data and use all
these requirements conditionally.

Given $R$, take a reference $P_0$ in its cell. Set
$a_0=s_{P_0}s_H$ and $x_P=P(H(0))/a_0$.
For each $R$, suppose that with probability at least $1-2^{-cN}$
in $H$ the following hold. The initial diameter of the coordinates
is at most $2^{-C' N}$ for $C'>C_G+4$. Split each node of
diameter greater than $2^{-J}$ at the largest adjacent gap
in a coordinate of greatest range. A label $V$ of $P$ is constant
in each leaf. For each difference $F=P-\widetilde P$ across
any split,
\begin{equation}\label{plane:eq:local}
 F\circ H\ne0,\qquad
       |(F\circ H)'/(F\circ H)|\le C
\end{equation}
on a fixed connected enlarged neighborhood of $I$ (one may
shrink the enlargement). If $|Z'-Z|\le a_0 2^{-J-3N}$, then
\begin{equation}\label{plane:eq:all}
    \MI(P;H,G,Z'\mid R)\ge
                   (1-\omega(\beta))\HH(V\mid R)-O(1),
                \qquad\omega(\beta)\longrightarrow0 .
\end{equation}
Here $H,G$ can denote the full records. The constants in the
additive error are uniform in $J$.

Indeed consider a node of diameter in $(2^{-j-1},2^{-j}]$.
Across the split, $2^{-j-\tau N}\le|x_P-x_{\widetilde P}|
\le 2^{-j}$ for large $N$, since $\kappa<\tau$. Put
$v=\lfloor L(G)\rfloor$ and $u=j-v\ge2N$.
Accept a candidate if its image of the list
$\mathcal E_{u,N}$ under its composition with $H G$ comes
within $a_0 2^{-J-3N}$ of $Z'$ (one may take closures).
The true candidate fails with probability at most $\beta$
given $R,H,P$, by independence of $Y$.

If a wrong candidate $\widetilde P$ in the opposite child
passes, let $y'$ be a corresponding list point, $y=Y$ and
\[
              U=\frac{F\circ H}{(\widetilde P H)'} .
\]
Then $c_0 2^{-j-\tau N}\le |U|\le C_0 2^{-j}$, and
$|U'/U|$ is uniformly bounded by \eqref{plane:eq:local} and distortion,
using bounded path lengths on compacta. The output discrepancy
tolerance is negligible compared with $a_0 2^{-j-\tau N}$
since $j\le J$ (take $\tau<1$). The two-point bounds first give
$c_1 2^{-u-\tau N}\le |y'-y|\le C_1 2^{-u}$.
Taylor expansion of $\widetilde P H G$ at $y$ now gives
\[
                y'-y=\frac{U(Gy)}{G'(y)}(1+O(2^{-N})).
\]
Thus the log modulus and, for $d=2$, the angle of $y'-y$
equal the corresponding coordinates of $U(Gy)$ minus
$\Theta_G(y)$ to error $O(2^{-N})$.

Flag the event that the cell of $\Theta_G(Y)$ at level $N$
has mass greater than $2^{-(d-\alpha)N}$ conditional on
$Y,\mathcal A$. Its probability is at most $\beta$, by
\eqref{plane:eq:spread} and the bound $O((N+1)2^{dN})$ on the
number of cells. This follows by bounding the entropy on
the two parts separately. This single flag works for all
nodes. Given $Y,\mathcal A,H,R,P$ the coordinates of $U(GY)$
are determined to $O(2^{-2N})$ by the diameter condition
and the logarithmic derivative bound. For each possible $v$,
only $O(1)$ level $u$ parents meet the distance range near
$y$. Each of their at most $2^{d'N}$ selected children gives,
in log modulus and angle, diameter $O(2^{-(1-\tau)N})$
on that range, allowing the angular cut. Its contribution
is thus at most $O(2^{d\tau N})$ possible derivative cells.
Summing over $O(N)$ values of $v$ without conditioning on
$v$ bounds false acceptance per candidate off the flag by
\[
                   O(N2^{-(d-d'-d\tau-\alpha)N}).
\]

Reveal the flag for one bit. It is independent of the candidate
given $R,H$. Off the flag test the less probable child of mass
$q\le1/2$ by accepting if any of its candidates passes. The
binary error conditional on reaching the node is at most
$2\beta q+2^{-c_2N}$ for small $\beta$ and $c_2>2\kappa$,
since conditioning on the complement of the flag costs a
factor at most $1/(1-\beta)$ in both error estimates. Here we
take $\kappa<\min(\tau,(d-d'-d\tau-\alpha)/3)$ and sum the
false acceptance estimate over the tested candidates.
The residual split entropy is
therefore at most
\[
          (2\beta+h_2(2\beta))h_2(q)+h_2(2^{-c_2N})
\]
where $h_2$ is binary entropy. For the first term thin a bit
of mass $q$ by an independent bit of mass $2\beta$. Its
information about the original bit is at most $2\beta h_2(q)$
by revealing the thinning bit, and its conditional entropy
is $q h_2(2\beta)$. Use subadditivity for the error sum.
Sum by the chain rule over the tree with the same observation,
weighting by node probabilities. There are at most $2^{\kappa N}$
internal nodes, and on the flag we lose at most the full leaf
entropy weighted by the flag probability. The leaf determines
$V$, and bad $H$ costs at most $\kappa N2^{-cN}$ on average.
This proves \eqref{plane:eq:all}.

\paragraph{Localization.}
For nonzero product differences put
$b(F)=1+\log(\|F\|_O/\|F\|_I)$ on a fixed enlarged domain.
For a parameter $N_0$, suppose at most $2^{C_0N_0}$ differences
with $b(F)\le2^{c_0N_0}$ are used. Suppose $H(0)$ is within
$O(2^{-C_4N_0})$ of a point with ball masses bounded by
$2^{C_6N_0+O(1)}r^\gamma$ down to $r=2^{-C_5N_0}$, and
$s_H\le O(2^{-C_4N_0})$. If
\[
             \gamma C_5>C_0+c_0+C_6,\qquad C_4>C_5+c_0 ,
\]
then except with probability exponentially small in $N_0$,
\eqref{plane:eq:local} holds and
\begin{equation}\label{plane:eq:read}
             |F(H(0))|\ge\|F\|_I\,2^{-C_7N_0 b(F)}
\end{equation}
simultaneously. Indeed on each of finitely many disks covering
$K$, after normalizing by $\|F\|_O$, remove the $O(b(F))$ zeros
in a slightly larger disk, using propagation, Blaschke factors
and Harnack as in Section~\ref{plane:sec:guards}. Off their enlarged
$2^{-C_5 N_0}$ neighborhoods, the negative log modulus is
$O(N_0 b(F))$ and the logarithmic derivative is
$O(2^{C_5 N_0}b(F))$, by the individual factors and the interior
gradient estimate on the remaining harmonic logarithm.
Use the ball bound and a union bound. The diameter estimate
and chain rule for $H$ give the first assertion on the whole
required neighborhood.

\subsection{Refinements beyond exponential precision}

Take packets as in Section~\ref{plane:sec:long}, each with one independent
target $X=W D_n$ of length at most $2n$, with $W$ of length $n$
and one spelling per map. After it there are at least $bn$ slots
as in Proposition~\ref{plane:p:guard}, outside $S_n$, independent
conditional on a template independent of the target. Write
\[
  a(v)=\MI(A_1;[Y]^S_{\lfloor v\rfloor}\mid S),\qquad
               a(\infty)=\MI(A_1;Y)=\lim_{v\to\infty}a(v).
\]
Here $Y$ denotes the stationary packet point and $A_i$ the records.
For $0<\xi<1/2$ choose $\beta$ small enough to have coefficient
at least $1-\xi/10$ in \eqref{plane:eq:all}. For sufficiently large
$\Lambda_0$ and all $t\ge2^n$, put $k=\lceil(\log t)^2\rceil$.
For each fixed $0<\zeta<1/20$ and all sufficiently large $n$,
\begin{align}
 \HH(\mathcal C_{t^2}(X)\mid\mathcal C_t(X))
 &\le(1+\xi)(a(t^{2+6\zeta})-a(t^{1-\zeta}))\label{plane:eq:layer}\\
 &\qquad{}+O(1/k)+e_n(r(t^2)-r(t)).\nonumber
\end{align}
The lower threshold on $\Lambda_0$ is independent of $\zeta$.

Take the first $k$ packets with product $P$ and give all
records other than the targets, together with their $\mathcal C_t$
labels, in $\mathcal F$. Use the actual independent factors
as records. The support for $P$ has size at most $M^{nk}$ and
diameter at most $k2^{-t}$ given $\mathcal F$. Its spelling
length is $O(b_n k)\le(\log t)^4$. Join candidate pairs at
distance at most $2^{-t^{2+\zeta}}/M^{nk}$ and take the component
label $V$. It has accuracy $2^{-t^{2+\zeta}}$, sufficient in
\eqref{plane:eq:needed} for $u=t^2$ since
$(\log t)^8(t^2+n+1)=o(t^{2+\zeta})$. Thus \eqref{plane:eq:coll}
bounds the left side of \eqref{plane:eq:layer} by
$\HH(V\mid\mathcal F)/k$ plus the term in $e_n$.

Use $N=\lceil C_8 nk\rceil$ with $C_8$ large so that
$M^{nk}\le 2^{\kappa N}$. Take $H$ made of $\lceil C_9 N/b_n\rceil$
further packets and then $\widehat G$ as at the end of
Section~\ref{plane:sec:long}. For each $\mathcal F$ use localization
with $N_0=N$ and $b(F)\le t^{2+3\zeta}\le 2^N$.
Continuing $H$ by a fresh stationary point couples $H(0)$
to the stationary law within $O(2^{-C_9N/2})$. By
\eqref{plane:eq:power} and $N/b_n\to\infty$, $C_9$ can be fixed
independently of $\Lambda_0,\eta,\zeta$. The two extra words
use in total at most $C_{10}N/b_n$ packets, with the same
independence of constants. Take $\Lambda_0$ large enough
that $C_{10}(C_8+1)/(B_0+C_g\Lambda_0)\le\xi/10$, so these
words use at most $\xi k/10$ packets. The packet counts are
deterministic and the unread point is independent.

Use $J=\lceil t^{2+2\zeta}\rceil$ in the coordinate tree.
We have $a_0\ge2^{-O(b_n k+N)}$. The initial diameter is at
most $2^{-t/2}$, and the derivative norms are comparable by
the diameter bounds for the maps and \eqref{plane:eq:geom}.
Distinct $V$ labels have gaps greater than $2^{-J}$ in the
complex coordinate on the good event by \eqref{plane:eq:read},
since $b(F)\le t^{2+\zeta}+O(nk)$ for these pairs.
Each actual split gives absolute differences at $H(0)$ of at
least $c a_0 2^{-J}M^{-nk}$, even within one $V$ class, so all
such differences were included for localization.
With $v=\lceil t^{2+4\zeta}\rceil$ the observation $[Y]^S_v$
and $S$ give the required precision. Write $\mathcal B$ for
the first $k$ records and $\mathcal J$ for the extra records.
By \eqref{plane:eq:all} and independence,
\begin{align*}
 (1-\xi/10)\HH(V\mid\mathcal F)-O(1)
 &\le\MI(\mathcal B;\mathcal J,[Y]^S_v\mid\mathcal F,S)\\
 &=\MI(\mathcal B,\mathcal J;[Y]^S_v\mid S)
                   -\MI(\mathcal F,\mathcal J;[Y]^S_v\mid S).
\end{align*}

Put $w=\lfloor t^{1-\zeta/2}\rfloor$. Replacing $P$ by a
representative given $\mathcal F$ changes the level $w$ cell
with probability at most $C k 2^{w-t}$ by uniform translation.
The new cell is independent of $\mathcal B$ given
$\mathcal F,\mathcal J,S$. Recording a discrepancy bit and the
cell on that event costs $o(1)$ entropy. Thus the subtracted
term is at least $\MI(\mathcal B,\mathcal J;[Y]^S_w\mid S)-o(1)$
by nesting.

Expand both informations in packet order with $p\le(1+\xi/10)k$
packets in total. Given previous records, inversion of the prefix
on the level $w$ cell leaves input diameter at most
$2^{-w+O(b_n k+N)}$. Thus the translated cell of the input at
level $\lfloor t^{1-\zeta}\rfloor$ has residual entropy $o(1/p)$.
Conversely, knowing the input cell at level
$\lfloor t^{2+6\zeta}\rfloor$ and the preceding records gives
the level $v$ observation up to the same entropy error.
Indeed each ambiguity requires that the true point lie within
the indicated diameter of a translated boundary, of probability
$O(2^j r)$ for level $j$ and diameter $r$, averaged over $S$.
The true points are independent of $S$, and paying for the
cell on the error event is negligible in both estimates.
The unread records have the original joint law independently
of the prefix. Consequently the difference of the informations
is at most $p(a(t^{2+6\zeta})-a(t^{1-\zeta}))+o(1)$.
Substitution proves \eqref{plane:eq:layer}.

\begin{cor}\label{plane:c:tail}
For these choices, uniformly for $h\ge n$,
\[
 \HH(X\mid\mathcal C_{2^{2h}}(X))
       \le (1+2\xi)\big(a(\infty)-a(2^{h/2})\big)+o(1).
\]
\end{cor}
\begin{proof}
Choose a large integer $l$ so that $(1+\xi)(1+1/l)\le1+2\xi$.
Put $q_0=2^{1/l}$ and take $\zeta$ small enough that
$2+6\zeta\le 2q_0(1-\zeta)$. For $i\ge0$ set
$x_i=h q_0^i$, $t_i=2^{x_i}$, so $t_{i+l}=t_i^2$.
Sum \eqref{plane:eq:layer} from $i=0$ until the last $l$ partitions
are exact, possible for every finite support. The left side
is at least $l\HH(X\mid\mathcal C_{2^{2h}}(X))$. The main
terms sum to at most
$(1+\xi)(l+1)(a(\infty)-a(2^{h/2}))$ by monotonicity.
The remaining terms total $O(l/h^2)+e_n l M^n$, by grouping
the geometric sequence by residues modulo $l$. Divide by $l$.
\end{proof}

\section{Combining the scales and lowering the deficit}
\label{plane:sec:splice}

Fix a finite law $Q$ of nonempty words, retaining the record
of the choices used to obtain each word. Suppose a random template
specifies $r\ge1$ slots of length $\ell$ and all the other letters.
The slots are independently filled with uniform words independently
of the template. Here $\ell,b$ are fixed once for all by
Proposition~\ref{plane:p:guard}. Write
\[
    I_Q=\MI(Q_1;Y_Q),\quad \chi_Q=\E[-\log|Q_1'(Y'_Q)|],
                  \quad \Delta(Q)=D\chi_Q-I_Q\ge0
\]
where $Q_1$ denotes the first record or its map, $Y_Q$ the
stationary point and $Y'_Q$ an independent continuation.
Nonnegativity follows from \eqref{plane:eq:rate}. All subsequent
choices can depend on this law.

Take $m=\lceil bn/r\rceil$ and $U=Q_1\cdots Q_m$ from fresh
independent copies. Let $W$ have any law on distinct maps of
length $n$ with one spelling per map. Fix
$0<\epsilon |f|<1/2$, where $|f|$ is the blocked spelling length
of the linear word. For $0<\delta,\xi<1/2$ we construct packets
\begin{equation}\label{plane:eq:new}
\begin{aligned}
 X_1&=X=W D_n,\qquad X_2=S_n D_n,\qquad X_3=U D_n,\\
 T&= M_n f^{J_n}(D_n B_{1,i_1}X_1)L_i T_{j,s}
                 (D_n B_{2,i_2}X_2)(D_n B_{3,i_3}X_3).
\end{aligned}
\end{equation}
The $B_{a,i_a}$ are markers as in Proposition~\ref{plane:p:reverse}.
All displayed random factors and indices have independent
choices, apart from the prescribed internal structure of $S_n$.
Use the full record $A$. In particular the factor $L_iT_{j,s}$
lies between independent parts. The bound $C_0 n$ for the
number of letters outside $S_n$ can be fixed from $Q,m/n$
and the system, before the separated alphabet and markers are
chosen, since any fixed number of letters is absorbed for
large $n$. The $mr$ slots in $U$ can be used in each guard of
Section~\ref{plane:sec:one}. They remain independent after all
template choices, including those in $W$ and $S_n$.

We prove that along a subsequence and with fixed markers we have
\begin{equation}\label{plane:eq:joined}
 I_T\ge \HH(W)+m I_Q+(D-\eta)b_n
                         -(4\delta+2\xi\log M)n-o(n).
\end{equation}
The coefficient of $n$ in $b_n$ is chosen before $\eta$.
We detail the choices, in particular where large fixed exponents
are required.

\subsection{Information at fixed exponential precision}

For the moment fix the separated construction. Along a subsequence
there is an integer $C$ as large as desired and a label
\[
  \mathcal L=(R_1,S_n,E_G,R_3,M_n,J_n,i,j,s,i_1,i_2,i_3),
             \qquad R_1=\mathcal C_{Cn}(X),
\]
where $R_3$ is a label of $X_3$, such that for every $v_n/n\to\infty$
\begin{align}
 \HH(\mathcal L\mid S,[Y]^S_{\lfloor v_n\rfloor})
                       &\le 3\delta n+o(n),\label{plane:eq:baseloss}\\
 \HH(\mathcal L)&\ge\HH(R_1)+(D-\eta)b_n+mI_Q-o(n).
                                             \label{plane:eq:basegain}
\end{align}
All components except $R_1$ are independent of $X$ jointly.

Indeed make nested component partitions of $X_1,X_3$ for all
positive integral $C$, using edge threshold $2^{-Cn}$ divided
by an exponential upper bound for the respective support size,
with $M^n$ for $X_1$. Take a subsequence on which the two
normalized entropies converge for each $C$. Their limits are
bounded and increasing, so choose $C$ large enough that every
further fixed refinement costs at most $\delta n+o(n)$ per
variable. Use these two labels as $R_1,R_3$. Within fixed $E_G$,
distinct $S_n$ have disjoint images containing disks of radii
$\gtrsim 2^{-b_n}$ at $S_n(0)$. Thus $R_2=S_n$ also meets
the exponential label condition of Proposition~\ref{plane:p:reverse}
for $X_2$, since $D_n(0)=0$.
For any fixed exponential accuracy, refining the first and
third label sufficiently gives a report of the whole packet
by contraction and telescoping. This gives the first hypothesis
of Proposition~\ref{plane:p:clock} with $\delta_f=2\delta$.

Choose a fixed number $s_0$ of marker choices for each segment
with $\sum_{a=1}^3\HH(X_a)/s_0\le\delta n$ for large $n$.
The original lengths of all segments are $O(n)$ independently
of $s_0$. Use Proposition~\ref{plane:p:reverse} for each segment,
with uniform independent indices $i_a$. Consider any report
on $l$ packets of accuracy $2^{-C'ln}$ for the resulting common
$C'$ independent of $l$. Give all external data in the row first,
including $E_G$ and the indices. These data cost $o(n)$ per
packet. Conditional on them the segments are independent.
Expand the information of the report from right to left.
At each segment its term is at least the conditional entropy
of $R_a$ given external data, less the remaining entropy of
$R_a$ given also the report and all true later records.
The remaining entropy averaged over the data is at most
$\HH(X_a)/s_0+O(\log(n+1))$. Indeed fix the external data except
the current marker index. That index is uniform and independent
of the segment and the suffix. Apply Proposition~\ref{plane:p:reverse},
which gives this index in the conditioning of its conclusion.
The later records specify the suffix. For the middle segment
average over $E_G$. This proves the second hypothesis with
$\delta_r=\delta$. Proposition~\ref{plane:p:clock} yields
\eqref{plane:eq:baseloss} on this subsequence.

Finally $R_3$ gives $U(0)$ within $2^{-Cn}$. Put
$w=\lfloor m\chi_Q\rfloor$ and take $C>w/n+1$ uniformly.
Applied to an independent continuation, $U$ gives a point of
law $Y_Q$, within $O(2^{-L(U)})$ of $U(0)$. Its level $w$
cell given $R_3$ costs at most
\[
              O(\log(n+1))+d\,\E(w-L(U))_+=o(n).
\]
First reveal the integer loss bin and use the ergodic theorem
on the derivative at the coded tail, with bounded distortion.
Now $H_w(Y_Q)=mI_Q+o(n)$ by \eqref{plane:eq:rate}. Thus
$\HH(R_3)\ge mI_Q-o(n)$, which with \eqref{plane:eq:long} and
independence proves \eqref{plane:eq:basegain}.

\subsection{The intermediate observation}

Choose $\beta$ for $\xi$ in Section~\ref{plane:sec:one}, ensuring
also $\omega(\beta)<\xi$. Take an integer
$J_0>(\log M)/\delta$. The intervals $[2^{h/8},2^{2h}]$ for
$h=32^j n$, $1\le j\le J_0$, are disjoint. Since
$\HH(X)=\HH(W)\le n\log M$, some $h$ has
\[
 V=\mathcal C_{2^{h/8}}(X),\qquad V'=\mathcal C_{2^{2h}}(X),
                      \qquad \HH(V'\mid V)\le\delta n .
\]
Equality of the entropies of $X$ and $W$ follows by the identity
theorem. For $v=2^{h/2}$ we show
\begin{equation}\label{plane:eq:middle}
       \MI(X;[Y]^S_{\lfloor v\rfloor}\mid\mathcal L,S)
                   \ge(1-\xi)\HH(V\mid R_1)-O(1).
\end{equation}

Given $R_1$ and just the outer prefix
$M_n f^{J_n}D_n B_{1,i_1}$ with its data, remove the prefix
from the observed point at accuracy $2^{-\lfloor v\rfloor+O(n)}$.
For instance choose any point of the prefix image in the observed
cell and invert it using \eqref{plane:eq:geom}. The point to be tested is
\[
 X H_* G Y^*,\qquad
 H_*=L_i T_{j,s} D_n B_{2,i_2}H,\qquad
 Y^*=D_n D_n B_{3,i_3} U D_n Y_{\rm next},
\]
with $Y_{\rm next}$ a fresh stationary packet point.
The four factors are independent. In particular at this step
we have not conditioned on $R_3$. At $N=\Lambda_0 n$ we have
the lists \eqref{plane:eq:lists} for $Y^*$ and \eqref{plane:eq:spread}
for $G$.

For localization use $N_0=n$, at most $M^{2n}$ differences
and $b(F)\le 2^{3h/8}$. The constant $c_0$ there may be fixed
in terms of $J_0$. The separated law $\mu_0$ has ball bound
$O_\eta(r^{D/2})$ by \eqref{plane:eq:mass} and packing at a stop.
By continuing the stopped $H$ with an independent tail, $H_*(0)$
is within
$O(2^{-B_0n})$ of the image of this law under
$L_iT_{j,s}D_nB_{2,i_2}$. The prefix increases the prefactor
by at most $2^{C_{11}n+O(1)}$ with $C_{11}$ independent of
$B_0,\Lambda_0,\eta$, since only $D_n$ has growing length.
Thus we can take $B_0$ large before $\Lambda_0,\eta$.
Next take $\Lambda_0$ sufficiently large for Corollary~\ref{plane:c:tail},
the lists and $M^n\le2^{\kappa N}$. Now take $\eta$ as small
as needed, with the alphabet and $J$ as in Section~\ref{plane:sec:long}.
The exceptional probability exponentially small in $n$ is still
exponentially small in $N$ for this fixed $\Lambda_0$.

Finally in the preceding subsection take $C$ large enough for
the initial coordinate diameter in each $R_1$ to be below
$2^{-C'N}$. Indeed the scale denominator in \eqref{plane:eq:all}
is at least $2^{-O((B_0+1)n)}$ by the lengths, with the
fixed markers absorbed for large $n$. The derivative norms
of the candidates are comparable by \eqref{plane:eq:geom} and their
small mutual distances. Take tree cutoff $J_{\rm tree}=
\lceil2^{h/4}\rceil$. Distinct $V$ labels have distance greater
than $M^{-n}2^{-2^{h/8}}$ as maps, so $b(F)\le2^{h/8}+O(n)$
and \eqref{plane:eq:read} separates their coordinates by more than
$2^{-J_{\rm tree}}$. Every split pair differs at $H_*(0)$ by
at least $c a_0 2^{-J_{\rm tree}}M^{-n}$, so was included
in localization. The observation error is below
$a_0 2^{-J_{\rm tree}-3N}$.

The full label $\mathcal L$ supplies $H_*,G$ and their indices.
Indeed given $E_G$ the first differing stopped factor separates
the images of $S_n$, so the map and indices recover all the
stopped choices. Write $F_0$ for the outer prefix record,
$Z=[Y]^S_{\lfloor v\rfloor}$ and $Z'$ for the approximate
point obtained by removing the prefix. The order matters here.
Since $\MI(X;\mathcal L,S\mid R_1)=0$ and $F_0$ is independent
of $(X,R_1)$, we have
\[
 \MI(X;Z\mid\mathcal L,S)=\MI(X;\mathcal L,S,Z\mid R_1)
    \ge \MI(X;H_*,G,Z'\mid R_1,F_0),
\]
where $H_*,G$ include their index data. This discards $R_3$
before using the lists for $Y^*$. Now \eqref{plane:eq:all} proves
\eqref{plane:eq:middle}.

Combining \eqref{plane:eq:baseloss}, \eqref{plane:eq:basegain} and
\eqref{plane:eq:middle} by the chain rule, since $X,\mathcal L$
are functions of the first record, gives
\[
 a(v)\ge\HH(R_1)+(D-\eta)b_n+mI_Q
          -3\delta n+(1-\xi)\HH(V\mid R_1)-o(n).
\]
Corollary~\ref{plane:c:tail} gives
$a(\infty)-a(v)\ge(1-2\xi)\HH(X\mid V')-o(1)$.
The successive labels $R_1,V,V',X$ are nested for large $n$.
Adding and using the short entropy gap gives \eqref{plane:eq:joined}.

\subsection{Conclusion}

\begin{proof}[Completion of the proof of Theorem~\ref{plane:t:formula}]
Use $W$ with probabilities proportional to $s_W^D$ over
the distinct products at length $n$. Then
\[
          \HH(W)-D\,\E L(W)=\log\sum_W s_W^D\ge gn
\]
by subadditivity and \eqref{plane:eq:gap}. Choose
$\epsilon,\delta,\xi$ sufficiently small that
\[
      7D|f|\epsilon\log(1/\sigma)+5\delta+2\xi\log M<g/3 .
\]
For any law $Q$ above take $\eta b_n\le\delta n$ in the
construction. The packet \eqref{plane:eq:new} is another such law
with $mr$ independent slots, including every choice outside
these slots in the template. By bounded distortion,
\[
   \chi_T\le \E L(W)+m\chi_Q+b_n+
                 7|f|\epsilon n\log(1/\sigma)+o(n).
\]
Indeed there are six copies of $D_n$ and one clock, an
$O(\sqrt n)$ outer marker and a bounded cost for all fixed
choices of marker words. For $U$ compare its loss with the
derivative at an independent continuation of law $Y_Q$,
paying distortion only once for the entire word. Its expected
loss at that point is $m\chi_Q$ by stationarity.

Take one sufficiently large $n\ge r$ on the subsequence of
\eqref{plane:eq:joined}. We obtain
\[
       \Delta(T)\le m\Delta(Q)-gn/2,\qquad
       \frac{\Delta(T)}{mr}\le\frac{\Delta(Q)}r-\frac{g}{2(b+1)}
\]
since $mr\le bn+r$. The class of laws is nonempty, as a single
uniform slot is allowed. Its infimum of $\Delta(Q)/r$ is
nonnegative by \eqref{plane:eq:rate}. The fixed decrease contradicts
this infimum, because $b$ does not depend on the law or its
slot count. This rules out \eqref{plane:eq:gap}.
\end{proof}

This completes Theorem~\ref{plane:t:formula}. At the two
ends of the classification the same operation, restricting
the maps to the part of the space seen by $K$, had very
different consequences. It detected equality on a real curve
by analytic continuation. For real homotheties spanning the
plane it left the whole plane, and the quotient formula remained
necessary. We now turn to the corresponding issue for spheres.

\clearpage
\renewcommand{\area}{\hyperref[part:conformal]{\color{slate}Chapter 6\quad Conformal systems in higher dimensions}}
\part{Conformal systems in higher dimensions}\label{part:conformal}

We return to the notation of Section~\ref{sphere:sec:main}.
First work with a full spherical span and no common fixed point.
Bounded algebraic degree now makes one prefix capable of detecting
every difference, however small. In exchange, the derivative
test must retain the full rotation. For sets we can encode the
length together with the product. Section~\ref{sphere:sec:extension}
then removes the span condition and treats low orders.
Section~\ref{sphere:sec:exterior} completes the reduction to
similarities when there is a common exterior fixed point.

\section{Geometry and algebraic density}\label{sphere:sec:geom}

In Sections~\ref{sphere:sec:geom}--\ref{sphere:sec:free-code} impose
\eqref{sphere:eq:compact}, $d\ge3$, no common fixed point on the
sphere, and no proper generalized sphere containing $K$. The
estimates leading to the existence of $K$ need only compact
containment. The estimates for M\"obius transformations also work
on a disconnected open set if the maps are restrictions of single
transformations on the entire sphere.

\subsection{Exponential decay from compact containment}

Replace the open set by a bounded relatively compact open subset
containing the closures of all first-letter images. It may be
taken connected if the original open set was connected. The new
set still has \eqref{sphere:eq:compact} and its closure lies in the
original domain. Every orbit of a point in the original domain
enters the smaller set at the first step. Use $\Omega$ for the
smaller set, and choose a compact neighborhood $I$ of the closed
first-letter images in it, with a margin for enlargement.

For $x\in\Omega$ define
\[
 \rho_\Omega(x)=
 \max_{a,b\in\widehat{\R^d}\setminus\Omega}
                    \frac{|a-b|}{|x-a|\,|x-b|}.
\]
Use the continuous extension in the variable equal to infinity.
This is the diameter of the complement after inversion centered
at $x$. The expression is positive, finite and continuous. For any
letter $f$ the distance rule for M\"obius maps gives
\[
            \rho_{f\Omega}(fx)\|Df(x)\|=\rho_\Omega(x).
\]
Indeed at finite points where the images are finite one has
\begin{equation}\label{sphere:eq:mob-dist}
            |Xx-Xy|^2=\|DX(x)\|\,\|DX(y)\|\,|x-y|^2 .
\end{equation}
This follows from the formula for inversion and composition, with
the other cases in the diameter expression obtained by limits.

There is a $\rho_0<1$ such that
$\rho_\Omega(y)\le\rho_0\rho_{f\Omega}(y)$ for $y\in f\Omega$,
uniformly over the finitely many letters. To see this, inversion
at $y$ sends $\widehat{\R^d}\setminus\Omega$ a uniform positive
distance away from the image of $f\Omega$. In fact on writing
$[a,b]$ for chordal distance normalized by
$[a,b]=|a-b|/(\sqrt{1+|a|^2}\sqrt{1+|b|^2})$, the new distance is
\[
                  \frac{[a,b]}{(1+|y|^2)[a,y][b,y]} .
\]
The numerator is bounded below for $a$ in the complement of
$\Omega$ and $b\in f\Omega$. Hence a fixed Euclidean neighborhood
of the smaller inverted complement belongs to the larger one.
Their diameters differ by a positive constant, and
$\rho_\Omega$ is bounded above on $\overline{f\Omega}$.
Multiplying the resulting strict inequalities along an orbit gives
$\sup_I\|DX\|\le C\rho_0^{|X|}$, where $|X|$ is the length of the
spelling in use. The same holds on any fixed compact subset.

By \eqref{sphere:eq:mob-dist} the nested closed images of $I$ along a
one-sided infinite word shrink to a point. This defines the
continuous coding and its compact image $K=\bigcup_i f_iK$.
A nonempty word has a unique fixed point in the domain, obtained
by repeating it. All points of the domain converge to this point
under iteration of that word, and its derivative norm is less than
one, by applying the exponential bound to powers. There is a second
fixed point, outside the domain. Indeed send the first fixed point
to infinity. The transformed map is an expanding similarity, with
a unique finite fixed point. Thus there are exactly two fixed points,
attracting and repelling. If $K$ were finite each letter would
permute it and hence fix it pointwise by contraction, forcing a
singleton. The fixed points of positive words are dense in $K$ by
periodic approximation.

\subsection{Uniform shapes, entropy and pressure}

For $p_X=X^{-1}\infty$ finite, the scale of $X$ is a constant times
$|x-p_X|^{-2}$, and
\[
       \pi_X(x)=\nabla\ln\|DX(x)\|
                           =2(p_X-x)/|p_X-x|^2 .
\]
For $p_X=\infty$ the scale is constant and $\pi_X=0$.
All poles lie outside $\Omega$. On a fixed slightly enlarged $I$
we thus have
\[
 \|DX(x)\|\asymp s_X,\qquad |Xx-Xy|\asymp s_X|x-y|,\qquad
    0\le L(XY)-L(X)-L(Y)\le C .
\]
The last estimate uses $Y(K)\subset K$. The maps normalized by
subtracting $X(x_0)$ and dividing by $\|DX(x_0)\|$ at a fixed
$x_0\in I$ are precompact in every smooth norm there, with
nondegenerate M\"obius limits. To see this, translate $x_0$ to
zero. The normalized map has the form
\[
 O\,\frac{x-p|x|^2}{1-2p\cdot x+|p|^2|x|^2},\qquad
     O\in O(d),\qquad p=\frac{p_X-x_0}{|p_X-x_0|^2}
\]
in the translated input, with $p=0$ at infinite pole. This follows
by an inversion, a translation and an inversion. The parameters
are compact after taking closure, and the denominators stay
uniformly away from zero. The same argument holds at any point
of $I$ with uniform constants.

We have $a_0|X|-C\le L(X)\le b_0|X|+C$ for constants
$0<a_0<b_0$. Also $L(f_w)$ agrees up to a bounded additive error
with the sum of the negative log one-letter scales evaluated at the
successive unread coded points. These facts give the asserted
exponent and its positivity. Subadditivity gives $\rw$, since
two successive maps determine their product. The sum
$Z_n(s)=\sum_{\cD_n}s_X^s$ is submultiplicative in $n$, so its
limiting logarithm per letter exists and is finite. For $t>s\ge0$
we have
\[
          -b_0(t-s)\le P(t)-P(s)\le-a_0(t-s).
\]
There are two letters with distinct attracting points. High powers
at a common length have disjoint images of $K$, so $P(0)>0$.
This proves existence and uniqueness of $s_*$. Replacing the letters
by all words of a fixed length $m$ multiplies $\chi,\rw,P$ by
$m$ and preserves $K,\mu,s_*$. Thus in the measure proof we can
require every letter to contract strictly on the enlarged $I$.

If $s>s_*$, $\sum_n Z_n(s)<\infty$. Stop a word the first time
$s_X\le r$ for $0<r<1$. The preceding scale exceeds $r$ and the
uniform distortion and one-letter lower bounds give $s_X\gtrsim r$.
The stopped images cover $K$, have diameter $O(r)$ and number at
most $O_s(r^{-s})$ when counted by distinct map at each length.
Thus $\overline{\dim}_{\rm B}K\le\min(d,s_*)$. The lower Hausdorff
bound suffices for all four dimensions by the general dimension
inequalities.

\subsection{The Lorentz group}

Use $V=\R^{d+1,1}$ with form
$\langle(x,a,b),(y,c,e)\rangle=x\cdot y-ae-bc$ for
$x,y\in\R^d$. The sphere is the projectivized null cone, with
finite $x$ represented by $(x,1,|x|^2/2)$ and infinity by
$(0,0,1)$. M\"obius maps have unique orthogonal lifts preserving
the future cone. For example translation by $t$ acts by
\[
       (x,a,b)\longmapsto
       (x+at,\ a,\ b+t\cdot x+a|t|^2/2),
\]
a positive dilation by $r$ acts by $(x,a,b)\mapsto(x,a/r,rb)$,
and inversion in the unit sphere uses $(x,a,b)\mapsto(x,2b,a/2)$.
Orthogonal transformations act in the first coordinate. These
generators give the assertion, since a lift fixing every null line
has scalar action there, and the pairings of distinct future null
vectors force all those positive scalars to be one. Orientation
preservation corresponds to determinant one. A generalized sphere
is the projective null cone of a subspace with one negative direction,
as seen by writing the equation of a hyperplane or sphere in these
coordinates and intersecting such equations.

\begin{lem}\label{sphere:lem:zar}
The orientation-preserving positive words are Zariski dense in
the special orthogonal group of the form, also after complexification
and after any fixed blocking. The set $K$ is Zariski dense in the
projective quadric. In the finite coordinate it is contained in no
proper algebraic subset of $\R^d$.
\end{lem}

\begin{proof}
Let $H$ be the real algebraic closure of the semigroup of all
positive words in the orthogonal group. This is a group. Indeed
left multiplication by a word maps the closed set into itself,
and the descending chain of its translates stabilizes, giving
equality. Thus the closure contains the group generated by the words
and is its closure. The same argument applies over $\C$.

Each positive word, in the decomposition given by its two fixed
null lines and their positive definite orthogonal complement, acts
by $\lambda,\lambda^{-1},R$ with $\lambda>1$ and $R$ orthogonal.
Its real algebraic closure of powers contains the entire positive
one-parameter group replacing $\lambda$ by any positive real and
$R$ by the identity. Indeed diagonalize $R$ over $\C$. A polynomial
in the matrix entries evaluated on the powers is an exponential sum
with bases $\lambda^j\omega$, $|\omega|=1$. Vandermonde separates
the coefficients of the distinct bases, and equal bases have equal
$j$. Grouping just by $j$ gives the claimed vanishing with all
angles set to zero.

Fix one such word, choose the corresponding future vectors $u,v$
with $\langle u,v\rangle=-1$, and put $E=\langle u,v\rangle^\perp$,
where the angle brackets in this expression denote the span.
Identify $x\wedge y$ with the skew endomorphism
$z\mapsto\langle x,z\rangle y-\langle y,z\rangle x$.
The Lie algebra $\mathfrak h$ of $H$ contains $A=u\wedge v$.
Splitting by the eigenvalues $0,1,-1$ of $\operatorname{ad}A$ gives
\[
 \mathfrak h=\R A\oplus\mathfrak k\oplus
                       u\wedge E_+\oplus v\wedge E_-,
 \qquad\mathfrak k\subset\mathfrak{so}(E),\quad E_\pm\subset E .
\]
In particular $\mathfrak k$ preserves $E_+$ and $E_-$. If just one
of these spaces is nonzero, the algebra has exactly one invariant
null line, since the only possibilities from $A$ are the lines
of $u,v$. The group normalizes its algebra, hence fixes this line.
If both spaces vanish, the group preserves the pair of lines.
No positive word can exchange the pair, as its square has the same
two fixed points as the word. Both alternatives contradict our
fixed point hypothesis.

For nonzero $E_+,E_-$, bracketing $u\wedge x$ with $v\wedge y$
gives $x\wedge y\in\mathfrak k$ after subtracting a multiple of
$A$ and adjusting the sign. Applying it to $x$ and $y$ yields
$E_+=E_-=E_0$ and $\mathfrak{so}(E_0)\subset\mathfrak k$.
Thus $\mathfrak h$ preserves $V_0=\operatorname{span}(u,v)+E_0$
and its positive definite orthogonal complement. The infinitesimal
dilation associated with every positive word belongs to
$\mathfrak h$ by the powers argument. Its two real nonzero
eigenvalues have eigenlines inside $V_0$, since on the complement
the operator is skew for a positive definite form. All attracting
points lie in the projective null cone of $V_0$. Density of these
points in $K$ forces $V_0=V$ by the span assumption.

We have the full orthogonal Lie algebra. Consequently the complex
Zariski closure contains the special orthogonal group, by equality
of Lie algebras and connectedness of this algebraic group. The
orientation-preserving words give its determinant-one part by
separating the two determinant values. The same conclusions hold
after blocking. Indeed the whole semigroup is covered by finitely
many translates of the blocked semigroup with the identity adjoined,
using the remainder of each word length. A finite union of lower
dimensional closed sets cannot contain the special orthogonal group.

Finally the algebraic closure of $K$ in the quadric is sent into
itself by each letter. By the same descending chain argument it
is invariant under their group and hence under its algebraic
closure. Transitivity on the projective null cone gives the claim,
and restricting to the affine chart proves the last assertion.
\end{proof}

\paragraph{Why a constant subspace test does not suffice.}
If $K$ is in a proper smallest generalized sphere, the tangent
spaces of that sphere give an invariant continuous field of nonzero
proper subspaces along $K$ when $K$ is infinite. Ruling out only a
single constant subspace in the chosen Euclidean coordinates is
weaker, even for free systems with no common fixed point on the sphere.

For an example in dimension three let $R$ be a quarter turn about
the first axis, $r\in(3/5,2/3)$ transcendental, $a=1/(1-r)$ and
$a<b<3$. On the open ball of radius $b$ use
\[
 f_\pm(x)=rRx\pm e_1,\qquad
 g_t(x)=r\frac{x+t e_1|x|^2}{1+2t x_1+t^2|x|^2}.
\]
Take $t>0$ sufficiently small and transcendental over $\mathbb Q(r)$.
The third map is a dilation following inversion, translation and
inversion. All three maps send the closed ball into its interior.
On the axis $g_t$ acts as $z\mapsto rz/(1+tz)$. It preserves
$[-a,a]$ into itself and the first two maps already cover that
interval, so the segment is the attractor. The only common fixed
point of the first two maps is infinity, moved by the third.
At $t=0$ all different spellings give different restrictions to
the axis by comparison of the polynomials in $r$ with digits
$-1,1,0$ and of the slopes $r^n$. The matrix equations for equality
of two fractional linear restrictions are polynomial in $t$ over
$\mathbb Q(r)$. Thus no equality holds for the chosen $t$.

Conjugate by inversion centered at $3e_2$. At the two fixed points
of the conjugated $f_\pm$ the derivatives are $r$ times quarter
turns with axes the two tangents of the image circle. These lines
are not parallel. Their directions before normalization are
$(9-a^2)e_1\pm6a e_2$ by differentiation. The only nonzero proper
invariant spaces of a quarter turn in three dimensions are its
axis and the perpendicular plane. Hence no constant subspace
works for both derivatives. The attractor has dimension one, while
the uniform law has $\rw=\log 3$ and $\chi$ arbitrarily close to
$-\log r$ for small $t$. The latter follows directly from the
uniform scale bounds on the segment, unchanged at the level of
rates by conjugation. Consequently the ambient formula would give
more than one. This holds also for the ambient set formula since
$P(1)>0$ by the same scale bounds.

\section{Information in the full derivative}\label{sphere:sec:derivative-law}

In the measure argument assume \eqref{cut:forward} for a
stationary law with all one-letter probabilities positive.
We use the uniform transfer estimate \eqref{cut:transfer}
after summing the tests for a single observation. We shall also
use \eqref{cut:tail} at deterministic prefix lengths. Here
$W_{i:j}=A_{i:j}$ denotes the word in positions $i,\ldots,j-1$.
Both estimates hold after blocking with the original spellings.

\subsection{A random derivative}

Use the geometric bounds of Section~\ref{sphere:sec:geom}, after fixed
blocking. Write $I$ for the fixed compact neighborhood of $K$.
Take the blocking long enough that every blocked letter maps $I$
into itself with Lipschitz constant less than one, and take all two-point and smoothness estimates on a slightly larger
compact neighborhood. We use $s_P=2^{-L(P)}=\sup_K\|DP\|$ for the
scale of a product $P$. We have
\[
 \sigma s_P\le s_{Pi}\le\rho s_P,\qquad
 |Px-Py|\asymp s_P|x-y|,\qquad 0<\sigma<\rho<1,
\]
adjusting the constants if necessary. The first lower bound follows
from uniform distortion and the one-letter lower bound.
All lengths here count blocked letters. The rates $\rw,\chi$ and
the source entropy rate are per block. The nonexistence of a common
fixed point persists since the blocked maps include the pure powers,
which have the same two fixed points as the corresponding generators.
When drawing a word we use the marginal of $p$ of that length.
Independence below is between separately drawn words.

We identify a linear similarity with its natural log scale and
orthogonal part. Set
\[
 \begin{aligned}
 \mathcal G&=\R\times O(d), & q&=1+d(d-1)/2,\\
 D_*P(x)&=\big(\ln\|DP(x)\|,O_P(x)\big),&
 O_P(x)&=DP(x)/\|DP(x)\|.
 \end{aligned}
\]
Multiplication adds the first coordinates and multiplies the second
coordinates in order. Give $\mathcal G$ the sum of the usual distance
on the line and the Frobenius distance on matrices. Both translations
and inversion are isometries. We use $[x]_N=\lfloor 2^N x\rfloor$
coordinatewise, including all matrix entries for $\mathcal G$, and
$H_N(X\mid A)=\HH([X]_N\mid A)$, in bits. Variables at distance
$O(2^{-N})$ have grid indices determining each other up to bounded
multiplicity. The same holds under uniformly bi-Lipschitz changes of
coordinates. In particular we may use local coordinates on $O(d)$
on small balls of a uniform radius, with the real coordinate of
$\mathcal G$ unrestricted. Such charts and their inverses have uniform
first and second derivative bounds, by group translation of a chart
at the identity. On a real coordinate interval of length $O(N)$ the
grid has at most $O((N+1)2^{qN})$ occupied indices.

\begin{prop}\label{sphere:prop:derivative-law}
For every $\varepsilon>0$ and all sufficiently large $N$, there is a law
on words $G$ of a fixed length $m\le C_\varepsilon N$, obtained
by cutting the original law into a bounded number of independent
pieces as in Section~\ref{cut:sc:cuts}, with a finite label
$\mathcal A$ depending on its letters such that
\[
           \inf_{y\in I} H_N(D_*G(y)\mid\mathcal A)
                                  \ge(q-\varepsilon)N.
\]
At any fixed label the union of the possible images $G(I)$ has
diameter at most $2^{-2N}$.
\end{prop}

The scalar and angular increments in \cite[Section~3]{CM} commute.
Here we will produce several perturbations in a single observation
by multiplying pairs of products in alternating order. The rotations
joining successive random blocks will be kept in their original
positions.

\subsection{A finite family of derivative ratios}

For a product $P$ let $p_P=P^{-1}\infty$ and
\[
               \pi_P(x)=\nabla\ln\|DP(x)\|
                         =\frac{2(p_P-x)}{|p_P-x|^2}
\]
with value zero when $p_P=\infty$. Let $\Lambda^-$ be the compact
set of limits of such poles along words of lengths tending to infinity.
It lies outside the domain and is forward invariant under each inverse
letter since $p_{Pi}=f_i^{-1}p_P$. Its Zariski closure in the
projective null cone is the whole cone. Indeed each inverse letter
maps the closure into itself, hence onto itself by stabilization of
the descending chain of its images. Apply the density from
Section~\ref{sphere:sec:geom} and transitivity on the sphere. Equivalently one
may use the complex projective quadric and its transitive special
orthogonal group. The same argument applied to $K$ and the positive
letters shows that no nonzero real polynomial on $\R^d$ vanishes
on $K$, by the rational chart on the quadric.

At every $x\in I$ the vectors $2(p-x)/|p-x|^2$ for $p\in\Lambda^-$
affinely span $\R^d$. An affine equation on these vectors would put
all the poles on a generalized sphere through $x$. By compactness of
$I$ choose finitely many poles witnessing the spanning condition with
a uniform lower bound. Approximating by long words and padding on the
left gives fixed words $L_0,\ldots,L_a$ of one common length such that
for every prefix $A$ and $x\in I$,
\begin{equation}\label{sphere:eq:derivative-frames}
 b_i(x)=\pi_{A L_0}(x)-\pi_{A L_i}(x),\qquad
                  \sum_{i=1}^a b_i(x)b_i(x)^{\mathsf T}\ge c\,{\rm Id}.
\end{equation}
Indeed the chain rule gives
$\pi_{AP}=\pi_P+DP^{\mathsf T}(\pi_A\circ P)$, so an arbitrary
left extension of a word $P$ changes its field by $O(\rho^{|P|})$.
All these estimates are uniform on a slightly enlarged neighborhood,
shrinking it if needed.

Write $H_i(x)=D(A L_i)(x)$ as a matrix and
$F_i(x)=H_0(x)H_i(x)^{-1}\in\mathcal G$. The $F_i$ have values in
a fixed compact set and uniform $C^2$ bounds. In fact the scales of
the $H_i$ are comparable to $s_A$, and the normalized maps have
uniform smooth bounds. For any smooth conformal map $U$,
\[
  (DU)^{-1}\partial_v DU
     =(\pi_U\cdot v){\rm Id}+v\pi_U^{\mathsf T}-\pi_U v^{\mathsf T}.
\]
To verify this, differentiating $(DU)^{\mathsf T} DU=\|DU\|^2{\rm Id}$
fixes the symmetric part. The remaining condition is symmetry in
$v,w$ after applying the displayed matrix to $w$, by symmetry of the
second derivative. The formula satisfies both, and the difference of
two solutions would give a trilinear form symmetric in its first
two and antisymmetric in its last two arguments, hence zero.
Consequently
\begin{equation}\label{sphere:eq:derivative-tangent}
  (\partial_v F_i)F_i^{-1}
   =\operatorname{Ad}(H_0)
        \big((b_i\cdot v){\rm Id}+v b_i^{\mathsf T}-b_i v^{\mathsf T}\big).
\end{equation}
These directions span $\R\oplus\mathfrak{so}(d)$ quantitatively.
Indeed conjugation by $H_0$ is orthogonal in the scalar and
Frobenius coordinates. Before conjugation the sum over $i$ of the
squared maximum pairings with $(c_0,Z)$ over unit $v$ equals
\[
       \sum_i |(c_0{\rm Id}+2Z)b_i|^2
                          \ge c(d c_0^2+4\|Z\|_{\rm F}^2).
\]
Thus for every unit functional one of the directions has absolute
evaluation bounded below uniformly. This uses all the available
ratios. Each individual ratio has at most $d$ input directions.

\subsection{Products with shared factors}

Fix $z_0\in K$. Choose $b_N=\lceil C_0 N\rceil$ large enough that
the images of $I$ at that length all have diameter at most $2^{-4N}$.
A block consists of
\[
               A\,L\,B\,R,
       \qquad |A|=|B|=|R|=b_N,\qquad |L|=|L_0|.
\]
Draw $A,L,B,R$ independently with their respective marginals,
and use independent copies for successive blocks. The environment
consists of the spellings of $A,L,R$. Give the
block the value $Z=D_*(A L B)(Rz_0)$. For any two successive blocks
$i,j$ insert the known factor
\[
                       K_{ij}=D_*R_i(A_j z_0).
\]
A string of $j$ blocks has value $Z_1 K_{12}Z_2\cdots K_{j-1,j}Z_j$.
For adjoining strings the connecting factor uses the last block of
the first string and the first block of the second. Write $*$ for
this concatenation of values, with environments understood.

For every $y\in I$ the actual derivative in $\mathcal G$ of this
string at $y$ differs from its value times $D_*R_j(y)$ on the right
by $O_j(2^{-4N})$. Indeed the true input to each $B$ is within
$2^{-4N}$ of $Rz_0$, and the true input to each nonterminal $R$
is within $2^{-4N}$ of the next $A$ applied to $z_0$. The uniform
distortion and smooth bounds give a uniform local Lipschitz constant
for $D_*P$ for any word $P$. The errors add by the invariant metric.

Let $h_j$ denote the level-$N$ entropy of a string value given all
its environments. For $k\ge j$,
\begin{equation}\label{sphere:eq:derivative-monotone}
          h_j-O(1)\le h_k\le qN+O_k(\log(N+1)).
\end{equation}
For the first inequality give the remaining string, leaving a known
right translation of the first $j$ blocks. For a single test block
prescribe $L=L_i$, and denote its value by $Z(i)$, using the same
$A,B,R$ for all choices. Then exactly
\[
                 Z(0)Z(i)^{-1}=F_i(BRz_0)
\]
with $A$ as in \eqref{sphere:eq:derivative-tangent}. The unknown derivative
of $B$ cancels.

We will show that for $0<\delta<1$ there is a constant
$c_\delta>0$ such that, for every fixed $j\ge1$ and all sufficiently
large $N$,
\begin{equation}\label{sphere:eq:derivative-growth}
        h_j\le(q-\delta)N
                 \quad\Longrightarrow\quad h_{4j}-h_j\ge c_\delta N .
\end{equation}
The threshold may depend on $j$, the gain does not.

Use independent strings of $j$ blocks with values
\[
      S_0,\ldots,S_q,\qquad C_1,\ldots,C_{q-1},
                   \qquad U_1,\ldots,U_q
\]
and $q$ independent test blocks. Let $\mathcal E$ record all the
string environments, and $A_i,R_i$ in the test blocks. Denote the
unrecorded test words by $\mathbf B=(B_1,\ldots,B_q)$.
For each fixed $\mathbf a=(a_1,\ldots,a_q)\in\{1,\ldots,a\}^q$
form $2q$ observations
\[
 \begin{aligned}
 O_1^+&=S_0*Z_1(0)*U_1,\\
 O_i^+&=C_{i-1}*S_{i-1}*Z_i(0)*U_i &&(2\le i\le q),\\
 O_i^-&=C_i*Z_i(a_i)*U_i &&(1\le i<q),\\
 O_q^-&=S_q*Z_q(a_q)*U_q .
 \end{aligned}
\]
Each marginal is a string of $2j+1$ or $3j+1$ blocks with one
specified $L$. For each possible $L$ its average conditional
entropy given $\mathcal E$ is at least $h_j-O(1)$, by leaving
only $U_i$ unknown. With $L$ sampled from its original law and
revealed, the average is at most $h_{4j}+O(1)$ by
\eqref{sphere:eq:derivative-monotone}. Since the prescribed spellings
have probabilities bounded below,
\[
          H_N(O_i^\pm\mid\mathcal E)
                  \le h_j+C(h_{4j}-h_j)+O(1).
\]

Now take the ordinary group product
$T_{\mathbf a}=\prod_{i=1}^q O_i^+(O_i^-)^{-1}$ in increasing order.
Put $x_i=B_iR_i z_0$ and write $F_{i,a_i}$ for the ratio from the
$i$-th test block. Direct cancellation gives
\begin{equation}\label{sphere:eq:derivative-alternating}
\begin{aligned}
 T_{\mathbf a}={}&S_0 K_{S_0,1} F_{1,a_1}(x_1)\\
   &{}\cdot\prod_{i=1}^{q-1}
       \left(K_{C_i,i}^{-1}K_{C_i,S_i}\,
              S_i K_{S_i,i+1} F_{i+1,a_{i+1}}(x_{i+1})\right)
                K_{S_q,q}^{-1} S_q^{-1}.
\end{aligned}
\end{equation}
In fact $U_i$ and its left connecting factor cancel within a
pair, and $C_i^{-1} C_i$ cancels across successive pairs. The
remaining connecting factors are fixed by $\mathcal E$, independently
of the choices in the tests.

Let $\mathcal O$ be the tuple of level-$N$ indices of all observations,
$\mathcal T=[T_{\mathbf a}]_N$ and $\mathbf S=(S_0,\ldots,S_q)$.
The indices $\mathcal O$ determine $\mathcal T$ up to $O_q(1)$
possibilities. Given also $\mathcal E,\mathbf S,\mathbf B$, they
recover, in order, the indices of
\[
                     U_1,C_1,U_2,C_2,\ldots,C_{q-1},U_q
\]
up to $O_q(1)$ possibilities. Use $O_1^+$ to recover $U_1$, then
$O_1^-$ to recover $C_1$, and continue through $O_q^+$. Inversion
and translations accumulate error at most $O_q(2^{-N})$. These
$2q-1$ hidden strings are independent given $\mathcal E,\mathbf S,\mathbf B$
alone, and $\mathcal T$ is determined by these data.
Hence
\[
 \begin{aligned}
 \HH(\mathcal O\mid\mathcal E,\mathcal T)
     &\ge\HH(\mathcal O\mid\mathcal E,\mathbf S,\mathbf B)
                                  \ge (2q-1)h_j-O_q(1),\\
 \HH(\mathcal T\mid\mathcal E)
     &\le\sum_{i,\pm} H_N(O_i^\pm\mid\mathcal E)-(2q-1)h_j+O_q(1)\\
     &\le h_j+C_q(h_{4j}-h_j)+O_q(1).
 \end{aligned}
\]
This is the entropy saving provided by the shared factors.

\subsection{An entropy gain in local coordinates}

Fix a small $\eta>0$. Enlarge $\mathcal E$ to $\mathcal F$
by recording separately the orthogonal part of each $S_i$ in
a fixed finite partition of diameter $\eta$. This costs
$O_{q,\eta}(1)$ bits. Given $\mathcal F=f$, the $S_i$ are still
independent, and the $B_i$ retain their independent word laws,
independently of the $S_i$. Put $r_f=H_N(S_0\mid\mathcal F=f)$. Then
\[
 h_j-O_{q,\eta}(1)\le \E r_{\mathcal F}\le h_j,\qquad
 D_{\mathbf a}(f,\mathbf b)
    :=\HH(\mathcal T\mid f,\mathbf B=\mathbf b)-r_f+C_q\ge0
\]
for a sufficiently large constant $C_q$. The last inequality
follows by giving all the $S_i$ except $S_0$, which leaves a
known right translation of $S_0$. Consequently for each fixed
$\mathbf a$,
\begin{equation}\label{sphere:eq:derivative-charges}
 \begin{aligned}
 &\MI(\mathbf B;\mathcal T\mid\mathcal F)
                  +\E D_{\mathbf a}(\mathcal F,\mathbf B)\\
 &\qquad=\HH(\mathcal T\mid\mathcal F)-\E r_{\mathcal F}+C_q
       \le C'_q(h_{4j}-h_j)+O_{q,\eta}(1).
 \end{aligned}
\end{equation}

Suppose $h_j\le(q-\delta)N$ and $h_{4j}-h_j<c_\delta N$,
where $c_\delta$ will be sufficiently small. With probability
at least $\delta/(2q-\delta)$ we have $r_f\le(q-\delta/2)N$.
Apply Markov's inequality to each nonnegative charge in
\eqref{sphere:eq:derivative-charges} and take the union over the finite
set of tuples $\mathbf a$. On a set of $(f,\mathbf b)$ of probability
at least $\delta/(4q)$ we obtain
\begin{equation}\label{sphere:eq:derivative-common}
  H_N(T_{\mathbf a}\mid f,\mathbf B=\mathbf b)
           \le(q-\delta/4)N \qquad\text{for every }\mathbf a .
\end{equation}
Only the threshold on $N$ in this argument depends on $\eta$.

Fix such a base point $(f,\mathbf b)$ and the associated
$x=(x_1,\ldots,x_q)$. Choose representatives of the coarse orthogonal
parts. In \eqref{sphere:eq:derivative-alternating} vary the $x_i$.
The derivative in variable $i$, translated on the right to the
identity, is the derivative in \eqref{sphere:eq:derivative-tangent}
conjugated by the product preceding $F_{i,a_i}$. Its dependence
on the $S_i$ is only through their orthogonal parts. It does not
depend on the later choices $a_{i+1},\ldots,a_q$. Successively
select $a_i$ and a unit input vector for the $i$-th variable to
give a column with component of magnitude at least a uniform
constant orthogonal to the preceding columns. This is possible
by \eqref{sphere:eq:derivative-frames}--\eqref{sphere:eq:derivative-tangent}.
The columns are uniformly bounded, so their smallest singular
value is bounded below.

Take a smooth chart $\Phi$ at the resulting representative orthogonal
part, keeping the full real coordinate. For small $\eta$ the actual
orthogonal parts lie in a smaller ball in this chart, with a fixed
margin. Write $X=\Phi(T_{\mathbf a}(x))$, random only through the
conditional law of $\mathbf S$ given $f$. There are fixed matrices
$A_i:\R^d\to\R^q$ such that
\begin{equation}\label{sphere:eq:derivative-chart}
 \Phi(T_{\mathbf a}(x+\Delta))=
       X+\sum_i A_i\Delta_i+O(\eta|\Delta|+|\Delta|^2).
\end{equation}
Use the derivatives at the representatives for $A_i$. The row of
blocks $[A_1,\ldots,A_q]$ has a uniformly bounded right inverse by
the column choice. The error follows from smoothness on compact
orthogonal factors and the uniform bounds on the ratios. The
unrecorded real coordinates of the $S_i$ only add translations.

We give the local information argument in detail because both the
tuple and the chart have so far been chosen at the base point.
By \eqref{sphere:eq:derivative-common}, $H_N(X)\le(q-\delta/5)N$.
For $r=2^{-u}$ let $\nu$ be the law of $X+U_r$, with independent
uniform noise on $[0,r]^q$. For at least $c_1 N$ levels
$1\le u\le N$ there is a coordinate vector $e$ such that
\begin{equation}\label{sphere:eq:derivative-tv}
                    \|\nu-\tau_{re}\nu\|_{\rm TV}\ge c_1
\end{equation}
where $\tau$ is translation and total variation is the supremum
over events. Indeed, for differential entropy in bits,
\[
 h(X+U_1)\ge0,\qquad h(X+U_{2^{-N}})\le H_N(X)+q-qN.
\]
The second inequality conditions on the input grid cell. Doubling
the box size adds $q$ independent fair bits of coordinate translations
by $r$. The increase of differential entropy is their information
in the output, at most the sum of the $q$ distances in
\eqref{sphere:eq:derivative-tv}. For each bit give all other bits, then
expose the common part of the two translated laws. Telescoping
proves the assertion with $c_1>0$ depending only on $q,\delta$.

For each of these levels stop every $B_i$ at the shortest prefix
$P_i$ with $s_{P_i}\le\beta r$, for a small fixed $\beta>0$.
Thus $\sigma\beta r\le s_{P_i}\le\beta r$. In each $P_iK$
choose $d+1$ points such that the matrix of edges from the first
has least singular value at least $c_2\beta r$. Indeed, upon
normalization by $s_{P_i}$ and translation, any limit of these
maps is a nondegenerate M\"obius map by Section~\ref{sphere:sec:geom}.
Its image of $K$ affinely spans $\R^d$, since otherwise $K$ lies
on a proper generalized sphere. Compactness gives uniformity.
Apply $A_i$ to the $d$ edges of the $i$-th set of points. The
resulting $qd$ vectors together have a right inverse of norm
$O(1/(\beta r))$. Express $re$ in these vectors and round each
coefficient to an integer. The sum of the absolute coefficients
is $O(1/\beta)$, and the remaining error is $O(\beta r)$.
Translating a box-smoothed law by this error costs $O(\beta)$
in total variation. By \eqref{sphere:eq:derivative-tv} and the triangle
inequality, some image edge $w$ satisfies
\[
                  \|\nu-\tau_w\nu\|_{\rm TV}\ge c_3\beta
\]
for a fixed $c_3>0$, taking $\beta$ sufficiently small.

Choose two vectors of continuation words, one for each endpoint
of that edge, keeping the selected points for the other variables
the same. A continuation of length $l_0$ following $P_i$ can
approximate any of the chosen points within $O(\rho^{l_0}\beta r)$
throughout the corresponding cylinder, by an address of its preimage.
For sufficiently large $l_0$ the two continuation events are
disjoint, by the edge length bound. We will keep atoms for which
every length-$l_0$ continuation of each $P_i$ has conditional
probability at least a fixed $\kappa>0$. On such atoms each
event has conditional probability at least $\kappa^q$. All stops
leave at least $l_0$ further letters for large $N$, by the choice of
$b_N$. Given the stopped prefixes, use the same conditional law of
$\mathbf S$ for these continuations and for the base point. By
\eqref{sphere:eq:derivative-chart}, in the two events the outputs in the
chart are coupled to two translates of $X$ differing by $w$, to
within
\[
          O\big(\eta\beta r+(\beta r)^2+\rho^{l_0}\beta r+2^{-N}\big)
\]
even if we use a representative of the observed group cell in
place of the actual value. Indeed all the inputs with those stopped
prefixes are within $O(\beta r)$ of the base inputs.

Take $\beta$ small, then $\eta$ small and $l_0$ large, and discard
a bounded number of final levels so that the displayed error after
box smoothing costs less than $c_3\beta/4$ in total variation.
For a group cell meeting the support use any group representative
in the cell, and define the chart output arbitrarily outside the
chart. This followed by independent box noise is a common
postprocessing of $\mathcal T$ for the two continuations. Their
conditional output laws have total variation distance at least
$c_3\beta/2$. By data processing, the triangle inequality and
Pinsker's inequality, the conditional information of the continuation
words in $\mathcal T$ is bounded below by a fixed positive constant.

We justify the loss at the continuation step. For a fixed
realization of $B_i$ each prefix of length $b$ can occur as the
stop for at most $O_\sigma(1)$ values of $u$, by the lower bound
on a one-letter scale change. Thus the sum over $u$ of probabilities
of bad stopped prefixes is at most $C_\sigma(b_N+1)\eta_0$, using
\eqref{cut:tail} with $a=l_0$ and exception probability $\eta_0$
at each deterministic $b$. Choose $\eta_0$ small enough that the
total over all $q$ words is less than $(\delta/(4q))c_1N/4$.
This fixes $\kappa$ after the number of useful levels and the
continuation length have been fixed. These choices do not depend
on $j$.

Fix $\mathbf a,u,f$ and mark each retained stopped prefix atom
which admits a base point giving the preceding test for this
tuple and level. Choose just one witnessing base point
per marked atom, for example the first in lexicographic order.
This fixes the chart, group representatives and continuation
events for the entire atom before applying the conditional test.
The observation always uses the original global grid. The sum
over $\mathbf a,u$ of the probabilities of the marked atoms,
averaged over $f$, is at least $c_4 N$ by \eqref{sphere:eq:derivative-common},
since each base point there supplies one tuple with at least
$c_1N-O(1)$ levels before the indicated loss.

Let $W_u$ be the vector of stopped prefixes and $J_u$ the vector of
their next $l_0$ letters. For a fixed integer $a_0$ with
$2^{-a_0}<\sigma^{l_0+1}$, $W_{u+a_0}$ determines $(W_u,J_u)$
by replaying the stops. In each residue class modulo $a_0$ the
chain rule thus gives, for each fixed $\mathbf a$,
\[
       \sum_{u\text{ in the class}}
               \MI(J_u;\mathcal T\mid\mathcal F,W_u)
                       \le\MI(\mathbf B;\mathcal T\mid\mathcal F).
\]
The last term of the sum may use $\mathbf B$ in place of the
next stopped prefixes. Summing over all tuples now gives
\[
             \sum_{\mathbf a}
                \MI(\mathbf B;[T_{\mathbf a}]_N\mid\mathcal F)
                                                \ge c_5 N .
\]
This contradicts \eqref{sphere:eq:derivative-charges} if $c_\delta$
was chosen sufficiently small, and proves
\eqref{sphere:eq:derivative-growth}.

\begin{proof}[Completion of the proof of Proposition~\ref{sphere:prop:derivative-law}]
Take $\delta=\varepsilon/2$, decreasing $\varepsilon$ if necessary.
Starting at $j=1$, replace $j$ by $4j$ a bounded number of times.
By \eqref{sphere:eq:derivative-monotone} and \eqref{sphere:eq:derivative-growth}
the threshold $(q-\delta)N$ must be reached. We may use the last
of a fixed number of iterations even if it is reached earlier,
at a cost of $O(1)$ bits. Take these blocks with their environments
as $\mathcal A$. Their total length is $O_\varepsilon(N)$ and
the number of cuts is bounded in terms of $\varepsilon$.
The actual derivative is recovered up to a known right translation
and a subgrid error, uniformly in $y$. The first $A$ already
localizes the entire image, proving the result.
\end{proof}

\begin{cor}\label{sphere:cor:derivative-flag}
For $0<\alpha<1$ and each $y\in I$, flag a realization if the
cell of $D_*G(y)$ has conditional probability given $\mathcal A$
greater than $2^{-(q-\alpha)N}$. Its probability is at most
\[
                \varepsilon/\alpha+O_{\varepsilon,\alpha}
                          \big(\log(N+1)/N\big)
\]
uniformly in $y$. For every fixed $y$ and label, on the unflagged
part the conditional subprobability of any level-$N$ cell of
\begin{equation}\label{sphere:eq:derivative-vector}
             \big(\ln\|DG(y)\|,O_G(y)^{-1}z\big),
                              \qquad z\in S^{d-1},
\end{equation}
is at most $C 2^{-(d-\alpha)N}$, simultaneously for all $z$.
The bound also holds up to a fixed factor if $z$ varies by
$O(2^{-2N})$ within the label.
\end{cor}
\begin{proof}
Split entropy according to the flag and use the upper bound
$O_\varepsilon((N+1)2^{qN})$ on the total number of cells.
For the second assertion, at most $C2^{(q-d)N}$ group cells are
needed over one output cell. Indeed the fibers of
$O\mapsto O^{-1}z$ are cosets of $O(d-1)$ of dimension $q-d$.
To see uniformity, rotate $z$ to a fixed axis and on finitely
many spherical caps complete the output vector to an orthogonal
frame by smooth Gram--Schmidt with denominators bounded below.
This gives bounded local product coordinates, and the log scale
already has the required precision. Sum the unflagged cell masses
without renormalizing. A change in $z$ as stated meets only a
bounded number of neighboring output cells.
\end{proof}

\section{Recovering the entropy of exact products}\label{sphere:sec:measure-proof}

\begin{thm}\label{sphere:thm:measure-proof}
Under the geometric hypotheses of Section~\ref{sphere:sec:geom}, for
every stationary law of positive one-letter probabilities satisfying
\eqref{cut:forward}, the projection $\mu$ is exact dimensional and
\[
                         \dim\mu=\min\{d,\rw/\chi\}.
\]
\end{thm}

Write $A_i$ for the letters, $Y_i$ for the point coded from
position $i$, $P_n$ for the product of $W_n$, $Y=Y_0$ and
$D=\dim\mu$. We may use fixed blocking as in
Section~\ref{sphere:sec:derivative-law}. By \cite[Theorem~2.8]{FH} we have
exact dimensionality with
\[
       s:=D\chi=\MI(A_0;Y_0)-\MI(A_0;Y_1).
\]
The ergodicity needed here was proved in Section~\ref{cut:sc:cuts}.
Use the two-sided process for the following calculation and its
one-sided marginal in the projection entropy formula. Then
\begin{equation}\label{sphere:eq:measure-start}
 \begin{gathered}
 H_v(Y)=Dv+o(v),\qquad L(P_n)=n\chi+o_{L^1}(n),\\
 \MI(W_n;Y)=ns+\MI(W_n;Y_n),\qquad
            \MI(W_n;A_{\ge n})=o(n).
 \end{gathered}
\end{equation}
For the first assertion the ratio of the mass of a ball of radius
$2\sqrt d\,2^{-v}$ about $Y$ to the mass of its grid cell has
bounded expectation by summing over neighboring cells. Thus the
normalized cell information tends to $D$ in probability. Above
any $t>d$ its tail is $O(2^{(d-t)v})$ by counting cells, giving
convergence in mean. The second follows from the ergodic theorem
and bounded distortion.

For the third assertion expand over the letters as in \cite{QB}.
Given the preceding letters the prefix can be inverted, whence
\[
 \begin{aligned}
 \MI(A_i;Y\mid W_i)
   &=\MI(A_i;Y_i\mid W_i)\\
   &=s-\MI(W_i;Y_i)+\MI(W_{i+1};Y_{i+1}).
 \end{aligned}
\]
Indeed given $A_i$, the variables $Y_i,Y_{i+1}$ determine each
other. Sum over $i$. For the last assertion, if $h$ is the symbol
entropy rate then $\HH(W_n\mid A_{\ge n})=nh$, by the reverse
chain rule and stationarity. Here
$\HH(A_0\mid A_{\ge1})=h$ by the reverse chain rule on finite
blocks and convergence of conditional probabilities. Thus the
information is $\HH(W_n)-nh=o(n)$. We do not need the information
between the two infinite halves to be finite.

Since $Y$ is determined by $P_n,Y_n$, we get
$ns\le\HH(P_n)$ by \eqref{sphere:eq:measure-start} and the chain rule.
Suppose $D<d$. We will prove $\HH(P_n)\le ns+o(n)$.
A report on a word is a finite-valued function of its letters. Its
accuracy is at most $r$ if at each value the possible maps have
diameter at most $r$ in the supremum norm on $I$. We first establish
the information bound for reports at any fixed exponential precision,
following \cite[Section~2]{CM}. We then refine one such report to
the exact product, using one observation for all comparisons as in
\cite{CM,QB}. Bounded polynomial degree after clearing denominators
will allow arbitrarily small differences to be tested directly.

\subsection{Reports at exponential precision}

Uniformly in integers $u\ge0$ we have
\begin{equation}\label{sphere:eq:measure-increments}
                    H_{u+l}(Y)-H_u(Y)\le Dl+o(l).
\end{equation}
For $b=\lfloor l/\chi\rfloor$ the information in $Y$ about
$W_b$ is $bs+o(l)$. Given $W_b$ and $[Y_b]_u$, the remaining grid
entropy at level $u+l$ is at most
$O(1)+d\,\E(l-L(P_b))_+=o(l)$ by \eqref{sphere:eq:measure-start}.
The marginal grid entropy $H_u(Y_b)=H_u(Y)$ bounds the cost of
giving $[Y_b]_u$ even after conditioning on $W_b$. For $r=2^{-j}$ and independent uniform noise
$U_r$ on $[0,r]^d$, differential entropy satisfies
\[
                       h(Y+U_r)=H_j(Y)-dj+O(1).
\]
For the upper bound give the input cell. For the lower bound its
ambiguity given the sum is bounded, and giving the input itself
leaves the entropy of the noise. The doubling argument leading to
\eqref{sphere:eq:derivative-tv}, telescoped over any sufficiently long
interval of fixed length using \eqref{sphere:eq:measure-increments}, gives
some level $j$ in that interval with
\begin{equation}\label{sphere:eq:measure-move}
    \|\mathcal L(Y+U_r)-\mathcal L(Y+U_r+re)\|_{\rm TV}\ge\gamma
\end{equation}
for a coordinate unit vector $e$ and fixed $\gamma>0$.

At such a sufficiently fine level, let $w_1,\ldots,w_d$ be uniformly
bounded Lipschitz vector fields near $K$, with uniformly bounded
inverse column matrix. Suppose
\[
            S_i x=x+\beta w_i(x)+O(\beta^2)
                        \quad(x\in K),\qquad 0<\beta\le c r .
\]
For $c$ small enough some $i$ admits a real test $G_i$ such that
\begin{equation}\label{sphere:eq:measure-local}
 \|G_i\|_\infty\le Cr,\qquad\operatorname{Lip}G_i\le C,\qquad
          |\E(G_i(S_i Y)-G_i(Y))|\ge c'\beta .
\end{equation}
Indeed average a $[0,1]$-valued witness to \eqref{sphere:eq:measure-move}
against the box and smooth once more at a sufficiently small fixed
fraction of $r$. The box average is $O(1/r)$-Lipschitz. The resulting
function $g$ satisfies $\E(g(Y)-g(Y+re))\ge\gamma/2$ and has first
two derivatives bounded by $C/r,C/r^2$. Put
\[
       H(x)=-\int_0^r g(x+te)\,\dd t,\qquad
       e=\sum_i a_i(x)w_i(x),\qquad G_i=a_iH .
\]
The coefficients are bounded and Lipschitz, and
$\partial_e H=g-g(\cdot+re)$. The sum of the mean changes of the
$G_i$ is at least $\beta\gamma/2-O(\beta^2/r+\beta r)$ by Taylor's
formula for $H$ and the bound $|H|\le r$. This proves
\eqref{sphere:eq:measure-local}. Real tests on subsets may always be
extended with their Lipschitz bound and truncated.

\begin{lem}\label{sphere:lem:measure-direction-table}
Let $\psi$ be a translation and scalar normalization of a product,
with uniform upper and lower two-point bounds, sending a fixed
neighborhood of $I$ into the ball of radius $1/2$ about zero. Let
$Q_0,Q_1$ be vector polynomials of fixed bounded degree, uniformly
bi-Lipschitz on the unit ball and with bounded coefficients. Suppose
\[
             c_0\le\|\Delta\|_{\rm coeff}\le1,\qquad
                     \Delta=2^u(Q_1-Q_0)
\]
in maximum coordinate norm. There is a fixed finite table of prefixes
such that for all sufficiently large $u$ one of them, $J$, admits
a real test $g_J$ satisfying
\begin{equation}\label{sphere:eq:measure-table}
 \begin{gathered}
 \|g_J\|_\infty\le C2^{-u},\qquad\operatorname{Lip}g_J\le C,\\
 |\E(g_J(Q_1\psi JY)-g_J(Q_0\psi JY))|\ge c'2^{-u}.
 \end{gathered}
\end{equation}
The table and constants depend only on the system and the fixed bounds.
\end{lem}

\begin{proof}
There is a point $x_0\in K$ with $|\Delta(\psi x_0)|$ uniformly
bounded below. Otherwise compactness of the coefficient and normalized
map families would give a nonzero polynomial vanishing on the image
of $K$ under a nondegenerate M\"obius map, contradicting Zariski
density. Choose a sufficiently long prefix $A$ of an address of $x_0$,
of a fixed length to be specified. We need $d$ prefixes of the form
$J_i=A W_i T$.

Put $A_*=(A-Az_0)/s_A$. For any possible $A_*$ or limit of these
normalizations, and any unit vector $v$, the family
\begin{equation}\label{sphere:eq:measure-rational}
                 \{[D(A_*W)(z_0)]^{-1}v: W\text{ a positive word}\}
\end{equation}
spans $\R^d$. A linear equation on these vectors is rational in
the Lorentz matrix of $W$, on the open set where the composite
$A_*W$ is finite at $z_0$. Clearing denominators for the composite
and using density, the equation holds for all orientation-preserving
M\"obius transformations there. In particular take
$W=A_*^{-1}R$ with $R$ an orthogonal map of the same orientation
as $A_*$. The vectors $R^{-1}v$ span the space. The normalized
maps form a compact family after taking limits, so a finite table
of words suffices in \eqref{sphere:eq:measure-rational}, with some $d$
columns having uniformly positive least singular value. The
derivative of $A_*$ is evaluated at $Wz_0$ and may depend on $W$.

Use this table with the direction of
\[
              v_0=[D(Q_0\psi)(Az_0)]^{-1}\Delta(\psi Az_0).
\]
For long enough $A$ this vector has modulus bounded above and
below. Choose the length of $A$ large and then a fixed $T$ sending
the enlarged neighborhood close to $z_0$, by an address of $z_0$.
With $T_i=Q_0\psi J_i$, $\widetilde T_i=Q_1\psi J_i$, consider
\[
           w_i(x)=s_{J_1}DT_i(x)^{-1}\Delta(\psi J_i x).
\]
The column matrix has uniformly bounded inverse throughout a
neighborhood of $K$. Indeed after removing the common left factor
$(s_{J_1}/s_A)DT(x)^{-1}$, which is uniformly bounded with bounded
inverse, the columns are arbitrarily close to
$[D(A_*W_i)(z_0)]^{-1}v_0$. The variation of $D(Q_0\psi)$ and of
$\Delta\circ\psi$ on the $A$-image is $O(s_A)$, and the normalized
$A_*W_i$ have uniform smooth bounds with uniformly invertible
derivatives near $z_0$. The fields are also uniformly Lipschitz.
Only finitely many prefixes have been used.

Set $\beta=2^{-u}/s_{J_1}$. For large $u$ we have
\[
          T_i^{-1}\widetilde T_i(x)
                     =x+\beta w_i(x)+O(\beta^2)
\]
on $K$ by the inverse function theorem with uniform margins.
Search a fixed number of levels below $\log(c/\beta)$ to obtain
\eqref{sphere:eq:measure-move} with $c_1r\le\beta\le cr$ for a fixed
$c_1>0$. Apply \eqref{sphere:eq:measure-local} and transfer the successful
test as $s_{J_1}G_i\circ T_i^{-1}$ on the image neighborhood.
Extension and truncation give \eqref{sphere:eq:measure-table}.
\end{proof}

\begin{prop}\label{sphere:prop:measure-exponential}
For each fixed $C>0$ there are reports of accuracy $2^{-Cn}$
on length-$n$ words with entropy at most $ns+o(n)$.
\end{prop}
\begin{proof}
Fix $0<\delta<1$. Write $P_n=GB$ with $B$ the final
$l=\lfloor\delta n\rfloor$ letters. Set
\[
 a=B z_0,\qquad b=C_0s_B,\qquad \psi=(B-a)/b,\qquad
 j=\lfloor L(G)\rfloor,\qquad \theta=b2^{-j},
              \qquad v=\lfloor G(a)/\theta\rfloor,
\]
using $C_0$ large for the normalization in
Lemma~\ref{sphere:lem:measure-direction-table}. Let $R$ give the spelling
of $B$ and $j,v$. For $Z=P_nY_n=Y$ and $r=\lfloor n\chi\rfloor$
we have $|Z-\theta v|=O(\theta)$ and
$\E|r+\log\theta|=o(n)$ by \eqref{sphere:eq:measure-start} and distortion.
Given $B,j$, the indices $v,[Z]_r$ each determine the other up to
$O(2^{d|r+\log\theta|})$ possibilities, and $j$ has $O(n)$ values.
Consequently
\[
          \HH(R)\le l\log|\Lambda|+ns+o(n),\qquad H_r(Z\mid R)=o(n).
\]
Take $m=\lceil(C+2)n\rceil$. The degree-$k$ Taylor polynomial $Q$
at zero of
\[
                      \frac{G(a+bt)-\theta v}{\theta}
\]
has error $O_k(b^k)$ through order one on the unit ball, since the
normalized $G$ have uniform smooth bounds on a fixed neighborhood.
Choose $k$ large enough for this to be $o(2^{-m})$. The $Q$ have
uniformly bounded coefficients and uniform two-point bounds above
and below on the unit ball. For the lower bound use the two-point
bound of the normalized map and the Lipschitz error on this convex
ball.

Write $X_*=Q(\psi Y_n)$. Its level-$m$ cell and that of
$(Z-\theta v)/\theta$ have bounded mutual ambiguity. Comparing
meshes conditionally on $R$ gives
\[
 \begin{aligned}
 H_m(X_*\mid R)
   &\le H_{r+m}(Z\mid R)+o(n)\\
   &\le H_r(Z\mid R)+H_{r+m}(Z)-H_r(Z)+o(n)
                                               \le Dm+o(n),\\
 H_m(X_*\mid Q,R)&\ge H_m(Y_n)-\MI(W_n;Y_n)-O(1)=Dm-o(n).
 \end{aligned}
\]
The last line uses the two-point bounds and
\eqref{sphere:eq:measure-start}. Thus $\MI(Q;[X_*]_m\mid R)=o(n)$ in
the actual process.

In the reference experiment keep the true marginal of $W_n$,
choose an independent spelling $J$ uniformly from any fixed
nonempty finite table, and use an independent $Y'$ of law $\mu$.
Replace $Y_n$ by $JY'$ in the formula for $X_*$. At each table
length this is bounded by a fixed multiple of the experiment
with two independent cuts, since every table entry has positive
cylinder mass. Apply \eqref{cut:transfer} before revealing $J$
and then give $J$ at bounded cost. In this experiment
\begin{equation}\label{sphere:eq:measure-small-information}
                  \MI(Q;[X_*]_m,J\mid R)=o(n).
\end{equation}
Here $Q$ has at most $|\Lambda|^n$ possibilities, and the joint
law of $Q,R$ is unchanged.

Suppose $H_m(Q\mid R)\ge\alpha m$ along a subsequence. Take $u$
uniform on $0,\ldots,m-e$ for a fixed $e$, and sample two
polynomials independently given $R,[Q]_u$ with the true conditional
law. For fixed sufficiently large $b_0$ and any fixed $e\ge b_0$
their coefficient distance is at least $2^{-u-b_0}$ with probability
bounded below. Indeed the level-$(u+b_0)$ child index has mean
conditional entropy at least $\alpha b_0-o(1)$ by telescoping.
Given an independent sibling, reveal a bit indicating whether some
indices differ by at least two. Off this event there are at most
$3^a$ possibilities, and in all at most $2^{a b_0}$, for coefficient
dimension $a$. This proves the claim. The upper distance is $2^{-u}$.

Use the reference experiment with the table for $c_0=2^{-b_0}$. Bounded $u$ have vanishing probability. Thus on
a positive proportion of samples and prefixes $J$ we have the
test \eqref{sphere:eq:measure-table}. Replacing each sample by its entire
conditional law in its level-$(u+e)$ child and rounding outputs
at level $m$ changes its expectation by $O_k(2^{-u-e})$.
With $e$ sufficiently large after fixing the test constants, the
two conditional output laws given the children and the same $R,J$
have total variation distance bounded below, by the supremum bound
on the test. But by the chain rule in residue classes modulo $e$,
\[
 \sum_{u=0}^{m-e}\MI([Q]_{u+e};[X_*]_m,J\mid R,[Q]_u)
                       \le e\MI(Q;[X_*]_m,J\mid R).
\]
By \eqref{sphere:eq:measure-small-information}, independence of $J$ and
Pinsker's inequality the mean total variation distance from child
to parent given $R,J$ tends to zero, for either sample. This is
a contradiction. Hence $H_m(Q\mid R)=o(n)$ and $(R,[Q]_m)$
reports the whole map to within $O_k(2^{-m})$. Minimize the entropy
among reports of the required accuracy, then let $\delta$ decrease
to zero.
\end{proof}

\subsection{Simultaneous localization of all differences}

Translate coordinates so that $0\in K$. Each product $P$ has
component functions with numerator of degree at most two and
denominator
\[
           Q_P(x)=1-2p_P\cdot x/|p_P|^2+|x|^2/|p_P|^2
\]
with $Q_P=1$ for a pole at infinity. These denominators are uniformly
bounded above and below, with bounded derivatives, on a fixed
neighborhood of $I$. For $F=P-P'\ne0$, the vector $Q_P Q_{P'}F$
is polynomial of degree at most four. By equivalence of norms on
this polynomial space some component has norm comparable to
$\|F\|_I$, and the $C^1$ norm of $F$ on the enlarged compact
neighborhood is at most $C\|F\|_I$.

\begin{lem}\label{sphere:lem:loc-ac}
For some $C_0,C_1>0$ and every large $N$, a word $H$ of length
$\lceil C_0N\rceil$ with its original marginal has probability
at least $1/2$ of satisfying, simultaneously for all nonzero
differences of products of lengths at most $N$,
\begin{equation}\label{sphere:eq:measure-localize}
 \begin{gathered}
 |F(H(0))|\ge 2^{-C_1N}\|F\|_I,\qquad
 |F(Hx)|\asymp |F(H(0))|,\qquad
                 \|D(F\circ H)(x)\|\le C|F(H(0))|
 \end{gathered}
\end{equation}
throughout a fixed neighborhood of $I$.
\end{lem}

\begin{proof}
Let $f$ be a nonzero real polynomial of degree at most four.
For every prefix $U$ the polynomial $Q_U^4(f\circ U)$ has degree
at most eight. On this finite-dimensional space the supremum on
$K$ is a norm by Zariski density. Thus
$\|f\circ U\|_K\gtrsim\|f\circ U\|_I$, and division by the latter
norm gives a uniformly Lipschitz family on $K$. In particular one
continuation $v$ of fixed length $a$, depending on $f,U$, gives
\[
              \inf_{x\in K}|f(Uv x)|\ge c\|f\circ U\|_I .
\]
The image $U(I)$ contains a ball of radius $c'\sigma^{|U|}$ by
the two-point lower bound applied about an interior point.
Translation and dilation of coefficients on that ball give
$\|f\circ U\|_I\gtrsim\sigma^{4|U|}\|f\|_I$.

Use $b=\lceil C_2N\rceil$ successive trials of length $a$. Call a
prefix just before a trial good if every length-$a$ continuation
has conditional probability at least $\kappa$ there. By
\eqref{cut:tail}, taking $\kappa$ sufficiently small, with
probability at least $3/4$ at least $b/2$ trials have good
prefixes. Indeed the expected number of bad prefixes is at most
$b/8$. This event is the same for all polynomials. For a fixed
$f$ the probability that it occurs but all the indicated
continuations $v$ are missed is at most $(1-\kappa)^{b/2}$.
To see this, multiply the indicator of no success so far by
$(1-\kappa)$ to the negative number of good trials so far.
Its expectation cannot increase at any step, by conditioning on
the preceding letters.

Use one polynomial component as above for each difference $F$.
There are at most exponentially many in $N$. Taking $C_2$ large
makes the union of the last exceptional events have probability
at most $1/4$. A success gives the required lower bound on the
entire corresponding cylinder in $K$, with a fixed $C_1$ chosen
after $C_2$. Finally take $C_0$ sufficiently large compared to
$C_1,aC_2$. Then $H(0)$ lies in each successful cylinder, while
the diameter and derivative of $H$ are small enough that the
$C^1$ bound for $F$ gives the other estimates. The argument
uses no lower bound on $\|F\|_I$ itself.
\end{proof}

\subsection{A single exact observation}

Let $N=n$, $W=W_n$, and $P=P_n$. We work for now in a reference
experiment. Draw $W,H$ with their original marginals, independently.
Let $Y'$ have law $\mu$ independently, and in this subsection
write $Y$ for this independent point. We will also draw the word
$G$ from Proposition~\ref{sphere:prop:derivative-law} independently.

Fix $D<D_1<d$. By \eqref{sphere:eq:measure-increments}, uniformly in
$u\ge0$ and large $L$, there is a set $E_{u,L}\subset K$ of mass
at least $b_0>0$ meeting at most $2^{D_1 L}$ level-$(u+L)$
cells in each level-$u$ cell. Indeed keep children of conditional
mass at least $2^{-D_1 L}$ and use Markov's inequality on their
conditional information.

Choose $\tau,\alpha>0$ with $D_1+d\tau+\alpha<d$ and
$\varepsilon>0$ with $\varepsilon/\alpha<b_0/4$. Take
$L=\lceil C_3N\rceil$ and use Proposition~\ref{sphere:prop:derivative-law}
at scale $L$ with this $\varepsilon$ to sample $G,\mathcal A$
with these independent choices. Put $m=|G|=O_\varepsilon(L)$.
The observation gives the spellings $H,G$, the label $\mathcal A$,
the single bit from Corollary~\ref{sphere:cor:derivative-flag} at
$y=Y$ and the exact point
\[
                            Z=P H G Y .
\]
The same bit will be used in every test below.

Fix a good $H$ from \eqref{sphere:eq:measure-localize} and a report value
$R$ at which the scales $s_P$ are comparable. For a representative
$P_*$ set
\[
                a_*=s_{P_*}s_H,\qquad x_P=P(H(0))/a_* .
\]
We have $a_*\ge 2^{-CN}$ and $\|D(PH)(x)\|\asymp a_*$
throughout the neighborhood for each candidate. Let
$j\ge C_4(m+L)$, with $C_4$ large. Put
$v=\lfloor L(G)\rfloor$, $u=j-v\ge2L$, $r=2^{-u}$.
Accept a proposed product $P'$ if the flag is off and
$Z\in P'HG(E_{u,L})$. Under the true product
$P=P'$ the acceptance probability is at least $b_0/2$ for large
$N$, since $v$ is fixed before drawing $Y$, and the heavy flag
costs less than $b_0/2$ on average. The tests are measurable since the point maps are homeomorphisms
onto their images and the grid sets are Borel.

For a false proposal suppose
\begin{equation}\label{sphere:eq:measure-split}
                  2^{-j-\tau L}\le |x_P-x_{P'}|\le 2^{-j}.
\end{equation}
Fix $Y=y$ and form
\[
                V(z)=[D(P'H)(z)]^{-1}(P-P')(Hz).
\]
By \eqref{sphere:eq:measure-localize} its norm is everywhere comparable
to $|x_P-x_{P'}|$, and $\|DV\|\le C|x_P-x_{P'}|$ by the uniform
smooth bounds for normalized products. On acceptance there is
$y'\in E_{u,L}$ with
$P'HG y'=P H G y$. The two-point bound for $P'HG$ first gives
$|y'-y|\asymp |x_P-x_{P'}|/s_G$. Taylor expansion of this
product at $y$, with second derivative bounded by $C a_*s_G$ on
the short segment, now gives
\begin{equation}\label{sphere:eq:measure-vector}
 \begin{gathered}
 y'-y=DG(y)^{-1}V(Gy)
          +O\big(r|DG(y)^{-1}V(Gy)|\big),\\
                         c r2^{-\tau L}\le |y'-y|\le C r .
 \end{gathered}
\end{equation}

For fixed $v,y$ the possible $y'$ are covered by at most
$C2^{D_1L}$ grid cells of side $r2^{-L}$. Each such cell gives
uncertainty $O(2^{-(1-\tau)L})$ in the natural log length and the
unit direction of $y'-y$. Given $y,\mathcal A$, the possible
$Gy$ are within $2^{-2L}$, so the log length and unit direction
of $V(Gy)$ vary by only $O(2^{-2L})$. For each label choose one
representative direction $z$. By \eqref{sphere:eq:measure-vector}, for
each candidate cell the output in \eqref{sphere:eq:derivative-vector}
lies in a ball of radius $C2^{-(1-\tau)L}$ in $\R\times S^{d-1}$.
This meets at most $C2^{d\tau L}$ level-$L$ cells by the same
local charts used in Corollary~\ref{sphere:cor:derivative-flag}. Take
the union over the $O(m+1)$ possible $v$ before using conditional
probabilities, without conditioning on $v$. The probability of
false acceptance is thus at most
\[
          C(m+1)2^{(D_1+d\tau+\alpha-d)L}\le 2^{-\gamma L}
\]
for a fixed $\gamma>0$. The same flag controls every comparison,
even though the direction $z$ may depend on the two products.

\subsection{The tree of tests}

\begin{proof}[Completion of the proof of Theorem~\ref{sphere:thm:measure-proof}]
Write $M_0=|\Lambda|$, $\lambda=1+\log M_0$. Fix $C_3$ so large that
\[
       \tau L\ge 2+N\log M_0+\log d,\qquad
                         M_0^N 2^{-\gamma L}\le 2^{-\lambda N}.
\]
Use the report $R$ of Proposition~\ref{sphere:prop:measure-exponential}
with a sufficiently large fixed exponent. Give also
$\lfloor L(P)\rfloor$, a bit indicating whether the word mass is
less than $2^{-\lambda N}$, and the full word in that case. This
costs $O(\log(N+1))$ bits in mean, as the total mass of these
words is at most $2^{-N}$. We still have
$\HH(R)\le ns+o(n)$ and the scales are comparable on each value.
The exponent is chosen after bounding $m/N$ so that each set of
coordinates $x_P$ at fixed $H,R$ has diameter at most
$2^{-C_4(m+L)-1}$. This uses $a_*\ge 2^{-CN}$ uniformly and
will also permit the inversion below.

For good $H$ and fixed $R$, form a tree on the coordinates $x_P$.
All distinct products have different coordinates by
\eqref{sphere:eq:measure-localize}. At a node of positive diameter $r'$
sort by a coordinate of greatest range and split at its largest
gap. This gap is at least $r'/(\sqrt d M_0^N)$. Hence all pairs
across the split satisfy \eqref{sphere:eq:measure-split} with
$j=\lfloor-\log r'\rfloor$. There is no upper restriction on $j$.
Continue all the way to individual products.

Test the union of proposals in the child with smaller conditional
probability $p'\le1/2$ at that node. This probability is at least
$2^{-\lambda N}$ since rare words were reported separately and
$H$ is independent of the target in the reference experiment.
The acceptance probabilities $a',b'$ on the smaller and larger
children satisfy $a'\ge b_0/2$, $b'\le2^{-\lambda N}$ by the
union bound on false proposals. The test gives at least a fixed
multiple of the binary entropy of $p'$ in information about the
child. Indeed the total acceptance probability is at most $2p'$.
The binary relative entropy contribution of the smaller child
alone is at least $p'((b_0/2)\log(1/(2p'))-1)$, sufficient for
small $p'$. For $p'$ bounded away from zero use Pinsker's
inequality and the fixed separation of $a',b'$ for large $N$.

Put $J=HG$ including both spellings. The full observation determines
every test given its node, $R,H$. Summing the information by the
chain rule down the tree, then averaging over good $H$ and $R$,
gives
\begin{equation}\label{sphere:eq:measure-tree}
 \tfrac12\HH(P\mid R)\le
                 C\MI_{\rm ref}(W;J,Z\mid R)+O(1).
\end{equation}
Indeed given $R,H$ the successive children encode $P$ on every
good $H$. The conditional law of $W$ given $R$ is unchanged by
fixing $H$, and at least half the choices of $H$ are good.
The other choices have nonnegative information. The flag is removed
only after the sum, costing at most one bit, and $\mathcal A$ is a
function of $G$. The left side uses only the actual word marginal.

We now show $\MI_p(W;J,Z\mid R)=o(n)$ for the actual process,
where $Z=Y_0$, $J$ is the spelling of the next $m'=O(n)$ letters
and the input after $J$ is $Y_{n+m'}$. By \eqref{sphere:eq:measure-start},
\[
 \begin{aligned}
 \MI_p(W;J,Z\mid R)
   &=\MI_p(W;J\mid R)+\MI_p(W,J;Z)
                  -\MI_p(R;Z)-\MI_p(J;Z\mid R)\\
   &\le(n+m')s-\MI_p(R;Z)-\MI_p(J;Z\mid R)+o(n).
 \end{aligned}
\]
Here $\MI_p(W;J\mid R)\le\MI_p(W;J)=o(n)$ since $R$ is a
function of $W$. We have $\MI_p(R;Z)\ge ns-o(n)$ since the first report
locates $Z$ to a region of diameter $O(s_P)$ and hence
$H_{\lfloor n\chi\rfloor}(Z\mid R)=o(n)$ by scale concentration.
Also $R,Z$ locate $Y_n$ to within $O(2^{-m'\chi})$. Indeed
two compatible inputs have images under one representative
within twice the report accuracy. Apply the lower two-point
bound and take the accuracy exponent sufficiently large. Therefore
\[
 \begin{aligned}
 \MI_p(J;Z\mid R)
 &\ge\MI_p(J;[Y_n]_{\lfloor m'\chi\rfloor})-\MI_p(J;R)-O(1)\\
 &\ge m's-o(n)
 \end{aligned}
\]
by stationarity and the same scale estimate given $J$.
This proves the required information bound. By
\eqref{cut:transfer} it holds also in the reference experiment,
whose number of cuts is bounded independently of $n$. Consequently
\eqref{sphere:eq:measure-tree} gives $\HH(P\mid R)=o(n)$.
Together with the report cost this proves the theorem.
\end{proof}

\section{A free code on all lengths}\label{sphere:sec:free-code}

Return to the original alphabet, before blocking. For each distinct
map $X\in\cD_n$ fix one spelling of length $n$. We keep the length
tag even when a map has spellings of several lengths.

\begin{thm}\label{sphere:thm:free-code}
Under the hypotheses of Section~\ref{sphere:sec:geom} there are words
$A_{n,X},B_{n,X}$ in the original alphabet such that the maps
\[
         Y_{n,X}=A_{n,X}X B_{n,X},
             \qquad n\ge1,\quad X\in\cD_n,
\]
are orientation preserving and freely generate on the indicated
pairs. In other words the map from finite ordered lists of pairs
to products of the $Y_{n,X}$ is injective. At each level $n$ all
these words have one length $n+e_n$, where $e_n=O(\log(n+2))$.
When the level has at least two symbols, two of its coded maps
can be required to have disjoint images of $K$ and together to
generate a Zariski dense semigroup in the special orthogonal group
of the Lorentz form.
\end{thm}

We use two finite lists of absolute values as in
\cite[Section~14]{DP} and the common cones and length coding of
\cite[Section~5]{RC}. The higher dimensional step is to control
a quotient using several planes at once. We will need a plane for
each unbounded gap in the list of expansion factors. In even matrix
size we also have to distinguish the two summands of the middle
exterior power.

Put $D=d+2\ge5$ within this section, and write $G$ for the special
orthogonal group of the Lorentz form over an algebraically closed
field of characteristic zero. Use a rational form and the
future-cone-preserving lifts in the physical representation.
Let $\Gamma$ consist of the orientation-preserving positive
words, with their spellings. We write a word also for its matrix.
These matrices are Zariski dense in $G$ by Section~\ref{sphere:sec:geom}.
An identity of the original maps gives equality of their lifts.
In the quotient tests even equality up to sign will suffice.

\subsection{A quotient estimate using partial flags}

A place below consists of a homomorphism on the ring of matrix
entries and an absolute value on an algebraically closed field
containing its image. We use the usual absolute value on $\C$ or
a real-valued non-Archimedean absolute value. At one place choose
a fixed basis making the bilinear form standard. Norms on vectors
and matrices are maximum entry norms in fixed bases. Set
\[
 M_k(X)=\|\wedge^k X\|,\qquad r_k(X)=\frac{M_k(X)}{M_{k-1}(X)},
 \qquad g_k(X)=\frac{M_k(X)^2}{M_{k-1}(X)M_{k+1}(X)},
\]
where $M_0=M_D=1$ and $1\le k<D$ for $g_k$. Up to uniform
factors, $r_k$ is the $k$-th diagonal modulus in decreasing order
after diagonalizing by left and right basis changes bounded together
with their inverses. Over $\C$ use singular value decomposition.
In the non-Archimedean case use a largest entry in absolute value
as pivot, clearing its row and column and repeating in the smaller
matrix. The elementary operations and their inverses have entries
of absolute value at most one, and the successive pivot moduli
are nonincreasing. In particular
\begin{equation}\label{sphere:eq:code-gap}
 g_k(X)\gtrsim1,\qquad
 \frac{\|\wedge^2(\wedge^k X)\|}{M_k(X)^2}\asymp\frac1{g_k(X)}.
\end{equation}
Indeed the two largest moduli in the $k$-th exterior power of
a diagonal matrix come from the first $k$ diagonal entries and
from replacing entry $k$ by entry $k+1$. We use the set of cuts
\[
        \mathcal I=\{1\le k<D:\ \sup_{X\in\Gamma}g_k(X)=\infty\},
\]
which can vary from place to place.

\begin{lem}\label{sphere:lem:code-quotient}
Suppose $X,X'\in\Gamma$ have comparable $M_k$ for every $k$.
Suppose they admit input flags $(U_k)_{k\in\mathcal I}$ and
$(U'_k)_{k\in\mathcal I}$ of the indicated dimensions with
\[
 \begin{gathered}
 XU_k=X'U'_k,\qquad
 \|(\wedge^k X)u_k\|\gtrsim M_k(X)\|u_k\|,\qquad
 \|(\wedge^k X')u'_k\|\gtrsim M_k(X')\|u'_k\|,
 \end{gathered}
\]
where $u_k,u'_k$ represent the corresponding Pl\"ucker lines.
Then $\|(X')^{-1}X\|\lesssim1$ uniformly in the words. The assertion
also holds for words multiplied on either side by matrices from
fixed finite subsets of $G$.
\end{lem}

\begin{proof}
We prove a slightly stronger assertion. At each designated cut
it suffices to have a common nonzero output
\[
       z=(\wedge^k X)x=(\wedge^k X')x',\qquad
       M_k(X)\|x\|+M_k(X')\|x'\|\lesssim\|z\|.
\]
The vectors may be arbitrary alternating tensors, chosen
independently at the different cuts. The hypotheses in the lemma
give such tensors by rescaling the Pl\"ucker representatives.
Include $D$ as a last cut, where the condition is automatic.
All omitted gaps are bounded above, also after multiplication
by the indicated fixed matrices.

Take $v$ with $\|v\|\le1$. We write $Xv$ as a sum of vectors
having bounded preimages under both matrices. At step $k$ the
remainder $r$ satisfies
\[
             \|X^{-1}r\|\lesssim 1,\qquad
             \|r\|\lesssim r_k(X).
\]
This holds initially for $r=Xv$. At an omitted cut keep $r$,
since $r_k(X)/r_{k+1}(X)=g_k(X)$ is bounded.

At a designated cut normalize $z$ by a largest coordinate and
take the corresponding coordinate $k$-form $\omega$, so
$\omega(z)=1$. Define the correction $b$ by
\[
              \ell(b)=(\ell\wedge\iota_r\omega)(z)
\]
for each linear form $\ell$, with $\iota_r$ inserting $r$
as first argument. For $Y=X,X'$ put $x_Y=(\wedge^k Y)^{-1}z$.
Pulling the forms back by $Y$ gives
\[
 \ell(Y^{-1}b)=
 \bigl(\ell\wedge(\wedge^{k-1}Y)^*(\iota_r\omega)\bigr)(x_Y).
\]
Thus $\|Y^{-1}b\|\lesssim M_{k-1}(Y)\|r\|/M_k(Y)\lesssim1$,
using comparability at both orders. Moreover
\[
    \ell(r-b)=(\ell\wedge\omega)(r\wedge z),\qquad
    r\wedge z=(\wedge^{k+1}X)(X^{-1}r\wedge x).
\]
The new remainder $r-b$ has bounded $X$-preimage and size
$O(M_{k+1}(X)/M_k(X))$ for $k<D$. It vanishes at $k=D$.
The sum of at most $D$ corrections has bounded $X'$-preimage,
as required. Only estimates for minors in fixed bases entered
the argument.
\end{proof}
\subsection{Simultaneous choices at finitely many places}

Consider a finite list of places at each of which $\Gamma$ is
Zariski dense in $G$. We will choose auxiliary words from a
subsemigroup $\Delta\subseteq\Gamma$ with the following property.
There is a fixed finite list of pairs $D_i,E_i$ of words in
$\Gamma$, allowing the empty word, such that
\begin{equation}\label{sphere:eq:code-cover}
          \text{for every }X\in\Gamma\text{ some }D_i X E_i
                                         \text{ belongs to }\Delta .
\end{equation}
In particular $\Delta$ is Zariski dense at each such place.
Indeed $\Gamma$ is covered by the finite union of
$D_i^{-1}\Delta E_i^{-1}$ and $G$ is irreducible. The unbounded
gaps on $\Delta$ are exactly those on $\Gamma$, by comparability
of the exterior norms under these multiplications. Both conclusions
continue to hold at any subsequently introduced place with dense
$\Gamma$. We start with $\Delta=\Gamma$.

We may impose simultaneously finitely many nonempty Zariski open
conditions in $G^t$ at the different places on a tuple of $t$
independent words of $\Delta$. To see this, embed the finitely
generated fields of coefficients, including the entries of the
original generators and all fixed data of the conditions, into
one algebraically closed field of characteristic zero. Density is
preserved by scalar extension, as is seen by expanding polynomial
coefficients in a basis over the smaller field. The joint Zariski
closure of the word images in the product of the groups is a
group. Indeed left multiplication by a member sends the closure
into itself and hence onto itself by the descending chain condition
for closed sets. Each component projects densely to every factor.
The components are translates of the identity component, and
finitely many translates of a proper closed subset cannot cover
a dense subset of the irreducible factor. The same applies to
independent word variables by taking products. Thus the required
open conditions intersect on every component and are attained
by some word tuple. Absolute values enter afterwards, separately
in each field.

In an orthonormal basis the exterior representation $\wedge^k$
for $1\le k<D$, $2k\ne D$, spans its full matrix space. For
$D=2m$, $\wedge^m$ splits into the two eigenspaces $V_+,V_-$ of
the Hodge star, with eigenvalues $\pm1$ or $\pm\sqrt{-1}$. Here
we use the bilinear form and a fixed unit volume form, so the star
is linear. Each restriction $\rho_\pm$ spans its full matrix
space. For a direct proof take the group of even coordinate sign
changes. Two index sets give the same character precisely when
equal or complementary. At fixed degree the only coincidence is
therefore at the middle degree. In either star summand a complementary
pair contributes one line, since the star interchanges the two
basis vectors up to sign. Character averages give all the individual
line projections. Determinant-one signed permutations act transitively
on those lines, giving all matrix units between them by composition.
The linear span is an algebra, proving the assertions, including
irreducibility. All calculations take place in characteristic zero.

We use the following two consequences for any fixed finite list of
these representations $\rho$, possibly at different places. First,
for a fixed $t$ there is a finite table of tuples $B_1,\ldots,B_t$
of words of $\Delta$ such that for arbitrary words $Z_1,\ldots,Z_t$
in $\Gamma$ one row satisfies all the bounds
\begin{equation}\label{sphere:eq:code-bridges}
 \left|\operatorname{tr}
       \prod_{i=1}^t\big(\rho(Z_i)\rho(B_i)\big)\right|
                          \ge c\prod_{i=1}^t\|\rho(Z_i)\|.
\end{equation}
Second, given a nonzero vector $u$ and covector $\ell$ in each
test representation there is a finite table of pairs $a,b\in\Delta$
such that for each $X\in\Gamma$ one row satisfies simultaneously
\begin{equation}\label{sphere:eq:code-sandwich}
                 |\ell\,\rho(bXa)u|\ge c\|\rho(X)\|.
\end{equation}
Constants can depend on the tests and the places.

Indeed the trace in \eqref{sphere:eq:code-bridges}, as a multilinear form
on $t$ matrix arguments $T_i=\rho(Z_i)$, ranges over a spanning
set of the full tensor dual as the bridges vary. By multilinearity
in the bridges we can insert the matrix units $E_{b_i,a_{i+1}}$
with $a_{t+1}=a_1$. The resulting trace is exactly
$\prod_i(T_i)_{a_i b_i}$. In \eqref{sphere:eq:code-sandwich} the analogous
span of the matrix dual follows by varying the two outer factors.
Write $h_j$ for the dual dimension for test $j$. Choose
$1+\sum_j(h_j-1)$ rows so that for each $j$ any $h_j$ rows
give a basis in that test. These are finitely many simultaneous
nonempty open conditions by the span just proved. The finitely
many inverse basis matrices give a positive uniform lower bound
on the maximum evaluation in any such basis on a tensor of norm
one, or equivalently a bound relative to the tensor norm.
At most $h_j-1$ rows can fail each test, proving both claims.
This argument uses no compactness of a valued-field unit ball.
\subsection{The middle exterior power and a common flag}

At each place we will construct projective balls at a subset
$\mathcal I_0$ of the cuts. It equals $\mathcal I$ with just
one possible deletion. If $D=2m$ and $m-1,m$ both belong to
$\mathcal I$, delete $m$. We will recover the missing plane by
one of two canonical extensions of the $(m-1)$-plane.

Suppose first that $D=2m$, $m\in\mathcal I$ and
$m-1\notin\mathcal I$. There is one fixed sign at this place
such that
\begin{equation}\label{sphere:eq:code-star}
              \|\rho_\epsilon(X)\|\gtrsim M_m(X)
                              \qquad(X\in\Gamma).
\end{equation}
Otherwise take sequences $X,Y$ along which
$\|\rho_+(X)\|/M_m(X)$ and $\|\rho_-(Y)\|/M_m(Y)$ both tend to
zero. By \eqref{sphere:eq:code-bridges} for $\wedge^{m-1}$ choose
$W=XbYc$ with $b,c$ in a fixed finite table and
$M_{m-1}(W)\gtrsim M_{m-1}(X)M_{m-1}(Y)$. In each middle summand
one factor is small, so $M_m(W)=o(M_m(X)M_m(Y))$. Using the
multiplicative upper bound for $M_{m-2}$ gives
\[
     g_{m-1}(W)\gtrsim g_{m-1}(X)g_{m-1}(Y)
                         \frac{M_m(X)M_m(Y)}{M_m(W)}
                                  \longrightarrow\infty
\]
by \eqref{sphere:eq:code-gap}, a contradiction. Thus at a retained middle
cut we can use the representation in \eqref{sphere:eq:code-star}.

For every place and retained cut $k$ choose one $Z_i\in\Delta$
with $g_k(Z_i)$ as large as required, using \eqref{sphere:eq:code-cover}.
Apply \eqref{sphere:eq:code-bridges} simultaneously to their whole list,
using $\wedge^k$ at ordinary cuts and the chosen summand at
retained middle cuts. The resulting word
$G_0=\prod_i Z_i B_i\in\Delta$ satisfies at every retained cut
\[
 \begin{aligned}
 \max|\operatorname{eig}(\rho(G_0))|
       &\gtrsim\prod_i M_k(Z_i),\\
 \|\wedge^2(\wedge^k G_0)\|
       &\lesssim\prod_i\frac{M_k(Z_i)^2}{g_k(Z_i)} .
 \end{aligned}
\]
The first line follows from the trace. The second follows from
\eqref{sphere:eq:code-gap} and finiteness of the table. The table and
its constants are fixed before the $Z_i$ are selected. At each
cut one of the gaps in the product is arbitrarily large and all
others are bounded below. Consequently the largest eigenvalue
modulus of the full $\wedge^k G_0$ is attained by a unique simple
eigenvalue $\lambda_k$, in the indicated representation. Indeed
two eigenvalues counted with multiplicity of at least the lower
bound in the first line would violate the second line by taking
their product.

There is a strict modulus gap after the first $k$ eigenvalues of
$G_0$, ordered with multiplicity. Let $U_k$ be the sum of the
corresponding generalized eigenspaces. These spaces form a partial
flag, with Pl\"ucker lines $[u_k]$ the top eigenlines. We have
\begin{equation}\label{sphere:eq:code-powers}
       \lambda_k^{-l}\wedge^k(G_0^l)\longrightarrow u_k\ell_k,
                      \qquad \ell_k u_k=1.
\end{equation}
This follows from Jordan form also at non-Archimedean places,
where integer binomial coefficients have absolute value at most one.
At a retained middle cut the projector is supported on the chosen
summand. If every list of cuts is empty, we use no balls or
auxiliary words in this round. The size labels below will suffice.

Consider now a deleted cut $m$. The $(m-1)$-st eigenvalue modulus
of $G_0$ is greater than one since the $m$-th is at least one by
inverse pairing. The space $U=U_{m-1}$ is totally isotropic, as
$G_0^{-l}$ sends its vectors to zero and preserves the form.
Moreover $U^\perp$ is the top $(m+1)$-dimensional space by inverse
pairing. Indeed generalized eigenspaces can pair nontrivially
only for reciprocal eigenvalues, since the form identifies $G_0$
with its contragredient. Thus every larger retained plane contains
$U^\perp$.

For any totally isotropic $(m-1)$-plane $W$, the nondegenerate
two-dimensional quotient $W^\perp/W$ has exactly two isotropic
lines. These give the maximal isotropic extensions $W^+,W^-$
whose Pl\"ucker lines belong respectively to $V_+,V_-$. To see
this, the star sends the Pl\"ucker line of a plane to that of
its orthogonal complement, by contraction with the volume form.
Each maximal isotropic plane equals its orthogonal complement.
Exchanging the two null lines in a complementary hyperbolic plane
and acting trivially on its orthogonal complement gives a determinant
minus one isometry fixing $W$ and interchanging the extensions.
It anticommutes with the star. Determinant-one isometries preserve
the labels, so
\begin{equation}\label{sphere:eq:code-extensions}
                 T(W^\epsilon)=(TW)^\epsilon\qquad (T\in G).
\end{equation}
These two extensions vary continuously. In local coordinates
choose a Pl\"ucker representative $w$ of $W$ and a basis of
$W^\perp$ continuously by a nonzero minor. The image of
$v\mapsto w\wedge v$ on $W^\perp$ is the two-plane spanned by
the two extension lines. Projection onto either star summand gives
one line, with a nonzero column furnishing a local representative.
This argument works in all the absolute values being used.
\subsection{Uniform neighborhoods for all suffixes}

For the retained cuts use \eqref{sphere:eq:code-sandwich} with $u_k,\ell_k$
from \eqref{sphere:eq:code-powers}. At a deleted cut use both summands,
with representatives $u_m^\pm$ of the extensions $U^\pm$ just
constructed and arbitrary nonzero covectors in the respective duals.
We obtain a finite table $a_j,b_j\in\Delta$ such that for each
$X\in\Gamma$ one index $j$ satisfies
\begin{equation}\label{sphere:eq:code-position}
 \begin{aligned}
  |\ell_k\,\wedge^k(b_j X a_j)u_k|
       &\gtrsim M_k(X) &&(k\in\mathcal I_0),\\
  \|\rho_\pm(Xa_j)u_m^\pm\|
       &\gtrsim\|\rho_\pm(X)\| &&(m\text{ deleted})
 \end{aligned}
\end{equation}
at every place. In the second line we used the fixed upper bound
for the norms of the covectors composed with $\rho_\pm(b_j)$.

Take
\[
              D_j=G_0^l b_j,\qquad E_j=a_j G_0^l,
                      \qquad Z=D_j X E_j .
\]
For $k\in\mathcal I_0$,
\[
 \lambda_k^{-2l}\wedge^k Z
        =\big(\ell_k\,\wedge^k(b_j X a_j)u_k\big)u_k\ell_k
                                            +o_l(1)M_k(X)
\]
in norm, uniformly in $X$, by \eqref{sphere:eq:code-powers}. Choose
sufficiently small closed projective balls $\mathcal B_k$ about
$[u_k]$, for instance in affine charts. Then take a common fixed
$l$ sufficiently large. Both $G_0^l$ and $Z$ send each ball into
itself in the corresponding exterior power and
\begin{equation}\label{sphere:eq:code-expansion}
            \|(\wedge^k Z)v\|\gtrsim M_k(Z)\|v\|
                               \qquad([v]\in\mathcal B_k).
\end{equation}
Indeed $|\ell_k v|\gtrsim\|v\|$ there, and the leading coefficient
in the approximation has the lower bound in
\eqref{sphere:eq:code-position}. The balls may be made smaller before
choosing $l$.

At each deleted cut select a sign $\epsilon(X)$ with
$\|\rho_{\epsilon(X)}(X)\|\gtrsim M_m(X)$, taking a larger block
in norm. If $W$ is a totally isotropic $(m-1)$-plane with
Pl\"ucker line in $\mathcal B_{m-1}$, we claim
\begin{equation}\label{sphere:eq:code-missing}
  \|(\wedge^m Z)w\|\gtrsim M_m(Z)\|w\|,
           \qquad [w]\text{ the line of }W^{\epsilon(X)} .
\end{equation}
By the second line of \eqref{sphere:eq:code-position} the required
expansion for $Xa_j$ holds throughout a fixed neighborhood of
$[u_m^{\epsilon(X)}]$ in that summand, using
$\|\rho_{\epsilon(X)}(Xa_j)\|\lesssim\|\rho_{\epsilon(X)}(X)\|$.
Before fixing $l$, shrink $\mathcal B_{m-1}$ by continuity so that
both extensions lie in their respective neighborhoods. The same
is then true for $G_0^l W$ by invariance of the ball. Apply
\eqref{sphere:eq:code-extensions} to $G_0^l$, then the expansion for
$Xa_j$, and use the inverse norms of the fixed $G_0^l$ and $D_j$
in the exterior power. This proves \eqref{sphere:eq:code-missing}, with
a constant allowed to depend on the chosen $l$.

Label $X$ by the selected $j$, the signs at deleted cuts, and
all integers $\lfloor\log M_k(X)\rfloor$ at the listed places.
For words of length at most $n$ there are polynomially many labels
in $n+2$, since the norms and inverse norms grow at most
exponentially. If there are no retained cuts at any place, take
$D_j,E_j$ empty and retain just the size labels. For words of equal label we have uniformly
\begin{equation}\label{sphere:eq:code-test}
  ZW=\pm Z'W'
       \quad\Longrightarrow\quad
             \|(X')^{-1}X\|\le C
                     \quad\text{at all places in this round}.
\end{equation}
Here $Z'=D_jX'E_j$ and $W,W'$ are any orientation-preserving
words preserving all the indicated balls, with the empty word
allowed. Equality of matrices is sufficient in the original
representation since it passes to all the places.

To prove this, at each place choose the initial flag from $G_0$,
inserting $U^{\epsilon(X)}$ at a deleted cut. This sign is the
same for $X'$ and the insertion is nested by the description of
$U^\perp$. Apply $W,W'$ separately to this one initial flag.
In particular the two middle planes are the extensions of $WU$
and $W'U$ with the same sign by \eqref{sphere:eq:code-extensions}. The
resulting two input flags satisfy \eqref{sphere:eq:code-expansion} and
\eqref{sphere:eq:code-missing} for $Z$ and $Z'$ respectively. Their
outputs agree, and all exterior norms of $Z,Z'$ are comparable
by the labels and finiteness of the table. Thus
Lemma~\ref{sphere:lem:code-quotient} bounds $(Z')^{-1}Z$, also when
there are no cuts. Removing the conjugation by the fixed $E_j$
proves \eqref{sphere:eq:code-test}. Its bound is independent of every
later choice of suffixes.

For the next round take as allowed words the subsemigroup of
$\Delta$ preserving all the new balls. It contains the $D_j X E_j$
for $X\in\Delta$. Thus \eqref{sphere:eq:code-cover} persists by composition
with the previous finite table. This inheritance of the finite
cover is useful even though the new semigroup need not be finitely
generated.

The greatest common divisor $g$ of allowed spelling lengths is
preserved too. Initially $g=2$ if all original letters reverse
orientation, and $g=1$ otherwise. Choose $H_1,\ldots,H_s\in\Delta$
whose lengths have gcd $g$, and include $H_0=1$. Choose one
$W\in\Delta$ satisfying
\[
                  \ell_k\,\wedge^k(H_i W)u_k\ne0
\]
for every $i$ and every retained cut at every place. These are
simultaneously attainable open conditions by irreducibility in
the appropriate summand. By \eqref{sphere:eq:code-powers}, for all
sufficiently large $l'$ the words $G_0^{l'} H_i W G_0^{l'}$
preserve all the new balls and belong to $\Delta$. Subtracting
the length for $i=0$ gives each $|H_i|$, proving the gcd assertion.
For a round without new balls it is automatic. In particular
every sufficiently large multiple of $g$ occurs. Indeed after
division by $g$ a finite list of lengths of gcd one generates
all residue classes modulo one of them by nonnegative sums.
Fix one representative sum per class and add multiples of the
chosen length.
\subsection{From bounded quotients to a finite set}

We specify the two lists of places, following the field construction
of \cite[Section~14.2]{DP} and \cite[Section~5.2]{RC}. Write the
field generated by the original matrix entries as
\[
 F=F_0(\theta),\qquad F_0=\mathbb Q(t_1,\ldots,t_r),
              \qquad [F:F_0]=f
\]
with the $t_i$ algebraically independent. Choose a nonzero integer
polynomial $P$ so that the coordinates of the generator entries in
the power basis of $\theta$ and the coefficients of its monic
minimal polynomial belong to
\[
                       R_0=\mathbb Z[t_1,\ldots,t_r,1/P].
\]
Then every entry of every product and inverse product is in
$R_0[\theta]$ with power basis coordinates in $R_0$, by reduction
using the monic equation and since the original determinants are
$\pm1$. Basis changes used locally for exterior powers are made
only after applying the ring homomorphisms.

For the first list use the valuations at the nonconstant irreducible
factors of $P$ over $\mathbb Q$ and the valuation at infinity in
each variable over the field of the remaining variables. Extend
each valuation to an algebraic closure of $F_0$, and use all $f$
embeddings over $F_0$. We use the usual extension of a discrete
valuation to an algebraic closure, recalled in
\cite[Section~14.2]{DP}. The extended value of any nonzero
algebraic element is rational in the original valuation units,
since the minimum in a polynomial relation occurs at least twice.
These embeddings preserve density. If $r=0$ the list is empty.

Run the construction with $\Delta=\Gamma$, denote the resulting
allowed semigroup by $\Delta_1$ and the output for $X$ by
$Y=D_1 X E_1$, suppressing the table index. Consider the possible
quotients $R=(X')^{-1}X$ under the first bound
\eqref{sphere:eq:code-test}. At each valuation we have bounds on the
entries in every embedding. The fixed inverse Vandermonde matrix
of the conjugates of $\theta$ gives bounds on each power basis
coordinate. Consequently all these coordinates are of the form
\begin{equation}\label{sphere:eq:code-degrees}
         q(t)/P(t)^a,\qquad q\in\mathbb Q[t_1,\ldots,t_r],
                       \qquad \deg_{t_i}q\le b
\end{equation}
for fixed nonnegative integers $a,b$. Indeed the only possible
nonconstant denominator factors are those of $P$, with orders now
bounded. After clearing them, the bounds at infinity control the
degrees. At this stage the rational coefficients of $q$ may still
vary over an infinite set.

We need finitely many rational tuples $\xi$ giving injective
evaluation on the space of numerators in \eqref{sphere:eq:code-degrees}
and retaining density of $\Gamma$ at each root of the specialized
equation for $\theta$. We verify that only a proper algebraic
exceptional set needs to be avoided.

First choose words of $\Gamma$ whose adjoint matrices form a basis
of the full endomorphism space of the Lie algebra. These exist by
density and the matrix-unit argument for $\wedge^2$, since $D\ge5$
and the form identifies the adjoint representation with $\wedge^2$.
Keep the corresponding determinant nonzero. Next take a word
$A\in\Gamma$ of infinite order, available since every nonempty
word contracts under iteration in the original representation.
Every eigenvalue after rational specialization has degree at most
$Df$ over $\mathbb Q$. There are finitely many roots of unity of
such degree, for their monic minimal polynomials have integer
coefficients bounded in terms of the degree by their unit-modulus
roots. Let $h$ be a common multiple of their orders and keep a
nonzero entry of $A^h-1$ nonzero. This ensures infinite order after
specialization, since a finite-order matrix in characteristic zero
is diagonalizable.

These conditions for all roots follow by excluding zeros of the
field norms to $F_0$ of the specified nonzero entries or determinants,
clearing denominators and requiring $P$ and the discriminant to
be nonzero. On this open set the specialized Zariski closure is
an infinite algebraic subgroup of $G$. Its nonzero Lie algebra is
invariant under the adjoint matrices, hence under all endomorphisms.
It is therefore the full Lie algebra, giving density by connectedness.
Rational points in this open set are Zariski dense. Their evaluations
span the dual of the finite-dimensional numerator space, so a finite
set suffices. For $r=0$ use just the empty tuple.

For each tuple use the ordinary complex absolute value and the
absolute values at all rational primes dividing a denominator of
a coordinate of $\xi$ or the numerator or denominator of $P(\xi)$.
At each absolute value include every root of the specialized
equation in the corresponding algebraically closed field. These
are ring homomorphisms on $R_0[\theta]$ by the monic equation.
This is our second list. Apply the construction with
$\Delta=\Delta_1$ to $Y$, obtaining $Z=D_2 Y E_2$ and the
semigroup $\Delta_2$ preserving both rounds of balls.

Suppose both labels agree and
\[
                      ZW=\pm Z'W',
                 \qquad W,W'\in\Delta_2\cup\{1\}.
\]
Cancel the common $D_2$. The suffixes $E_2W,E_2 W'$ belong to
$\Delta_1\cup\{1\}$, so the first test gives the original first
bound on $R$, independent of the second list. The second test
bounds $(Y')^{-1}Y=E_1^{-1}R E_1$ at the second list. Since $E_1$
is from a finite table, $R$ too is bounded there. A second
Vandermonde inversion, now over each specialized tuple, bounds each
$q(\xi)/P(\xi)^a$ both in ordinary absolute value and at all the
listed primes. These rational numbers belong to
$\mathbb Z[\xi,1/P(\xi)]$, so the only possible denominator primes
were listed. Bounded denominators and bounded ordinary absolute
value leave finitely many choices. Injectivity of evaluation now
shows that
\begin{equation}\label{sphere:eq:code-finite}
                    (X')^{-1}X\in\mathcal R
\end{equation}
for a fixed finite set of matrices, independent of all word lengths.
\subsection{Length tags and the final choice of suffixes}

Now let $X\in\cD_n$ again denote the original target, allowing
either orientation. If it reverses orientation, append a fixed
orientation-reversing letter $T$ and use $\widehat X=XT$ as input
to the two rounds. Otherwise put $\widehat X=X$. Record the
original orientation along with the two labels, so this extra
multiplication is reversible within a label. Let $Z_X$ be the
result of the two rounds on $\widehat X$. There are polynomially
many labels at level $n$, since all multiplications so far have
bounded length.

Within a level and a label join distinct inputs by an edge when
either quotient of their hatted matrices belongs to $\mathcal R$.
The degree is at most $2|\mathcal R|$, by cancellability. Add a
greedy color from a fixed finite palette to the label. By
\eqref{sphere:eq:code-finite}, two $Z_X$ at the same level with the same
enlarged label can agree after arbitrary suffixes in
$\Delta_2\cup\{1\}$ only for identical targets.

The semigroup $\Delta_2$ contains two words with different attracting
fixed points in $K$. Otherwise it would preserve one point of the
projective quadric, contrary to its density. Take positive powers
of these words so their images of $K$ are disjoint, possible by
uniform contraction under iteration. We may take them of the same
length by passing to further powers. Use them as binary digits
for a prefix-free encoding of the level and label. For example
give the bit length of $n$ in unary with a delimiter, the binary
digits of $n$, then a fixed number of label bits depending on $n$.
Prepend one more bit, assigning different values to two designated
targets at each nonsingleton level. Each header has length
$O(\log(n+2))$ in the original alphabet.

Use the header followed by $Z_X$, with any fixed additional suffix
in $\Delta_2\cup\{1\}$ per symbol. Each resulting letter belongs to
$\Delta_2$. Distinct headers give disjoint images of $K$ at their
first differing bit, since all remaining words send $K$ into $K$.
For equal headers cancel them on the left. The remaining suffixes
after the two $Z_X$ are allowed words, even when they include all
subsequent coded letters. Thus the first targets agree, and we may
cancel the entire first coded letter and repeat. A nonempty product
cannot represent the identity by contraction under iteration.
This proves freeness across all levels.

The lengths so far are multiples of $g$. At each level choose
a common multiple of $g$ exceeding the largest length by a large
fixed constant up to rounding. Pad each letter on the right to
that length using $\Delta_2$, possible by the gcd argument.
This still leaves room to append a common fixed number of original
letters to every coded symbol. We use that last freedom to obtain
density for the two designated targets.

\begin{lem}\label{sphere:lem:code-escape}
Fix a degree bound $t$. At every sufficiently large multiple $j$
of $g$, any polynomial of degree at most $t$ in matrix entries
nonzero as a function on $G$ takes a nonzero value on a word of
$\Delta_2$ of length $j$. The threshold is independent of the
coefficients. The same holds on $G^2$ with two words of that length.
\end{lem}

\begin{proof}
Let $V_t$ be the space of restrictions of such polynomials to $G$,
and $E_j\subset V_t^*$ the linear span of evaluations at length-$j$
words of $\Delta_2$. Right multiplication by $W\in G$ induces an
invertible linear transformation on the dual sending
$\operatorname{ev}_X$ to $\operatorname{ev}_{XW}$, since right
translation preserves the polynomial degree bound. For
$W\in\Delta_2$ it sends $E_j$ into $E_{j+|W|}$. Choose a length
attaining the largest dimension along multiples of $g$ and use
the available padding lengths. At all sufficiently large multiples
the dimension has this same value, so the maps just described
are onto $E_{j+|W|}$. For each such $j$, $E_j$ is invariant under
right multiplication by every $UV^{-1}$ for $U,V\in\Delta_2$
of the same spelling length.

In particular take $U=AB$, $V=BA$. The two lengths agree
for every $A,B\in\Delta_2$, with no restriction on their
individual lengths. Thus $E_j$ is invariant under every
commutator $ABA^{-1}B^{-1}$ with $A,B\in G$, by density of
$\Delta_2$ and closedness of the stabilizer.

Here is an elementary justification that these commutators
generate $G$, valid also in sizes three and four. Write $s_u$
for reflection perpendicular to a nonisotropic vector $u$.
Every isometry is a product of reflections. Indeed, for a unit
vector $x$ and its image $y$, at least one of $y-x,y+x$ is
nonisotropic. Reflecting in the first case sends $y$ to $x$.
In the second, follow the reflection by $s_x$. Now restrict
to $x^\perp$ and induct. Determinant one requires an even
number of reflections.

Consider a pair $s_v s_u$. We may suppose $u,v$ span a
nondegenerate plane. Otherwise insert $s_w s_w$ between them,
choosing a nonisotropic $w$ for which both planes are
nondegenerate. Each excluded condition is the zero set of a
nonzero polynomial, as one sees for either Gram determinant
by taking a nonisotropic vector perpendicular to the given
vector. Normalize $u,v$ to have quadratic value one. In their
plane take a determinant-one isometry $C$ carrying $u$ to $v$
by completing both to orthonormal bases with matching
orientation. Extend by the identity on the complement and
choose a nonisotropic vector $a$ there. Then
\[
       C(s_u s_a)C^{-1}(s_u s_a)^{-1}=s_v s_u .
\]
Thus $E_j$ is invariant under all right translations. It
contains an evaluation and hence all evaluations, giving
$E_j=V_t^*$. Tensoring the spans proves the assertion for two
word variables. To avoid $r$ zero sets simultaneously apply
the argument at degree $rt$ to the product, which is nonzero
by irreducibility.
\end{proof}

There is a fixed nonzero polynomial condition on $G^2$ guaranteeing
that adjoint matrices of positive products span all endomorphisms
of the Lie algebra. To see this, choose a diagonal maximal torus
in a hyperbolic basis and an element $a$ whose powers are dense in
that torus. Multiplicatively independent rational primes as its
torus parameters work by the Vandermonde identity for distinct
Laurent monomials. For any nonzero element $H$ of the torus Lie
algebra, the span of its adjoint orbit is the full Lie algebra by
simplicity. Thus one can choose $b\in G$ such that
$\operatorname{Ad}(b)H$ has nonzero component in every nonzero
torus weight space, by avoiding finitely many proper closed sets.
These spaces are one-dimensional. Indeed in $\wedge^2$ the nonzero
weights are $\pm e_i\pm e_j$ for $i<j$, with also $\pm e_i$ in
odd size, each once. The zero weight space is the torus Lie algebra.

The closure of the positive products in $a,b$ is a group containing
the torus and its conjugate by $b$. Its Lie algebra is torus
invariant and contains both $H$ and $\operatorname{Ad}(b)H$, hence
all the nonzero weight lines and the full zero weight space.
So these products are dense. Choose a basis of adjoint matrices
of positive words at this pair and take the determinant of their
coordinates as a function of the pair. It is polynomial since
inversion on $G$ is linear in matrix entries, and it is nonzero
at $(a,b)$.

\begin{proof}[Completion of the proof of Theorem~\ref{sphere:thm:free-code}]
Let $A_0,B_0$ be the two designated coded matrices at a level,
after padding. Evaluate the determinant just obtained at
$(A_0 U,B_0 V)$. This is a nonzero function on $G^2$ of uniformly
bounded degree in $U,V$. Lemma~\ref{sphere:lem:code-escape} gives
$U,V\in\Delta_2$ of one fixed length making the determinant
nonzero, with the length independent of the level. Append these
suffixes and use arbitrary allowed suffixes of the same length
for all remaining targets. The two designated letters have infinite
order in the physical representation, so the adjoint basis implies
density by the Lie algebra argument used for specialization.
The first differing bit still separates their images of $K$.
The final length is $n+O(\log(n+2))$ uniformly within each level.
\end{proof}
The order of the extra length cannot be reduced to $o(\log n)$
on all levels. Indeed let $d_n=|\cD_n|$ and
$\lambda=\lim_n d_n^{1/n}=\inf_n d_n^{1/n}$ by submultiplicativity.
The two equal-length bit words give $\lambda>1$ by disjointness
and iteration. For any free code as in the theorem, even with
lengths varying within levels, let $\bar e_n$ be the mean extra
length on level $n$. As in \cite[Section~5]{RC},
\[
                            \sum_{n\ge1}\lambda^{-\bar e_n}\le1.
\]
In fact for $r>\lambda$ the series $\sum_n d_n r^{-n}$ converges.
The sum of $r^{-\text{length}}$ over coded letters must be less
than one, since its positive powers count all coded lists by total
length and their sum is bounded by the convergent series by
freeness. Let $r$ decrease to $\lambda$, then use Jensen's inequality
within each level and $d_n\ge\lambda^n$. This even excludes
$\bar e_n\le\log_\lambda n+O(1)$ at all large levels.

\subsection{The lower bound for the attractor}\label{sphere:sec:code-lower}

Take $0<t<\min\{d,s_*\}$. The sum of $s_X^t$ over $X\in\cD_n$
grows exponentially. At a fixed level of
Theorem~\ref{sphere:thm:free-code} put $a_X=\inf_K\|DY_{n,X}\|$. Uniform
distortion, invariance of $K$ under each letter into itself and
the positive lower bound on one-letter derivative norms on $K$
give
\[
                      a_X\gtrsim(n+2)^{-C}s_X .
\]
Indeed only $O(\log(n+2))$ extra letters precede or follow $X$.
Thus for all large $n$ we have $S=\sum_X a_X^t>1$.
Give the coded alphabet the probabilities $p_X=a_X^t/S$.
Its attractor is contained in $K$, and its semigroup is dense in
the special orthogonal group in the Zariski topology. In particular
it cannot fix a common point on the sphere. The Zariski closure
of its attractor in the projective quadric is invariant under
the group by the descending chain argument, hence the whole
quadric. All geometric hypotheses therefore hold for the coded
system.

By freeness its random walk entropy rate equals its one-letter
entropy. With $\chi_n$ the exponent of this law in coded letters,
\[
     \HH((p_X)_X)=\log S+t\sum_X p_X(-\log a_X)>t\chi_n
\]
since $\chi_n\le\sum_X p_X(-\log a_X)$. Theorem~\ref{sphere:thm:measure-proof}
gives a measure on $K$ of dimension greater than $t$. Letting $t$
increase proves $\dimh K\ge\min\{d,s_*\}$.

\section{Restrictions to spheres and dimensions of low order}\label{sphere:sec:extension}

In this section allow any ambient dimension $d\ge1$. In dimension
one take real projective transformations on the circle, and in
dimension two allow both fractional linear maps and their compositions
with complex conjugation. Assume the same compact containment as
before and no common fixed point on the ambient sphere, including
infinity. We first remove the assumption on the span of the
attractor. We then give the full low-order spectrum for a class of
reference laws on spellings.

\subsection{Which products to count}

Let $\Sigma$ be the smallest generalized sphere containing $K$,
allowing the whole ambient sphere, and let $k=\dim\Sigma$.
To see that this is well defined, $K$ is infinite. A finite
invariant attractor would be permuted by each letter, hence a
singleton by contraction under iteration. In the Lorentz model
let $V$ be the span of the null lines representing $K$. Two
different null lines already span a plane of signature $(1,1)$,
whose orthogonal complement is positive definite. Thus $V$ is
nondegenerate of signature $(k+1,1)$ with $k\ge1$, and its
projective null cone gives precisely $\Sigma$. Each letter sends
$V$ into itself and hence onto itself. In particular restrictions
to $\Sigma$ are again M\"obius maps.

Use the alphabet of original spellings and the distinct restricted
products
\[
             X_w=f_w|_\Sigma,\qquad
             \cD_n^\Sigma=\{X_w:|w|=n\}.
\]
They identify exactly the products agreeing on $K$. Indeed if a
quotient fixes all the points of $K$, its future-cone-preserving
lift on $V$ scales each of their null vectors by a positive number.
The product of the scalings at any two different points is one
by preservation of their nonzero pairing. With at least three
points this forces every scaling to be one, so the lift fixes $V$
pointwise. Put $s_{X_w}=\sup_K\|Df_w\|$ and $L(X_w)=-\log s_{X_w}$.
These depend only on $X_w$, since the tangent space of $\Sigma$
has positive dimension and the ambient differential is conformal.

We now prove Theorem~\ref{sphere:thm:intrinsic}.

We explain the geometric reduction and the two small matrix sizes
needed for this theorem. Shrink the ambient open set to a relatively
compact open neighborhood of the closures of all first-letter
images. The original domain cannot contain all of $\Sigma$,
since then the uniform contraction under iteration on that compact
set would contradict surjectivity on $\Sigma$. Choose a spherical
coordinate on $\Sigma$ with pole outside the original domain.
In this coordinate the intersection of the smaller open set with
$\Sigma$ is a bounded open set in $\R^k$, possibly disconnected,
and each restricted letter maps it compactly inside itself. The
coordinate and its inverse are bi-Lipschitz on the compact region
in use. Their scale factors at the two ends of a word change
$L$ by $O(1)$, uniformly over all products. Thus rates and
pressure zeros are unchanged. The two point grids, ambient and
intrinsic, determine one another up to bounded multiplicity on $K$.
The same fact gives an $O(1)$ entropy change at every order
$0<q<1$, since splitting a mass into at most $m$ parts increases
the sum of $q$-powers by a factor at most $m^{1-q}$.

The geometric estimates of Section~\ref{sphere:sec:geom} hold on the
restricted open set. The inversion estimate for the complement
only uses compact containment. Equivalently the exponential
derivative bound follows by restricting on a compact neighborhood
and changing coordinates. The two-point identity and pole formulas
hold for the entire restricted transformations, also between
different components. We may use a compact neighborhood of $K$
inside this open set containing all first-letter images, with a
margin for enlargement. After blocking we have strict uniform
Lipschitz contraction there. Taylor estimates only use short
segments inside the enlargement, and estimates between arbitrary
points use the two-point identity. The conformal exact-dimensionality
input \cite[Definition~2.4 and Theorem~2.8]{FH} applies to the
contractions on this compact set, since the blocked letters are
contracting diffeomorphisms onto their images on a slightly larger
open neighborhood and map it into itself. There
is no common fixed point on $\Sigma$ and the attractor spans it.
The density argument of Section~\ref{sphere:sec:geom} applies with
transverse Euclidean space of dimension $k$ also for $k=1,2$.
In the one-dimensional transverse space a nonzero root subspace
is already the whole transverse space and its skew algebra is zero.
\subsection{The two small sizes}

The fixed-length step of Lemma~\ref{sphere:lem:code-escape}
applies for both $D=3$ and $D=4$. Its commutator argument
uses only a nonisotropic direction perpendicular to a
nondegenerate plane.

All derivative and reporting arguments now apply with $d$ replaced
by $k$. For $k=1$ the angular group is discrete and the group
dimension in Section~\ref{sphere:sec:derivative-law} is one. In the
alternating product there is one pair $O_1^+,O_1^-$, one hidden
$U_1$ and no $C_i$. The sphere of directions has two points and
each fiber of the angular test has size one. The spanning test
\eqref{sphere:eq:measure-rational} needs just one nonzero vector. For
$k=2$ the orthogonal part can include reflections. The formulas
use the ordered products in $O(2)$, and conjugation by a reflection
still preserves the required norms. In particular the argument
does not require the orientation-preserving letters alone to be
a contracting alphabet with the given attractor.

For the code, $D=k+2=3$ needs no change in the linear algebra.
Here $\wedge^2$ is the standard representation up to the volume
identification and the algebra $\mathfrak{so}_3$ is simple also
over the algebraic closure. Alternatively its adjoint action
spans all matrices by the sign argument of Section~\ref{sphere:sec:free-code}.
For $D=4$ some extra care is needed, since the complex Lie algebra
has two simple summands. The proofs of the partial flag estimate,
the finite tables, the middle extensions, the common balls and
the gcd assertion of Section~\ref{sphere:sec:free-code} still apply.
At the middle cut the preceding degree is one and the degree two
steps earlier is zero, with $M_0=1$. Orientation is always that
on $\Sigma$. In particular the fixed reversing letter is appended
to each reversing target \emph{before} using either star summand,
with the original orientation recorded in the label.

Two changes in the density arguments are needed for $D=4$.
First identify the adjoint space with
$\wedge^2=V_+\oplus V_-$ over the algebraic closure. The matrix
span of the adjoint group is exactly
\begin{equation}\label{sphere:eq:ext-span}
         {\rm End}(V_+)\oplus{\rm End}(V_-),
                         \qquad\text{of dimension }18 .
\end{equation}
Indeed averaging the even sign changes in an orthonormal basis
projects onto each coordinate pair indexed by complementary
two-element sets. A determinant-one permutation exchanging the
two sets by a product of two transpositions acts on this pair by
interchanging the basis vectors up to sign. It commutes with
the star and has distinct eigenvalues there. Composing with
the pair projection and taking linear combinations therefore
isolates each of the two star lines. Determinant-one signed
permutations now give all the matrix units within either summand
separately.

In choosing rational specializations preserve a nonzero minor
of order $18$ for the list of vectorized adjoint matrices of
fixed words. Also take one physical orientation-preserving word
$A$ and let $h$ be a common multiple of the orders of all roots
of unity of degree at most $6f$ in the notation of
Section~\ref{sphere:sec:free-code}. Preserve one nonzero minor witnessing
\begin{equation}\label{sphere:eq:ext-rank}
                   \operatorname{rank}((\operatorname{Ad} A)^h
                                                     -{\rm Id})\ge4 .
\end{equation}
In fact $A$ has a reciprocal pair of eigenvalues off the unit
circle on the two null lines and the two remaining eigenvalues
have unit modulus. Their four mixed products in $\wedge^2$ are
off the unit circle. Both minor conditions are taken in a rational
basis of the Lie algebra of the fixed form and thus pass to all
specialized roots by the same field norm argument as before.

At a specialization the Lie algebra of the closure is invariant
under \eqref{sphere:eq:ext-span}, hence a sum of whole summands.
Each summand is an ideal and acts trivially by brackets on the
other. If a summand were absent, the identity component would
act trivially on that absent summand. Indeed the differential
there is zero and in characteristic zero the image of a connected
algebraic group with zero differential is trivial. The whole action
on it would then be finite. Every eigenvalue of the specialized
$\operatorname{Ad} A$ has degree at most $6f$, so its $h$-th power
would be the identity on that three-dimensional summand, contrary
to \eqref{sphere:eq:ext-rank}. This proves the required density at each
specialization.

Second, in the construction of a dense pair by a torus, choose
$H$ in the torus Lie algebra with nonzero projection to each
summand. Such a choice exists since the torus Lie algebra is the
zero weight space, with a line from each summand. In a hyperbolic
basis these are the two star combinations of the wedges of the
two hyperbolic pairs. By \eqref{sphere:eq:ext-span} the adjoint orbit
of $H$ spans the full Lie algebra. The nonzero weights still have
multiplicity one, so the same torus construction gives a dense
pair. Use a nonvanishing adjoint minor of order $18$ at this pair
for the final fixed-length choice. For the resulting physical pair,
\eqref{sphere:eq:ext-rank} holds for either coded letter by contraction
under iteration, for every positive exponent. Thus the identity
component cannot miss either summand, as in the specialization
argument. This proves density for the pair, and completes the code.

\begin{proof}[Completion of the proof of Theorem~\ref{sphere:thm:intrinsic}]
The preceding arguments prove the measure formula and the coding
assertion on the restricted system. Section~\ref{sphere:sec:code-lower}
now gives the lower bound for the set with these same restricted
products. For the upper bound take $s>s_*^\Sigma$. Then
$\sum_{n\ge1}\sum_{X\in\cD_n^\Sigma}s_X^s<\infty$ by the strictly
negative pressure. Stop on first crossing $s_X\le r$ along each
address. Every parent has scale greater than $r$ and each distinct
parent restriction at a given length has at most the alphabet
size many children. The number of required children is therefore
$O_s(r^{-s})$, including children of the empty parent. Each
covers a set of diameter $O(r)$, giving the upper box bound.
The additional cap $k$ follows from the spherical coordinate.
\end{proof}
\subsection{A pressure formula for low orders}\label{sphere:sec:low-order}

We prove Theorem~\ref{sphere:thm:low-order} in the
notation of Section~\ref{sphere:sec:main}. Recall that $q$ is
the order, $c=q/(1-q)$ and $p_n$ is the law on restricted
products. The reference law $p$ is positive on cylinders and
satisfies \eqref{sphere:eq:ext-ref}. We write $a_n(w)=-\log p(w)$.

We use the pressure and phase arguments of
\cite[Sections~2 and~4]{LS}. The simultaneous code allows a direct
proof with the original reference law. In particular we will check
the cost of moving the beginning of a word when this law need
not be stationary.

\paragraph{Periodic spellings and costs.}
For $\nu\in\mathcal S$ the word entropy rate $h_\nu$ and $R_\nu$
exist and are upper semicontinuous by subadditivity. The function
$\chi_\nu$ is continuous and bounded above and below by positive
constants. Indeed $L(X_w)$ differs by $O(1)$ from the sum of
the continuous function $-\log\|Df_{w_1}(\pi(\sigma w))\|$ along
its spelling, where $\pi$ is the coding map and $\sigma$ the shift.
This follows by bounded distortion, and we have throughout
\begin{equation}\label{sphere:eq:ext-length}
       an-C\le L(X_w)\le bn+C,\qquad
       |L(XY)-L(X)-L(Y)|\le C
\end{equation}
for fixed $0<a<b$ and $|w|=n$. The functions
$\int a_n\,\dd\nu/n$ converge uniformly on $\mathcal S$ to a
continuous affine function $A_p(\nu)$. Indeed, for fixed $m$
the comparison with complete $m$-blocks extends to arbitrary
$n$ by bounding $a_n$ between the costs at the preceding and
following multiples of $m$ along a spelling. Thus $a_n=O(n)$
uniformly, using one large fixed $m$, and
\[
       \limsup_n\sup_{\nu\in\mathcal S}
          \left|\int a_n\,\dd\nu/n-\int a_m\,\dd\nu/m\right|
                                             \le\delta_m .
\]
This gives the assertion by the uniform Cauchy criterion. Hence
$J_\nu=A_p(\nu)-h_\nu$ is lower semicontinuous. All rates are
affine for finite mixtures since revealing the component in an
entropy computation costs at most its label entropy.

For a law $\zeta$ invariant under $\sigma^m$, let $\bar\zeta$
be the average of its $m$ phases. Then
\begin{equation}\label{sphere:eq:ext-offset}
           \left|\int a_m\,\dd\zeta/m-A_p(\bar\zeta)\right|
                                                        \le\delta_m .
\end{equation}
Compare the $m$-blocks and the $j$-blocks at length $lmj$, with
$j$ coprime to $m$. In expectation the first give $\int a_m\,\dd\zeta/m$
per letter. The second give $\int a_j\,\dd\bar\zeta/j$ since
their starts visit every phase equally often. Let $l$ tend to
infinity with error at most $\delta_m+\delta_j$, then let $j$
tend to infinity through the indicated integers.

For any length-$n$ spelling $w$ let $\nu_w$ be the uniform phase
law of its bi-infinite periodic repetition. Using the point mass
at that repetition in \eqref{sphere:eq:ext-offset} gives
\[
                      |a_n(w)/n-A_p(\nu_w)|\le\delta_n .
\]
In particular if $\widetilde w$ is obtained by adding a total
of $o(n)$ letters at the two ends, uniformly over $w$, then
\begin{equation}\label{sphere:eq:ext-cost}
                    a_{|\widetilde w|}(\widetilde w)
                                         =a_n(w)+o(n)
\end{equation}
uniformly. On every fixed cylinder the difference between
$\nu_w$ and $\nu_{\widetilde w}$ tends uniformly to zero by
counting the added positions and those near the two joins.
Now use uniform continuity of $A_p$ on the compact space of
stationary laws. This step permits different headers for different
maps.
\paragraph{Limits on maps.}
Given any sequence of laws $\omega_n$ on $\cD_n^\Sigma$, choose
first a map according to $\omega_n$ and then a spelling according
to the reference conditional on that map. Write $\lambda_n$ for
the resulting spelling law. Then
$\KL(\lambda_n\Vert p|_n)=\KL(\omega_n\Vert p_n)$.
Pass to a subsequence for which
$\sum_w\lambda_n(w)\nu_w$ tends weakly to $\nu\in\mathcal S$.
We have
\begin{equation}\label{sphere:eq:ext-occ}
 \frac{\bar L_{\omega_n}}n\longrightarrow\chi_\nu,\qquad
 \limsup_n\frac{\HH(\omega_n)}n\le R_\nu,\qquad
 \liminf_n\frac{\KL(\omega_n\Vert p_n)}n\ge J_\nu .
\end{equation}
The first assertion follows from the continuous potential. To bound
entropy, give the complete $m$-block maps at one offset and at most
$2m$ end letters. Average the bound over the $m$ offsets. Every
complete starting position occurs once in the sum, which may be
enlarged by the missing cyclic starts. By concavity the normalized
limsup is at most $\HH_\nu(X_{W_m})/m$. Let $m$ tend to infinity.
The same argument for spellings gives a limsup at most $h_\nu$
for $\HH(\lambda_n)/n$. The normalized expected reference cost
tends to $A_p(\nu)$ by \eqref{sphere:eq:ext-offset} on the periodic
spellings, proving the last assertion. Conversely the map laws
of any fixed $\nu$ give convergence in the first two expressions
and the reverse limsup inequality in the third by data processing.

It follows that $\lim_n B_n(c)=\max_{\mathcal S} B_\nu(c)$.
Dividing the logarithm in \eqref{sphere:eq:ext-weighted} by $(1-r)n$
gives, by the finite Gibbs formula,
\[
       \max_\omega \frac{\HH(\omega)-u\KL(\omega\Vert p_n)
                                      -s\bar L_\omega}{n}
             \ \longrightarrow\ \max_{\nu\in\mathcal S}
                                  (R_\nu-uJ_\nu-s\chi_\nu).
\]
The positive bounds on $\chi_\nu$ give the asserted unique zero.
For the last formula in the theorem take the downward closure of
the pairs
\[
       \left((R_\nu-cJ_\nu)/\chi_\nu,\ k-cJ_\nu/\chi_\nu\right).
\]
This is a closed convex set. Closedness follows from compactness and
upper semicontinuity of both coordinates. Convexity follows by
mixing laws with coefficients adjusted inversely to $\chi_\nu$.
Separating from the open quadrant with both coordinates above
$\max_{\mathcal S} B_\nu(c)$ gives the minimum over
$0\le\theta\le1$ of the maximum weighted sum of the two coordinates
with weights $\theta,1-\theta$. For $\theta>0$ that maximum is
$(1-\theta)k+\theta S(c/\theta)$. Its value at zero is obtained
by continuity since all the rates are bounded. Substitution of
$u=c/\theta$ gives the stated expression.

\paragraph{The upper bound on the grid.}
The finite entropy identity
\[
         H^{(q)}(P)=\max_{\xi\ll P}
                          \big(\HH(\xi)-c\KL(\xi\Vert P)\big)
\]
follows by comparing to the law proportional to $P^q$.
Use $P$ the level-$t$ point law and lift a maximizing $\xi$
to spellings by the original conditional law given the point
cell. This preserves the relative entropy. Stop each spelling at
the first $n$ with $L(X_{W_n})\ge t$. By \eqref{sphere:eq:ext-length}
we have $n\asymp t$ and $L(X_{W_n})=t+O(1)$ for large $t$.
Let $\pi_n$ be the stopping length probabilities under the lift,
and $\omega_n$ its conditional law of the stopped restriction at
that length. The point is in its image of $K$, of diameter
$O(2^{-t})$. Thus
\[
 \HH(\xi)\le\HH((\pi_n)_n)
                  +\sum_n\pi_n\min\{\HH(\omega_n),kt\}+O(1)
\]
using also the $O(2^{kt})$ grid count on $K$. The reference
probability of stopping at $(n,X)$ is at most $p_n(X)$.
Data processing to the pair and expansion of the logarithm give
\[
 \KL(\xi\Vert P)\ge
          \sum_n\pi_n\KL(\omega_n\Vert p_n)-\HH((\pi_n)_n).
\]
The length entropy is $O(\log(t+2))$ and
$\bar L_{\omega_n}=t+O(1)$ at every used length, so the normalized
upper limit is at most $\lim_n B_n(c)$. This comparison requires
no conditional independence after the stop.

\paragraph{The lower bound and ergodic approximation.}
Fix a large $n$ and any strictly positive law $\omega$ on
$\cD_n^\Sigma$. Use the code of Theorem~\ref{sphere:thm:intrinsic}
at level $n$, retaining its two designated letters. Choose the
map $X$ with law $\omega$, then the spelling $w$ of $X$ with
the original reference conditional law. Add the prescribed
prefix and suffix for $X$. The resulting spelling law $\eta$ has
a common length $m=n+O(\log(n+2))$. The new spelling determines
the coded restriction, hence $X$, the cuts and $w$. Thus by
\eqref{sphere:eq:ext-cost}
\begin{equation}\label{sphere:eq:ext-packet}
 C_\eta:=\KL(\eta\Vert p|_m)=\KL(\omega\Vert p_n)+o(n),\qquad
           \chi_\eta=\bar L_\omega+O(\log(n+2))
\end{equation}
uniformly in $\omega$, where $\chi_\eta$ is the exponent per
coded symbol for independent copies of $\eta$. The second
estimate follows from bounded distortion and the number of
added letters. The coded system spans $\Sigma$ and has no common
fixed point there by density of the designated pair. By freeness
and Theorem~\ref{sphere:thm:intrinsic} in the intrinsic coordinate, its
point law has exact dimension
\[
                    D_\eta=\min\{k,\HH(\omega)/\chi_\eta\}.
\]
The Shannon entropy of its level-$t$ grid is $D_\eta t+o(t)$
as in \eqref{sphere:eq:measure-start}.

Concatenate $l=\lfloor t/\chi_\eta\rfloor$ independent copies of
$\eta$ and then use the true reference continuation conditional
on that entire spelling. The relative entropy of this trial
against $p$ is at most
\[
                    l C_\eta+lm(\delta_m+o(1))
\]
by \eqref{sphere:eq:ext-ref}, with $n,m$ fixed and $t\to\infty$.
Couple to the infinite independent coded law using the same $l$
initial copies. Given the integer part of the loss $L$ of their
product and either point cell, the other cell has at most
$C2^{k(t-L)_+}$ possibilities, by the diameter estimate in the
intrinsic coordinate. The loss bin costs $O_n(\log(t+2))$ bits,
and $\E(t-L)_+=o(t)$ by the ergodic theorem and bounded distortion.
Thus the trial cell has Shannon entropy at least $D_\eta t-o(t)$.
The finite entropy identity and data processing give
\[
       \liminf_t \frac{H^{(q)}(\operatorname{law}[Y]_t)}t
                     \ge D_\eta-c\,\frac{C_\eta+m\delta_m}{\chi_\eta}.
\]
The right side differs from the objective defining $B_n(c)$ at
$\omega$ by $o(1)$ uniformly as $n\to\infty$, using
\eqref{sphere:eq:ext-packet} and $\bar L_\omega\asymp n$.
Strictly positive laws approximate the finite maximum by continuity.
This proves existence of the spatial limit and its value.

Finally average the $m$ phases of the two-sided independent
concatenation of $\eta$. The resulting stationary law $\nu$ is
ergodic since $\sigma^m$ is ergodic within each phase and the
shift cycles the phases. Its rates satisfy
\[
       m\chi_\nu=\chi_\eta,\qquad mR_\nu=\HH(\omega),\qquad
       |J_\nu-C_\eta/m|\le\delta_m .
\]
Indeed at aligned cuts freeness recovers all the chosen targets
from their product. At another phase giving at most $O(m)$ end
letters allows insertion or cancellation of both end fragments
since restrictions are invertible. The entropy rates of both maps
and spellings therefore agree across phases, and the phase costs
at most $\log m$ bits. The exponent identity follows by averaging
the potential. Apply \eqref{sphere:eq:ext-offset} to get the last estimate.
These ergodic laws approximate the same finite objectives, proving
\eqref{sphere:eq:ext-spectrum} and completing the proof of
Theorem~\ref{sphere:thm:low-order}.
\subsection{When full products give the same formulas}\label{sphere:sec:normal-factors}

For codimension $d-k\le2$ all rates and pressure limits above
are unchanged if one counts the original full products, keeping
the intrinsic cap $k$. Indeed each Lorentz lift splits along
$V\oplus V^\perp$ into the restricted lift and a matrix in
$O(d-k)$. In $O(2)$ identify the plane with $\C$. Each generator
acts by multiplication by a unit complex number with optional
conjugation. Every length-$n$ product then uses a sign and a
product of these numbers with exponents between $-n$ and $n$.
Thus there are at most polynomially many possible normal factors
for each restriction. The same holds in smaller codimension.
The entropy cost of specifying the full product is $O(\log(n+2))$.
For \eqref{sphere:eq:ext-weighted} the split of an individual map mass
into $N$ positive pieces changes its sum of $r$-powers by a factor
between $1$ and $N^{1-r}$, with identical scale on the pieces.
This also proves the assertion whenever the number of possible
normal factors has subexponential growth.

Codimension three already permits strict differences in all
three formulas. In the unit ball of $\R^4$ let $e$ be the first
coordinate vector, $p=e/4$, and set
\[
 T_p(x)=\frac{x-p|x|^2}{1-2p\cdot x+|p|^2|x|^2},\qquad
       f_0(x)=x/16,\qquad f_1(x)=e/2+T_p(x)/16 .
\]
The map $T_p$ is inversion, translation by $-p$, then inversion,
with the removable value at zero. On the closed ball it has norm
at most $4/3$ and scale $(1-2p\cdot x+|p|^2|x|^2)^{-1}$.
The two images are disjoint and compactly inside the open ball.
Both scales lie in $[1/25,1/9]$. On $e^\perp$ take the rotations
\[
 U=\frac15\begin{pmatrix}5&0&0\\0&3&-4\\0&4&3\end{pmatrix},
 \qquad
 V_1=\frac15\begin{pmatrix}3&0&4\\0&5&0\\-4&0&3\end{pmatrix},
\]
extended to fix $e$. Use the four letters $f_i U,f_i V_1$ for
$i=0,1$. The rotations commute with $f_0,f_1$. There is no common
fixed point on the sphere, since $f_0 U$ fixes just $0,\infty$
and $f_1 U$ moves both. The attractor lies on the real axis
$\R e$ by starting there, and the two restrictions have disjoint
images, giving exactly $2^n$ restrictions.

To check the number of full products, reduce $5U,5V_1$ on
$e^\perp$ modulo five. They become the outer products
\[
             (0,3,4)^{\mathsf T}(0,1,2),\qquad
             (3,0,1)^{\mathsf T}(1,0,3).
\]
All four row-column pairings are nonzero and the two image lines
are distinct. Thus after multiplication by $5^n$ the reduction of
a length-$n$ rotation product identifies its first rotation.
Cancel it over the reals and repeat. The restriction already
identifies the sequence of $f_i$, so commutation and cancellation
give $4^n$ distinct full products.

The full pressure root is at least $2/\log 25$, strictly greater
than the upper bound $1/\log 9$ for the restricted pressure root.
For uniform probabilities the exact full product entropy rate is
two bits and the restricted rate one bit. Using full products
would give at least $2/\log 25$ in the measure formula and also
in the low-order stationary formula at every $0<q<1$, by using
the reference law itself. The true dimensions are at most
$1/\log 9$ by the set bound and the count of occupied cells.
The same example extends to any larger codimension by taking
the rotations trivial on the extra coordinates.

\section{A common exterior fixed point}\label{sphere:sec:exterior}

We complete the reduction for \eqref{sphere:eq:compact}. Suppose $K$ is not
a singleton but all the maps fix a point $p_*$ on the sphere.
Then $p_*$ is outside the original domain. A M\"obius change of
coordinates sending it to infinity makes the letters similarities
with ratios strictly less than one, since their attracting points
remain finite and their derivatives at those points have the original
norms. This coordinate is bi-Lipschitz near $K$, so it preserves all
dimensions here, including those computed with grids.
Restrict the transformed maps to the affine span of the transformed
attractor, which each maps onto itself by invertibility and preservation
of dimension. Continue to write $K$ for that attractor.

Use the notation of Theorem~\ref{sphere:thm:exterior}
and the definition of $\mathcal D(g,w)$ preceding it. Thus $G$
is the closed group generated by the orthogonal parts on the
affine span $E$, and $P_n^V$ is the map induced on $E/V$ by a
product of length $n$.

\paragraph{The stationary measure formula.}
Let $w_i$ now be the one-letter probabilities of a stationary
source satisfying \eqref{cut:forward}, all strictly positive.
Read $P_n$ along the actual word and put $h_V(p)$ equal to the
corresponding entropy rate of $P_n^V$. With the same $E$ and
$G$ as above, the projected measure is exact dimensional and
\[
 \dim\mu=\min_{V\text{ invariant}}
      \left\{\dim V+\frac{h_V(p)}{\sum_i w_i(-\log r_i)}\right\}.
\]
Indeed the common change of coordinates preserves the coding law
up to a bi-Lipschitz map on the attractor. It changes neither
symbol probabilities nor the cut. Each induced orthogonal map
on directions of $E$ is onto, since it is isometric into a
space of the same finite dimension. All the hypotheses of
Theorem~\ref{sim:ordinary} therefore hold on $E$, and that theorem
gives the displayed formula. In the special case of sublinear
entropy of the orthogonal products one may also apply
Corollary~\ref{sim:zero-rotations}. The zero-dimensional case is immediate.

\paragraph{Codes for the attractor and low orders.}
Here is a code version for the other dimensions, allowing the
nonstationary reference of \eqref{sphere:eq:ext-ref}. With independent
reference letters a prefix code formula is given in
\cite[Theorem~1.2]{GW}. We include the proof for the more general
reference because a word selected by a code can have random length.

In Theorem~\ref{sphere:thm:exterior}, $Q$ is a positive
probability on a finite prefix code. Recall that $T(w)$ is the
negative logarithm of the similarity ratio, $\chi_Q=\E T(U_1)$,
and $I_p(Q)$ compares the probabilities of concatenated codewords
with their original cylinder masses. We prove the theorem now.

\begin{proof}
First, $I_p(Q)$ is nonnegative since distinct lists of $n$ codewords
give disjoint cylinders. To see existence fix $m$ large with
$\delta_m<\infty$ and sum $-\log p(v)$ on the complete consecutive
$m$-blocks of any word $w$. This sum differs from $-\log p(w)$ by
at most
\[
                  (\delta_m+\eps)|w|+O_{m,\eps}(1).
\]
For lengths divisible by $m$ this is \eqref{sphere:eq:ext-ref}. For an
incomplete last block use the preceding multiple and extend to
the next multiple, applying monotonicity of cylinder masses.
For $U_1\cdots U_n$ the expectation of the sum per codeword has
a limit. Indeed the unfinished suffix of length less than $m$
at each code boundary evolves by a finite Markov chain. The
expected cost of the newly completed blocks is a function of
the old suffix. Ces\`aro averages of powers of a finite stochastic
matrix converge, so the claim follows. The limsup and liminf of
the original expected costs per codeword therefore differ by at
most $2(\delta_m+\eps)\E|U_1|$. Let $\eps$ tend to zero and then
$m$ to infinity.

For a fixed $Q$ use $n=\lceil(1+\eps)t/\chi_Q\rceil$ independent
codewords and then the original law conditional on that prefix.
Write $P$ for the original cell law at level $t$ and $R$ for this
new cell law. By data processing,
$\KL(R\Vert P)\le n I_p(Q)+o(n)$, since the cylinders are disjoint
and the two conditional laws on each are the same. With probability
$1-o(1)$ the first $n$ codewords have loss at least $t$. On this
event couple the point with one of law $\nu_Q$ by continuing the
same prefix with independent codewords. The two cells determine each
other up to bounded multiplicity. On the exceptional event each
cell label costs $O(t)$ bits. It follows that
\[
           \HH(R)=t\mathcal D(g_Q,Q)+o(t)
\]
by exact dimensionality and the bounded-support grid argument in
Section~\ref{sphere:sec:measure-proof}. The finite probability inequality
\[
            H^{(q)}(P)\ge\HH(R)-c\KL(R\Vert P)
\]
follows by comparing $R$ to normalized $q$-powers of $P$.
Taking the lower limit and then $\eps\downarrow0$ proves the
required lower bound. At order zero we also have
$\dimh K\ge\mathcal D(g_Q,Q)$ directly from the supported law.

For the other direction stop at the first multiple of $m$ letters
of loss at least $t$, using the original reference law. The stopped
words are a complete finite prefix code and
\[
   t\le T(w)<t+mb,\qquad |w|\le(t+mb)/a ,
 \qquad 0<a\le T(i)\le b<\infty
\]
for fixed one-letter bounds. Fix $x_0\in K$ and label each stopped
word by the cell of $g_w(x_0)$ at level $t$. Write $P_i$ for the
total mass of label $i$. The new and original grids determine each
other up to bounded multiplicity since $\diam g_wK\le2^{-t}\diam K$.
Thus their entropies of order $q$ differ by $O(1)$, also at zero.

Color the cells by their indices modulo a fixed integer large
enough that images of $K$ assigned to different cells of the same
color are separated by at least $2^{-t}$. Choose the color with
largest sum $Z$ of $P_i^q$ over occupied cells of that color.
This costs a bounded factor. On those labels put $l_i=P_i^q/Z$
and within each label keep the original conditional word law.
This defines a prefix trial $Q$ with
\[
 \HH(l)-c\sum_w Q(w)\log\frac{Q(w)}{p(w)}
      =\frac{\log Z}{1-q}\ge H^{(q)}(P)-O_q(1).
\]
For $t$ sufficiently large with $m,\eps$ fixed we also have
\[
 I_p(Q)\le\sum_w Q(w)\log\frac{Q(w)}{p(w)}
                     +2(\delta_m+\eps)\E|U_1| .
\]
Indeed every word uses complete $m$-blocks, and the approximation
by sums of the $m$-block costs applies to each word and to the
entire concatenation with no leftover block.

Finally
\[
                      \dim\nu_Q\ge\frac{\HH(l)}{t+mb}.
\]
At each of the first $N$ steps draw a table specifying one word
for every label with its conditional law, independently of all
the chosen labels. Given the tables, two different sequences of
labels use identical words until the first difference. Their
coded points, with arbitrary continuations, are then separated by
at least $2^{-N(t+mb)}$. The cell at level $N(t+mb)$ determines
the sequence up to bounded multiplicity given the tables, whereas
its conditional input entropy is $N\HH(l)$. Let $N\to\infty$ and
use the grid entropy of $\nu_Q$. This argument permits substantial
overlaps within a label.

Since $t\le\chi_Q\le t+mb$ and $\HH(l)=O(t)$, the supremum in the
theorem bounds $H^{(q)}(P)/t$ from below up to an error
$2c(\delta_m+\eps)(1+mb/t)/a+O_{q,m}(1/t)$.
Let $t$ tend to infinity, then $\eps$ to zero and $m$ to infinity.
At zero this bounds the upper box dimension, completing the proof.
\end{proof}

\clearpage
\appendix
\renewcommand{\thesubsection}{\thesection.\arabic{subsection}}
\renewcommand{\area}{Appendices}
\phantomsection
\addcontentsline{toc}{part}{Appendices}

\section{Smoothing on orthogonal groups}\label{sim:sec:acbands}
We first smooth by a matrix polynomial and estimate the error
band by band. A second proof uses real correlations and noise of
bounded displacement. It gives the estimate needed in
Section~\ref{sim:sec:comparison} and allows tests at every fixed
polynomial resolution, as in Proposition~\ref{sim:ac-polynomial-tests}.
The notation and natural logarithms are those of the similarity proof.

Let $K\subseteq\Ox(d)$ be the closed group generated by the letters
$U_a$, and let $H=[K^\circ,K^\circ]$. Write $N_w$ for the counts of the letters
in $w$ and retain $\xi_w=(N_w,U_wH)$. Use the Frobenius distance, normalized Haar
measure on $H$ and its translates on cosets. When $H=\{I\}$ all
the smoothing assertions are immediate. Assume henceforth that
$H$ is nontrivial. We give the short Lie group argument for the
structural facts here. A direct matrix proof, including the
volume estimate, is given on page~\pageref{sim:ac-secants}.

We recall why $H$ is compact, connected, normal in $K$, and its Lie
algebra satisfies $[\mathfrak h,\mathfrak h]=\mathfrak h$.
By the closed subgroup theorem $K$ is a compact Lie group.
Write $\mathfrak k$ for its Lie algebra and $\mathfrak z$ for
the center of that algebra. The Frobenius inner product is
invariant, so
\[
 [\mathfrak k,\mathfrak k]=\mathfrak z^\perp
   =\operatorname{span}\{(\operatorname{Ad}_g-I)X:
                             g\in K^\circ,\ X\in\mathfrak k\}.
\]
Indeed the two spans have orthogonal complement $\mathfrak z$,
using connectedness for the second one. In the complexified
ambient space take the common eigenspaces of the commuting
skew-adjoint matrices in $\mathfrak z$. Each is preserved by
$K^\circ$, which is generated by its exponentials. Commutators
have determinant one on each such space. Hence the Lie algebra
of the closure of $H$ has trace zero on each space and is
orthogonal to $\mathfrak z$. In the reverse direction take the
product of finitely many commutators
$g_i\exp(X_i)g_i^{-1}\exp(-X_i)$, with $g_i\in K^\circ$ chosen
so that the differential in the $X_i$ at zero has image
$\mathfrak z^\perp$. The differential is therefore onto the
Lie algebra of the closure. The submersion theorem gives a
neighborhood of the identity there contained in $H$. The closure
is connected since the products of commutators form a connected
set. Thus $H$ equals its closure, and normality follows by
conjugation. Finally $\mathfrak k=\mathfrak z\oplus\mathfrak h$
gives the asserted bracket identity.

Set $D_H=\dim H$. Haar masses of balls of sufficiently small
radius $r$ are comparable to $r^{D_H}$ by exponential coordinates
and translation. For $R\ge1$ a probability on a coset of $H$ is
\emph{$(R,M)$-spread} if every ball of radius $1/R$ has mass at
most $M R^{-D_H}$. For a word law or subprobability use this term
if the conditional distribution of $U_w$ for each positive-mass
label is $(R,M)$-spread. All coset identifications by translations,
conjugations by $K$ and inversions preserve the condition.

\subsection*{A local polynomial kernel}

\begin{lem}\label{sim:ac-kernel}
Fix an integer $s>D_H+2$. For each integer $N\ge1$ there is a
nonnegative probability density $K_N$ on $H$, invariant under
conjugation by $K$, which is a matrix polynomial of degree at
most $s(N-1)$ and satisfies
\[
 K_N(g)\gg N^{D_H}\quad(\|g-I\|_{\rm F}\le c_0/N),\qquad
         \int_H\|g-I\|_{\rm F}K_N(g)\,\dd g\ll N^{-1}.
\]
One can choose these polynomials on the entire orthogonal group
with Lipschitz constant $O_{K,s}(N^{D_H+1})$ for the operator norm.
There is $M_0\ge1$, depending only on the fixed matrix group and
$s$, such that for any $R\ge1$, if a coset law right multiplied
by independent $K_{\lceil R\rceil}$ noise has density at most
two, the original law is $(R,M_0)$-spread.
\end{lem}

\begin{proof}
Write $d$ for the size of the ambient matrices and put
\[
   r(g)=\frac{\|g-I\|_{\rm F}}{4(d+1)},\qquad
   z(g)=\big(\sqrt{1-r(g)^2}+i\,r(g)\big)^2 .
\]
Here $0\le r\le1/2$, so $z$ is Lipschitz for the operator
distance on the entire orthogonal group. We have $|z|=1$,
$|z-1|=2r$ and
$\Re z=1-2r^2$. In particular $\Re z$ is affine in
$\operatorname{tr}g$ since $\|g-I\|_{\rm F}^2=2d-2\operatorname{tr}g$.

Set $A_N(z)=N^{-1}\sum_{j=0}^{N-1}z^j$ and
$F_N(g)=|A_N(z(g))|^{2s}$. This is nonnegative and
conjugation invariant. On the unit circle,
\[
       |A_N(z)|^2
       =N^{-2}\sum_{j,k=0}^{N-1}T_{|j-k|}(\Re z),
\]
where $T_\ell$ is the Chebyshev polynomial of degree $\ell$.
Thus $F_N$ has matrix degree at most $s(N-1)$. The bounds
$|A_N|\le1$ and $|z^j-w^j|\le j|z-w|$ show that $F_N$ has
Lipschitz constant $O_s(N)$ and is bounded below by a positive
constant when $\|g-I\|_{\rm F}\le c_0/N$ for small fixed $c_0$.
The geometric sum gives
\[
 F_N(g)\ll(1+N\|g-I\|_{\rm F})^{-2s}.
\]
Indeed $|z-1|\,|A_N(z)|\le2/N$.

Write $Z_N=\int_H F_N$. The preceding small ball gives
$Z_N\gg N^{-D_H}$. On
$j\le N\|g-I\|_{\rm F}<j+1$ the Haar mass is
$O(((j+1)/N)^{D_H})$. Thus
\[
 \int_H(1+N\|g-I\|_{\rm F})F_N(g)\,\dd g
 \ll N^{-D_H}\sum_{j\ge0}(j+1)^{D_H+1-2s}
 \ll N^{-D_H}.
\]
It follows that $K_N=F_N/Z_N$ has all the asserted properties.
On the entire ambient orthogonal group it also satisfies
\[
      0\le K_N\ll N^{D_H},\qquad
      |K_N(g)-K_N(g')|\ll N^{D_H+1}
                             \|g-g'\|_{\rm op}.
\]

For the spread bound take $N=\lceil R\rceil$. The noise lies
within $1/N$ of the identity with probability bounded below,
by the small-ball estimate and the local lower bound for $K_N$.
If the input belongs to a ball of radius $1/R$ and the noise
belongs to this neighborhood, their product lies in the
concentric ball of radius $2/R$. By independence, the input
mass of the smaller ball is bounded by a constant times the
output mass of the larger one. The latter is $O(R^{-D_H})$
by the assumed density bound, which need only hold almost
everywhere.
\end{proof}

\subsection*{Bands and matrix coefficients}

In complex $L^2(H)$ use left translation $T_g f(x)=f(g^{-1}x)$.
Write $\PP_n$ for the restrictions of polynomials of total degree
at most $n$ in the entries of the ambient matrices. Both translations
and conjugation by $K$ preserve these spaces unitarily. Put
\[
        W_0=\PP_1\ominus\C\1,\qquad
        W_j=\PP_{2^j}\ominus\PP_{2^{j-1}}\quad(j\ge1).
\]
We omit zero spaces. With $B=2^j$, for unit vectors $x,y\in W_j$
we claim
\begin{equation}\label{sim:ac-coeff}
 \Lip(g\mapsto\langle T_gx,y\rangle)\ll B,\qquad
 \int_H|\langle T_gx,y\rangle|^2\,\dd g\ll B^{-1},\qquad
                    \dim W_j\ll B^{D_H}.
\end{equation}

First, on $\PP_n$ the differential $dT(X)$ for
$\|X\|_{\rm F}=1$ has norm at most $n$. Indeed all monomials
of degree $k$ are matrix entries of $g^{\otimes k}$.
Thus the space is the image under an intertwining linear map
of a direct sum of tensor powers of orders at most $n$, with
multiplicities. Left translation acts on the row indices by the
standard orthogonal action, and the differential is a sum over
the tensor positions. Its eigenvalues on the image are among
those on the direct sum. Since the differential is skew-adjoint,
this bounds its norm for the $L^2$ inner product as well.
By exponential coordinates, and the trivial bound two for
unitary differences away from the identity, we obtain
\[
              \|(T_g-I)|_{\PP_n}\|_{\rm op}
                              \ll n\|g-I\|_{\rm F}\qquad(n\ge1).
\]
This gives the Lipschitz assertion. Evaluation on a left
translation invariant finite dimensional polynomial subspace
of dimension $b$ has norm $\sqrt b$ everywhere: the sum of
squared moduli of an orthonormal basis is constant and has
integral $b$. On $\PP_n$ take a unit vector attaining the
evaluation norm at the identity. By the operator bound its
modulus is at least half that norm on a ball of radius $c/n$.
Integration proves $\dim\PP_n\ll n^{D_H}$.

Next any nonzero left translation invariant subspace
$V\subseteq W_j$ has dimension $b\gg B$. To see this, on $V$
we have the additional bound
\[
                  \|dT(X)|_V\|_{\rm op}\ll b
                        \qquad(\|X\|_{\rm F}=1).
\]
Diagonalize $dT(X)|_V$ with eigenvalues $i\lambda_u$.
Join indices $u,v$ if some $dT(Y)|_V$ has nonzero $(u,v)$ entry.
That entry, as a functional on the complexified Lie algebra,
is an eigenfunctional of $\operatorname{ad}X$ of eigenvalue
$i(\lambda_u-\lambda_v)$, by the bracket identity for the
differential of the action. Hence neighboring values differ
by at most a group constant. Each connected component spans
a subspace invariant under the entire Lie algebra. The trace of
$dT(X)$ there is zero since $\mathfrak h=[\mathfrak h,\mathfrak h]$.
The mean of the corresponding $\lambda_u$ is zero, proving the
bound by paths of length less than $b$. Consequently
$\|(T_g-I)|_V\|_{\rm op}\ll b\|g-I\|_{\rm F}$.
For large $B$ take $N=\lfloor B/(2s)\rfloor$. For each $x\in V$,
\[
                      \int_H K_N(g)T_g x\,\dd g=0 .
\]
Indeed at any evaluation point the change of variables
$y=g^{-1}h$ leaves a polynomial $K_N(hy^{-1})$ of degree at most
$B/2$ paired with $x(y)$, since inversion is transpose.
Subtract the displayed average from $x$ and use
Lemma~\ref{sim:ac-kernel} to get $1\ll b/N$. The bounded bands
satisfy the same dimension lower bound by adjusting constants.

Finally the positive operator
$\int_H(T_gx)(T_gx)^*\,\dd g$ on $W_j$ has trace one and commutes
with left translation. Its largest eigenspace has dimension
$\gg B$ by the preceding argument. Thus its norm is $O(1/B)$.
Testing against $y$ proves the remaining assertion of
\eqref{sim:ac-coeff}.

\subsection*{A finer scale from a fixed number of factors}

\begin{lem}\label{sim:ac-spread}
There is $a>0$ depending only on the group. For every $M\ge1$
there is $R_0(M)$ and for every $0<\eta\le1/2$ there is an
integer $l_0(M,\eta)$ with the following property.
Take $R\ge R_0(M)$ and at least $l_0(M,\eta)$ independent
$(R,M)$-spread coset laws. Multiply the samples in any fixed
order, allowing inversion of any of them and arbitrary fixed
elements of $K$ before, between and after them. After right
multiplication by independent $K_N$ noise with
$N=\lceil R^{1+a}\rceil$, the density on the resulting coset
lies everywhere in $[1-\eta,1+\eta]$. The product before
smoothing is $(R^{1+a},M_0)$-spread with $M_0$ as in
Lemma~\ref{sim:ac-kernel}, independently of $M,\eta$.
For independent word laws these conclusions hold conditionally
on any positive-probability tuple of their labels.
\end{lem}

\begin{proof}
Move the fixed elements and coset representatives to the right.
This only conjugates the independent $H$ factors by fixed elements
of $K$ and changes the final representative. Inversion of a coset
factor likewise preserves the hypothesis. The kernel is unchanged
under the final conjugation, so it suffices to work on $H$.

For an $(R,M)$-spread probability $\lambda$ on $H$ let
$A_\lambda=\int T_g\,\dd\lambda(g)$. For
$a=1/(10(D_H+3))$ we prove
\begin{equation}\label{sim:ac-band-gap}
       \|A_\lambda|_{W_j}\|_{\rm op}
        \le \min\{\rho_M,C_M B^{-a}\},\qquad
        B=2^j\le 2sN,\qquad \rho_M<1 ,
\end{equation}
for all sufficiently large $R$ depending only on $M$ and the
fixed group and kernel. Take $f(g)=\langle T_gx,y\rangle$ as
in \eqref{sim:ac-coeff}. In $\{|f|>2B^{-a}\}$ take a maximal
$1/R$-separated set. The balls of radius
$c\min(1/R,B^{-1-a})$ about its points are disjoint and have
$|f|\ge B^{-a}$ for a sufficiently small fixed $c$.
By \eqref{sim:ac-coeff} the number of points is at most
$C B^{-1+2a}(R+B^{1+a})^{D_H}$. The enlarged balls of radius
$1/R$ cover the set. Its $\lambda$-mass is at most
\[
 C M B^{-1+2a}(1+B^{1+a}/R)^{D_H}
        \ll_M B^{-1+2a+D_H(a+a/(1+a))}\ll_M B^{-a}.
\]
Here $B\le 2s\lceil R^{1+a}\rceil$. This proves the negative
power bound, giving a uniform gap for all sufficiently high bands.

For each of the remaining finitely many bands, failure of a
uniform gap would yield $R\to\infty$, a weakly convergent
subsequence of the probabilities and a convergent subsequence
of input unit vectors with limiting average of norm one.
The weak limit $\lambda_*$ is absolutely continuous with respect
to Haar measure. Indeed, covering any fixed small open ball of
radius $r$ by $O((1+Rr)^{D_H})$ balls gives an upper bound
$O(Mr^{D_H})$ for its limiting mass, and one can work in local
Euclidean charts. By equality in the Hilbert norm inequality
$T_g x$ is constant on a set $S$ of positive Haar measure for
the limiting input vector $x$. Then $x$ is fixed by $S^{-1}S$,
which contains an identity neighborhood by continuity of translations
of $\1_S$ in $L^1$. As $H$ is connected $x$ would be constant,
contrary to membership in a band. This proves \eqref{sim:ac-band-gap}.

For the product of $l$ factors, its smoothed density is
$A_{\lambda_1}\cdots A_{\lambda_l}K_N$. Let $\Pi_j$ be orthogonal
projection onto $W_j$. We have $\|\Pi_j K_N\|_2\le\sqrt{\dim W_j}$
by duality, since $K_N$ is a probability and evaluation has
that norm. Using evaluation once more, the uniform distance from
one is at most
\[
       \sum_{2^j\le2sN}\dim W_j\,
               \prod_{i=1}^l\|A_{\lambda_i}|_{W_j}\|_{\rm op}.
\]
These bands include the entire nonconstant part of $K_N$.
Fix an integer $l_1$ with $a l_1>D_H$. The first $l_1$ negative
power bounds give a convergent geometric series by
\eqref{sim:ac-coeff}, bounded independently of $R$. The remaining
factors contribute at most $\rho_M^{l-l_1}$. Choose $l_0(M,\eta)$
accordingly and apply Lemma~\ref{sim:ac-kernel}. Conditioning the
independent word laws on their individual labels preserves
independence, proving the final assertion.
\end{proof}

\subsection*{How fast can an orthogonal representation move?}

Our second route to smoothing works directly with correlations
and permits noise of bounded displacement. We use operator distance
throughout this argument. A representation of large dimension can
move quickly, but the cost in dimension is only linear. This matters
because the trace of a covariance operator counts each eigenvalue
with its multiplicity.

\begin{lem}\label{sim:ac-speed}
Let $H\subseteq\Ox(d)$ be a compact matrix group whose Lie algebra
$\mathfrak h$ satisfies $[\mathfrak h,\mathfrak h]=\mathfrak h$.
There is a $\delta_H>0$ such that every continuous homomorphism
$\rho:H\to\Ox(j)$, with $m=\max(j-1,0)$, satisfies
\[
 \|d\rho(X)\|\le m\|X\|\quad(X\in\mathfrak h),\qquad
 \|\rho(x)-\rho(y)\|\le m\|x-y\|
       \quad(\|x-y\|<\delta_H).
\]
On all of $H$ one can use $\max(m,2/\delta_H)$ in the second
inequality. In particular $m$ itself works globally for all
sufficiently large $j$. For connected $H$ one can use $C_Hm$
globally in every dimension. These conclusions apply to every
compact connected matrix group with discrete center.
\end{lem}

\begin{proof}
We recall a useful description of the differential that only
uses continuity of $\rho$. The graph is a compact matrix group.
Its Lie algebra consists of pairs $(X,Y)$ generating common
motions $(\exp(tX),\exp(tY))$ in the graph. Projection onto the
first coordinate is injective, since a motion above $I$ is constant.

For surjectivity take $X\in\mathfrak h$, put $u_t=\exp(tX)$ and
$s_t=\max(t,\|\rho(u_t)-I\|)$ for $t>0$. Along a sequence
$t\downarrow0$ let
\[
     t/s_t\to c,\qquad (\rho(u_t)-I)/s_t\to Y .
\]
Then $\max(c,\|Y\|)=1$ and $(cX,Y)$ belongs to the graph Lie
algebra. Indeed, raising the pair to the power
$\lfloor a/s_t\rfloor$ gives the limiting pair
$(\exp(acX),\exp(aY))$ for every $a>0$. This follows at once
from the matrix logarithm at $I$. Inversion gives negative times.
Thus $c>0$. The lift $X\mapsto d\rho(X)$ is linear and preserves
brackets, and $\rho(\exp X)=\exp(d\rho(X))$.

\paragraph{A gap splits the representation.}
Fix $X$ and diagonalize $d\rho(X)$ over $\mathbb C$ with
eigenvalues $i\alpha_1,\ldots,i\alpha_j$, repeated according to
multiplicity. For the $(p,q)$ entry $\psi(Z)$ of $d\rho(Z)$,
\[
    \psi([X,Z])=i(\alpha_p-\alpha_q)\psi(Z).
\]
The norm of $Z\mapsto[X,Z]$ is at most $2\|X\|$. Taking the norm
of the functional on both sides shows that $\psi$ vanishes
identically if $|\alpha_p-\alpha_q|>2\|X\|$. Join indices at
distance at most $2\|X\|$ in the list of frequencies. Each
connected component $S$ now gives a common block for all the
$d\rho(Z)$. Trace on this block kills brackets, hence vanishes
on $\mathfrak h$. In particular $\sum_{q\in S}\alpha_q=0$.

Start with any $p\in S$ and add indices one at a time, each
adjacent to a previous index. The $k$-th addition has distance
at most $2k\|X\|$ from $\alpha_p$. With $s=|S|$ we obtain
\[
 s|\alpha_p|
   \le\sum_{q\in S}|\alpha_p-\alpha_q|
   \le 2\|X\|\sum_{k=1}^{s-1} k
   =s(s-1)\|X\|.
\]
The operator norm of the skew-adjoint generator is the largest
absolute frequency. This proves the first bound, with the
zero-dimensional case immediate.

\paragraph{From speed to chord length.}
By translation it suffices to compare with $I$. Choose
$\delta_H$ so that $\|u-I\|<\delta_H$ gives $u=\exp X$ with
$X\in\mathfrak h$ and $\|X\|\le\pi$. For skew-adjoint $A$ of
norm at most $\pi$, diagonalization gives
$\|\exp A-I\|=2\sin(\|A\|/2)$. When $m>0$, each of the $m$ equal
steps $\exp(d\rho(X)/m)$ therefore has chord length at most
$\|u-I\|$. The triangle inequality gives the claim with no
change of constant. For $m=0$ the image is locally constant,
hence constant if $H$ is connected. Outside the neighborhood
use the diameter bound two. Finally, for a compact connected
group with discrete center, the orthogonal complement of the
bracket span is the center of the Lie algebra, which is zero.
\end{proof}

\subsection*{A uniform estimate for matrix coefficients}

\begin{lem}\label{sim:ac-energy}
Let $H$ and $\delta_H$ be as in Lemma~\ref{sim:ac-speed}.
For every strongly continuous orthogonal action $T$ on a real
Hilbert space, all vectors $x,y$ and every $\|t-I\|<\delta_H$,
\begin{equation}\label{sim:ac-mean-square}
 \int_H |\langle T_t x-x,T_a y\rangle|^2\,\dd a
      \le 2\|t-I\|\,\|x\|^2\|y\|^2 .
\end{equation}
Here and below $\dd a$ denotes Haar probability. There is no
restriction on the dimension of the Hilbert space.
\end{lem}

\begin{proof}
The positive operator
\[
 A_y=\int_H (T_a y)\otimes(T_a y)\,\dd a,
 \qquad (v\otimes v)u=\langle u,v\rangle v ,
\]
has trace $\|y\|^2$ and commutes with the action. The integrand
is continuous in trace norm, and commutation follows by left
invariance. The left side of \eqref{sim:ac-mean-square} is
$\langle A_y v,v\rangle$ for $v=T_t x-x$.

Consider a positive eigenvalue $\lambda$ with eigenspace $V$ of
dimension $j$. Then $V$ is invariant and $j\lambda\le\|y\|^2$.
For $x\in V$ use the diameter bound on one copy of the displacement
and Lemma~\ref{sim:ac-speed} on the other. This gives
\[
 \lambda\|T_t x-x\|^2
   \le\lambda(2\|x\|)(j\|t-I\|\|x\|)
   \le 2\|t-I\|\,\|y\|^2\|x\|^2 .
\]
The kernel contributes zero. Summing over the orthogonal
decomposition proves the estimate.
\end{proof}

\subsection*{Smoothing with bounded displacement}

Return to $H=[K^\circ,K^\circ]$. Its center is discrete since
its Lie algebra is perfect and has an invariant inner product.
We use operator distance on $H$. Haar probability $m_H$ will
be implicit in all function norms and integrals on $H$.
Let $k_r$ be the probability density proportional to
$(1-\|x-I\|/r)_+$, and set $b_r=k_r*k_r$. Both kernels are
invariant under inversion and conjugation by $K$. The second is
supported on $\{\|x-I\|\le2r\}$. For a probability $\lambda$
on a coset of $H$ we write
\[
     \mathcal S_r(\lambda)\quad\text{if}\quad
                 \|\lambda*b_r\|_\infty\le5/2 ,
\]
using Haar probability on that coset. This condition is unchanged
by translations on either side by elements of $K$ or by inversion.

\begin{lem}\label{sim:ac-compact}
Put $h=D_H+2$, where $D_H=\dim H$, and take
\[
                   D=2(h+2)(h+1).
\]
There is $M_*\ge1024$ depending only on $H$ and its embedding
with the following property. Take any real $M\ge M_*$,
$0<r\le M^{-D}$ and $s=r/M$. Let $\lambda$ be the law of a
product of independent coset factors satisfying $\mathcal S_r$.
One may invert any factors and insert arbitrary fixed elements of
$K$. For every integer $l\ge0$, if there are at least $l+4$ such
factors, then
\[
      \|\lambda*b_s-1\|_\infty^2
               \le 2\big(2(3/4)^l+8/M\big).
\]
In particular twenty factors give $\|\lambda*b_s-1\|_\infty\le1/4$.
Every probability dominated by $2\lambda$ then satisfies $\mathcal S_s$.
\end{lem}

\begin{proof}
Move the fixed elements and coset representatives to the right,
conjugating the remaining factors. We may work on $H$.

\paragraph{Correlations.}
Use the strongly continuous action $T_a g(x)=g(xa)$ on real
$L^2(H)$, with $C_{fg}(a)=\langle f,T_a g\rangle$. Write
$A_g$ for the covariance operator in the proof of
Lemma~\ref{sim:ac-energy}.

For square-integrable probability densities $f,g$ set
$V(f)=\|f-1\|_2^2$. Then $C_{fg}$ is a probability density and
\begin{equation}\label{sim:ac-real-corr}
        V(C_{fg})\le\tfrac12 V(f)V(g).
\end{equation}
Indeed $C_{fg}-1=C_{f-1,g-1}$. Each positive eigenspace of
$A_{g-1}$ is invariant and orthogonal to the constants. Such a
space has dimension at least two, since a continuous orthogonal
action of the connected group $H$ on a real line is trivial
and the only translation-invariant functions are constant.
Hence $\|A_{g-1}\|\le V(g)/2$. Apply this to $f-1$.

Since $C_{fg}(ta)=\langle T_{t^{-1}}f,T_a g\rangle$,
Lemma~\ref{sim:ac-energy} gives, for $\|t-I\|<\delta_H$,
\begin{equation}\label{sim:ac-real-mod}
     \|C_{fg}(t\,\cdot)-C_{fg}\|_2^2
        \le 2\|t-I\|\,\|f\|_2^2\|g\|_2^2 .
\end{equation}

\paragraph{Replacing one factor.}
Take $M_*$ large enough that $2r<\delta_H$. Set $B=M^h$.
Call a probability density $g$ a test if
$\|g\|_\infty+r\Lip(g)\le B$. Translates, inverses and their
averages preserve the test bounds. So does $C_{fg}$ whenever
$f$ is a probability density and $g$ is a test.

For $\mathcal S_r(\sigma)$ and $0<\theta\le1/4$ we have
\begin{equation}\label{sim:ac-real-cone}
 \|\sigma*k_{\theta r}\|_\infty
       +r\Lip(\sigma*k_{\theta r})\ll_H\theta^{-(D_H+1)} .
\end{equation}
Indeed $k_r\gg r^{-D_H}$ on the ball of radius $r/2$, by
volume comparison, and hence $b_r\gg r^{-D_H}$ on the ball
of radius $r/4$. Thus $\sigma$ gives every ball of radius
$r/4$ mass $O(r^{D_H})$. The cone at radius $\theta r$ has
height $O((\theta r)^{-D_H})$ and Lipschitz constant at most
this bound divided by $\theta r$. For a difference between
two points integrate over the union of their two balls.
This proves \eqref{sim:ac-real-cone}. In particular
$\sigma*k_s$ is a test for all sufficiently large $M$.

For two tests $f,g$ write $F=C_{fg}$. We claim
\[
   \left|\int F\,\dd\sigma-\int F\,\dd(\sigma*b_r)\right|
                                   \le M^{-1}.
\]
Fix $\|t-I\|\le2r$. Since $f,g$ are probability densities
bounded by $B$, each has squared norm at most $B$. Thus
\eqref{sim:ac-real-mod} gives $\|F(t\,\cdot)-F\|_2\le2B\sqrt r$.
Take $\theta=M^{-(h+2)}$. By \eqref{sim:ac-real-cone},
$\|\sigma*k_{\theta r}\|_2\le\theta^{-h}$ once $M_*$ is large
enough. Integrating $F(x)-F(tx)$ against this density costs at
most $2B\sqrt r\,\theta^{-h}$ by Cauchy--Schwarz. Returning to
$\sigma$ costs at most $2B\theta$ by the Lipschitz bound. The
choice of $D$ gives
\[
  2B\big(\theta+\sqrt r\,\theta^{-h}\big)
  \le 2M^{-2}+2M^{h-(h+2)(h+1)+h(h+2)}
  =4M^{-2}\le M^{-1}.
\]
Average over $t$ with density $b_r$, which commutes with $\sigma$.

\paragraph{Variance along the product.}
For a test $g$ put $f=\int T_a g\,\dd\sigma(a)$, also a test.
Since $\int C_{fg}\,\dd\sigma=\|f\|_2^2$, the preceding bound
with $u=\sigma*b_r$ gives
\[
    V(f)\le\int u C_{fg}-1+1/M\le 3/2+1/M .
\]
Using $V(u)\le3/2$, \eqref{sim:ac-real-corr} and
Cauchy--Schwarz also gives
\[
    V(f)\le \sqrt{3V(f)V(g)/4}+1/M
           \le V(f)/2+3V(g)/8+1/M .
\]
Consequently each step has $V(f)\le(3/4)V(g)+2/M$.
These estimates hold for left convolution as well, by inversion.

Smooth a product of at least $l+2$ factors by one $k_s$.
The last factor gives a test, the next one gives variance at
most two, and the remaining steps give variance at most
$2(3/4)^l+8/M$. Split the full product into two factors and
at least $l+2$ factors, smoothing each part by $k_s$.
Their convolution is $\lambda*b_s$ by centrality. After
subtracting one from the two densities, Cauchy--Schwarz gives
the asserted uniform bound. Take $l=16$ for the last claims.
\end{proof}

\paragraph{Keeping the sharp input bound under discretization.}
One can also deduce the estimate for Borel laws from its
finite-support case without assuming slack in $\mathcal S_r$.
Work on $H$ and fix the radii and the number $k$ of factors.
For $0<t<1$, round every factor and Haar probability to a common
finite mesh. By uniform continuity of the translates of $b_r$,
a sufficiently fine mesh changes each smoothed density by at
most $t$ everywhere. Mix each rounded factor with a proportion
$t$ of the rounded Haar law. Its smoothed density is at most
\[
              (1-t)(5/2+t)+t(1+t)=5/2-t/2 .
\]
The corrected product distribution dominates $(1-t)^k$ times
the rounded product distribution. Let $t$ and the mesh diameter
tend to zero. The corrected products converge weakly to the
original one, so testing against every translate of $b_s$ gives
the same conclusion with the original constants.

\subsection*{Tests at any polynomial resolution}

The preceding argument also gives a form of smoothing in which the
initial spread bound is arbitrary and the required resolution can
be any fixed power of the initial one. The threshold for the initial resolution is
chosen before the test exponent and the accuracy.

\begin{prop}\label{sim:ac-polynomial-tests}
For every $A\ge1$ there is $R_0(A)$ with the following property.
Fix $C\ge0$, $P\ge0$ and $\eta>0$. Let $\lambda$ be the law of a
product of at least $l_0(A,C,P,\eta)$ independent $(R,A)$-spread
coset factors, where $R\ge R_0(A)$. We can invert any factors and
insert arbitrary fixed elements of $K$. If $m$ denotes Haar
probability on the resulting coset, then
\[
   \left|\int F\dd\lambda-\int F\dd m\right|\le\eta
   \qquad\left(\int |F|\dd m\le1,\quad \Lip_{\rm F}(F)\le C R^p\right)
\]
for every real $p\le P$ and every real function $F$ on that coset.
The Lipschitz bound uses Frobenius distance on the coset alone.
The test may depend on all the input laws.
\end{prop}

\begin{proof}
It suffices to use $p=P$. As before we may work on $H$. The operator and Frobenius norms
differ by a factor of at most $\sqrt d$. Put $r=(8R)^{-1}$.
A ball of operator radius $2r$ can be covered by a bounded number
of Frobenius balls of radius $1/R$, by Euclidean packing. Since
$b_r$ has height $O_H(r^{-D_H})$ and support of radius $2r$, every
factor $\sigma$ has $\|\sigma*b_r\|_\infty\le B_0$ with $B_0\ge1$
depending only on $A$ and the group.

\paragraph{Starting the iteration.}
We first reduce this arbitrary bound to $\mathcal S_{r/4}$ in a
fixed number of steps. In any continuous real orthogonal action
$T$ of $H$, suppose $\int T_a y\dd a=0$. For any probability
density $u\le B_0$ we claim
\[
 \int u(a)\|x-T_a y\|^2\dd a\ge c\|y\|^2,\qquad
          c=1/(8m_0^2),\quad m_0=\lceil 2B_0\rceil .
\]
For $y\ne0$ the continuous function $\langle y,T_a y\rangle$
vanishes somewhere by its mean and connectedness. Thus the
distances to $y$ on its orbit include $[0,\|y\|]$. Choose $m_0$
points $T_{a_i}y$ at successive distances $i\|y\|/m_0$ for
$0\le i<m_0$. For each $a$ the points $T_{aa_i}y$ remain separated
by at least $\|y\|/m_0$. At most one is closer to $x$ than
$\|y\|/(2m_0)$. Sum the squared distances with weights $u(aa_i)$
and integrate over $a$. Right invariance gives the claim since
the integrated total weight is $m_0$ and the exceptional weight
is at most $B_0$. The case $y=0$ is immediate.

Apply this to $x=f-1$, $y=g-1$ in the real regular representation.
It gives
\[
   2\left(\int u C_{fg}-1\right)\le V(f)+(1-c)V(g).
\]
The cone estimate \eqref{sim:ac-real-cone} now has an additional
constant depending on $B_0$. Fix a test bound $B\ge1$ large enough
to include all $\sigma*k_{r/4}$, using the cone estimate with this
larger constant. For any fixed $\delta>0$, the
replacement of $\sigma$ by $u=\sigma*b_r$ in an integral of
$C_{fg}$ for two such tests costs at most $\delta$ for sufficiently
small $r$. Indeed choose $\theta$ first to make $2B\theta<\delta/2$,
then take $r$ small enough that $2r<\delta_H$ and the term
$2B\sqrt r\,\|\sigma*k_{\theta r}\|_2$ is at most $\delta/2$,
using \eqref{sim:ac-real-mod} and the cone estimate.
In particular the average $f=\int T_a g\dd\sigma(a)$ is a test.
Since $\int C_{fg}\dd\sigma=\|f\|_2^2$, we obtain
\[
                     V(f)\le(1-c)V(g)+2\delta .
\]
Choose $\delta=c/(4B)$. Start at the last factor smoothed by
$k_{r/4}$, whose variance is at most $B$. A fixed number of
additional steps gives variance at most $1/B$. Pair this with
the first factor smoothed by $k_{r/4}$. Its variance is at most
$B$, so by Cauchy--Schwarz the product has density at most two
after smoothing by $b_{r/4}$. This proves the reduction at a cost
depending only on $A$ and the group.

\paragraph{Reaching the test scale.}
Use $D,M_*$ from Lemma~\ref{sim:ac-compact}. Increase $R_0(A)$
so that the largest power of two $M$ with $M^D\le R$ satisfies
$M\ge M_*$ and $M\ge2$. Then $R\le M^{2D}$. Starting at
$r/4$, replace each consecutive block of twenty factors by its
product and divide the current radius by $M$. The lemma applies
at every step, since all radii are at most $1/R$. After
$2D\lceil P\rceil+e$ rounds the radius $t$ satisfies
$R^P t\le 2^{-e}$. Each resulting law satisfies $\mathcal S_t$.

Choose $M'\ge M_*$ and $l$ so that
$2(2(3/4)^l+8/M')\le(\eta/2)^2$. Choose $e$ large enough that
$2^{-e}\le(M')^{-D}$ and $2C\sqrt d\,2^{-e}\le\eta/2$. A last application
of the lemma to $l+4$ factors gives
$\|\lambda*b_{t/M'}-1\|_\infty\le\eta/2$. Extra independent
factors preserve this estimate by averaging translates. All block
sizes are independent of $R$. Pairing with $F$ costs at most
$\eta/2$ by the $L^1$ assumption, and removing the last smoothing
costs at most $2\sqrt d\,(t/M')\Lip_{\rm F}(F)\le\eta/2$.
\end{proof}

\paragraph{Uniform noise scales.}
Here is a consequence with the same kernel and $M_0$ as in
Lemma~\ref{sim:ac-kernel}. First choose $R_0(A)$ as above.
Next fix $E\ge0$ and $0<\eta\le1/2$. One length threshold works
simultaneously for the conclusion of Lemma~\ref{sim:ac-spread}
with $R^{1+a}$ replaced everywhere by $R^b$, $0\le b\le E$.
Indeed for $N=\lceil R^b\rceil$ and any point $y$ of the output
coset use $F(x)=K_N(x^{-1}y)$. This function has Haar integral one
and is nonnegative. Its Lipschitz constant is bounded by
\[
 C_{K,s} N^{D_H+1}\le
 C_{K,s}2^{D_H+1}R^{E(D_H+1)}.
\]
Its integral against $\lambda$ is the density at $y$ after adding
the noise. Proposition~\ref{sim:ac-polynomial-tests} gives the
claimed estimate and Lemma~\ref{sim:ac-kernel} gives the spread
bound before smoothing. Conditioning on a positive-probability
tuple of separate labels again preserves independence.

\subsection*{An alternative argument using real matrices}

For the qualitative smoothing statement, the local linear estimate
can be replaced by any polynomial bound in $j$. We give a direct
way of getting such a bound. It uses near commutation of real
matrices and avoids differentiating the representations.

Use the operator norm $\|\cdot\|$ unless indicated otherwise.
Write $\|X\|_*=\|X\|+\|X\|_{\rm F}$. This norm is strictly convex,
is invariant under orthogonal changes of basis on both sides,
and is comparable to the operator norm in the fixed source space.

Let $H$ be a compact connected subgroup of $\Ox(d)$ with discrete
center. There is $C_H<\infty$ such that for every $j$ and every
continuous homomorphism $\rho:H\to\Ox(j)$,
\[
             \|\rho(x)-\rho(y)\|
           \le C_H(j+1)^{10}\|x-y\|\qquad (x,y\in H).
\]

\begin{proof}
First fix $U\in\Ox(j)$ and let $W$ run through a connected
subgroup of $\Ox(j)$. Put $V=WUW^{-1}$. Suppose
$\|UV-VU\|\le\epsilon^2$ for all $W$, where $0<\epsilon\le1$.
We claim
\begin{equation}\label{sim:ac-orbit}
             \|U-V\|^2\le 29(j+1)^5\epsilon .
\end{equation}
The point is that every squared distance in this connected
family is an approximate spectral value of a single operator.
On real $j$ by $j$ matrices put
\[
  D_U(Y)=2Y-UYU^{-1}-U^{-1}YU .
\]
This operator is symmetric in the Frobenius inner product.
For $\lambda=\|U-V\|^2>0$ let $A=(U-V)^*(U-V)$ and put
\[
       P=\epsilon((\lambda+\epsilon)I-A)^{-1},\qquad Y=PW .
\]
The top eigenvalue of $A$ is $\lambda$, so $\|P\|=\|Y\|=1$.
Expanding $A=2I-U^{-1}V-V^{-1}U$ gives
\[
 \|AU-UA\|\le 2\epsilon^2,\qquad
 D_U(W)-AW=(V^{-1}U-UV^{-1})W .
\]
The inverse identity gives $\|PU-UP\|\le2\epsilon$. Thus
$\|D_U(PW)-P D_U(W)\|\le4\epsilon$. Since
$PA-\lambda P=\epsilon(P-I)$, we get
$\|D_U(Y)-\lambda Y\|\le7\epsilon$.

Take $n=(j+1)^2$ and $a=(28nj+1)\epsilon$. If a squared
distance reaches $na$, connectedness supplies matrices $Y_i$
as above at $\lambda_i=ia$, $1\le i\le n$. Symmetry gives
\[
 |\lambda_i-\lambda_k|\,|\langle Y_i,Y_k\rangle_{\rm F}|
 \le 14j\epsilon ,
\]
using $\|Z\|_{\rm F}\le\sqrt j\,\|Z\|$ twice. Their Gram matrix
has diagonal entries at least one and off-diagonal entries of
modulus less than $1/(2n)$. This gives $n$ independent matrices
in dimension $j^2$, a contradiction. Since
$na\le29(j+1)^5\epsilon$, this proves \eqref{sim:ac-orbit}.

For a representation $\rho$ let $L$ be the least nonnegative
constant satisfying
\[
    \|\rho(x)-I\|\le \tfrac14+L\|x-I\|_* \qquad(x\in H).
\]
It is finite by continuity at the identity and compactness.
If positive it is attained at some $x\ne I$, by maximizing
the quotient on $\{\|\rho(x)-I\|\ge1/4\}$. The additive error
can be removed. For $Q=\rho(y)$ and $b=L\|y-I\|_*$ take
$n=\lceil1/(4b)\rceil$ if $b>0$, and any positive integer $n$
if $b=0$. For $0\le i<n$ we have $\|Q^i-I\|\le1/4+ib\le1/2$
by applying the estimate to $y^i$. Summing the powers gives
\[
 n\|Q-I\|\le\|Q^n-I\|+\tfrac n2\|Q-I\|,
 \qquad \|Q-I\|\le16b .
\]
Hence $\Lip(\rho)\ll_d L$ by translation.

Suppose along a sequence $L/(j+1)^{10}\to\infty$ and choose
maximizers $x$. Write $r=\|x-I\|$. Then $Lr\asymp_d1$.
Passing to a subsequence, $(x-I)/r\to X$ with $\|X\|=1$.
In exponential coordinates $X$ belongs to the Lie algebra of $H$
and $y=\exp(\tfrac12\log x)=I+rX/2+o(r)$ belongs to $H$.
For $z=hyh^{-1}$, $h\in H$, expanding about $I$ gives
$\|yz-zy\|=O(r^2)$ uniformly. The Lipschitz estimate gives
$\|\rho(yz)-\rho(zy)\|=O(r)$. Apply \eqref{sim:ac-orbit} with
$U=\rho(y)$, $W=\rho(h)$ and $\epsilon=C\sqrt r$ to get
\[
     \|\rho(z)-\rho(y)\|^2\ll_d (j+1)^5\sqrt r=o(1).
\]
Thus $v=xzy^{-1}$ satisfies $\rho(v)=\rho(x)+o(1)$. Maximality gives
$L\|x-I\|_*\le L\|v-I\|_*+o(1)$. Divide by $Lr$ and let $r\to0$.
For every $h\in H$ we obtain
\[
        \|X\|_*\le\big\|\tfrac12(X+hXh^{-1})\big\|_* .
\]
Strict convexity implies $hXh^{-1}=X$. Then $\exp(tX)$ is a
nonconstant one-parameter subgroup of the center, a contradiction.
\end{proof}

Here is how the weaker estimate still suffices. In the regular
action, cut the spectrum of $A_g$ at $Y^{-6}$, where $Y\ge2$
bounds both $\|f\|_2$ and $\|g\|_2$. Above the cut the dimension
is at most $Y^8$ by the trace bound. For $v=T_{t^{-1}}f-f$
the two parts therefore give
\[
 \|C_{fg}(t\,\cdot)-C_{fg}\|_2^2=\langle A_gv,v\rangle
 \le Y^4 C_H^2(1+Y^8)^{20}\|t-I\|^2+4Y^{-4}.
\]
For $\|t-I\|\le2Y^{-96}$ this is $O_H(Y^{-4})$. In the
replacement argument take $Y=M^{(h+2)(h+1)}$. This proves
the same smoothing conclusion under the more restrictive
condition $r\le M^{-96(h+2)(h+1)}$.

\subsection*{A direct matrix proof of the group facts}
\phantomsection\label{sim:ac-secants}
We give the argument without invoking the closed subgroup theorem.
Throughout
this argument $\|\cdot\|$ denotes operator norm. For a compact
subgroup $L\subseteq\Ox(d)$ let $V(L)$ consist of the real matrices
$X$ such that, for every prescribed positive sequence $t_i\to0$,
there are $u_i\in L$ with $(u_i-I)/t_i\to X$. Products, inverses
and changes of scale make $V(L)$ a vector space. It contains every
limit $X$ of normalized secants $(g_i-I)/r_i$ in $L$, with
$r_i=\|g_i-I\|\to0$. Indeed, for fixed $t>0$ take a subsequential
limit $u\in L$ of $g_i^{\lfloor t/r_i\rfloor}$. Telescoping
twice gives
\[
   \|g^k-I-k(g-I)\|\le \tfrac12 k(k-1)\|g-I\|^2
   \qquad(g\in L),
\]
so $\|u-I-tX\|\le t^2/2$. Making this choice at each $t_i$
proves the assertion.

Let $P$ be a linear projection onto $V(L)$ and set $p(g)=P(g-I)$.
For $g,h\in L$ sufficiently close to $I$,
\begin{equation*}
  \|g-h\|\le 2\|p(g)-p(h)\|.
\end{equation*}
Otherwise take violating pairs tending to $I$. A subsequence of
$(gh^{-1}-I)/\|g-h\|$ tends to a unit vector of $V(L)$ and
multiplying on the right by $h$ gives the same limit, a contradiction.

To relate this description to Lie notation, $X\in V(L)$ if and
only if $\exp(tX)\in L$ for all real $t$. Indeed $X$ is
skew-adjoint by orthogonality, so $u_i$ and $\exp(t_iX)$ are
orthogonal and differ by $o(t_i)$. For $t>0$ their respective
$\lfloor t/t_i\rfloor$ powers differ by $o(1)$, and inversion
handles negative $t$. The converse follows by differentiation.
The map $X\mapsto p(\exp X)$ on $V(L)$ has derivative the identity
at zero. The inverse function theorem on this vector space, with
the local injectivity of $p$, identifies a neighborhood of $I$ in
$L$ with a neighborhood of zero in $V(L)$. Thus $V(L)$ is the
matrix Lie algebra of $L$ and $L^\circ$ is generated by its
exponentials. Conjugation preserves $V(L)$, so differentiating
conjugation by exponentials gives closure under brackets.

Now take $L=\overline H$ for $H=[K^\circ,K^\circ]$.
The commutators form a connected set containing $I$. Their finite
products and then the closure show that $L$ is connected.
It is normal in $K$ and contained in $K^\circ$. Its center
is discrete. Indeed, if $z$ is central in $L$, all $gzg^{-1}$
with $g\in K^\circ$ commute with $z$. When $g$ is close to $I$
they equal $z$, by simultaneous unitary diagonalization and the
positive separation between distinct eigenvalues of $z$. Thus $z$
commutes with $K^\circ$. Each complex eigenspace is invariant
under $K^\circ$, so every element of $L$ has determinant one
on it. Consequently the eigenvalues of $z$ are roots of unity
of orders at most $d$.

We show $[L,L]=L$ using only first-order variations of products.
If this subgroup were proper, connectedness would give points
$y\in L\setminus[L,L]$ arbitrarily close to $I$. Put
$Q(X)=\|X\|+\|X\|_{\rm F}$. For $\varepsilon\downarrow0$
choose such a $y$ with $Q(y^{-1}-I)<\varepsilon^2$ and a
finite $\varepsilon$-net $g_1,\ldots,g_m$ of $L$. Over $v_j\in L$
minimize
\[
    Q(x-I)+\varepsilon\sum_j\|v_j-I\|,\qquad
    x=\left(\prod_j[g_j,v_j]\right)y^{-1},
    \qquad [g,v]=gvg^{-1}v^{-1}.
\]
Comparison with $v_j=I$ gives $0<r=\|x-I\|<\varepsilon^2$
and $\sum_j\|v_j-I\|<\varepsilon$. In particular all prefixes
of the product are within $2\varepsilon$ of $I$. Pass to a
subsequence for which $(x-I)/r\to X\in V(L)$, $\|X\|=1$.

For any $g\in L$, take $g_j\to g$ from the nets and replace
$v_j$ by $a v_j$ where $a=I+rX/2+o(r)\in L$. With
$B=[g_j,v_j]$ and $A$ the product preceding $B$, the new
residual is
\[
   x'=A\big((g_j a g_j^{-1})(B a^{-1} B^{-1})\big)A^{-1}x.
\]
As $A,B\to I$ we obtain $(x'-I)/r\to(X+gXg^{-1})/2$.
The increase in the penalty is at most
$\varepsilon\|a-I\|=o(r)$. Minimality therefore gives
$Q(X)\le Q((X+gXg^{-1})/2)$. Equality in the Frobenius
triangle inequality forces $gXg^{-1}=X$. This holds for every
$g$, contradicting discreteness of the center since
$\exp(tX)\in L$. We conclude $L=[L,L]\subseteq H$, so
$H=L$ is compact, connected and normal. Its Lie algebra
$\mathfrak h=V(H)$ has zero center. The following trace
argument also explains why the bracket calculation can be
done with secants. For any compact matrix group $L$, suppose
$X\in V(L)$ commutes with $V(L)$. For $U\in L$ put
$Y=UXU^{-1}-X\in V(L)$. Since $XY=YX$,
\[
 \operatorname{tr}(Y^2U)=
 \operatorname{tr}\bigl(Y(UX-XU)\bigr)=0.
\]
But $\operatorname{tr}(Z^2)=-\|Z\|_{\rm F}^2$ for $Z\in V(L)$.
By compactness, $\operatorname{tr}(Z^2U)<0$ uniformly over its
unit sphere when $U$ is close to $I$. Thus $Y=0$ there and the
closed subgroup fixing $X$ contains $L^\circ$. For $L=H$ this
puts $\exp(tX)$ in the discrete center and forces $X=0$.
Invariance of the Frobenius inner product now gives
$[\mathfrak h,\mathfrak h]=\mathfrak h$. Finally
$(\operatorname{Ad}_g-I)X\in\mathfrak h$ for $g\in K^\circ$
and $X\in\mathfrak k$, by taking the velocity of
$g\exp(tX)g^{-1}\exp(-tX)$. Differentiation in $g$ gives
$[\mathfrak k,\mathfrak k]\subseteq\mathfrak h$ and perfectness
of $\mathfrak h$ gives the reverse inclusion.

Set $D_H=\dim H=\dim V(H)$. By the local projection bound and
the preceding chart, $p$ is bi-Lipschitz on a small ball $B$
about $I$ in $H$ and $p(B)$ contains a fixed ball in $V(H)$.
Write $m(r)$ for the Haar mass of an operator ball of radius
$r$, independent of its center. For $0<r\le1$, integrate
$\mathbf1_{\{\|p(g)-x\|<Cr\}}$ over $H$ and a fixed ball
inside $p(B)$, using Lebesgue measure on $V(H)$ and
$C>\|P\|$. For each $x$ the section contains an operator ball
of radius $r$ in $H$, whereas each $g$ contributes at most
$O(r^{D_H})$. This proves $m(r)\ll r^{D_H}$. Conversely,
take $g\in B$ and integrate $\mathbf1_{\{\|p(g)-x\|<r/4\}}$
over a fixed ball containing the unit neighborhood of $p(B)$.
Each $g$ contributes a constant times $r^{D_H}$, and each
nonempty $x$-section lies in a ball of radius $r$ in $H$ by
the inverse bound. Positivity of the mass of $B$ gives
$m(r)\gg r^{D_H}$. Norm comparison yields the same estimates
for Frobenius balls.

\clearpage
\renewcommand{\area}{Sources and Lean verification}
\section{Sources and scope of formal verification}\label{formal}

The links here point to Lean~4 at a fixed revision. The table
gives entry points for all the principal results of
Chapter~\ref{part:results}. Each file displays the hypotheses and
conclusions in Lean. The formal proofs sometimes take a different
route from the proofs in this paper.

\begin{center}
\small
\begin{tabular}{@{}p{.25\linewidth}@{\hspace{.03\linewidth}}p{.72\linewidth}@{}}
\toprule
Entry & Hypotheses and conclusions\\
\midrule
\href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/papers/cut-overlaps/Line.lean}{Interval measures}
 & Theorem~\ref{line:th:analytic}, Corollary~\ref{line:cor:iid}
and Proposition~\ref{line:p:periodic}, including the recurrence
test with pairs.\\[4pt]
\href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/papers/cut-overlaps/Domain.lean}{Plane measures}
 & Theorems~\ref{plane:thm:real} and~\ref{plane:th:analytic}.
The tests use multipliers of all nonempty words.\\[4pt]
\href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/papers/cut-overlaps/Attractors.lean}{Attractors}
 & Theorems~\ref{line:t:formula} and~\ref{plane:t:formula}.
All four dimensions and the ordinary covering limit, including
the variational case.\\[4pt]
\href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/formal/CutOverlaps/SevenExample.lean}{Seven maps}
 & Example~\ref{plane:ex:seven}. The maps on the disk, both
attractors, freeness, the pressure zeros and the projection
obstruction.\\[4pt]
\href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/papers/cut-overlaps/Similarity.lean}{Similarities}
 & Theorem~\ref{sim:ordinary}, including the attained minima on
all invariant quotients and the dimensions of fibres.\\[4pt]
\href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/papers/cut-overlaps/Compatibility.lean}{Common states}
 & Theorems~\ref{sim:main}, \ref{sim:cost} and~\ref{sim:thm:tail}.
The quotients can vary with the common state.\\[4pt]
\href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/papers/cut-overlaps/Conformal.lean}{Conformal systems}
 & Theorems~\ref{sphere:thm:main}, \ref{sphere:thm:intrinsic},
\ref{sphere:thm:low-order} and~\ref{sphere:thm:exterior},
including the prefix-code formula.\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Real analytic systems}\label{formal:line}

The arguments combine \cite{AO,DP,QB,Cut} and the addendum
to~\cite{DP}. The interval measure theorem takes the maps on
$[0,1]$, the derivative assumptions, the absence of a common
fixed point and the stationary law with positive letters and
\eqref{cut:forward}. It constructs the limit of prefix products
at zero on every path. The rate uses the entropy of the actual
maps on the closed interval. The exponent integrates the
single-letter loss at the coded point of the shifted path.
The result gives exact local dimension and Hausdorff dimension.
The independent version takes the letter probabilities, proves
existence and uniqueness of the invariant probability, sums over
spellings of a map and identifies the derivative integral.

The \href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/formal/CutOverlaps/PairCriterion.lean}{adjacent exchange test}
complements the periodic criterion.
The \href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/formal/CutOverlaps/PairPeriodTests.lean}{periodic calculation}
uses the analytic linearization of a single generator, with no
common chart supplied. The \href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/formal/CutOverlaps/StepTelescoping.lean}{sliding
averages} give the discrete entropy argument of
Chapter~\ref{part:analytic}. For the set theorem the
\href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/formal/CutOverlaps/HistoryRealAttractor.lean}{interval construction}
proves existence and uniqueness of the nonempty compact
invariant set. The pressure uses the supremum of the absolute
derivative on $[0,1]$. The proof includes the two branches
according to projective conjugacy, and equality on the attractor
detects equality of the maps even at different word lengths.

For the \href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/papers/cut-overlaps/Companion.lean}{copying example}, the formal construction starts
from the random blocks. It includes stationarity, the two cut
laws, the divergence of the information with the coded point,
the two finite entropy bounds and the equality of pressure zeros.

\subsection{Holomorphic systems}\label{formal:plane}

The classification uses \cite{RM}. Sections~\ref{cut:sc:cuts},
\ref{cut:sc:sample}, \ref{joint:sc:tree}
and~\ref{joint:sc:returns} use the stationary method of~\cite{Cut}.
The local comparisons and the example come from~\cite{CM}.
Proposition~\ref{joint:p:two} uses the graph argument of~\cite{HP,DP}.
The distinct-product argument from
Section~\ref{plane:sec:complex-projective} onwards comes from~\cite{HP}.

The plane statements start with holomorphic injections on a
connected open set whose images have compact closures inside it,
and no common fixed point there. The measure theorem takes the
same source assumptions as on the interval. It gives convergence
from every initial point in the domain and computes the entropy
of products as functions on the original domain. In case III
one can use any injective analytic coordinate giving real
homotheties. The quotient labels record actual functions on
$\C/V$. The zero subspace gives the original labels, and the
whole space has rate zero.

For sets, \href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/formal/CutOverlaps/HistoryVarFinal.lean}{the plane theorem}
uses the supremum derivative norm on the compact attractor and
retains every original length. In case III the supremum ranges
over stationary ergodic laws, including laws on subalphabets.
Neither a cut assumption nor letter positivity enters here.
The inner minimum is attained. Appendix~\ref{alt:plane} explains
the two choices of blocks in this proof.

The \href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/papers/cut-overlaps/Coast.lean}{four-disk argument} includes the additive precision
bound in \eqref{line:eq:edge}. One can supply a \href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/papers/cut-overlaps/Comparison.lean}{comparison
table} at a fixed length and use it at that same length or at
any larger one. The \href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/papers/cut-overlaps/Chain.lean}{interval} and \href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/papers/cut-overlaps/Atlas.lean}{plane} estimates
track the passage from local comparisons to pressure. The
\href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/papers/cut-overlaps/Survey.lean}{simultaneous tests} use the same observations for all
the alternatives.

\subsection{Similarities and common states}\label{formal:sim}

The similarity arguments combine \cite{DR,CS,Cut}. Under
\eqref{cut:forward} the \href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/papers/cut-overlaps/Similarity.lean}{dimension theorem} starts with
the original similarities. It gives the simultaneous minima
for arbitrary orthogonal products. Almost every conditional measure
on the fibres of each invariant projection is exact dimensional
with dimension equal to the drop. The \href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/papers/cut-overlaps/Bridges.lean}{conditional law
of a bridge}, \href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/papers/cut-overlaps/Exchanges.lean}{changes of order} and \href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/papers/cut-overlaps/Packets.lean}{point
observations} give separate entry points into the proof.

Under \eqref{cut:reverse}, the \href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/papers/cut-overlaps/Compatibility.lean}{state-dependent theorem}
takes a stationary ergodic source. It constructs the common states
and allows the invariant family of subspaces to depend on them.
The bounds for a fixed subspace require full support. The proof
includes the examples showing sharpness of the infimum and of
the weak second-moment threshold. The \href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/papers/cut-overlaps/Boundary.lean}{equality cases}
separate bounded densities from densities with all finite moments.

For Appendix~\ref{sim:sec:acbands}, the \href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/papers/cut-overlaps/Smoothing.lean}{polynomial
kernel} and its recovery bound use the algebraic commutator
subgroup of the identity component. The \href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/papers/cut-overlaps/Comparison.lean}{Lie algebra
calculation} identifies its tangent space. The \href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/papers/cut-overlaps/Speeds.lean}{linear
speed bound} leads to the mean-square estimate and the stated
smoothing exponent. The \href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/papers/cut-overlaps/Bands.lean}{second
argument} includes the real matrix bound and the uniform result
for Lipschitz tests on a coset.

\subsection{Higher-dimensional conformal systems}\label{formal:sphere}

Chapter~\ref{part:conformal} integrates the geometry, derivative
estimates, coding and restriction arguments of~\cite{MO}.
The \href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/papers/cut-overlaps/Conformal.lean}{dimension theorems} start from the conformal system.
When there is no common fixed point on the sphere, the entropy
counts the actual restricted maps on the smallest generalized
sphere. For orders strictly between zero and one the proof
computes the spectrum from those restrictions. When there is a
common exterior fixed point, it reduces the problem to similarities.
For the prefix-code supremum the formal proof also permits one to
restrict to trials with a common vector of letter counts.

\paragraph{How to check the statements.}
The \href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/papers/cut-overlaps/Coverage.md}{proof guide} gives the main entry
points. The \href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/papers/cut-overlaps/README.md}{build instructions} use the
pinned Lean toolchain and package versions.
The \href{https://github.com/AxelHu/math-research/blob/da67ab7b6650ee3a031a23c46922b9131ea750a2/papers/cut-overlaps/Audit.lean}{declaration audit} follows dependencies
through the imported libraries and checks the axiom list.
Individual entries establish their displayed statements.
The coverage of a main theorem does not assert a separate
formal proof of every auxiliary argument or illustration.

\clearpage
\renewcommand{\area}{The planar variational argument}
\section{Two block laws suffice in the plane}\label{alt:plane}

Here is a second proof of the set formula in case III of
Theorem~\ref{plane:t:formula}. It uses the independent measure
formula for real homotheties, contained in
Corollary~\ref{sim:zero-rotations}, and the arithmetic argument
of Chapter~\ref{part:interval}. The key point is that only one
exceptional line can need attention after a first choice of blocks.

Work in the homothetic coordinate of Section~\ref{plane:s:reduction},
with $f_i(z)=a_i z+b_i$, $a_i\in\R$, $0<|a_i|<1$. Write $K$
for the attractor in this coordinate. For a stationary law $\nu$ set
\[
 S_V(\nu)=\dim V+R_V(\nu)/\chi(\nu),\qquad
 \chi(\nu)=-\E_\nu\log|a_{w_0}|.
\]
All subspaces are real. The quotient entropy rate $R_V$ is the
infimum of the finite-window map entropies divided by window
length, by subadditivity. We prove
\[
 \overline{\dim}_{\rm B} K
 \ \le\ \sup_{\nu\ {\rm ergodic}}\min_V S_V(\nu)
 \ \le\ \dimh K .
\]
Here and below the supremum is over stationary ergodic laws.
There is no restriction on which letters they use.

\subsection{The exceptional line}\label{alt:line}

Fix $t\le2$ and suppose $S_0\ge t$. Since $S_{\C}=2$,
a subspace with $S_V<t$ must be a line. Two distinct such
lines would give
\[
 t\le R_0/\chi\le (R_U+R_V)/\chi<2(t-1)\le t,
\]
since the two quotient maps together determine the map.
Taking $t=\min(2,S_0)$ shows also that the minimum exists.
This observation applies to any finite system of nonzero real
homotheties with contraction ratios less than one.

On the probability simplex of a fixed finite block alphabet,
choose the blocks independently. For a \emph{fixed} $V$, the
condition $S_V<t$ is open, since one finite-window entropy
witnesses it and that entropy is continuous, including at zero
weights. Suppose $t>\dimh K$, the block maps are compositions
of the original maps and $S_0\ge t$ all along a continuous
path of block laws. At each point the independent measure
formula gives $\min_V S_V\le\dimh K$, by dropping unused
letters and using that the resulting measure is supported on
$K$. The exceptional line exists and is unique. Its open sets
of occurrence are disjoint and cover the path. By connectedness,
the line is constant. A mixture here chooses a fresh component
at each draw. A mixture of the two infinite product laws would
not give this argument.

\subsection{Recovering padded blocks}\label{alt:recover}

Fix one ergodic $\nu$, with letter frequencies $p_i$. A block
will consist of a typical central word $w$ with the same short
word $h$ attached on both sides. We give the precise recovery
property first. It is important that blocks of two different
lengths can be used together.

Enumerate the alphabet by $1,\ldots,M$. For length $n$ restrict
to words for which, at each prefix of length $j\le n$, the
number of occurrences of $i$ differs from $jp_i$ by at most
$\eta_n n$, where $\eta_n\downarrow0$ can be chosen to give
probability tending to one. Indeed the maximal prefix error
divided by $n$ tends to zero almost surely by the ergodic
theorem. For $0<e<1$ take $h=h(e,n)$ with counts
\[
                  \big\lfloor n(e p_i+e^{i+1})\big\rfloor .
\]
Choose any one order for each pair $(e,n)$. We call a condition
eventual if it holds for every sufficiently small $e>0$ and,
for each such $e$, every sufficiently large $n$. Finite
intersections preserve this convention.

\paragraph{Recovery property.}
Fix a quotient, using coordinates in which its maps have the
same scalar linear parts. For an eventual set of pairs we can
label each typical $w$ with at most $(n+1)^C$ labels, where $C$
is fixed. In any list of padded blocks from this set, knowledge
of the pairs, the labels in order and the composite quotient
map determines every central quotient map in order. For a
zero-dimensional quotient this is automatic. For a fixed
finite list of other quotients we can intersect the eventual
sets and keep separate labels.

\paragraph{Reduction to one scalar.}
Record the central counts, so two spellings with matching
labels at one position have the same slope. Work with one
coordinate of translation in the quotient. Write $A_w,B_w$
for the slope and this translation, and put $c=A_h$. If two
suffixes have translation difference $\delta$, prepending
$hwh$ on one side and $huh$ on the other changes it to
\[
                  c(B_w-B_u)+A_wc^2\delta .
\]
In a collision the first position must therefore satisfy
\[
          \Delta=\frac{B_w-B_u}{A_wc}=-\delta .
\]
The number $\Delta$ belongs to the ring generated by the
slopes, their inverses and the single-letter translations
in this coordinate. We show that it vanishes, by bounding it
at suitable places. The ring includes the inverse slopes, so
the denominators remain units under all the specializations
used below.

\paragraph{A test at one place.}
Use a ring homomorphism followed by a complex or a
non-Archimedean absolute value $|\cdot|_v$. Put
$d_i=\log|a_i|_v$ and $\alpha=\sum_i p_i d_i$. If some $d_i$
is nonzero, the polynomial
\[
                  \beta(e)=e\alpha+\sum_i e^{i+1}d_i
\]
has constant nonzero sign for small positive $e$, agreeing with
the sign of $\alpha$ when $\alpha\ne0$. For fixed such $e$,
$\log|c|_v=n\beta(e)+O(1)$ and
$\log|A_w|_v=n\alpha+o(n)$ uniformly on the typical words.
The prefix bounds and the translation sum give
\[
                 |B_w|_v\le 2^{n\max(0,\alpha)+o(n)} .
\]
For any prescribed $b>0$ this yields $|\Delta|_v\le b$
eventually in every collision. Indeed, if $\beta>0$, divide
the translation bound by $|A_wc|_v$. If $\beta<0$, the two
coefficients in the suffix recursion satisfy
$|c(B_w-B_u)|_v\le b/2$ and $|A_wc^2|_v\le1/2$ eventually.
Starting at zero keeps every suffix difference bounded by $b$,
even when different eligible pairs are used in succession.
Use the equality $\Delta=-\delta$ in this case.

If all $d_i=0$, then $|\Delta|_v=|B_w-B_u|_v$. In the
non-Archimedean case a fixed bound follows from the
single-letter translations. In the complex case $B_w$ lies
in a disk of radius $O(n)$, so recording its unit square costs
only polynomially many labels and bounds the difference.

\paragraph{From boundedness to equality.}
For clarity we specify the order of choices in the arithmetic
argument of Theorem~\ref{line:t:mobius-selection}. Present the
ring inside $\mathbb Z[t_1,\ldots,t_r,1/P][\theta]$ as there,
inverting also the discriminant of the monic relation for
$\theta$. First use the valuations at the nonconstant factors of
$P$ and at infinity in each variable, with all conjugates of
$\theta$. Where arbitrarily small bounds are available use
the bound one. Inverting the conjugate matrix gives the fixed
denominator and degree bounds of \eqref{line:eq:mobius-coeff}
for the power basis coefficients of $\Delta$. Only now choose
a finite grid of rational specializations off $P=0$ on which
evaluation detects the bounded-degree numerators. At each
specialization use all roots, the usual absolute value and
the prime places for the denominators of the parameters and
of $1/P$ there. The same inversion bounds each specialized
rational coefficient at those places. All other primes are
integral, so only finitely many rational values occur.
Interpolation leaves a finite set of possible $\Delta$.
For $r=0$ only the second step is needed.

Finally the original absolute value has $d_i<0$ for every $i$.
Choose its bound smaller than every nonzero modulus on that
finite list. Intersect the finitely many eventual sets and
concatenate their labels. We get $\Delta=0$. Do this in each
coordinate. The first central maps are equal and the padded
map can be cancelled. Induction proves the recovery property.

\subsection{The two choices and the converse bound}\label{alt:finish}

Suppose some ergodic $\nu$ has $\min_V S_V(\nu)>t>\dimh K$.
For an eventual pair draw the central word with its original
law, replacing every atypical outcome by a fixed typical word.
For a prescribed $V$, let $X_V$ be the resulting central map
on that quotient, $Z_V$ its label, and $L$ the negative log
slope modulus of the padded block. Then
\[
 \HH(X_V\mid Z_V)\ \ge\ nR_V(\nu)-o(n),\qquad
 \E L=n\chi(\nu)+O(en)+o(n).
\]
Indeed the replacement costs at most one bit plus the atypical
probability times $n\log M$, by revealing the replacement event
and the original spelling on it. The labels cost $O(\log n)$
and the slope estimate follows from the counts. Thus for a
fixed finite list of $V$ we can arrange simultaneously
\[
         \HH(X_V\mid Z_V)\ge(t-\dim V)\E L .
\]
Recovery shows that the independent block law has $S_V\ge t$.
In fact, condition on the labels of $k$ draws. The composite
quotient map determines the $k$ central maps, whose conditional
entropies add. The same lower bound holds for mixtures of
eligible block laws at each draw, by also revealing the
component labels and averaging both sides.

Choose the first law for $V=0$ alone. It has an exceptional
line $U$ by Section~\ref{alt:line}. Choose the second for
$0$ and $U$, retaining the first recovery scheme for $0$.
Only the second law needs recovery on $U$. On the disjoint
union of the alphabets, the straight path between the laws
keeps $S_0\ge t$ by the mixture observation. The first
exceptional line must therefore remain exceptional at the
second endpoint, contradicting $S_U\ge t$. This proves the
right-hand inequality.

For the other inequality take $0<t<\overline{\dim}_{\rm B} K$.
At arbitrarily small scales $r=2^{-m}$ choose a separated set
in $K$ with mutual distances at least $(2\diam K+2)r$ and
cardinality at least $2^{t'm}$ for some fixed
$t<t'<\overline{\dim}_{\rm B} K$. Along an address of each point
stop when the contraction ratio first drops below $r$. The
images of $K$ are separated by at least $r$, the ratios are
at least $r\min_i |a_i|$, and the lengths are $O(m)$. Keeping
one common length $n$ loses only a factor $O(m)$. Write $N$ for
the number kept and fix $C>0$ with $2^{-C}\le\min_i|a_i|$.
We may take $\log N\ge t(m+C)$.

Choose these blocks independently and uniformly and randomize
the phase uniformly among the $n$ possibilities. This gives
a stationary ergodic law on the original alphabet. Indeed the
$n$-th shift on each phase is a factor of the Bernoulli block
shift, and the shift cycles the phases. We have $n\chi\le m+C$.
Evaluate all $k$-block products at one point of $K$. By the
first differing block the resulting points have separation at
least $2^{-k(m+C)}$. For a given quotient map the corresponding
points lie in a single translate of $V$, so packing in this
bounded slice gives at most $O_V(2^{k(m+C)\dim V})$ possibilities.
Conditioning on the phase and the two partial end blocks costs
at most a constant independent of $k$ and allows cancellation
of the end maps on every quotient. Taking rates gives
\[
                nR_V\ge \log N-(m+C)\dim V .
\]
For $\dim V<t$ divide by $n\chi$ to obtain $S_V\ge t$.
Otherwise the dimension term suffices. The same law works for
all $V$, which proves the left-hand inequality.

\clearpage
\renewcommand{\area}{Index of results}
\phantomsection\label{allresults}
\addcontentsline{toc}{part}{Index of results}
\begingroup
\newcommand{\resultentry}[3]{%
  \noindent\hyperref[#1]{\makebox[9.6em][l]{\sffamily #2~\ref*{#1}}#3}%
  \nobreak\hspace{.5em}{\color{slate!55}\dotfill}%
  \makebox[2.1em][r]{\pageref{#1}}\par}
\newcommand{\resultgroup}[2]{%
  \par\vspace{.6em}\pdfbookmark[1]{#2}{results.#1}%
  \noindent{\normalsize\color{ink}\bfseries #2}\par\vspace{.18em}}
\section*{Index of results}
\noindent The entries link to the statements. For the analytic and conformal
proofs see the \hyperref[proofindex]{next page}. The \go{formal}{formal verification guide}
records the hypotheses used in Lean.

\small\setlength{\parskip}{0pt}\setlength{\parindent}{0pt}

\resultgroup{1}{Measures and attractors}
\resultentry{line:th:analytic}{Theorem}{Stationary measures on the interval}
\resultentry{line:cor:iid}{Corollary}{Independent letters and the entropy of a product}
\resultentry{line:t:formula}{Theorem}{The pressure of distinct interval maps}
\resultentry{plane:thm:real}{Theorem}{Real multipliers, curves and real homotheties}
\resultentry{plane:th:analytic}{Theorem}{Stationary measures in the three planar cases}
\resultentry{plane:t:formula}{Theorem}{Holomorphic attractors and optimization over projections}
\resultentry{plane:ex:seven}{Example}{A free system with seven maps and only two vertical digits}
\resultentry{sim:ordinary}{Theorem}{Invariant quotients and the dimensions of fibres}
\resultentry{sim:main}{Theorem}{Quotients depending on a common state}
\resultentry{sphere:thm:main}{Theorem}{Measures and attractors with full spherical span}
\resultentry{sphere:thm:intrinsic}{Theorem}{Counting restrictions to the smallest generalized sphere}
\resultentry{sphere:thm:low-order}{Theorem}{Low orders under a block approximation of spelling costs}
\resultentry{sphere:thm:exterior}{Theorem}{Prefix codes and low orders at a common exterior fixed point}
\resultentry{sphere:thm:measure-proof}{Theorem}{The measure formula for a stationary source}

\resultgroup{2}{What independence at a cut gives}
\resultentry{cut:le:cuts}{Lemma}{Equivalence at the cut and ergodicity of every power}
\resultentry{cut:le:ends}{Lemma}{One exceptional set at each end, uniform in word length}
\resultentry{cut:le:resample}{Lemma}{Resampling on a single typical set}
\resultentry{sim:prop:edits}{Proposition}{Testing the cut after changing finitely many letters}
\resultentry{sim:lem:span}{Lemma}{The affine span of a conditional support}
\resultentry{sim:lem:fixedrate}{Lemma}{Fixed-time rates and rates at returns}

\resultgroup{3}{How much a common state can change}
\resultentry{sim:cost}{Theorem}{The loss from using a fixed subspace}
\resultentry{sim:thm:tail}{Theorem}{The sharp weak second-moment threshold}
\resultentry{sim:normal}{Proposition}{When the ambient space gives the correct answer}
\resultentry{sim:zero-rotations}{Corollary}{The ambient formula at zero rotation entropy rate}
\resultentry{sim:ac-opposite}{Proposition}{A hidden common state with every finite word allowed}
\resultentry{sim:lem:orbit}{Lemma}{Orbits of subspaces for finitely many states}
\resultentry{sim:t:sharp-equality}{Theorem}{Attainment of the integer bound and the density at the cut}
\resultentry{sim:prop:rigid}{Proposition}{Equality of rates forces agreement on exact relations}
\resultentry{sim:prop:sharp-intersection}{Proposition}{A criterion using intersections of sets of pasts}
\resultentry{sim:l:sharp-record}{Lemma}{A record with full support and zero additional entropy rate}

\resultgroup{4}{Bridges, rotations and observation}
\resultentry{sim:thm:bridge}{Theorem}{The conditional law of a bridge of prescribed length}
\resultentry{sim:lem:bridge-tail}{Lemma}{The tail of a compact group extension}
\resultentry{sim:cor:bridge-gaps}{Corollary}{Several gaps in one comparison}
\resultentry{sim:cor:bridge-targets}{Corollary}{Prescribing rotations in a bridge}
\resultentry{sim:thm:rotate}{Theorem}{Rotation estimates when some words are forbidden}
\resultentry{sim:lem:delete}{Lemma}{A single restriction for many directions}
\resultentry{sim:prop:backward}{Proposition}{Exchanges from a stationary endpoint}
\resultentry{sim:prop:packet}{Proposition}{Testing a point with the original connecting words}
\resultentry{sim:ac-kernel}{Lemma}{A polynomial kernel concentrated near the identity}
\resultentry{sim:ac-spread}{Lemma}{Smoothing after a bounded number of products}
\resultentry{sim:ac-speed}{Lemma}{Linear speed of orthogonal representations}
\resultentry{sim:ac-energy}{Lemma}{Uniform mean square for matrix coefficients}
\resultentry{sim:ac-compact}{Lemma}{Smoothing with bounded displacement}
\resultentry{sim:ac-polynomial-tests}{Proposition}{Tests at every polynomial resolution}

\clearpage
\phantomsection\label{proofindex}
\section*{Index of results}
\noindent\go{allresults}{Formulas and stationary sources}\hfill
\go{pressure:guide}{Comparing the pressure proofs}

\resultgroup{5}{Analytic coordinates and the precision of an observation}
\resultentry{line:p:obstruction}{Proposition}{The derivative obstruction in a common similarity coordinate}
\resultentry{line:p:periodic}{Proposition}{Recognizing a common coordinate by periodic multipliers}
\resultentry{plane:lem:coord}{Lemma}{Fixed points and linearization on a plane domain}
\resultentry{plane:ex:common}{Example}{Why a common fixed point must be excluded}
\resultentry{line:p:rough}{Proposition}{The entropy cost of exponential accuracy on the interval}
\resultentry{joint:le:exp}{Lemma}{Doubly exponential accuracy and the projective case}
\resultentry{joint:pr:tree}{Proposition}{A summable estimate for refinement at remote scales}

\resultgroup{6}{From local comparisons to a bound for two histories}
\resultentry{line:t:sch-reach}{Theorem}{Local disk actions from interval comparisons}
\resultentry{plane:t:cmp-disks}{Theorem}{Local disk actions in the presence of a nonreal multiplier}
\resultentry{line:thm:graph}{Theorem}{Counting edges in a graph on four disks}
\resultentry{line:cor:copies}{Corollary}{Bounding the combined mass of two couplings}
\resultentry{joint:p:two}{Proposition}{Two histories with a separate threshold at each chosen step}

\resultgroup{7}{Collisions and the pressure deficit on the interval and in the plane}
\resultentry{line:l:collision}{Lemma}{From collision probabilities to loss of label entropy}
\resultentry{line:p:many}{Proposition}{Detecting several discrepancies by independent insertions}
\resultentry{plane:p:guard}{Proposition}{Collisions with independent insertions in the plane}
\resultentry{line:l:orth}{Lemma}{Independent spaces of infinitesimal coordinate changes}
\resultentry{line:p:transfer}{Proposition}{Recovering the inner map of an interval composition}
\resultentry{plane:p:reverse}{Proposition}{Recovering an inner holomorphic map}
\resultentry{line:t:clock-transfer}{Theorem}{From reverse tests to a point observation on the interval}
\resultentry{plane:p:clock}{Proposition}{From a sequence of words to a point in the holomorphic case}
\resultentry{line:p:gate}{Proposition}{A random change of scale at small entropy cost}
\resultentry{line:l:gate-growth}{Lemma}{Entropy growth under independent addition}
\resultentry{line:c:tail}{Corollary}{The remaining entropy at fine scales on the interval}
\resultentry{plane:c:tail}{Corollary}{The remaining entropy at fine scales in the holomorphic case}
\resultentry{line:p:base}{Proposition}{Information visible at exponential accuracy}
\resultentry{line:p:splice}{Proposition}{Combining the estimates at three ranges of resolution}
\resultentry{line:lem:posterior}{Lemma}{Two independent samples conditional on one report}
\resultentry{line:prop:entropy}{Proposition}{An entropy estimate for shorter intervening words}

\resultgroup{8}{Free words and projective selection}
\resultentry{plane:cor:free}{Corollary}{The free case of the holomorphic set formula}
\resultentry{line:t:mobius-selection}{Theorem}{Free selection at polynomial cost on the projective line}
\resultentry{line:l:mobius-places}{Lemma}{Simultaneous matrix bounds at several absolute values}
\resultentry{plane:prop:complex-projective}{Proposition}{Dimension in the complex projective case}
\resultentry{plane:lem:complex-allowed}{Lemma}{Weighted selection for complex projective maps}
\resultentry{plane:lem:complex-table}{Lemma}{A finite test for a nonreal multiplier}
\resultentry{plane:lem:complex-length}{Lemma}{Choosing the test words at the same length}
\resultentry{plane:prop:complex-full-length}{Proposition}{Preserving a nonreal multiplier at the original word length}

\resultgroup{9}{Derivatives and codes in higher dimensions}
\resultentry{sphere:lem:zar}{Lemma}{Zariski density of positive words and of the attractor}
\resultentry{sphere:prop:derivative-law}{Proposition}{Entropy growth in the full derivative}
\resultentry{sphere:cor:derivative-flag}{Corollary}{Exceptional cells for derivative measurements}
\resultentry{sphere:lem:measure-direction-table}{Lemma}{A finite set of directions for testing coefficients}
\resultentry{sphere:prop:measure-exponential}{Proposition}{An information bound at exponential accuracy}
\resultentry{sphere:lem:loc-ac}{Lemma}{Localizing every difference with a single prefix}
\resultentry{sphere:thm:free-code}{Theorem}{One free code for products of all lengths}
\resultentry{sphere:lem:code-quotient}{Lemma}{A quotient estimate using partial flags}
\resultentry{sphere:lem:code-escape}{Lemma}{Avoiding a polynomial zero set at prescribed lengths}
\endgroup

\clearpage
\renewcommand{\area}{References}
\phantomsection


\addcontentsline{toc}{part}{References}
\begin{thebibliography}{99}
\raggedright

\bibitem{ABRS}
A.~Algom, S.~Ben Ovadia, F.~Rodriguez Hertz and M.~Shannon.
\emph{How linear can a non-linear hyperbolic IFS be?}
\arX{2410.22145}.

\bibitem{Ba}
S.~Baker.
\emph{Iterated function systems with super-exponentially close cylinders}.
\arX{1909.04343}.

\bibitem{BS}
S.~Baker and T.~Sahlsten.
\emph{Spectral gaps and Fourier dimension for self-conformal sets with overlaps}.
\arX{2306.01389}.

\bibitem{BK}
B.~B\'ar\'any and A.~K\"aenm\"aki.
\emph{Super-exponential condensation without exact overlaps}.
\arX{1910.04623}.

\bibitem{BridgeBerbee}
H.~Berbee.
\href{https://ir.cwi.nl/pub/2487/2487D.pdf}{\emph{Periodicity and absolute regularity}}.
Israel J. Math. \textbf{55} (1986), 289--304.

\bibitem{BridgeCP}
Z.~Coelho and W.~Parry.
\href{https://www-users.york.ac.uk/~zc3/download/endo.pdf}{\emph{Shift endomorphisms and compact Lie extensions}}.
Bol. Soc. Brasil. Mat. (N.S.) \textbf{29} (1998), 163--179.

\bibitem{Deb}
{\L}. D\k{e}bowski.
\emph{On hidden Markov processes with infinite excess entropy}.
\arX{1211.0834}.

\bibitem{EVS}
A.~Eremenko and S.~van Strien,
\emph{Rational maps with real multipliers}, \arX{0810.2260}.

\bibitem{Feng}
D.-J.~Feng.
\emph{Dimension of invariant measures for affine iterated function systems}.
\arX{1901.01691}.

\bibitem{FH}
D.-J.~Feng and H.~Hu.
\emph{Dimension theory of iterated function systems}.
\arX{1002.2036}.

\bibitem{FR}
Z.~Feng and A.~Rapaport.
\emph{Dimension of self-conformal measures associated to an
exponentially separated holomorphic IFS}.
\arX{2608.17137v1}.

\bibitem{GK}
P.~G\'acs and J.~K\"orner.
\href{https://cs-web.bu.edu/faculty/gacs/papers/commoninf.pdf}{\emph{Common information is far less than mutual information}}.
Problems of Control and Information Theory \textbf{2} (1973).

\bibitem{EO}
Axel Hu.
\href{https://hexagonmath.org/2612.02957v1}{\emph{Exact overlaps and full slices for self-similar sets and measures in Euclidean space}}.
Hexagon 2612.02957v1, December 2026.

\bibitem{GW}
Axel Hu.
\href{https://github.com/AxelHu/entropy-and-tensors/tree/718c7450b1c71325da75f55ed386fa8d35541c4d/papers/guarded-words}{\emph{Guarded words and low-order dimensions of self-similar measures}}.
Preprint \#114.

\bibitem{DC}
Axel Hu.
\href{https://github.com/AxelHu/entropy-and-tensors/tree/718c7450b1c71325da75f55ed386fa8d35541c4d/papers/dependent-clock}{\emph{Exact overlap rates with a dependent clock}}.
Preprint \#116.

\bibitem{AO}
Axel Hu.
\href{https://github.com/AxelHu/math-research/tree/956af5d780a26c9f90b64de73b09154b075c242b/papers/analytic-overlaps}{\emph{Exact overlaps for real analytic contractions on the line}}.
Preprint \#223, revision 4.

\bibitem{DP}
Axel Hu.
\href{https://github.com/AxelHu/math-research/tree/956af5d780a26c9f90b64de73b09154b075c242b/papers/distinct-pressure}{\emph{Distinct products and the dimension of real analytic attractors}}.
Preprint \#246, revision 3, with the addendum on four-disk graphs.

\bibitem{RC}
Axel Hu.
\href{https://github.com/AxelHu/math-research/tree/956af5d780a26c9f90b64de73b09154b075c242b/papers/weighted-spectrum}{\emph{Low-order dimensions, stationary laws and exact overlaps}}.
Preprint \#247, revision 3.

\bibitem{QB}
Axel Hu.
\href{https://github.com/AxelHu/math-research/tree/956af5d780a26c9f90b64de73b09154b075c242b/papers/dependent-overlaps}{\emph{Exact overlaps for quasi-Bernoulli sources}}.
Preprint \#249, revision 2.

\bibitem{DR}
Axel Hu.
\href{https://github.com/AxelHu/math-research/tree/956af5d780a26c9f90b64de73b09154b075c242b/papers/dependent-rotations}{\emph{Exact overlaps with dependent rotations}}.
Preprint \#251, revision 4.

\bibitem{RM}
Axel Hu.
\href{https://github.com/AxelHu/math-research/tree/956af5d780a26c9f90b64de73b09154b075c242b/papers/real-multipliers}{\emph{Real multipliers and changes of word order in holomorphic iterated function systems}}.
Preprint \#252.

\bibitem{CS}
Axel Hu.
\href{https://github.com/AxelHu/math-research/tree/956af5d780a26c9f90b64de73b09154b075c242b/papers/common-states}{\emph{Common states and exact overlaps for dependent similarities}}.
Preprint \#253, revision 2.

\bibitem{CM}
Axel Hu.
\href{https://github.com/AxelHu/math-research/tree/956af5d780a26c9f90b64de73b09154b075c242b/papers/holomorphic-overlaps}{\emph{Exact overlaps for holomorphic iterated function systems}}.
Preprint \#254, revision 3.

\bibitem{HP}
Axel Hu.
\href{https://github.com/AxelHu/math-research/tree/956af5d780a26c9f90b64de73b09154b075c242b/papers/holomorphic-pressure}{\emph{Distinct products and the dimension of holomorphic attractors}}.
Preprint \#256.

\bibitem{LS}
Axel Hu.
\href{https://github.com/AxelHu/math-research/tree/956af5d780a26c9f90b64de73b09154b075c242b/papers/holomorphic-spectra}{\emph{Low-order dimensions for holomorphic systems and the failure of stationary optimization}}.
Preprint \#260.

\bibitem{MO}
Axel Hu.
\href{https://github.com/AxelHu/math-research/tree/956af5d780a26c9f90b64de73b09154b075c242b/papers/mobius-overlaps}{\emph{Exact overlaps and dimension for conformal systems in higher dimensions}}.
Preprint \#262, revision 2.

\bibitem{Cut}
Axel Hu.
\href{https://github.com/AxelHu/math-research/tree/956af5d780a26c9f90b64de73b09154b075c242b/papers/cut-overlaps}{\emph{Exact overlaps with infinite past--future information}}.
Preprint \#270.

\bibitem{JR}
T.~Jordan and A.~Rapaport.
\emph{Dimension of ergodic measures projected onto self-similar
sets with overlaps}.
\arX{1908.00271}.

\bibitem{Ka}
A.~K\"aenm\"aki.
\emph{Exponential separation of self-conformal systems}.
\arX{2609.23743}.

\bibitem{BridgeKI}
Y.~Kawada and K.~It\^o.
\href{https://www.jstage.jst.go.jp/article/ppmsj1919/22/12/22_12_977/_article}{\emph{On the probability distribution on a compact group. I}}.
Proc. Phys.-Math. Soc. Japan (3) \textbf{22} (1940), 977--998.

\bibitem{KK}
S.~Kittle and C.~Kogler.
\emph{The exact overlaps conjecture for self-similar measures on the real line}.
\arX{2610.10511}.

\bibitem{OA}
OpenAI.
\href{https://github.com/openai/math/tree/main/preprints/The-entropy-rate-dimension-formula-for-self-similar-measures-on-the-line-September-24-2026}{\emph{The entropy-rate dimension formula for self-similar measures on the line}}.
September 2026.

\bibitem{R}
A.~Rapaport.
\emph{Dimension of self-conformal measures associated to an exponentially
separated analytic IFS on $\mathbb R$}.
\arX{2412.16753v2}.

\bibitem{T}
S.~Troscheit.
\emph{Arbitrary dimension drop of self-conformal attractors on the line}.
\arX{2612.09661}.

\end{thebibliography}
\end{document}